\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage[a4paper,margin=23mm,footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxmath,mathrsfs,microtype}
\DeclareFontFamily{U}{rsfs}{\skewchar\font127 }
\DeclareFontShape{U}{rsfs}{m}{n}{<-6.5>rsfs5<6.5-8>rsfs7<8->rsfs10}{}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=2]{hyperref}
\hypersetup{pdfauthor={Kaiwen Jin},pdftitle={Global approximate and null controllability of the focusing cubic heat equation}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\allowdisplaybreaks[2]
\begin{document}
\title{Global approximate and null controllability \\of the focusing cubic heat equation}
\author{Kaiwen Jin\thanks{\texttt{yui.ui.siki@gmail.com}}}
\date{December 22, 2026}
\maketitle

\begin{abstract}
For the heat equation with source $y^3$ on a smooth bounded connected domain, we determine the closure of the states reachable in any prescribed positive time from any bounded datum. Bounded signed controls in an arbitrary nonempty interior open set give exact control to zero and approximate control to every $L^p$ target for $1\le p<\infty$. In the uniform norm the closure consists precisely of continuous functions vanishing on the boundary. The trajectories remain bounded. The key step is to add a smooth increment supported in a doubled ball by forcing only the smaller ball, to arbitrary uniform accuracy in arbitrarily short time. We construct oscillations near a sphere and choose their normal profile to make the nonlinear mass of the residual front decay. Chains of balls then carry the increments across the domain, first to reach the small-data regime for null control and then to leave zero for the target.
\end{abstract}

\section{Introduction}

Consider the Dirichlet problem
\begin{equation}
 \partial_t y-\Delta y=y^3+\mathbf 1_\omega u
   \quad\text{in }(0,T)\times\Omega,\qquad
 y|_{\partial\Omega}=0,\qquad y(0)=y_0 .                 \tag{1}\label{physical}
\end{equation}
Can a localized force bring a solution arbitrarily close to a prescribed profile at a given time? Can it bring the solution exactly to rest? These questions are distinct for semilinear heat equations \cite[pp.~589--590]{fz}. In \eqref{physical} the reaction amplifies either sign. The solution must stay bounded even in regions of large initial values far from the actuator.

For small bounded data, Le Balc'h and Takahashi \cite[Theorem 1.2]{local} obtain a bounded null control with additional regularity of an odd root, by weighted observability, duality and a fixed point argument. We use their result once the solution is small. Reaching this regime is the global problem. See \cite[pp.~241--242]{local} for the role of parity.

Le Balc'h \cite[Theorem 1.1]{log} proves global null controllability in arbitrary time for $K y\log^p(2+|y|)$ with either sign of $K$ and $1<p<2$. The cubic grows faster. For certain fixed-sign sources Fern\'andez-Cara and Zuazua \cite[Theorem 1.1 and Remark 1.1]{fz} show that localized control cannot prevent blow-up. Buffe, Duca and Parada \cite[\S1.5]{bdp} raise the blow-up issue for the focusing cubic. Here changing the sign of $y$ reverses the source, leaving room for signed controls.

We treat the null control problem of \cite{aim} and determine the closure of the reachable set. We use $\Delta=\sum_{j=1}^d\partial_{x_j}^2$ and extend the control by zero. All data, states and controls are real and may change sign.
Let $d\ge1$, let $\Omega\subset\mathbb R^d$ be a bounded connected smooth domain and let $\omega\Subset\Omega$ be a nonempty open set. For $T>0$ and $y_0\in L^\infty(\Omega)$ let $\mathcal R_T(y_0)$ consist of all traces $y(T)$ obtained from controls $u\in L^\infty((0,T)\times\omega)$ and weak solutions of \eqref{physical} satisfying
\[
\begin{gathered}
 y\in L^\infty((0,T)\times\Omega)\cap C([0,T];L^2(\Omega))
                   \cap L^2(0,T;H^1_0(\Omega)),\\
 y_t\in L^2(0,T;H^{-1}(\Omega)).
\end{gathered}
\]
The two endpoints are taken in $L^2(\Omega)$. The derivative is distributional and for almost every time and every $\phi\in H^1_0(\Omega)$,
\[
 \langle y_t,\phi\rangle+\int_\Omega\nabla y\cdot\nabla\phi
       =\int_\Omega y^3\phi+\int_\omega u\phi .
\]
Write $C_0(\Omega)=\{g\in C(\overline\Omega):g|_{\partial\Omega}=0\}$.
\begin{theorem}\label{main}
For every $d,\Omega,\omega$ as above, every $T>0$, $y_0\in L^\infty(\Omega)$ and $1\le p\le\infty$,
\[
 0\in\mathcal R_T(y_0),\qquad
 \overline{\mathcal R_T(y_0)}^{\,L^p(\Omega)}=X_p,\qquad
 X_p=
 \begin{cases}
 L^p(\Omega),&1\le p<\infty,\\
 C_0(\Omega),&p=\infty .
 \end{cases}
\]
In particular, for each $y_1\in X_p$ and $\varepsilon>0$ one can choose a bounded control and a bounded solution on the whole interval with
$\|y(T)-y_1\|_{L^p(\Omega)}<\varepsilon$.
The bounds may depend on all these choices.
\end{theorem}

Even at exceptional times the continuous $L^2$ representative obeys the spacetime bound, by almost everywhere subsequential convergence from ordinary times. We impose no initial boundary compatibility or common amplitude bound.

\paragraph{How the control spreads.}
A short, large force in a ball can approximately add a smooth function supported there. Multiplying such functions cannot enlarge the support. Proposition~\ref{addition} reaches the \emph{doubled} ball from any state in $C_0(\Omega)$. Controlling errors only at the ends of interventions, we follow a chain of overlapping balls and approximate the negative of a smoothed initial state. Small-data null control brings us to rest. The same chain lets us leave zero for a smooth target. Waiting at zero accommodates the variable duration of this last motion.

\paragraph{The remainder on a sphere.}
We generate rapid oscillations on a shell outside the actuator. Their departure from a nearly periodic profile leaves the desired bounded field and a large signed front on a sphere. Height $B$ and width $1/B$ allow order-one normal mass. On the time scale $1/B^2$ both diffusion and reaction contribute at leading order. Even a zero initial integral leaves the cubic contribution to deal with. We choose successive extremal heights in a one-dimensional solution to cancel the limiting mass, including this contribution. Free evolution can then remove the front.

\paragraph{Realizing the oscillations.}
As the number of oscillations grows, a small relative frequency error can displace a peak by a whole period. Counting zeros fixes the absolute phase and lets us prescribe each peak's departure. We correct the normal profile, then account for angular variation of the initial state. We control the error at departure on a finite angular band and obtain an exact solution outside the actuator by a second estimate on all modes. Keeping the ordinary exterior evolution preserves the physical boundary condition.

\paragraph{Reading the proof.}
Section~\ref{sec2} reduces control to local addition and removal of the signed front. Sections~\ref{sec3}--\ref{sec5} analyze normal oscillations and \S\S\ref{sec6}--\ref{sec10} construct the line solution. Sections~\ref{sec11}--\ref{sec15} give the shell estimates. Sections~\ref{sec16}--\ref{sec17} construct and join the physical solutions, proving exact null control. Section~\ref{approx} proves the approximation and the restriction at the uniform endpoint.

\tableofcontents

\section{Short controls and a signed remainder}\label{sec2}
We first show how to propagate additions by controlling only their terminal errors. We then show that free evolution removes a potentially large error concentrated near a sphere.

\paragraph*{Conventions.}
Fields are real except in transforms and analytic extensions. Use Lebesgue measure with the indicated densities, probability surface measure on spheres, and essential sup norms. The density in normal Hilbert norms is given locally. For complex fields take sesquilinear pairings and their real part in quadratic identities, or treat both components separately. Unless otherwise specified a microscopic box of radius $R$ has spatial radius $R$ and duration comparable to $R^2$. Parabolic $C^\alpha$ uses $|x-x'|+|t-t'|^{1/2}$, and order $2+\alpha$ controls two spatial derivatives and one time derivative with their Hölder seminorms. Primes denote spatial derivatives. The index $k$ in $p_k$ enumerates equilibria. Locally $p$ may denote an exponent, tangential variable or derivative. The constant $C$ may increase. In $\lesssim,\asymp$ constants may depend on fixed data, dimension, cutoffs, margins and derivative orders, but are uniform in the running scale or index. Limits in all fixed norms use diagonal selection over compact boxes and integer orders. The physical Dirichlet generator is $+\Delta$ and the free line kernel is $G_t$ of \S\ref{p25}. Artificial endpoints in auxiliary inverses impose no condition inside $\Omega$. The ordinary evolution and final outer problem use the physical boundary.

We number selected equations within each numbered subsection. The tags can have gaps. References from elsewhere specify the subsection. Weights and spatial variables can change with coordinates.

\paragraph*{Bounded evolution and the final time interval.}

For the Dirichlet heat semigroup $S(t)$ we use positivity, Gaussian domination, strong continuity on $L^2$ and $C_0$, and the $L^2$ energy estimate \cite{heat,energy,hunter}. See \S\ref{analytic} for regularity.
Write $\mathcal C=C_0(\Omega)$. For a force $f$, the integral equation
\[
 y(t)=S(t)y_0+\int_0^t S(t-s)(y^3+f)(s)\,ds
\]
is contractive for short time on a sup ball of radius $R>\|y_0\|_\infty+\int\|f\|_\infty+1$. The nonlinear term costs at most $tR^3$ with Lipschitz constant $3tR^2$. Use the heat kernel in spacetime essential sup for measurable data and continuous $\mathcal C$ paths for $\mathcal C$ data with integrable $\mathcal C$ forcing. Iteration up to first exit gives continuation while bounded. Gronwall bounds changes by $e^{3R^2t}$ times the sum of initial and time-integrated forcing discrepancies. For bounded solutions and forces on finite intervals the right side of the PDE is in $L^2$, giving the energy formulation and continuous $L^2$ traces. Short free evolution smooths by local Hölder bounds up to homogeneous sides followed by differentiation on smaller cylinders. We use smooth ordinary fields away from initial time or after this smoothing gives compatible data.

For null control Le Balc'h and Takahashi \cite[Theorem 1.2, (1.13)--(1.18) and Definition 2.4]{local} with $N=3$, $n=1$, $p=2$ and duration $T/2$ give a fixed sup threshold $\delta>0$. Use their entire bounded forcing $h\chi_\omega$ in (1.13), if necessary on a smaller interior ball with zero extension to $\omega$. The source sign and coefficient agree with \eqref{physical}. We need only boundedness, which also gives energy traces as above. It suffices to enter this small ball strictly before $T/2$.

\subsection{From a local addition to the small-data ball}\label{p65}

\begin{proposition}[Local addition]\label{addition}
There is a fixed $D>2$ such that, if $\overline B(x_c,Da)\subset\Omega$ and $a>0$, one can make the following addition. For every $g\in\mathcal C$, $F\in C_c^\infty(B(x_c,2a))$, $\epsilon>0$ and $t_0>0$, a bounded signed force supported in a compact spatial subset of $B(x_c,a)$ gives a bounded solution $y$ with
\[
       y(0)=g,\qquad \|y(t_1)-g-F\|_\infty<\epsilon,\qquad 0<t_1<t_0 .
\]
The trajectory is continuous in $\mathcal C$ and the force admits approximation in $L^1_t\mathcal C$ by step functions with spatial support in the same ball.
\end{proposition}

We prove the proposition in \S\ref{sec17}. By density one may take smooth compact spatial step values. Spending part of the time and tolerance on free smoothing of $g$ allows smooth initial data in the construction. Time and amplitude may depend on $a,g,F$ and accuracy.

\paragraph{Consequence of Proposition~\ref{addition}.} Call an open $O\subset\Omega$ \emph{available} if we can approximate $g+F$ in arbitrarily short time from any $g\in\mathcal C$ for every $F\in C_c^\infty(O)$, to arbitrary sup accuracy by bounded controls in $\omega$ with bounded continuous $\mathcal C$ trajectories. Initially $\omega$ is available. The force $F/h$ over time $h$ gives a bounded state for small $h$ by the integral formula with radius $2+2\|g\|+2\|F\|$. The error tends to zero by strong heat continuity.

For available $O$ we can follow any bounded $\mathcal C$ trajectory whose force admits $L^1_t\mathcal C$ approximation by steps in $C_c^\infty(O)$, to arbitrary terminal accuracy with arbitrarily little extra time. Indeed, replacing the force by such steps preserves existence and changes the solution uniformly little by Gronwall on a ball exceeding its bound by one. For each constant force $f$ alternate free steps of length $h$ with formal additions of $hf$. From a point on the forced trajectory the local error is at most
\[
    h\sup_{0\le s\le h}\|(e^{s\Delta_D}-1)f\|+C h^2.
\]
Indeed forced and free states differ by $O(h)$ during the step. The free map is $e^{Ch}$-Lipschitz on the chosen ball for short steps. Since the one-step bound is $o(h)$ by strong continuity, iteration and first exit give convergence at mesh points and bounded free segments. Fix the resulting finite mesh. Replace each formal addition from the actual current state by an available impulse with sufficiently small error and duration. The same Lipschitz estimate propagates endpoint errors independently of the size attained \emph{during} each individually bounded impulse.

If $O$ is available, $B(x_c,a)\subset O$ and $\overline B(x_c,Da)\subset\Omega$, follow the trajectory of Proposition~\ref{addition} with some duration and error to spare. Thus $B(x_c,2a)$ is available. Unions preserve availability by a finite subcover of each compact support, a subordinate partition and successive additions. Connect a point of $\omega$ to any point of $\Omega$ by a polygonal path in the connected open domain. Choose $a$ below the starting inradius in $\omega$ and below the path clearance divided by $D$. With steps shorter than $a/2$ each next radius-$a$ ball lies in the preceding doubled ball. Finite iteration and the union property give availability of $\Omega$.

We use availability first in \S\ref{sec17} to approximate the negative of the smoothed initial datum and then in \S\ref{approx} to approximate a target from rest.

\subsection{Free evolution of a thin signed front}\label{p64}

For Proposition~\ref{addition} fix a sphere $\Sigma=\{|x-x_c|=R_f\}$ strictly inside $B(x_c,Da)$. We will use $R_f=5a/2$ and choose $D$ sufficiently large. Set $q=R_f-|x-x_c|$, $B\to\infty$ and $H=(1+\log B)^b$ for fixed $b>0$. Let $0\le\chi\le1$ be a smooth normal cutoff supported in a fixed regular annulus about $\Sigma$, equal to one near it.

\begin{lemma}\label{thin} Suppose we can reach in time $o(1)$ the state
\[
               g+F+d_B+\chi B U_B(0,Bq)+e_B.                      \tag{1}
\]
All fields are continuous with the prescribed boundary behavior. Assume $\|d_B\|_\infty=o(1)$. The error $e_B$ is supported in a fixed regular annulus, is bounded by $C B$ and satisfies
\[
       \int\sup_{p\in\mathbb S^{d-1}} |e_B(q,p)|\,dq
                              =o((\log B)^{-1/2}).                 \tag{2}
\]
Let $U_B(h,z)$ be real cubic heat solutions on the line for $0\le h\le H$, satisfying
\[
 \begin{aligned}
   &\sup_{h,B}(\|U_B(h)\|_\infty+\|\partial_z U_B(h)\|_\infty)<\infty,
       \qquad \sup_B\int_0^H\|U_B(h)\|_\infty^2\,dh<\infty,\\
   &\sup_z (1+|z|)(|U_B(h,z)|+|\partial_z U_B(h,z)|)
                                           \le C(1+H)^c,\\
   &\|U_B(H)\|_1=o((\log B)^{-1/2})
 \end{aligned}  \tag{3}
\]
for fixed $c$. Then a free interval of length $o(1)$ gives the required terminal approximation. In particular one may use a fixed solution satisfying the first two bounds uniformly and $\|U(h)\|_1\le C(1+h)^{-\gamma}$ for some $\gamma>0$ by choosing $b>1/(2\gamma)$.

\end{lemma}
\begin{proof} Let $P$ be the ordinary free solution from $g+F+d_B$, bounded uniformly on a fixed short interval. Compare during elapsed time $t\le H/B^2$ to
\[
              V=P+\chi B U_B(B^2t,Bq).
\]
The residual lies in a fixed regular annulus. Drift, cutoff derivatives and mixed products with $P$ cost $O(B^2)$, so its $L^1_tL^\infty_x$ norm is polynomially bounded in $1+H$. In the time integral of the radial $L^1$ norm of the angular sup they cost $O(B^{-1}(1+\log B)(1+H)^{C_0})$ by (3) and $\int_{|z|\le CB}(1+|z|)^{-1}dz=O(\log B)$. The remaining term $(\chi-\chi^3)B^3U_B^3$ occurs only at $|q|\ge c_0>0$, costing at most $CB^{-2}H(1+H)^{3c}$ in either norm. Mild subtraction suffices for initially continuous $P$. Also (3) bounds $\int\|V\|_\infty^2dt$ uniformly.

For bounded $l$ supported on a fixed regular annulus set $m=\int\sup_p|l(q,p)|\,dq$. Then
\[
 \|S(t)|l|\|_\infty\le \min(\|l\|_\infty,Cm/\sqrt t),\quad
 \int_{I}\sup_p S(t)|l|(q,p)\,dq\le C m                            \tag{4}
\]
for $0<t\le1$ and any fixed regular concentric annulus $I\Subset\Omega$, identified also with its radial interval. Indeed for radii $s,s'$ in a compact positive interval the squared distance is $(s-s')^2+ss'|\theta-\theta'|^2$. Integrating the free Gaussian in the initial angle gives $Ct^{-1/2}e^{-c(q-q')^2/t}$ by a local chart and exponential decay off it. For separated radii absorb powers of $t$ by reducing the Gaussian exponent. In dimension one sum over two rays. Off a slightly larger annulus the $m/\sqrt t$ bound gains $e^{-c_1/t}$.

Let $E$ be $S(t)|e_B|$ plus the free heat convolution of the absolute residual of $V$. On this first interval
\[
                        \int\|E(t)\|_\infty^2dt=o(1).              \tag{5}
\]
Indeed integrating the square of (4) up to time one costs $Cm^2(1+\log_+(B/m))=o(1)$ for $e_B$ by (2), with zero cost for $m=0$. For the residual multiply the polynomial bound by $\sqrt H/B$ to estimate the $L^2_t$ norm. The actual discrepancy $D$ from $V$ satisfies
\[
              |D(t)|\le E(t)\exp\!\left(
             C\int_0^t(\|V\|_\infty^2+\|D\|_\infty^2)\,ds\right).
\]
This follows from a scalar upper bound on the difference potential in the heat formula. Under $\int\|D\|_\infty^2\le1$, (5) closes the bootstrap, and the finite sup for each $B$ gives continuation. At $H/B^2$, (4) and the residual mass bound give discrepancy $O(B)$ satisfying (2) on a slightly larger annulus and $o(1)$ uniformly outside by Gaussian decay. Split it smoothly there. By (3) the remaining front in $V$ satisfies (2), while $P$ tends uniformly to $g+F$ by heat continuity and initial convergence.

Repeat (4)--(5) relative to free evolution from the new bounded part on a fixed short interval, now without profile or residual. After $t_B\downarrow0$ with $m/\sqrt{t_B}\to0$ the sup error is $o(1)$. This also allows bounded errors on strips of width $o((\log B)^{-1/2})$ in $e_B$. Perturbative errors require no signed cancellation.\end{proof}

\subsection{Local estimates used in the construction}\label{analytic}

We use interior parabolic estimates on backward cylinders shrunk by fixed factors. Under uniform ellipticity and corresponding coefficient bounds, bounded solutions and forcing give a Hölder gradient with smaller exponent, and Hölder forcing gives a parabolic $2+\alpha$ estimate \cite{reg,holder,wang,strong}. We use the local $L^2$ to sup estimate with bounded divergence-form forcing, including homogeneous lateral data \cite{sup}. Differentiate smooth-coefficient equations on successively smaller cylinders. The same conventions apply at a smooth homogeneous Dirichlet side after straightening. In one space dimension two spatial derivatives and one time derivative in $L^2$ give a uniform Hölder modulus on smaller boxes including their final slice \cite{embed}. On finite slabs use the linear Dirichlet $L^2$ estimate, including transposition for solutions obtained by duality \cite{strong}. These estimates use local units. Regularity at fixed frequency may cost frequency-dependent constants for slabs or finite systems. We give separate uniform estimates for limits.

We use the spectral theorem and the variational principle for semibounded closed forms \cite{spectral}, specifying the form domain and scalar product mass at singular endpoints.

\section{Stationary oscillations in similarity variables}\label{sec3}
To leave behind a prescribed smooth function we construct half-line profiles with many zeros. We map the half-line to a finite interval and rescale by the prescribed lobe count, revealing a singular oscillator at the end farthest from the source.

\subsection{The cubic oscillator and two variational estimates}\label{p01}
Let $q$ be the periodic solution of $q''+q^3=0$ with $q(0)=0$, $q^\prime(0)=1/\sqrt{2}$.
Set
\[
 d_* =2\sqrt 2\int_0^1(1-u^4)^{-1/2}\,du,\qquad C_*=d_*^4/12.
\]
By the first integral and integration by parts, the first positive arch of $q$ has height one and length $d_*$, with $\int_0^1 q(d_*y)^4\,dy=1/3$. Hence on a Dirichlet interval of length $l$,
\[
             \int u'^2\ge (d_*^2/\sqrt3) l^{-3/2}\sqrt{\int u^4}.
\]
Indeed compactness gives a nonnegative minimizer at unit fourth mass. After rescaling, the multiplier rule and initial value uniqueness identify it with the positive arch. To see $d_*>3.70$, substitute $u=\sin\theta$ and expand $(1-\cos(2\theta)/3)^{-1/2}$ uniformly. Odd terms integrate to zero, and terms of orders zero, two and four give $(2\pi/\sqrt3)(1+3/(8\cdot18)+105/(128\cdot 8\cdot81))>3.70$ as a lower bound.

For the first lobe adjoining the singular endpoint, the quotient with potential $2/y^2$ will enter the spectral bound in \S\ref{p09}. Take $a_*=1.385$ and test in unit coordinates with

\[
             p(y)=y^2(1+y-2y^2-2y^3+2y^4)
\]

Termwise integration gives $1889/3465$ and $4375337/3346393050$ respectively for the integrals below, before squaring. Hence

\[
 \frac{3}{d_*^4 a_*^3}
    \frac{(\int_0^1 (p'^2+2p^2/y^2))^2}{\int_0^1 p^4}<a_* .
\]

\subsection{The Dirichlet similarity operator}\label{p02}
Consider $u_t=u_{xx}+u^3$ for $x>0$, with zero trace at $x=0$ and $t>0$.
Put $s=\log(t)$, $\xi=x/\sqrt{t}$, $v=\sqrt{t}\,u$, $\rho=e^{\xi^2/4}$, $w=\sqrt\rho\,v$. Then
\[
 v_s=v_{\xi\xi}+\xi v_\xi/2+v/2+v^3,\qquad
 w_s=-H w+\rho^{-1} w^3,\qquad
 H=-\partial_{\xi\xi}+\xi^2/16-1/4.
\]
The Dirichlet form domain in $L^2(d\xi)$ is $\mathcal V=H^1_0\cap\{\xi w\in L^2\}$. Odd reflection gives eigenvalues $\lambda_j=(2j-1)/2$, $j\ge1$. Indeed conjugation by $e^{-\xi^2/8}$ makes $H$ triangular on odd polynomials with this diagonal. For polynomial density, weighting an orthogonal function by the Gaussian gives an entire Fourier transform vanishing to all orders at zero. The eigenfunctions are Gaussian multiples of odd polynomials of successive degrees with $j-1$ simple positive zeros by orthogonality in $\xi^2$.

\subsection{A finite interval and control of the end near infinity}\label{p03}
We need the scalar estimate but allow any fixed $m$ independent components, with $V^{[3]}$ denoting componentwise cubing.
For a half-line solution $Y(t,r)$ at physical position $r$ use $s=\log t$, $x=r/\sqrt t$, $W=\sqrt t\,Y$ and set
\[
       \sigma=e^{-x^2/12},\quad z=\int_0^x \sigma,\quad
       D=\sqrt{3\pi},\quad d=D-z,\quad h=(1/3-x^2/18)/\sigma^2 .
\]
A shift of the physical time origin by $t_0>0$ allows finite initial similarity time. On $H^1_0(0,D)^m$ define
\[
 \mathcal A(V)=\int(|V_z|^2-h|V|^2),\quad
 B(V)=\int\sum_i V_i^4,\quad E=\mathcal A/2-B/4.
\]
Integrals use $dz$ unless specified. The fourth power of the Euclidean norm and the sum of fourth powers are comparable with constants depending on $m$. For $W=\sigma V$ the unperturbed equation becomes
\[
                          V_s=\sigma^2(V_{zz}+hV+V^{[3]}).
\]
The oscillator form of \S\ref{p02} evaluated at $e^{x^2/8}W$ equals $\mathcal A$, with mass
$M=\int |V|^2/\sigma^2$, by substitution on compact supports and form completion. Indeed $h\le1/3$ by differentiation, $D^2/(3\pi^2)=1/\pi<1$ and $|h|\le C(1+d^{-2})$. Poincaré and Hardy (integration by parts and Cauchy) thus make $\mathcal A$ equivalent to the squared derivative norm. As $d\to0$,
\[
 \sigma\asymp d\sqrt{\log(1/d)},\quad
 h\sim-2/d^2,\qquad \partial_d(-h)\sim-4/d^3.                     \tag{2}
\]
Integration by parts gives $d\sim6\sigma/x$. For the last estimate differentiate the exact formula for $h$. Also $M\le C\mathcal A$.

\paragraph*{Tail estimates for an arbitrary slice.}

For a sufficiently regular $V$ put
\[
  F=V_{zz}+hV+V^{[3]},\qquad \mathcal D=\int\sigma^2|F|^2 .
\]
For every sufficiently small $b>0$, uniformly in the slice,
\[
 \int_{d<b} (|V_z|^2+|V|^4+|V|^2/d^2)
       \le C b E_+ + C\mathcal D/\log(1/b).                       \tag{3}
\]
Constants may depend on $m$. We have $\mathcal A+B\le C(E_++\mathcal D)$ by $\int V\cdot F=B-\mathcal A=\mathcal A-4E$ and $M\le C\mathcal A$. Choose $d_0$ small so that $W_0=-h$ is positive on $0<d\le2d_0$ and $-d W_0'/W_0\ge3/2$, with primes denoting derivatives in $d$. Write
\[
      H=|V_d|^2/2+\sum_i V_i^4/4-W_0|V|^2/2,\qquad
      H_d=V_d\cdot F-W_0'|V|^2/2 .
\]
Use a multiplier $m_b(d)=d$ for $0<d<b$, and beyond $b$ solve
\[
       m_b'=\epsilon \log(1/b)m_b^2/\sigma^2,\qquad m_b(b)=b .
\]
By (2), $\int_b^{2d_0}\sigma^{-2}\le C/(b\log(1/b))$, and $d\log(1/d)$ increases on $[b,2d_0]$. Hence for small fixed $\epsilon$, $b\le m_b\le 2b$ and $0<m_b'\le m_b/d$ there, with $m_b^2/m_b'\le C\sigma^2/\log(1/b)$ on both pieces. Consequently
\[
 (m_b H)' \ge c m_b'(|V_d|^2+|V|^4+W_0 |V|^2)
                               - C \sigma^2 |F|^2/\log(1/b).
\]
Here $-(m_b W_0)'\ge m_b' W_0/2$. Integrability gives $dH\to0$ along a sequence at zero, and averaging yields a point of $[d_0,2d_0]$ with $|H|\le C(\mathcal A+B)$. Integrating between these endpoints proves (3), also for form slices of finite $\mathcal D$ by local ODE regularity in $d>0$.

\subsection{Equilibria and signed determinants}\label{p04}

In \S\ref{p02} take $s\in\mathbb R$. The unweighted field $v(s,x)$ solves
\[
 v_s=v_{xx}+\frac{x}{2}v_x+\frac12v+v^3,\quad x>0,\quad v(s,0)=0.    \tag{1}
\]
Write $\rho=e^{x^2/4}$, $w=\sqrt\rho\, v$, $H=-\partial_{xx}+x^2/16-1/4$, $\mathcal V$ for the Dirichlet form space, and
\[
 E(v)=\tfrac12\langle H w,w\rangle-\tfrac14\int\rho v^4.
\]
Energy-space boundedness of $v$ means boundedness of $w$ in $\mathcal V$. Recall $\lambda_i=(2i-1)/2$, $i\ge1$. We seek $k=j+1$ lobes for any integer $j\ge0$.

\paragraph*{Equilibrium and its gap.}

For real form vectors put $A=\langle H w,w\rangle$ and $B=\int\rho^{-1}w^4$. The one-dimensional sup estimate, $\lambda_1>0$ and the formula for $H$ give $B\le C A^2$ and continuity of $B$ under strong $L^2$ convergence on form-bounded sets. Minimize $\sum_{i=1}^{j+1} A_i/4$ over nonnegative nonzero form components with $A_i=B_i$, their supports ordered left to right with only endpoints allowed to touch. Rescaled smooth functions on disjoint intervals are admissible. Since each $A_i\ge c$, the infimum is positive. Compact embedding in $L^2$ and lower semicontinuity give nonzero ordered limits with $A_i\le B_i$. Scaling each by $(A_i/B_i)^{1/2}$ restores equality without increasing the limiting cost.

Partition the half-line between components. Each minimizes $A_i^2/(4B_i)$ among nonzero vectors supported on its interval, including signed ones by taking absolute values. The Euler equation $Hw_i=\rho^{-1}w_i^3$ gives interior positivity and simple finite endpoint zeros by uniqueness. To match slopes, transport by $x\mapsto x+\epsilon\phi(x)$ with smooth $\phi$ supported near a junction. The quotient accounts for rescaling and at $A_i=B_i$ has the same derivative as $A_i/2-B_i/4$. Writing $w_i$ as $h$ and setting $V=x^2/16-1/4$, we get
\[
 \int\big((-h'^2/2+Vh^2/2-\rho^{-1}h^4/4)\phi'
         +(V'h^2/2-(\rho^{-1})'h^4/4)\phi\big).
\]
By the equation this is the endpoint difference of
$(-h'^2/2+Vh^2/2-\rho^{-1}h^4/4)\phi$. The sum vanishes for arbitrary $\phi$, so adjacent slopes agree in modulus. Alternate signs and undo the conjugation to obtain $Q$. Testing any equilibrium with at least $j$ sign changes gives $A=B$ on every sign piece. The first $j+1$ pieces are admissible up to signs, proving minimality.

Let $L=\partial_{xx}+(x/2)\partial_x+1/2+3Q^2$ on $L^2(\rho\,dx)$. Its Dirichlet eigenvalues, ordered decreasingly from index 1, obey
\[
                        \mu_{j+1}>0,\qquad \mu_{j+2}=-1 .            \tag{4}
\]
The $j+1$ restrictions of $Q$ to its lobes give a positive subspace for $L$, with diagonal entries $2\int\rho Q^4>0$ on the respective lobes and zero cross terms. Scaling gives the eigenfunction $Q+xQ'$ of eigenvalue $-1$. Every lobe of $xQ$ has a critical point, including the last by Gaussian decay. There $Q'=-Q/x,\ Q''=-Q^3$, so
\[
                  (Q+xQ')'=-(2/x+xQ^2)Q .
\]
Thus each lobe has exactly one such critical point, since all are simple with the same orientation. Sturm oscillation gives (4). For the odd extension of $Q$ the even translation mode $Q'$ has eigenvalue $-1/2$ and full-line index $2j+3$ since $(\rho Q')'=-\rho(1/2+Q^2)Q$ gives one critical point of $Q$ per lobe. Both counts follow by oscillation after conjugation and exhaustion by bounded intervals.

The conjugate $-H+3Q^2$ has compact resolvent as a smooth bounded perturbation of $-H$. Simplicity follows since the constant Wronskian is integrable by square integrability of eigenfunctions and derivatives. The first $k$ eigenfunctions of $H-3Q^2$ have evaluation determinant of strict constant sign on ordered tuples. Indeed by antisymmetric expansion and positivity improvement their exterior product is the simple first Dirichlet eigenfunction on the chamber. Thus the $k$th eigenfunction has at most $k-1$ distinct interior zeros. Orthogonality forces at least $k-1$ sign changes by testing against the determinant of preceding columns at separating points. Now $H(\sqrt\rho Q)=\rho^{-1}(\sqrt\rho Q)^3$ puts $\sqrt\rho Q$ in the oscillator domain. Its graph norm controls $\|w''\|_2+\|x^2 w\|_2+\|xw'\|_2$ by expanding $\|(-\partial_{xx}+x^2/16)w\|_2^2$ and integrating by parts on the core of finite Hermite sums given by the free spectrum. Hence the differentiated modes lie in weighted $L^2$ and, by their equations and boundary conditions, in the respective linearized domains. By (4), compactness of the perturbation and the sup embedding, the implicit function theorem for $w-H^{-1}(\rho^{-1}w^3)=0$ gives local isolation in the energy space.

\paragraph*{A backwards growth bound gives a forward zero count.}

To count zeros without losing any at infinity, consider the conjugated equation
\[
                     f_s=(A+B(s))f,\qquad A=-H+3Q^2 ,
\]
on the line or Dirichlet half-line with real smooth bounded multiplier $B(s)$ tending uniformly to zero as $s\to-\infty$. For $\mu_k>\beta>\mu_{k+1}$ the solutions satisfying $\|f(s)\|_2=O(e^{\beta s})$ there form a $k$-dimensional space. Each nonzero member has at most $k-1$ distinct interior zeros at every finite time. We shall use $B=3(v^2-Q^2)$.

Let $\Pi$ project onto the first $k$ eigenfunctions of $A$. Prescribe $\Pi f(a)=g$ at sufficiently negative $a$ and solve for $s\le a$
\[
 f(s)=e^{(s-a)A}g-\int_s^a e^{(s-b)A}\Pi B(b)f(b)\,db
                 +\int_{-\infty}^s e^{(s-b)A}(1-\Pi)B(b)f(b)\,db .
\]
The contraction factor in $\sup_{s\le a}e^{-\beta(s-a)}\|f(s)\|_2$ is at most
$\sup_{b\le a}\|B(b)\|_\infty[(\mu_k-\beta)^{-1}+(\beta-\mu_{k+1})^{-1}]$. Conversely send the initial time to $-\infty$ on the complement to recover this formula. Setting $B=0$ before $b_0\to-\infty$ gives convergence in this norm and on later bounded intervals by continuous dependence. At $b_0$ the approximants span the first $k$ eigenspaces since forward uniqueness makes the map from $g$ injective. Parabolic propagation preserves the strict sign of their evaluation determinant on the chamber. For fixed basis data $g$ the limit retains a weak sign along a subsequence and its exterior product at $a$ is nonzero by projection. Propagating from any sufficiently early such time gives strict sign on all interior tuples thereafter, hence the zero bound everywhere.

\subsection{The regular singular oscillator and its limiting amplitude}\label{p05}

In the scalar half-line problem of \S\ref{p03} write $d=D-z$, $W(d)=-h$, $\sigma=e^{-x^2/12}$, $D=\sqrt{3\pi}$. Then $W\sim2/d^2$ at zero, $|W|\le C/d^2$ and $\sigma\ge c d$ throughout. For real profiles in $H^1_0(0,D)$ put
\[
 E=\int_0^D[(V_d^2+W V^2)/2-V^4/4],\qquad
 F=V_{dd}-W V+V^3,\qquad \mathcal D=\int_0^D \sigma^2 F^2 .
\]
Set $\mathcal D=+\infty$ unless $F\in L^2_{\rm loc}$. Recall the unit-amplitude zero spacing $d_*$ for $q''+q^3=0$ and $C_*=d_*^4/12$ from \S\ref{p01}.

\paragraph*{Scaling and compactness.}

For the equilibria of \S\ref{p04}, $A=B\le C A^2$ on each lobe forces $E\to\infty$ as their number grows. Here take $K=(12E/D)^{1/4}$ and $KD/d_*=k+\theta$ with $k$ the integer part. In \S\ref{pin} $k$ again counts lobes. Stationarity gives $F=0$ and $\mathcal D=0$. Set
$K=(k+\theta)d_*/D,\ N=KD,\ X=Kd,\ u=V/K,\ w_K=K^{-2} W(X/K),\ f=F/K^3=0$. Then
\[
 u''+u^3-w_K u=f,\quad u(0)=u(N)=0,\quad
 \int_0^N X^2 f^2=o(1),\quad
 \int_0^N[(u'^2+w_Ku^2)/2-u^4/4]=N/12 .                            \tag{2}
\]
Also $|w_K|\le C/X^2$ and $w_K\to2/X^2$ locally uniformly in $X>0$. By (3) of \S\ref{p03} and the global form bound there,
\[
        \int_0^l(u'^2+u^4+u^2/X^2)\le C l+o(1)
                                    \quad(0<l\le N).              \tag{3}
\]
For small $l/K$ the local error vanishes since $\mathcal D=0$. Otherwise use the global bound and Hardy. By compactness a subsequence converges to $p$ locally uniformly on $[0,\infty)$, and in $C^1$ on compacts off zero by the $L^2$ bound on second derivatives from (2). Thus $p''+p^3-2p/X^2=0$ and $p(0)=0$, with energy and fourth-power densities tight at zero by (3).

Set $A=(2u'^2+u^4)^{1/4}$. Then $|(A^2)'|\le C(|f|+|w_Ku|)$, also across zeros by the Euclidean norm formula. On $X\ge R\ge1$,
\[
  \operatorname{osc}_{[R,N]} A^2
          \le C/R+o(1)/\sqrt R.                                    \tag{4}
\]
Apply Cauchy to (2) and sum $X^{-2}|u|$ dyadically using (3). The global average then bounds $A$ uniformly on $[1,N]$. Integrating
\[
  3[(u'^2+w_Ku^2)/2-u^4/4]
     =A^4/4+(uu')'+w_Ku^2/2-uf
\]
gives
\[
          \int_0^N (A^4-1)/4
                       =-\tfrac12\int_0^N w_K u^2+\int_0^N uf.     \tag{5}
\]
Hardy and the weighted bound on $f$ justify weak testing with $u$ at zero. By (3) near zero and boundedness of $u$ at infinity, $\int u^2/X^2$ stays bounded. Thus $\int uf\to0$ and the potential integral tends to $\int_0^\infty 2p^2/X^2$. Together (4) and (5) yield $A(N)\to1$ and $A>1/2$ on $[R,N]$ for fixed large $R$ and large indices. Hence the limiting amplitude $A_p\to1$ as $X\to\infty$.

\paragraph*{The endpoint and the energy correction.}

For $p=X^2 v$ we have $(X^4v')'=-X^2p^3$. Continuity and $p(0)=0$ exclude an inverse linear term in $p$, forcing zero integration constant. First $v'=O(1/X)$ and $v=O(1+|\log X|)$, then substitution gives $v'=O(X^5(1+|\log X|)^3)$ and finite $v(0)$. The integrated equation has Lipschitz constant $C_R l^6$ on the sup ball of radius $R$ on $[0,l]$. Thus $v(0)$ determines the solution and is nonzero. Dilation $p\mapsto\lambda p(\lambda X)$ for $\lambda>0$ multiplies this datum by $\lambda^3$ and the limiting amplitude by $\lambda$, proving uniqueness up to sign. Choose $p>0$ initially.

To avoid losing a factor $N$ in (4), use Hardy on $[R,N]$,
\[
 \int_R^N |A-A(N)|^2\le 4\int_R^N X^2|A'|^2
                        \le C/R+o(1).                              \tag{6}
\]
Integrate by parts with $X-R$ and use Cauchy, (2), bounded $u$ and $A\ge1/2$. By (5), $\int_0^N(A^4-1)=O(1)$, so
\[
 \limsup N|A(N)^4-1|^2\le C/R .
\]
The initial segment contributes $O_R(1)$ and Cauchy with (6) controls $A^4-A(N)^4$ thereafter. Letting $R\to\infty$ gives $\sqrt N(A(N)-1)\to0$. Thus the quadratic errors $(A^4-1)/4-(A-1)$ have uniformly small integrated tails as $R\to\infty$, and (3) gives convergence of their integrals on compacts. Hence
\[
 \int_0^N (A-1)\ \longrightarrow\
 -\int_0^\infty p^2/X^2
 -\int_0^\infty[(A_p^4-1)/4-(A_p-1)]=:J_p .                       \tag{7}
\]
This equals $\lim_{R\to\infty}\int_0^R(A_p-1)$. Indeed for $p$ set $J=2p'^2+p^4-4p^2/X^2$. Then $J'=8p^2/X^3$, $J=1+O(X^{-2})$ at infinity, and
\[
 \int_0^R(A_p^4-1)=R(J(R)-1)-4\int_0^R p^2/X^2
\]
by differentiating $XJ$. In particular $A_p=1+O(X^{-2})$ there.

\paragraph*{Phase quantization.}

For $A>0$ write $u=A q(\varphi)$, $u'=A^2 q'(\varphi)$ with $q(0)=0,\ q'(0)=1/\sqrt2$. Differentiation using $2q'^2+q^4=1$ gives
\[
      \varphi'=A-u(w_Ku+f)/A^3 .
\]

\paragraph*{A variational bound for the end shift.}

Partition $(0,R)$ into $j$ consecutive intervals to minimize the sum of the interval minima of
\[
             \frac{(\int (v'^2+2v^2/X^2))^2}{4\int v^4}
\]
over nonzero Dirichlet functions. The sharp unweighted bound $C_* l^{-3}$ for length $l$ prevents collapse. At unit fourth mass, compactness after zero extension and weak lower semicontinuity give a minimizer. Scale nonnegative optimizers to equate quadratic and quartic integrals. As in \S\ref{p04}, each solves the equation for $p$ and is positive inside by uniqueness. Transport near junctions away from zero contributes minus half the squared slope times displacement at right endpoints, with reversed sign at left endpoints. Hence slopes match in modulus. Alternating signs gives a regular solution with $j$ positive zeros including $R$. When $R$ is the $j$th positive zero of $p$, uniqueness and dilation identify it with $p$ up to sign. The minimum is
\[
                  \tfrac14\int_0^R p^4=R p'(R)^2/6
\]
by the identity for $XJ$ and testing by $p$.

\subsection{Normalization by the number of lobes}\label{pin}
Let $D=\sqrt{3\pi}$, $d_0(x)=\int_x^\infty e^{-z^2/12}\,dz$, $X=K d_0(x)$, $N=KD$, $\sigma=e^{-x^2/12}$, $m=K^2\sigma^2$, $w=(x^2-6)/(18m)$. Orient the stationary profile $U=V/K$ of \S\ref{p03} positively near $X=0$. It satisfies $U''+U^3-wU=0$.

Subscripts $E$, $k$ and $1$ denote the energy, lobe-count and unit terminal amplitude scales. At $K_E=(12E/D)^{1/4}$, Cauchy and the initial integral bound give $|U_E|\le C X_E$ near zero. There $w-U_E^2>0$, so testing up to a proposed zero excludes zeros below a fixed threshold. Local $C^1$ convergence away from zero to a solution with simple zeros bounds their number on each compact interval there.

On the tail at this scale $J=2U'^2+U^4-2wU^2$ satisfies $J'=-2w'U^2=O(X^{-3})$, hence $A(X)=A(N)+O(X^{-2})$ uniformly. The lifted angle changes by $A_E(N_E)N_E+O(1)$ and ends at $k d_*$ for the actual lobe count $k$. Hence
\[
 K_k=k d_*/D,\qquad K_1=K_E A_E(N_E)=K_k+O(1).
\]
Writing $r_j=K_E/K_j$ for $j=k,1$, the change of variables is
\[
 \begin{aligned}
  X_j&=K_j d_0(x), & N_j&=K_jD,\\
  U_j(X_j)&=r_j U_E(r_j X_j), &
  A_j(X_j)&=r_j A_E(r_j X_j).
 \end{aligned}
\]
Thus $A_1(N_1)=1$, $A_k(N_k)=1+O(1/K_k)$ and the absolute phase error stays bounded on the tail. Write $p_k=U_k$ and normally take $K=K_k$. The stationary estimates in \S\ref{p37} take $K=K_1$, a relative change of $1+O(1/K_k)$ with endpoint and coefficients rescaled accordingly. At the integer scale replace $1$ in tail estimates for $A$ by $A(N)$ with unchanged differentiated error.

Equivalently, for the linearized normal operator
\[
                   m L y=m\big(y''+(3U^2-w)y\big)
\]
this dilation intertwines the operators exactly, contributing a constant norm factor to each weighted integral and bounded factors to polynomial and logarithmic weights. See \S\ref{p12} for the stronger comparison on $X\le\sqrt K$.

\subsection{Variations on the oscillatory tail}\label{p06}

For a stationary tail and its homogeneous linearization write $A^4=2u'^2+u^4$, $u=Aq(\varphi), u'=A^2 q'(\varphi)$ as in \S\ref{p05} and
\[
         J=A^4-2w_Ku^2,\qquad
         J'=-2w_K'u^2,\qquad
         \varphi'=A-w_Ku^2/A^3 .
\]
By (2) of \S\ref{p03} and smoothness elsewhere, $|w_K|\le C/X^2$, $|w_K'|\le C/X^3$. On $[R_1,N]$ we have $1/2\le A\le 2$ for large $R_1$ and $k$ by (4)--(5) of \S\ref{p05}. The change from $A$ to $J$ is uniformly regular, with $A=J^{1/4}+O(X^{-2})$ also in first derivatives in $(J,\varphi)$. In a Jacobi direction put $j=\delta J$, $\psi=\delta\varphi$. Differentiation gives
\[
 |j'|\le C X^{-3}(|j|+|\psi|),\qquad
 |\psi'-\tfrac14J^{-3/4}j|\le C X^{-2}(|j|+|\psi|).                \tag{3}
\]

\section{Phase diffusion and exclusion of resonances}\label{sec4}
Linearization about many oscillations permits an almost constant phase variation. We derive its diffusion equation, exclude slowly growing solutions at both ends and test the spectrum on the Gaussian time scale. The resulting compactness estimates serve both the one-dimensional construction and the control of angular frequencies.

\subsection{Local energy estimates in action and angle}\label{p07}

To obtain local compactness of Jacobi fields under bounded phase discrepancy, take the second variation in \emph{action} and angle before differentiating in time. This gives a bilinear flux without commuting cell averages and derivatives.

On an interior box of length comparable to $L\gg1$ and duration comparable to $L^2$ consider
\[
            u''+u^3-w u=b u_t,\qquad
            y''+3u^2y-w y=b y_t.                                  \tag{1}
\]
Primes denote $X$ derivatives and $t$ is local fast time. Allow fixed enlargements of the box. Assume time-independent coefficients $c\le b\le C$, $|b'|\le C/L$, $|w|\le C/L^2$, $|w'|\le C/L^3$. Set $v=u'$, $A^4=2v^2+u^4$ and take $q''+q^3=0$ with $q(0)=0,q'(0)=1/\sqrt2$. Suppose
\[
 c\le A\le C,\qquad u=Aq(\theta),\quad v=A^2q'(\theta),
 \quad |\theta-X-c_0|\le C,\qquad |y|+|y'|\le C .                  \tag{2}
\]
Here $c_0$ is any fixed phase offset. Assume smooth solutions and coefficients. Constants use only the stated bounds, and estimates for $u$ require no $y$.

Put
\[
 I=A^3/3,\quad I_0=1/3,\quad d=I-I_0,\quad
     \psi=\theta-X-c_0,\quad a=\delta I,\quad \beta=\delta\theta ,
\]
with $\delta$ the variation along $(y,y')$ in the $(u,v)$ plane. Using local angle lifts, these coordinates are uniformly smooth on the given annulus. On smaller boxes a fixed relative distance inside, the root mean square $[\,\cdot\,]_2$ satisfies
\[
 \begin{aligned}
   {}[d]_2+[a]_2 &\le C/L, \qquad [d^2]_2+[a^2]_2\le C/L^2,\\
   {}[u_t]_2+[u'_t]_2+[y_t]_2+[y'_t]_2&\le C/L^2,\\
   {}[\psi_t]_2+[\beta_t]_2+[\psi'']_2+[\beta'']_2&\le C/L^2 .
 \end{aligned} \tag{3}
\]
Hence $\psi,\beta$ are uniformly Hölder on smaller boxes in coordinates scaled by $L,L^2$.

\paragraph*{Identities.}

Use $U(I,\theta)=Aq(\theta)$, also written $\mathcal U(I,\theta)$ below, and
\[
                   H=H_0(I)-w U^2/2,\qquad H_0=A^4/4.
\]
From $2q'^2+q^4=1$ we get $v\,du=I\,d\theta+d(uv/3)$ (the last $d$ denotes the differential). Thus $H_0'=A$, $H_0''=1/A^2$ and
\[
      \theta'=H_I-bU_Iu_t,\qquad I'=-H_\theta+bU_\theta u_t .       \tag{4}
\]
The second equation also follows from $(A^4)'=4v(wu+bu_t)$. Write $D$ for differentiation in $(I,\theta)$ and put $\xi=(a,\beta)$, so $y=DU\,\xi$. Algebraic variation of (4) for a single solution and Jacobi field, without assuming a family of global solutions, gives
\[
 \begin{aligned}
 E_0&=d\theta'-H+H_0(I_0),\\
 (E_0)_t&=(d\theta_t)'-b u_t^2,\\
 E_1&=a\beta'-\tfrac12D^2 H[\xi,\xi],\\
 (E_1)_t&=(a\beta_t)'-b y_t^2+\mathcal R,\\
 \mathcal R&= b D^2U[(I_t,\theta_t),\xi]\,y_t
          - b D^2U[\xi,\xi_t]\,u_t
          -\tfrac12 D^3H[(I_t,\theta_t),\xi,\xi].
 \end{aligned}  \tag{5}
\]
Indeed $(a\beta')_t-(a\beta_t)'=a_t\beta'-a'\beta_t$. Substituting the variations of (4) cancels the $D^2H\,\xi_t$ terms. For $y_t$ use $DU\,\xi_t=y_t-D^2U[(I_t,\theta_t),\xi]$. The unperturbed third derivative contributes a factor $a^2$.

With $P=|u_t|+|u'_t|,\ Q=|y_t|+|y'_t|$, the coordinate bounds and (4) give
\[
 \begin{array}{ll}
 |E_0|\le C(d^2+L^{-2}+|d|P),&
 |E_1|\le C(a^2+L^{-2}+|a|(P+Q)),\\
 |(I,\theta)_t|\le CP,\quad |\xi_t|\le C(P+Q),&
 |\mathcal R|\le C\{P(P+Q)+P(a^2+L^{-2})\},                         \\
 |d'|\le C(L^{-2}+P),&
 |a'|\le C(L^{-2}+P+Q),\\
 \psi'=c_1(I)d+O(L^{-2}+P),&
 \beta'=A^{-2}a+O(L^{-2}+P+Q).
 \end{array} \tag{6}
\]
Here $c_1=(A-1)/(I-I_0)$ extends smoothly with a positive lower bound. In $E_0$ the linear terms in $d$ cancel since $H_0'(I_0)=1$. No smallness of frequency variations enters (6).

\paragraph*{Cutoff estimates.}

Take a smooth space-time cutoff $0\le\chi\le1$ supported inside the box, one on the smaller box, with $|\chi'|\le C/L$, $|\chi_t|\le C/L^2$. Let $\|\cdot\|$ denote the $L^2$ norm normalized by the square root of full box volume. For integers $j\ge2$,
\[
 \|\chi^j u'_t\|\le C\|\chi^j u_t\|+ C L^{-j},\qquad
 \|\chi^j y'_t\|\le C\|\chi^j y_t\|+C\|\chi^j u_t\|+C L^{-j}.       \tag{7}
\]
On a slightly larger box unit-scale interior estimates bound $u_t,y_t$ uniformly. Parabolic $L^p$ estimates with Lipschitz principal coefficient and bounded right sides in (1) yield Hölder bounds on the polynomial sources, so Schauder applies. For (7) differentiate (1) in time and test by $\chi^{2j}u_t$ and $\chi^{2j}y_t$. With spatial operator on the left the second equation has extra source $-6u y u_t$. Young's inequality on derivative terms bounds cutoff costs by $C L^{-2}\|\chi^{j-1}u_t\|^2$ and $C L^{-2}\|\chi^{j-1}y_t\|^2$ respectively. Splitting at $\chi=L^{-1}$ bounds $L^{-2}\chi^{2j-2}$ by $\chi^{2j}+L^{-2j}$, yielding the remainders in (7).

For $(h,\phi,S)$ equal to $(d,\psi,P)$ or $(a,\beta,P+Q)$, (6) gives
\[
 \|\chi^j h^2\|\le C\big(\|\chi^j S\|+L^{-2}\big),\qquad j\ge2 .    \tag{8}
\]
Test the last line of (6) by $\chi^{2j}h^3$ to control $\int\chi^{2j}h^4$. Integrate $\phi'$ by parts in space using bounded $\phi$. The $h'$ and error terms together cost, after normalization,
$C\|\chi^j h^2\|(L^{-2}+\|\chi^j S\|)$ since $h$ is bounded. The cutoff term $C L^{-1}\int\chi^{2j-1}|h|^3$ costs a small fraction of the main integral plus $C L^{-4}$ times volume since $2j-1\ge3j/2$. This gives (8) and, for fixed $j\ge4$,
\[
       \|\chi^{j-1}h\|^2\le C(\|\chi^j S\|+L^{-2}),                \tag{9}
\]
since $2j-2\ge j$.

Test the second identity in (5) by $\chi^{2j}$. With $D_0=\|\chi^{j-1}d\|$, $B=\|\chi^j P\|$, integration by parts bounds the right side by
\[
       C L^{-1}D_0 B+
        C L^{-2}(D_0^2+L^{-2}+D_0 B) .
\]
Here $2j-1\ge j+(j-1)$ also handles the time derivative product in the energy. Dissipation controls $c B^2-C L^{-2j}$ by (7). Young's inequality and (9) give
\[
              B^2\le C L^{-2}(D_0^2+L^{-2})
                      \le C L^{-2}(B+L^{-2}).
\]
Thus $B\le C L^{-2}$. In the fourth identity of (5) put $B_1=\|\chi^j Q\|$. The residual costs $C B(B+B_1+L^{-2})$ by (6) and (8) for $a$. The same cutoff bounds hold with $D_1=\|\chi^{j-1}a\|$ and $B$ replaced by $B+B_1$ in the products. Using (7) and Young's inequality gives
\[
               B_1^2\le C L^{-2}(D_1^2+L^{-2})
                        \le C L^{-2}(B_1+L^{-2}) .
\]
Thus $B_1\le C L^{-2}$. Together with (8)--(9) this gives the first two lines of (3). For second spatial derivatives differentiate (4) and its variation. By (6) and unit estimates, $\theta'$ and $\xi'$ are locally bounded, $I',a'$ have root mean square $O(L^{-2})$, and differentiated sources cost $C(P+Q+L^{-2})$. Time derivatives follow from (6).

\paragraph*{Effective diffusion.}

Set $z=X/L$ (allowing translation), $\tau=t/L^2$, $b_L(z)=b(Lz)$. For $\phi=\psi,\beta$, (3) and the first derivative formulas give
\[
        [\phi_\tau]_2+[\phi_{zz}]_2+[\phi_z]_2\le C.
\]
This gives local modulus $C(|\Delta z|^{1/2}+|\Delta\tau|^{1/4})$. Cut off inside the box and use the heat formula with zero initial data and $L^2$ source. For squared space-time $L^2$ norms of kernel differences integrate $\min(t^{-1/2},|\Delta z|^2t^{-3/2})$ in elapsed time for spatial shifts. For time shifts integrate $t^{-1/2}$ over the first $2|\Delta\tau|$ and $C|\Delta\tau|^2t^{-5/2}$ thereafter.

On smaller scaled boxes we also have
\[
 |\langle b_L\phi_\tau-3\phi_{zz},\zeta\rangle|
      \le C L^{-1}\|\zeta\|_{C^2},\qquad \zeta\in C_c^\infty.       \tag{10}
\]
Indeed $J=2v^2+u^4-2w u^2$ satisfies
\[
  J'/4=b v u_t-w'u^2/2,\qquad
  v u_t=I\theta_t+(uv/3)_t,\qquad
  \psi'=(J-1)/4+E,\qquad
        [E]_1\le C/L^2                                             \tag{11}
\]
by (4), $(A^4-1)/4=A-1+O(d^2)$ and (3), where $[\cdot]_1$ denotes mean absolute value. For the variation,
\[
 \beta'=\delta J/4+\widetilde E,\quad
  [\widetilde E]_1\le C/L^2,\qquad
 \delta(v u_t)=I\beta_t+a\theta_t+((uy)'/3)_t .
\]
The new error uses $|da|$ and $P+Q+L^{-2}$. After scaling, $w'$ terms are $O(1/L)$ and spatial errors are $z$ derivatives of terms of mean absolute size $O(1/L)$. By (3), $(I-I_0)\phi_\tau$ and $a\theta_\tau$ also cost $O(1/L)$ in mean. For $uv=(u^2/2)'$ and its variation $(uy)'$, integrate by parts in $\tau,z$ using bounded $b_L'$ and bounded primitives to gain the same factor. Since $I_0=1/3$ we obtain (10).

\subsection{Liouville estimates with sublinear growth}\label{p08}

Fix $0<\lambda<1/2$ independently of the stationary index $k$ throughout (3), the Wronskian estimates and the power barrier below. Let $p$ be the initially positive regular branch of \S\ref{p05} and $u=p_k$ the signed stationary profile at the integer scale of \S\ref{pin}. For $D=\sqrt{3\pi}$, $K=k d_*/D$, $N=KD$ put $X=K d_0(x)$, $x\ge0$, and
\[
 m(X)=K^2e^{-x^2/6},\qquad w=w_K=(x^2-6)/(18m(X)).
\]
We exclude the following sequence by two Liouville arguments. Suppose arbitrarily large $k$ admit nonzero classical fields with zero endpoints, smooth up to the right endpoint, satisfying for every $s\in\mathbb R$
\[
 y_s=m(X)\{y''+(3u^2-w)y\},\qquad 0<X<N,                         \tag{1}
\]
and normalized by index-dependent constants so that, with common $C$,
\[
 \sup_{s,X}|y|/(1+X)^\lambda=1,\qquad |y|\le CX\quad(0<X<1).
                                                                    \tag{2}
\]
Choose $(s_0,L)$ with quotient above $1/2$. The left bound excludes $L\to0$. For the constant spectral shift, \S\ref{p10} uses only the large-distance rescaling and comparison with a modified (1). For the line, \S\ref{p29} uses only local-in-time Wronskian estimates before its own growth argument.

\paragraph*{A Liouville statement at the singular end.}

For bounded $L$ pass to $L\to L_0>0$ and set $t=m(1)(s-s_0)$. The Gaussian formula $d_0(x)=(6/x)e^{-x^2/12}(1+O(x^{-2}))$ gives $m(X)/m(1)\to X^2$ locally on $X>0$, with locally bounded first derivatives since $(\log m)'=x/(3\sqrt m)$. By \S\ref{pin}, $u\to p$. Parabolic gradient estimates with bounded right sides and then Schauder with Hölder right sides give an entire limit $Y$. The center normalization makes it nonzero, and (2) passes to the limit, giving
\[
 Y_t=X^2\mathscr L Y,\qquad \mathscr L=\partial_{XX}+3p^2-2/X^2,
 \qquad |Y(t,X)|\le C\min(X,(1+X)^\lambda).                       \tag{3}
\]
Dilation gives $\mathscr L T=0$ for $T=p+Xp'$, with $T\asymp X^2$ at zero and linear growth along a sequence at infinity by the amplitude and phase in \S\ref{p05}. To construct an independent solution bounded at infinity, use the linearized coordinates $(j,\beta)$ of (3) in \S\ref{p06} on $[R,\infty)$ with $w=2/X^2$, $u=p$. Then
\[
 j'=O(X^{-3})(j,\beta),\qquad
 \beta'=O(1)j+O(X^{-2})\beta
\]
with linear combinations of the indicated orders. Prescribe $j(\infty)=0,\ \beta(\infty)=1$ by backward integration. For large $R$ the integral operator contracts in
\[
                \epsilon\sup X^2|j|+\sup|\beta|
\]
for small fixed $\epsilon>0$. The cross terms from $\beta$ and $j$ cost $C\epsilon$ and $C/(\epsilon R)$ respectively, and the diagonal bounds tend to zero. Inverting coordinates gives a field $S$ bounded with its derivative on the tail. Its limiting action distinguishes it from $T$, so their Wronskian is nonzero.

Mollify $Y$ in time with any smooth compactly supported kernel. The result $f$ satisfies $\mathscr L f=X^{-2} f_t$ and retains (3) for all time derivatives with kernel-dependent constants. Near zero $f''=O(1/X)$ gives $f'=O(1)$ by differencing on a comparable interval. At infinity variation of constants in $(T,S)$ gives coefficient derivatives $O(X^{\lambda-2})$ and $O(X^{\lambda-1})$ respectively. Thus the second coefficient is $O(X^\lambda)$ and the first constant up to $O(X^{\lambda-1})$. This constant vanishes since $f=O(X^\lambda)$ and $T$ grows linearly along a sequence. Applying the same estimates to $f_t$ shows the Wronskian of $f,f_t$ vanishes at both ends, with bound $O(X^{2\lambda-1})$ at infinity. Integrating by parts on finite intervals and passing to the limit gives
\[
           \frac{d^2}{dt^2}\int_0^\infty f^2\frac{dX}{X^2}
                         =4\int_0^\infty f_t^2\frac{dX}{X^2}.
\]
Indeed the Wronskian allows us to replace $\int f\mathscr L f_t$ by $\int f_t\mathscr L f$. The left integral is bounded for all time, hence constant by convexity. Thus $f$ is stationary, a multiple of $T$ by its Wronskian at zero, and zero by growth at infinity. Taking an approximate identity excludes (3).
\paragraph*{Large distances and the effective heat operator.}

For $L\to\infty$ set $t=m(L)(s-s_0)$, $\tilde y=y/L^\lambda$ and
\[
          z_1=X/L,\quad \tau=t/L^2,\qquad D_1=\lim N/L\in[1,\infty]
\]
along a subsequence. This $z_1$ differs from the Gaussian coordinate of \S\ref{p03}. On compact subintervals of $0<z_1<D_1$ use \S\ref{p07} for $u$ and $\tilde y$ with $b=m(L)/m(X)$. Normalization and unit interior estimates for the linear equation in $X,t$ with bounded coefficients control $\tilde y$ and its spatial derivative. At any $X\ge R+2$ the same unit estimate at time speed $m(X)$ gives
\[
              |y'(s,X)|\le C(1+X)^\lambda
\]
using odd reflection at the right wall when necessary. For $D_1<\infty$, \S\ref{p07} applies across the wall as well. Extend $u,\tilde y$ oddly and $m,w$ evenly since $x(X)$ is odd about $N$. The reflected lift $2k d_*-\theta(2N-X)$ preserves the absolute phase bound, and $b$ satisfies the local bounds throughout these patches.

Let $a,\beta$ be the action and angle variations along $(\tilde y,\tilde y')$. At $X=N$, $U_I=0$ and $U_\theta\ne0$ imply $\beta=0$. To prove $a(s_0,L)\to0$, take a box of dimensions $cL,cL^2$ about the center, reflected if needed. By (3) and (6) of \S\ref{p07} the ordinary $L^2$ norms of $a$ and its space-time gradient are bounded by $C L^{1/2}$ and $C L^{-1/2}$ respectively. On a disk of radius comparable to $L$ the mean is $O(L^{-1/2})$. Each halving changes it by $O(L^{-1/2})$ by Poincaré and Cauchy. Summing down to any fixed small radius gives a vanishing mean. Unit Hölder bounds from interior estimates for (1) of \S\ref{p07} then give the pointwise limit. Since $|\tilde y(s_0,L)|\ge1/2$ and $\tilde y=U_I a+U_\theta\beta$, the central angle variation stays bounded away from zero.

The scaled angle variations converge locally uniformly along a subsequence to $B(\tau,z_1)$ by \S\ref{p07}. Passing to the limit in (10) of \S\ref{p07} gives
\[
 B_\tau=3M_1(z_1)B_{z_1 z_1},\qquad
 M_1(z_1)=\lim m(Lz_1)/m(L),\qquad |B|\le C z_1^\lambda .          \tag{4}
\]
The coordinate change and derivative estimate give the growth bound uniformly in $z_1$. For $D_1<\infty$ the limiting coefficient is the smooth positive ratio
\[
          M_1(z_1)=\sigma(d=D z_1/D_1)^2/\sigma(d=D/D_1)^2
\]
up to the right wall, where $B(\tau,D_1)=0$. For $D_1=\infty$ the Gaussian tail ratio gives $M_1=z_1^2$. In either case $M_1\ge c z_1^2$ for some $c>0$ depending on the limit. Locally uniform convergence of $b$ and local $L^2$ bounds on scaled angle time derivatives justify passage in distributions. Interior regularity makes (4) classical.

From any earlier time $\tau_0$ apply the supersolution
\[
           C e^{-3c\lambda(1-\lambda)(\tau-\tau_0)}z_1^\lambda
                                  +\epsilon(1+z_1)
\]
to both signs on truncated intervals. The extra term dominates at sufficiently small left cutoffs and, on the half-line, sufficiently large right cutoffs. Let $\epsilon\to0$, then $\tau_0\to-\infty$. This contradicts $|B(0,1)|>0$, already impossible for $D_1=1$, and excludes (1)--(2).

\subsection{The first singular spectral parameter}\label{p09}

For the regular singular oscillator $p$ let $\eta_*$ be the least positive parameter admitting a nonzero bounded solution regular at zero. We prove existence and $\eta_*\ge8$ for
\[
        Y''+3p^2Y-(2+\eta_*)Y/X^2=0                              \tag{1}
\]

\paragraph*{The regular solution and its behavior at infinity.}

Allow $\eta\ge0$ in (1) and normalize by $Y/X^\sigma\to 1$ at zero, where $\sigma=(1+\sqrt{9+4\eta})/2$. For $V=Y/X^\sigma$ we have $(X^{2\sigma}V')'=-3p^2 X^{2\sigma} V$. Two integrations give a contraction near zero, hence existence, uniqueness and continuous dependence on compact parameter ranges. Every solution bounded by $C X$ there is a multiple, since reduction of order gives an independent solution growing as $X^{1-\sigma}$.

On the tail put $A^4=p^4+2p'^2$, $I=A^3/3$, $w=2/X^2$, write $\vartheta$ for the angle variation along $(Y,Y')$ and set
\[
 j=p'Y'+(p^3-wp)Y,\qquad k_1=X\left(j-\frac{\eta pY}{3X^2}\right).
\]
The variables $(\vartheta,k_1/X)$ are uniformly equivalent to $(Y,Y')$. We have
\[
 j'=p'\eta Y/X^2-w'pY,\quad
 p' Y=I\vartheta+(pY)'/3,\quad
 \vartheta'=j+O(X^{-2})(Y,Y').
\]
The last identity follows by varying the angle equation with $A=1+O(X^{-2})$. The error is a linear combination of the indicated order. In $\log X$ time,
\[
 \frac{d}{d\log X}\binom{\vartheta}{k_1}
     =\left(\begin{pmatrix}0&1\\\eta/3&1\end{pmatrix}
                                     +O(X^{-1})\right)\binom{\vartheta}{k_1}.
                                                                    \tag{3}
\]
Correcting $j$ gives the decaying matrix error. All remainders are uniform on compact $\eta$ ranges.

There is a pair of solutions with
\[
  \binom{\vartheta}{k_1}=X^{r_\pm}\left(\binom{1}{r_\pm}+o(1)\right),
 \qquad r_\pm=\frac{1\pm\sqrt{1+4\eta/3}}2 ,
\]
continuous in the parameter with locally uniform asymptotics. Diagonalize and divide out the chosen exponential in $\log X$. Integrate that component back from infinity with limit one. Integrate the other from infinity for positive shifted exponent or from zero data at a fixed large point for negative exponent. The linear integral part contracts on bounded pairs by the small $L^1$ tail of the error. The other component tends to zero by exponential convolution or the small tail. At successive positive zeros $R_n$ of $p$, $\mathcal U_I=0$ and $\mathcal U_\theta=Aq^\prime(\theta)$ give $Y=\mathcal U_\theta\vartheta$ with $|\mathcal U_\theta|$ bounded away from zero. Growth at most $(1+X)^\gamma$ with $\gamma<1$ therefore forces zero growing coefficient and hence boundedness. For the regular solution this coefficient is locally continuous in $\eta$.

\paragraph*{Existence and separation from zero.}

On $[0,R_n]$ use the Dirichlet form of
\[
                 H_\eta=-\partial_{XX}-3p^2+(2+\eta)/X^2
\]
on $H^1_0$ by Hardy. A fixed shift and compact embedding give compact resolvent for unweighted mass. At $\eta=0$ the negative dimension is at least $n$ by testing with the lobes of $p$. The regular solution $T=p+Xp'$ of $H_0 T=0$ has one interior zero per lobe since $Xp$ vanishes at both ends and $T'=-Xp^3$ at each interior root of $T$. Imposing zeros there has codimension $n$ and makes the form nonnegative by the identity $\int T^2|(v/T)'|^2$ between zeros, first for interior tests and then by density. Thus the index is exactly $n$.

In fact the lobe tests give
\[
              \langle H_0 v,v\rangle\le-8\int v^2/X^2             \tag{4}
\]
on their span, strictly for nonzero $v$. For a lobe $I$ of length $l$ put $B=\int_I p^4$, $J=\int_I p^2/X^2$. Testing gives $\int_I p'^2=B-2J$. By the partition argument of \S\ref{p05} this lobe minimizes the quotient with potential $2/X^2$ on $I$. With $X=\inf I+ly$ we have $2/X^2\le 2/(ly)^2$. Testing with the polynomial of \S\ref{p01} in $y$ and using its quotient bound gives
\[
       \sqrt B\le 1.385^2 \frac{d_*^2}{\sqrt3\,l^{3/2}} .
\]
Indeed translation away from zero decreases the potential, so the trial ratio relative to the unweighted minimum is at most
$\sqrt3(1889/3465)/(d_*^2\sqrt{4375337/3346393050})<1.385^2$.
Thus the sharp unweighted inequality yields $B-2J\ge B/1.385^2$ and $B/J\ge 2/(1-1/1.385^2)>4$. The lobe form at $\eta=0$ is $-2B$, proving (4).

Choose finite $\eta_1$ with $(2+\eta_1)/X^2>3p^2$ through $R_3$. For $n>3$ require zeros at $R_3$ and the $n-3$ later roots of $T$. The form of $H_{\eta_1}$ is nonnegative before $R_3$ by construction and afterwards by the same positive-solution identity. Its index is thus below $n$. By Hardy and min-max the $n$th eigenvalue varies continuously, so the strict lobe bound gives a zero at some $\eta_n\in[8,\eta_1]$. The singular branch is inadmissible at zero, hence $Y_{\eta_n}(R_n)=0$ for the regular solution. Along a convergent subsequence the uniform bases from (3) force the limiting growing coefficient to vanish, giving a bounded regular solution.

At $\eta=0$ the regular solution is proportional to $T$ with linear growth along a sequence. Local continuity of the growing coefficient now gives a smallest positive parameter $\eta_*$. For $0<\eta<8$ suppose there is a nonzero bounded regular $Y$. By (3) with $r=r_-<0$ we have $Y,Y'=O(X^r)$,
$\vartheta'=O(X^{r-1})$, $\vartheta''=O(X^{r-2})$ and $Y'+p^3\vartheta=O(X^{r-1})$. Indeed the equations for $j,\vartheta$ use $A=1+O(X^{-2})$ and bounded oscillator coefficient derivatives. By the explicit angle formulas and oscillator equation, the $X^{-2}$ coefficient errors retain this order after one derivative.

Let $\chi$ be smooth, one up to $R$ and zero past $2R$, with derivatives of order $i$ bounded by $C_i R^{-i}$. The corrected cutoff
\[
                     v_R=\chi Y+\chi' p\,\vartheta
\]
satisfies $H_\eta v_R=O(R^{r-2})$ on the transition and $H_\eta v_R=0$ elsewhere. Indeed $H_\eta p=-2p^3+\eta p/X^2$ makes $-2\chi' Y'$ and $-2\chi' p^3\vartheta$ cancel to this order. Thus $\|X H_\eta v_R\|_2\to0$ while $\|v_R/X\|_2$ stays bounded below. On $[0,R_n]$ with $R_n>2R$ use the Hilbert norm $\|v/X\|_2$. The form of $H_0$ is closed and bounded below by Hardy and boundedness of $X^2 p^2$. The nonnegative restriction of codimension $n$ bounds the negative spectral dimension by $n$. Conversely (4) gives Rayleigh quotients strictly below $-8$ on the $n$-dimensional lobe span, so the negative spectrum consists of $n$ eigenvalues below $-8$. Weak testing and the residual bound place $v_R$ in the domain of the shifted operator $X^2 H_\eta$. Its gap of at least $\min(\eta,8-\eta)$ contradicts the two norm estimates.

\subsection{Local finiteness of the exceptional parameters}\label{discrete}
Suppose distinct parameters admitting nonzero bounded regular solutions converge. Normalize the leading coefficient at zero. By \S\ref{p09} the growing coefficient vanishes, the decaying exponents are nonpositive and the endpoint bounds are uniform. Thus the solutions converge in $L^2(dX/X^2)$ to a nonzero limit. But the regular and decaying bases make pairwise Wronskians vanish at both ends, so integration of their derivatives gives weighted orthogonality, a contradiction. This permits large nonresonant choices below.

\subsection{Spectral concentration far along the tail}\label{p10}

Use the interval, stationary profiles and coefficients of \S\ref{p08} normalized as in \S\ref{pin}. Set $\Lambda=\log K$, $M_0=\Lambda/3$, $j=m/M_0$ and fix $0<\gamma<1/2$. Suppose along $k\to\infty$ we have $\eta\in[0,7]$ possibly varying with $k$, and normalized real eigenfunctions
\[
 j\{y''+(3p_k^2-w)y\}=\eta y,\qquad y(N)=0,\qquad
 \sup_X |y(X)|/(1+X)^\gamma=1 .
\]
Then $|y(L)|/(1+L)^\gamma>1/2$ precludes $L\to\infty$, using only the displayed growth bound on $y$ at zero.

\paragraph*{Two scales.}

Assume $L\to\infty$. The estimate $m\asymp X^2(1+\log(N/X))$ gives $j(L)\to\infty$ by considering $L\le\sqrt K$ and $L>\sqrt K$ separately. Write $d_c=\eta$ and $m_c=j(L)$. Pass to a subsequence.

1. For bounded $d_c L^2/m_c$ take $R=L$, $z=X/L$, $D_1=\lim N/L\in[1,\infty]$ and $d_\infty=\lim d_cL^2/m_c\ge0$.
2. For $d_c L^2/m_c\to\infty$ take $R=\sqrt{m_c/d_c}$, $z=(X-L)/R$, $d_\infty=1$. Then $R\to\infty$ by boundedness of $d_c$ and $R/L\to0$. Reflection at $N$ if needed gives the whole line in the limit.

Use compact patches in $0<z<D_1$ in case 1, also across any finite right endpoint, and arbitrary compact patches in case 2. At $N$ extend $p_k,y$ oddly and $m,w$ evenly. Put
\[
 b=m_c/j(X),\qquad \kappa=d_c R^2/m_c .
\]
On each patch $|(\log m)'|\le C/X$ gives $b\asymp1$ and $|b'|\le C/R$ in $X$. In case 1 the limit is $b_\infty=1/M_1(z)$ of \S\ref{p08}, with $b_\infty^{-1}\ge c z^2$ on $0<z<D_1$. In case 2, $b\to1$ by $R/L\to0$. Also $|w|\le C/R^2$, $|w'|\le C/R^3$. Use the phase and amplitude bounds of \S\ref{pin} and the reflected lift of \S\ref{p08}.

\paragraph*{A homogeneous time-dependent test.}

For $v\in\mathbb R$, set $h=v/R^2$ and
\[
 \widetilde y(v,X)=e^{\kappa h} y(X)/(1+L)^\gamma .
\]
The exact equation is
\[
 \widetilde y''+(3p_k^2-w)\widetilde y=b\widetilde y_v .
\]
On each patch for bounded $h$, normalization and bounded $\kappa$ control the field. Unit interval estimates for the stationary equation bound its $X$ derivative. Apply \S\ref{p07} at length $R$ about $u=p_k$. The angle variation converges locally uniformly along a subsequence and the central action variation vanishes by the disk argument of \S\ref{p08} with $L$ replaced by $R$. By linearity about a stationary field the angle variation equals $e^{\kappa h}$ times its value at $h=0$, so the limit is $e^{d_\infty h}B(z)$. By (10) of \S\ref{p07},
\[
                      3 B''=b_\infty d_\infty B .                   \tag{3}
\]
Since $b$ is time independent we can pass to the limit by integration by parts in time. Equation (3) makes the continuous limit twice differentiable. At $h=0$, $\widetilde y=U_I a+U_\theta\beta$ with vanishing central action term gives $B(1)\ne0$ in case 1 and $B(0)\ne0$ in case 2.

For large $X$ the unit interval estimate gives $|y'(X)|\le C(1+X)^\gamma$ uniformly, even across reflection, since $j(X)$ is bounded below for large $k$ and $p_k,w$ are bounded. Thus in case 1, $|B(z)|\le C z^\gamma$ with one constant and $B(D_1)=0$ for $D_1<\infty$ since angle variations vanish at $N$. This rules out $D_1=1$. In case 2, $B$ is bounded on the line.

In case 1 compare $\pm B$ with $\epsilon(1+z)$. The bound holds near zero and at the right wall or sufficiently far out. Since $b_\infty d_\infty\ge0$ in (3), the second derivative test on truncated intervals extends it throughout (add a small strictly concave positive function and let its coefficient vanish). Let $\epsilon\downarrow0$. In case 2 two-sided boundedness excludes both exponentials solving $3B''=B$. Each conclusion contradicts the center value.

\subsection{The moving outer endpoint and the spectral test}\label{p11}

Fix $0<L\le L_o$ and take a smooth solution of $Y_t=Y_{rr}+Y^3$ on the flat interval $0<r<L_o$. By opposite monotonicities there is a unique positive $\beta_*$ with $K\exp(-\beta_*^2/12)=\beta_*$. Set $\Lambda=\log K$, $t_*=L^2/\beta_*^2$ and $s_*=\log t_*$, so $\beta_*^2=12(\Lambda-\log\beta_*)\sim12\Lambda$. Use a single Gaussian throughout,
\[
 \begin{gathered}
 x=r/\sqrt t,\quad s=\log t,\quad
 \tau=M_0(s-s_*),\quad M_0=\Lambda/3,\\
 X=K\int_x^\infty e^{-z^2/12}\,dz,\quad d(\tau)=X|_{r=L_o},
 \quad v=\sqrt t\,Y/(K e^{-x^2/12}).
 \end{gathered}
\]
With $K=kd_*/\sqrt{3\pi}$ as in \S\ref{pin} and $N=K\sqrt{3\pi}$ the moving interval is $d(\tau)<X<N$. Set
\[
 j=K^2 e^{-x^2/6}/M_0,\quad w=(x^2-6)/(18 M_0 j),
 \quad \ell=1+\log(N/X).
\]
Then
\[
 v_\tau=j(v''+v^3-wv),\qquad
 W_\tau=j(W''+3v^2 W-w W),\qquad W=v_\tau .                     \tag{1}
\]

\paragraph*{Preliminary bounds.}

Fix $S>0$ independently of $k$. On $\tau\le S$, allowing a fixed enlargement, we have $d\le C_S$ and for $\tau\le0$,
\[
             d\le C e^{(3-o(1))\tau},\qquad
                 0<d'\le C d\,\ell(d)/\Lambda .
\]
Indeed for $\beta=L_o/\sqrt t$ the Gaussian tail gives $d\sim6K e^{-\beta^2/12}/\beta$ and $\partial_s\log d\sim\beta^2/12$ uniformly, with $\beta^2(s_*)\sim12\Lambda(L_o/L)^2$. For $L_o=L$ the definition of $\beta_*$ gives $d(0)\to6$. For $L_o>L$ use monotonicity. On $\tau\le0$ we have $\partial_\tau\log d\ge3-o(1)$, and on $[0,S]$ this derivative stays bounded at fixed ratio. Gaussian ratios also give $j\asymp X^2\ell/\Lambda$, with $j\to\infty$ and $j/X^2\le1+o(1)$ as $X\to\infty$. Locally off zero $j\to X^2$ and $w\to2/X^2$ smoothly.

\paragraph*{Spectral test.}

Take the profiles of \S\ref{p10} on $0<X<N$ before truncation at $d(\tau)$. For sufficiently large $k$ the stationary operator
\[
 \mathcal A_k=j(\partial_{XX}+3p_k^2-w)
\]
has no eigenvalue in $[0,7]$. At fixed $k$ the density $1/j$ is proportional to $1/m$. The coordinate change and multiplier $K\sqrt\rho\,\sigma$ of \S\ref{p03} and \S\ref{p04} conjugate $m(\partial_{XX}+3p_k^2-w)$ to $-H+3Q^2$, giving form domain $H^1_0$ on $(0,N)$ by form equivalence. The factor $1/M_0$ preserves the domain.

Suppose such eigenvalues $\eta_k$ exist along a sequence. Normalize real eigenfunctions as in \S\ref{p10} at fixed $0<\gamma<1/2$. Endpoint continuity ensures a maximum of the quotient. Near zero
\[
 y''=(w-3p_k^2+\eta_k/j)y,\qquad w-3p_k^2+\eta_k/j\ge X^{-2}
\]
on a fixed small $(0,a]$ by \S\ref{pin}. Comparing $\pm y$ with $(1+a)^\gamma X/a$ gives a uniform linear bound since any positive interior maximum of the excess would have positive second derivative. Maximizers thus stay away from zero.

For bounded maximizers pass to a subsequence with their limit in $(0,\infty)$ and $\eta_k\to\eta\in[0,7]$. Locally away from zero $j\to X^2$ smoothly and the equation bounds second derivatives. The resulting nonzero limit solves (1) of \S\ref{p09} at $\eta$ with unchanged growth and left endpoint bounds. The asymptotic bases give regularity at zero and boundedness at infinity, contradicting dilation growth in \S\ref{p08} for $\eta=0$ and the lower bound $8$ of \S\ref{p09} for $0<\eta\le7$. Diverging maximizers are excluded by \S\ref{p10}.

\subsection{Convergence rate to the singular oscillator}\label{p12}

With the Gaussian $X$ and $j,w=w_k$ of \S\ref{p11}, orient $p_k$ and the regular singular oscillator $p$ of \S\ref{p05} positively near zero. For any fixed number of derivatives,
\[
 \begin{array}{ll}
 |(X\partial_X)^i(p_k-p)|\le C_i X^{1.8}/\Lambda,&0<X\le 1,\\
 |\partial_X^i(p_k-p)|\le C_i(1+X)/\Lambda,&1\le X\le\sqrt K .
 \end{array}                                                        \tag{1}
\]
The frequency in \S\ref{p11} uses unshifted $k$. Thus $A_k(N)=1+O(K^{-1})$ by \S\ref{pin} with $\theta(N)=k d_*$, equivalently by integrating $|\theta'-A_k(N)|\le C/X^2$ from fixed large $X$. This constant rescaling preserves compact convergence off zero and the uniform tail bounds of \S\ref{p05} and \S\ref{pin}.

By integration by parts in the Gaussian tail, uniformly through $\sqrt K$,
\[
  |(X\partial_X)^i(X^2 w_k-2)|\le C_i/\Lambda .
\]
Indeed substituting $z=x+v/x$ gives $d_0(x)e^{x^2/12}=6 x^{-1}(1+O(x^{-2}))$ with the same relative error bounds under $x\partial_x$ derivatives. Here $x^2\gtrsim\Lambda$ and $X\partial_X=-d_0(x)e^{x^2/12}\partial_x$. Fix small $b>0$ and match $p_k(b)$ to $p_\lambda(b)=\lambda p(\lambda b)$ for $\lambda$ near one. The $\lambda$ derivative is nonzero by $p(X)\sim c X^2$, $c>0$. On $(0,b)$ the difference equation has potential $w_k-p_k^2-p_k p_\lambda-p_\lambda^2\ge 1.8/X^2$ and source bounded by $C/\Lambda$. Compare both signs with $C X^{1.8}/\Lambda$ using $1.8\cdot0.8<1.8$ and zero traces. Interpolation via the equation on $[b/2,b]$ bounds the derivative at $b$. Scaled differentiation gives (1) there against $p_\lambda$, and continuous dependence gives $O(1/\Lambda)$ comparison on subsequent fixed compacts.

On the tail use $a=2u'^2+u^4-2wu^2$ and lifted angle $\theta$ of $(u,u')$ for each field. Then $a'=-2w'u^2$, and on a fixed amplitude annulus $A$ depends smoothly on $a,\theta,w$ with $\theta$ derivative $O(X^{-2})$. Also $\theta'=A-wq^2/A$ by the $\varphi^\prime$ formula in \S\ref{p05}. For absolute differences $D_a,D_\theta$ and fixed large $R$,
\[
 \begin{aligned}
 D_a(x)&\le C_R/\Lambda+C\int_R^x y^{-3}
                    (D_a+D_\theta+1/\Lambda)\,dy,\\
 D_\theta(x)&\le C_R/\Lambda+C\int_R^x
                 (D_a+y^{-2}(D_\theta+1/\Lambda))\,dy .
 \end{aligned}
\]
Gronwall in the second bound gives $D_\theta(x)\le C_R/\Lambda+C x\sup_{[R,x]}D_a$. Substitution in the first and absorption of $C/R$ yield $D_a\le C_R/\Lambda$. At $\sqrt K$ the stationary tail bounds give amplitudes $1+O(K^{-1})$ and $\lambda+O(K^{-1})$ respectively. Thus $|\lambda-1|\le C/\Lambda$. Dilation, the derivative bounds for $p$ and differentiation of the equations give (1).

\section{Local linear bounds and transverse coercivity}\label{sec5}
Rapid oscillations require separate amplitude and phase bounds under rough forcing. For transverse modes the estimates must stay uniform as the transverse frequency approaches a normal eigenvalue.

\subsection{A square identity}\label{p13}

Take $L=\partial_{XX}+3u^2-w$ with smooth weight $b>0$ and use compactly supported tests or homogeneous Dirichlet data on a fixed interval.

For a time-compact Dirichlet function $z$, integration by parts gives
\[
 \|b^{-1/2}(b\partial_\tau-L)z\|_2^2
 =\|\sqrt b\, z_\tau\|_2^2+\|b^{-1/2}Lz\|_2^2+
                  \int(6u u_\tau-w_\tau)z^2.
\]

\subsection{Dirichlet solutions on a half-line}\label{p14}

With $q(0)=0$, $q'(0)=1/\sqrt2$, an entire Dirichlet solution $Y$ of $Y_t=Y''+3q^2Y$ with $|Y|\le C(1+X)^\gamma$, $0\le\gamma<1$, satisfies $Y=0$. Extend it oddly. For bounded time-independent potential $V$ the equation $Y_t=Y''+VY$ gives
\[
         \|Y_t\|_{L^2(Q_R)}\le (C/R)\|Y\|_{L^2(Q_{2R})},
                   \quad Q_R=\{|X|<R,\ |t|<R\},\quad R\ge2 .
\]
Cut off to $Q_{3R/2}$ and apply \S\ref{p13} with $b=1$ and $L=\partial_{XX}+V$. Since $V_t=0$ only cutoff commutators remain, controlled by $\|Y'\|_{L^2(Q_{3R/2})}\le C\|Y\|_{L^2(Q_{2R})}$. Iterating on $Y_t$ gives $\|Y_{tt}\|_{L^2(Q_R)}\le C R^{\gamma-1}\to0$. The uniform time bound forces stationarity, leaving only multiples of $q+Xq'$ for $V=3q^2$ by the Dirichlet condition. Linear growth along a sequence excludes nonzero multiples.

\subsection{Action estimates with rough forcing}\label{p15}

We adapt \S\ref{p07} without differentiating the forcing. All conclusions here concern smaller boxes with fixed relative interior margins in space and time. In local variables $x,t$ on a microscopic box of spatial radius $L\gg1$ and time radius $L^2$ assume
\[
   u''+u^3-wu=b u_t,\qquad
   y''+(3u^2-w)y=b y_t+g.                                        \tag{1}
\]
Assume $b\asymp1$ and time-independent $b,w$ bounded with all required $L\partial_x$ derivatives by $O(1),O(L^{-2})$ respectively. Let $u$ have amplitude tending uniformly to one, bounded phase discrepancy as in \S\ref{p07}, uniform smooth microscopic bounds and $|u_t|+|u'_t|\le C L^{-2}$. For $|y|\le1$, $|g|\le C L^{-2}$ without derivative bounds on $g$, we have on smaller boxes
\[
       [y_t]_2\le C L^{-2},\quad [a]_2\le C L^{-1}.                \tag{2}
\]
Here $a,\beta$ denote action and angle variations, and brackets denote root mean square. As $L\to\infty$, $a\to0$ locally uniformly and $\beta$ is precompact for locally uniform convergence in scaled coordinates. A nonzero central limit of $y$ forces nonzero limiting angle variation there. For $g=b D(t/L^2)y/L^2+o(L^{-2})$ with bounded smooth $D$ converging locally smoothly on the scaled box, the limiting equation in $z=x/L,\ h=t/L^2$ is
\[
        b_\infty(\beta_h+D_\infty\beta)=3\beta_{zz}.               \tag{3}
\]
We assume locally smooth convergence of the scaled $b$ here.

If also $\|g\|_{C^\alpha_{\rm par}}\le C L^{-2}$ on interior microscopic unit boxes for fixed $0<\alpha<1$, then on smaller unit boxes centered inside those reduced regions
\[
                  \|y_t\|_{C^\alpha_{\rm par}}\le C/L .          \tag{4}
\]
The time exponent is $\alpha/2$. A smaller fixed Hölder exponent also suffices.

\paragraph*{Estimate without commuting the source.}

Bounded forcing gives interior bounds on $y'$ and microscopic Hölder bounds on $y,y'$. At moving centers, unit-scale limits of the backgrounds are unit oscillators up to phase by (1). After phase translation, limits of $y$ are bounded entire solutions of $Y_t=c(Y''+3q^2Y)$. The iterated square estimate in \S\ref{p14} applies on the line, giving stationarity. Growth of $q+xq'$ leaves only multiples of $q'$. Thus action variations vanish uniformly in the limit and $\beta$ has vanishing oscillation on fixed microscopic boxes.

In (5) of \S\ref{p07} use varied force $b y_t+g$ and background force $b u_t$. Thus $(E_1)_t=(a\beta_t)^\prime-b y_t^2+\mathcal R-gD\mathcal U\,\xi_t$ with the original $\mathcal R$. The additional term $-g D\mathcal U\,\xi_t$ costs at most $C L^{-2}(|y_t|+L^{-2})$ since $D\mathcal U\,\xi_t=y_t-D^2\mathcal U[(I_t,\theta_t),\xi]$. We have
\[
 |a'|+|\beta'-A^{-2}a|\le C(L^{-2}+|y_t|),\qquad
       |E_1|\le C(a^2+L^{-2}+|a|\,|y_t|).
\]
With cutoff $\chi^8$ as in \S\ref{p07}, $y'_t$ occurs only in $u_t D^2\mathcal U[\xi,\xi_t]$ and the flux $(\chi^8)'a\beta_t$. Integrate it by parts in space in the first term. Before cutoff, $u'_t$, the equation for $y''$ and the annulus bounds control its multiplier and derivative by $C L^{-2}(1+|y_t|)$. The normalized cost is at most
$C L^{-2}(\|\chi^4 y_t\|^2+\|\chi^4 y_t\|)$.
The coefficient of $y'_t$ in $\beta_t$ has bounded spatial derivative. Integration by parts and the $a'$ bound give the following flux estimate up to a cutoff error,
\[
 C L^{-1}\|\chi^3 a\|(\|\chi^4 y_t\|+L^{-2})
       +C L^{-1}\|\chi^4 y_t\|(\|\chi^4 y_t\|+L^{-2})
       +C L^{-2}\|\chi^2 a\|\|\chi^4 y_t\|
\]
where the $a'$ product carries $\chi^7$ in place of $\chi^8$. Thus for the square of $y_t$ use
$L^{-1}\chi^7\le\epsilon\chi^8+C_\epsilon L^{-8}$. Absorb the first term for small $\epsilon$. For the second use $[y_t]_2=O(1)$ on an enlarged box by unit interior $L^2$ estimates. In the first integration by parts the quadratic term retains $\chi^8$ since differentiating the cutoff leaves a bounded multiplier times $y_t$.

The multiplier argument of (8) in \S\ref{p07} gives $\|\chi^4 a^2\|\le C(L^{-2}+\|\chi^4 y_t\|)$, hence the same bound on $\|\chi^3 a\|^2$ and $\|\chi^2 a\|^2$. The remaining terms of (5) in \S\ref{p07}, including the time cutoff, cost $C L^{-2}(L^{-2}+\|\chi^4 y_t\|)$. Young's inequality and absorption give (2). To extend these smooth calculations to bounded forcing, approximate on a slightly larger cylinder. Divide (1) by $b$ and mollify $y$ at fixed $L$. Integrating by parts in the principal coefficient commutator pairs kernel derivatives with first differences of the spatially Hölder $y'$. The commutator vanishes locally in $L^2$ and the new forcing retains its bound up to a vanishing error.

Convolve $\beta$ in space with a smooth unit-scale bump of mass one. Moving the spatial derivative in $y'_t$ onto the kernel and angle coefficients bounds the time derivative in root mean square by $O(L^{-2})$. For the same bound on the second spatial derivative transfer one derivative of the error in $\beta'=A^{-2}a+O(L^{-2}+|y_t|)$ to the kernel and use $|A'|\le C L^{-2}$ and the $a'$ bound with (2). The embedding in \S\ref{p07} and vanishing unit oscillation give scaled compactness. For (3) use the stress identity (11) of \S\ref{p07} with
$j_1=u' y'+(u^3-wu)y$. By $\beta'=A^{-2}a+O(L^{-2}+|y_t|)$ and $j_1=Aa-wuy$ we have $[\beta'-j_1]_1=o(L^{-1})$. Also
$j_1'=b(u' y_t+u_t y')+u'g-w'u y$. In the varied primitive of \S\ref{p07} integrate $I\beta_t$ by parts in time. Replacing $I$ by $1/3$ is valid since $L^2 I_t$ is uniformly bounded and tends weakly to zero by $I\to1/3$ while $\beta$ converges locally uniformly. By (2), $a L^2\theta_t$ vanishes. For $u'g$ use $u'y=I\beta+(uy)'/3$. This gives (3).

\paragraph*{Gain for a time derivative.}

For $|\sigma|\le1$ put $z=y(t+\sigma)-y(t)$. On smaller boxes $[z]_2=O(L^{-2})$ by (2), and the equation for $z$ has unchanged principal coefficients and $O(L^{-2})$ forcing by the time derivative bound on $u$. We claim $\sup|z|\le C/L$ there uniformly in $\sigma$. Otherwise choose a point where $L|z|\to\infty$. If the supremum on the centered box of spatial radius $\sqrt L$ and time radius $L$ exceeds twice the central magnitude, move to a doubling point and repeat. Since $|z|\le2$ there are at most $O(\log L)$ moves, keeping all boxes inside the enlarged region.

Divide $z$ by twice its central magnitude and apply compactness at radius $\sqrt L$. The forcing becomes $O(1/L)$ and the root mean square at most $C L^{-2} L^{3/4} L=o(1)$. Yet $a=o(1)$ makes the field $\mathcal U_\theta\beta+o(1)$ with nonzero limiting central angle variation. On a small scaled box with $|\beta|$ bounded below, uniform $\theta'\to1$ keeps the mean of $\mathcal U_\theta^2$ bounded away from zero, a contradiction.

Convolve $y$ smoothly in time at unit width. The difference bound gives $C/L$ for each fixed positive order time derivative. Unit gradient estimates on differences integrated against the differentiated kernel bound the first derivative in spatial Hölder norm by $O(1/L)$. The remainder has sup $O(1/L)$ and solves (1) with source of unit parabolic Hölder norm $O(L^{-2})$. Indeed $u_t,u'_t$ and the time difference formula bound the commutator factor $u(t+\sigma)^2-u(t)^2$ in that norm by $O(L^{-2})$. Interior Schauder gives (4).

If $g_x$ satisfies the same unit Hölder bound, (4) also holds for $y_{xt}$. Differentiate the remainder equation in space. The commutator derivative has unit Hölder norm at most $C L^{-2}$ by the bounds on $u_t,u_{xt}$ and local Schauder for $u_t$ and its spatially differentiated equation on slightly larger boxes. Estimate the time derivative multiplying $b'$ by (4). For the convolution use interior gradient estimates in unit Hölder norm on time differences. Thus \S\ref{p47} bounds $y_{X\tau}$ at the same size as $y_\tau$ when the source condition includes one further spatial derivative on the large tail. This concerns only centers strictly inside that tail, including the odd extension at $N$.

\subsection{Uniform elliptic estimates across transverse frequencies}\label{p16}

Under the background assumptions below we prove a linear Hilbert-space estimate for single modes, uniform as transverse frequencies cross high eigenvalues. Compactness also uses unit vectors at low transverse frequencies. On a flat product take normal coordinate $X$ as in \S\ref{pin} and tangential variable $p$ on a flat torus or $\mathbb R^d$. Write $t=e^s$, $\nabla_*=\sqrt t\nabla_p$ and $\Delta_*=t\Delta_p$, fixing $t$ in spatial integrations.

For $m,w,K,N$ as in \S\ref{pin} put $b=1/m$ and use the norm
\[
                \|y\|_b^2=\iint b(X)|y(X,p)|^2\,dX\,dp.
\]
Tangential integrals use Lebesgue measure or translation-invariant torus measure. Write $\int$ for unweighted spatial integration. For a real background $U=U(s,X,p)$ put
\[
       L y=y''+(3U^2-w)y,\quad \mathcal A y=m L y+\Delta_* y,
                   \qquad P=\partial_s-\mathcal A.                \tag{1}
\]
Here $U$ is the full normalized field of similarity height $K\sigma U$. Use real smooth Dirichlet tests supported away from $X=0$ and allowed up to $N$ with zero trace, compactly supported in noncompact tangential space and, for time-dependent tests, in $s$. Write $\|\cdot\|_{s,b}$ for the unweighted $L^2$ norm in $s$ with spatial norm $\|\cdot\|_b$.

Start with the stationary field $U=p_k$ of \S\ref{pin} without exterior data, writing $p_0=p$ for the limiting oscillator when suppressing the tangential variable. Then $E=U''+U^3-wU=0$ and time and transverse derivatives of $U$ vanish. On single modes the transverse Laplacian acts by a nonpositive constant.

\paragraph*{Elementary elliptic controls.}

At a fixed $s$ set $F=\mathcal A y$ and
\[
             D=\|y\|_b^2+\|F\|_b^2+\|\nabla_*y\|_b^2 .
\]
Fix $R_0$ large for the stationary tail estimates. Constants may depend on the fixed cutoff $R\ge R_0+2$. On $X\ge R$,
\[
   \int_{X\ge R} b(|y'|^2+|\nabla_* y'|^2)+b^2|\Delta_*y|^2
                                                      \le C_R D . \tag{3}
\]
Domain subscripts apply to the entire integrand. Test $Ly+\! b\Delta_* y=bF$ by $\chi^2 b y$ with $\chi$ zero up to $R-1$ and one past $R$. Since $3U^2-w$ and $b$ are bounded on the support and $|b'|\le C b/X$, Cauchy and absorption give the first term. For the remaining terms test by $\chi^2 b\Delta_* y$. The $y''$ contribution becomes
\[
        \int\chi^2 b |\nabla_* y'|^2+
                       (\chi^2 b)'\nabla_* y\cdot\nabla_* y' .
\]
Tangential derivatives have zero trace. Tangential integration by parts bounds the coefficient term on this support by $C\int b|\nabla_* y|^2+C\sup|\nabla_* U|\int b|y||\nabla_* y|$. The right side costs at most half the last term in (3) with cutoff plus $C\int\chi^2 b^2 |F|^2$. This proves (3). For bounded $D$ and $\|F\|_b+\|\nabla_*y\|_b\to0$ the last two terms of (3) therefore vanish in the limit.

On any fixed interval $0<X<R$, with $R_2>R$ fixed,
\[
       \int_{X<R}(|y'|^2+y^2/X^2)
           \le C_R\left[D+\int_{\delta<X<R_2}y^2\right]            \tag{4}
\]
for fixed sufficiently small $\delta$. Test with a cutoff times $y$ using the favorable sign near zero, bounded coefficients elsewhere and $D$ to bound $\int b y F$. No tangential background derivatives are needed near zero.

For fixed sufficiently large $R$ we claim
\[
  \mathcal E=\int y^2/X^2+
       \int_{X\ge R} a^2 \le C D,\qquad
      (a,\beta)=\delta(I,\theta)\text{ in direction }(y,y').        \tag{5}
\]
Here $\delta$ denotes linear variation of coordinates. We first allow an error on a fixed compact interval.

Let $\chi$ rise from zero to one on $[R,2R]$ with $|\chi'|\le C/R$. By (4) with outer cutoff at $3R$, $S=\int_{R\le X\le2R}(y^2+|y'|^2)$ is bounded by $C_R(D+\int_{\delta<X<3R} y^2)$. Write $\mathcal U(I,\theta)=Aq(\theta)$ for the position function, distinct from the profile $U$, and put $V=\mathcal U^2/2$. Then
\[
 \begin{aligned}
 I'&=w V_\theta+\mathcal U_\theta E,\qquad
 \theta'=A-w V_I-\mathcal U_I E,\\
 (a\beta)'&=A^{-2}a^2+
       w(V_{\theta\theta}\beta^2-V_{II}a^2)
      +E(\mathcal U_{\theta\theta}\beta^2-\mathcal U_{II}a^2)
          +(\mathcal U_\theta\beta-\mathcal U_I a)Ly.
 \end{aligned}  \tag{6}
\]
Use (4) of \S\ref{p07} with residual $E$ replacing the time source and $\delta E=Ly$. Here $a^2+\beta^2\asymp y^2+|y'|^2$. Put $J=\int\chi^2 a^2$ and $P_0=\int\chi^2\beta^2/X^2$. Then
\[
       P_0\le4\int|(\chi\beta)'|^2\le
                C J+C R^{-2}P_0+C_R(D+S),                         \tag{7}
\]
by Hardy, variation of the $\theta'$ formula, $|w|+|E|\le C/X^2$ and $\int_{X\ge R}|Ly|^2\le C_R D$ from (3). The coefficient of $J$ is independent of large $R$. Absorption and the same formula give $\int\chi^2|\beta'|^2\le C J+C_R(D+S)$.

Integrate (6) against $\chi^2$. The pairing with $Ly$ is bounded in absolute value by $C_R D$. Its multiplier $B=\mathcal U_\theta\beta-\mathcal U_I a$ combines $y,y'$ with bounded coefficients having bounded $\nabla_*$ derivatives. Thus (3) gives $\int\chi^2 b (B^2+|\nabla_* B|^2)\le C_R D$. Substitute $Ly=b(F-\Delta_*y)$ and integrate the Laplacian by parts. The derivative on the left costs $C_R S$ since $\beta(N)=0$. Stationarity eliminates the $E$ terms, and $w a^2$ costs $C R^{-2} J$.

For the remaining term use the periodic primitive $B_0=V_\theta/A$ with spatial derivative $V_{\theta\theta}+O(X^{-2})$ by (6). Integrating by parts,
\[
  \left|\int\chi^2 w V_{\theta\theta}\beta^2\right|
  \le C_R S+C R^{-1}P_0+
          C R^{-1}P_0^{1/2}\left(\int\chi^2|\beta'|^2\right)^{1/2}.
\]
Here $|w'|\le C/X^3$ and the right endpoint term vanishes. By (7), choosing $R$ large then $k$ sufficiently large permits absorption against the positive $J$ term. Thus $J+P_0\le C_R(D+S)$ and
\[
                    \mathcal E\le C_R(D+\int_{\delta<X<3R}y^2).   \tag{8}
\]

\paragraph*{Two compactness arguments.}

If (5) fails, normalize $\mathcal E=1$ and take $D\to0$. By (4), $y'$ is locally bounded in $L^2$ up to zero. By (8) positive $L^2$ mass remains on a fixed compact subinterval of $(0,\infty)$. There $m\le C_R\log K$, so the $\nabla_*$ term of $D$ forces the projection onto $|\sqrt t\,\xi|>\sqrt{\log K}$ to vanish in $L^2$. Choose a slice there with low projection bounded away from zero in norm and normalize this projection to a tangential unit vector $v_k$. Local $H^1$ bounds in $X$ give a nonzero locally uniform subsequential limit $Y$ of $\langle y(X),v_k\rangle_p$, with $\int_0^\infty Y^2/X^2\le1$ by Fatou. Test $Ly=b(F-\Delta_*y)$ against $v_k$ times smooth compact tests off zero. Cauchy makes the right side vanish in the limit since locally $b\le C/\log K$ and $\|\nabla_*v_k\|_2\le\sqrt{\log K}$. Uniform coefficient convergence gives $\mathscr L Y=0$ for the operator in (3) of \S\ref{p08}. At zero $H^1$ regularity and the weighted bound force vanishing Wronskian with $p_0+Xp_0'$, hence proportionality. Yet this dilation field has size comparable to $X$ on successive intervals of fixed positive length, hence divergent weighted square integral. This contradiction proves (5).

Next we prove
\[
                    \|y\|_b^2\le C(\|F\|_b^2+\|\nabla_*y\|_b^2).    \tag{9}
\]
Otherwise normalize $\|y\|_b=1$ and let both right-hand terms vanish in the limit. By (5) and $m\asymp X^2(1+\log(N/X))$, weighted mass on $X<\delta_1 K$ is at most $C/(1+\log(D_*/\delta_1))$, where $D_*=\sqrt{3\pi}=N/K$. Fix $\delta_1>0$ small enough to retain a positive fraction on $X\ge\delta_1 K$. There
\[
 \int_{X\ge\delta_1 K} b a^2=o(1),\qquad
 \int_{X\ge\delta_1 K} b|\nabla_* \beta|^2=o(1).
\]
The first bound follows from (5) since $b=O(K^{-2})$ here. The second uses the vanishing assertion of (3), small tangential coordinate derivatives and bounded $D$. Thus $y=\mathcal U_I a+\mathcal U_\theta\beta$ forces a positive lower bound on the weighted mass of $\beta$ here.

Set $r=X/K$ and regard $B_k(r)=\beta(X)/\sqrt K$ as a tangential vector. By (5), (7) and the estimate on $\int\chi^2|\beta'|^2$, $B_k$ is bounded in $H^1_r(L^2_p)$ on compact subintervals of $(0,D_*]$, while $\nabla_* B_k$ tends to zero in $L^2$ there. Project as before, now at $|\sqrt t\,\xi|\le1$. Choose unit low-frequency vectors $v_k$ giving a nonzero locally uniform limit $B_\infty$ of scalar projections, with $B_\infty(D_*)=0$ and, by (7), $\int_0^{D_*} B_\infty^2/r^2<\infty$.

Write
\[
        j=U'y'+(U^3-wU)y=Aa-w U y,\qquad
               j'=U' Ly+E y'-w' U y .
\]
On compact $r$ intervals off zero, varying $\theta'$ in (6) gives
\[
              \|\beta'-j\|_{L^2_{X,p}}\to0 .
\]
Indeed $A^{-2}a-Aa=o(1)a$, and terms of size $O(K^{-2})(|y|+|y'|)$ have $L^2$ norm $O(1/K)$ there by (3). Also $Ly\to0$ in $L^2$ by (3). Thus $\partial_r B_k$ differs from $\sqrt K j(Kr)$ by $o(1)$ locally in $L^2$. For smooth $\zeta$ compactly supported in $(0,D_*)$,
\[
             \sqrt K\int j'\zeta(X/K)v_k\,dX\,dp\longrightarrow0 .
\]
Pair $U'Ly$ using $F-\Delta_* y$ in the weighted integral and integrate the tangential Laplacian by parts. The $\|\cdot\|_b$ norms of $\zeta U'v_k$ and its $\nabla_*$ derivative are $O(K^{-1/2})$. The same weighted estimate with $E=o(1)b$ gives $o(1)$ after scaling for $E y'$. For $w'Uy$ use $|w'|\le C/K^3$. Hence $B_\infty''=0$, and the two endpoint conditions force zero. This contradiction proves (9).

\section{Prescribed extrema on a finite interval}\label{sec6}
The stationary oscillator $p$ produces a field growing in one direction. To obtain the decaying trajectory of \S\ref{p64}, we let different peaks leave equilibrium on different time scales.

For the line problem the variables are related by
\[
 W(h,z)=w(h,z+3h), \qquad X=6 e^{z+3h},\qquad W(h,z)=Xv(h,X)
\]
where $w$ solves the drift equation below. The drift cancels to give $W_h=W_{zz}+W^3$. Differentiating $X$ gives $v_h=X^2(v''+v^3)-2v$. The equilibrium $v=p$ corresponds to $w=6e^z p(6e^z)$. We first work on finite intervals, then let both endpoints escape.

\subsection{Stationary shots and their unstable directions}\label{p17}

In the translating frame we use
\[
    w_h=w_{zz}-3w_z+w^3,\qquad z\in(a,b),\quad w(a)=w(b)=0 .       \tag{1}
\]
Write $\ell=b-a$, with the spatial origin fixed up to translation. The stationary profile $X p(X)$, $X=6e^z$, on the left-infinite interval suggests $b\sim\log n$ for $n$ lobes. On $(a,b)$ we seek a stationary profile of least energy with that count.

The conjugate $u=e^{-3z/2} w$ satisfies $u_h=-H u+e^{3z} u^3$ with Dirichlet $H=-\partial_{zz}+9/4$ and eigenvalues $\lambda_j=9/4+j^2\pi^2/\ell^2$, $j=1,2,\ldots$. The form embedding into $C[a,b]$ and smooth positive quartic weight $e^{3z}$ allow the partition argument of \S\ref{p04}. It gives a stationary $w_*$ with matched slopes and $n$ lobes, minimizing energy among stationary solutions with at least $n$ lobes. For any such $n$-lobe profile, $p_*=w_*'$ has one simple zero per lobe by $(e^{-3z}p_*)'=-e^{-3z} w_*^3$ and opposite end slopes. Testing on the lobes gives at least $n$ positive linearized eigenvalues. Imposing zeros at the $n$ zeros of $p_*$ gives at most $n$ by the positive-solution identity on each piece, since $p_*$ solves the linearized equation. A Dirichlet zero mode would have exactly $n-1$ interior zeros by strict Sturm separation \cite{sturm} from $p_*$, yet the $n$th eigenvalue in decreasing order is positive. This also gives isolation.

\paragraph*{Zeros of the time-dependent solutions.}
For nonzero scalar linear parabolic solutions on an interval, the number of strict sign changes, counted by alternating nonzero samples, never increases. Local splitting at multiple zeros gives earlier sign samples even at tangencies \cite{ang}.

In \S\ref{p17}, \S\ref{p18} and their applications the stationary profile and positive-time evolution are smooth. Conjugation by $e^{-3z/2}$ preserves signs and removes the drift from $Y_h=Y_{zz}-3Y_z+cY$, leaving potential $c-9/4$. Spatial translation invariance gives the same linearization for the spatial derivative. Nonzero endpoint data have fixed strict signs on each slab. At homogeneous ends extend the conjugated solution oddly and the potential evenly. The first two derivatives match since the second vanishes there. If the first derivative also vanishes, earlier splitting gives an extra interior sign change by symmetry. All slices have a positive past margin. At fixed parameters, bounded parabolic evolution continues terminal slices slightly forward. For compact portions of line limits take a slightly larger interval with fixed strict endpoint signs for a short time, continuing smooth local Dirichlet data forward there if needed.

\subsection{Prescribing the absolute heights at time zero}\label{p18}

\begin{proposition}\label{peaks}
In (1) of \S\ref{p17} fix an $n$-lobe stationary solution $w_*$, first positive, with consecutive absolute extremal heights $m_i^*$. For \emph{every}
\[
                 0<m_i\le m_i^*,\qquad i=1,\ldots,n,              \tag{1}
\]
there is a trajectory on $h\le0$ from $w_*$ at $-\infty$ with these ordered absolute extremal heights at time zero. Its $n$ lobes are strictly unimodal throughout. No node preservation is required after time zero.

These trajectories converge to $w_*$ in the conjugated form norm, retain simple zeros including endpoints and lie on the $n$-dimensional unstable manifold. In the family constructed below, raising any one terminal height with the others fixed makes every earlier absolute extremal height and absolute slope at fixed regular level weakly increase. Hence equilibrium bounds both quantities from above. Branches are the monotone segments between consecutive extrema or between an extremum and a boundary. A level is the signed field value regardless of slope sign.

\end{proposition}

\paragraph*{Tangents.}

The form, spectrum and conjugation of \S\ref{p17} allow the unstable graph and sign tests of \S\ref{p04}. At sufficiently negative times integrate the stable projection forward and the unstable one backward in a small ball. The spectral gaps about zero and small Taylor remainder give contraction, exponential convergence in form norm and a graph over the positive eigenspace containing all solutions staying nearby in the past. Differentiation gives the linear graph of bounded-past solutions of $\partial_h y=y_{zz}-3y_z+3w^2 y$ with zero boundary values. Its $n$ columns have determinant of strict constant sign on increasing interior $n$-tuples. Indeed, replace the potential on a remote past ray by its limit. As in \S\ref{p04}, the columns with fixed projections converge as that ray recedes. Propagation on the chamber preserves strict sign of the ground state determinant of the first $n$ eigenfunctions. The limiting determinant is nonzero as a vector by the projections, hence strictly signed by interior positivity from any earlier slice. This persists at every later finite time.

By Sturm drop and past convergence, $n$ terminal lobes imply $n$ throughout the past. The boundary signs of $p=w_z$ are fixed and strict by boundary drop, using odd extension after conjugation or the chamber boundary derivative test. In the interior $p$ satisfies the same linear equation and has exactly $n$ zeros sufficiently early by convergence. Rolle's theorem and earlier splitting therefore give exactly $n$ simple zeros through the terminal slice. Since $p$ vanishes at each extremum, its motion contributes nothing to the height derivative. Smooth dependence and the column determinant thus give local invertibility of the absolute terminal height map.

Let $Y$ be tangent to a strictly positive increment of all terminal heights. For every $c$, $p+cY$ has exactly $n$ simple interior zeros on each slice. Indeed the early count is $n$ since $Y\to0$. For $c\ne0$ its terminal signs alternate at the extrema starting with $\operatorname{sgn} c$, and the boundary signs of $p$ supply one more change. The determinant limits $Y$ to $n-1$ distinct interior zeros. Terminal alternation and earlier splitting make all $n-1$ simple on every slice. Thus
\[
                  pY_z-p_zY>0                                    \tag{2}
\]
throughout the interior, by exclusion of double zeros and evaluation at a terminal extremum. Hence every earlier absolute height derivative is positive, as is the derivative $(pY_z-p_zY)/|p|$ of $|p|$ at fixed regular level. By linearity and approximation both signs are weak for nonnegative increments. Thus earlier heights and slopes decrease weakly along descending segments from $m^*$.

\paragraph*{Continuation.}

For fixed $a,b,n$, the stationary bounds on heights and slopes control $w,w_z$ uniformly. Dirichlet smoothing gives compactness on finite slabs through time zero. At a limit with positive target heights the slope bound keeps terminal extrema separated from one another and both boundaries. Their $n$ alternating nonzero samples, earlier splitting and the upper count by approximation preserve $n$ lobes with simple boundary zeros at every finite past time.

The limiting trajectory has stationary past limits by form boundedness and the conjugated gradient identity. The gap of $H$ and small cubic form bound make zero strictly attracting. Arbitrarily early entry into its attracting neighborhood would force the trajectory to vanish. By simple zeros and smooth compactness every nonzero stationary limit has $n$ lobes, first positive.

This determines $w_*$ uniquely. The shot from $a$ with slope $\alpha>0$ depends smoothly on $\alpha$, and $H_*=2(w_*')^2+w_*^4$ satisfies $H_*'=12(w_*')^2$, excluding finite spatial blow-up. While $w_*>0$, $r=w_*'/w_*$ satisfies $r'=3r-r^2-w_*^2$. Persistent $r\ge0$ implies that $w_*$ increases past 2, forcing $r$ negative, or tends to a positive finite limit. In the latter case $r$ is eventually bounded and integrable with bounded derivative, hence tends to zero, contradicting the equation. Once $r<0$, $w_*''=3w_*'-w_*^3<0$ forces a zero. Sign reversal and nonzero energy give an unbounded sequence of simple zeros. The initial-slope variation starts at a simple zero and solves the linear equation of $w_*'$. At every subsequent zero of $w_*$ the variation is nonzero by zero spectral exclusion in \S\ref{p17} on the intervening interval from $a$. Thus the $n$th zero has continuous nonvanishing derivative in $\alpha>0$ and is strictly monotone.

The limiting trajectory therefore converges to $w_*$ in the past. The continuation sequence stays uniformly in any sufficiently small closed form ball about $w_*$ on some early ray. Otherwise translate to first exits tending to $-\infty$. Compactness gives a bounded entire trajectory. By monotonicity its energy lies between $E(w_*)$ and the unshifted limiting energy at each fixed past time. Sending that time to $-\infty$ forces stationarity at energy $E(w_*)$, impossible on the isolating ball's boundary.

Thus we have compactness in a graph chart. The inverse function theorem at any limit extends the lift through the endpoint, agreeing with the branch near a sufficiently late member of the converging subsequence. Local uniqueness of lifts gives continuation along the segment. Straight segments from $m^*$ select a family on (1), smooth even up to the edges since finitely many successive charts covering a compact lift also lift nearby segments. Hence (2) gives comparison on the box without assuming global uniqueness of branches.

At time zero let $Y$ vary only the $k$th prescribed height. The level velocity $V=-Y/p$ is nonincreasing in position by (2) on either side of this peak. It extends continuously across all other extrema by simplicity and $Y=0$ there. As $V$ vanishes at both boundaries, levels to the left move weakly left and those to the right weakly right as this height increases. The constants so far may depend on $n$.

\subsection{Rigidity of nondegenerate entire oscillations}\label{p19}
To locate high-index extrema, we identify dilation limits under a joint nondegeneracy bound on field and slope.
Consider a real smooth solution of $u_t=u_{xx}+u^3$ on $\mathbb R_x\times\mathbb R_t$ with
\[
                c\le A=(2u_x^2+u^4)^{1/4}\le C                     \tag{1}
\]
everywhere. Then $u$ is a stationary cubic oscillator. No affine phase bound, fixed period, monotonicity or zero count is assumed. The conclusion need not hold for one-sided time domains or vanishing amplitude.

Take a global lift $\theta$ on the simply connected plane as in \S\ref{p07}. Write $Q_L$ for $|x|<L,\ |t|<L^2$ about any fixed center and $[\,\cdot\,]_2$ for root mean square. Unit parabolic estimates bound all fixed derivatives in (1) and positive-order angle derivatives uniformly. With $v=u_x$, $P=|u_t|+|u_{xt}|$, \S\ref{p07} gives
\[
 \theta_x=A-(u/A^3)u_t,\qquad I=A^3/3,\qquad
       (A^4/4)_x=v u_t=I\theta_t+(uv/3)_t .                         \tag{2}
\]
In particular $|\theta_t|+|\theta_{xx}|+|A_x|\le C_1 P$.

\paragraph*{Bounds and compactness.}

For $L\ge2$, $[P]_2\le C_1/L$ on $Q_L$. Test the energy identity
\[
          (v^2/2-u^4/4)_t=(v u_t)_x-u_t^2
\]
against a squared cutoff on $Q_{2L}$, absorb using (1), then apply (7) of \S\ref{p07} on intermediate boxes. Thus $\theta(Lz,L^2s)/L$ has bounded first spatial derivative and locally bounded time and second spatial derivatives in $L^2$. Poincaré bounds its $L^2$ norm after mean subtraction. The local parabolic modulus of \S\ref{p07}, applied from an enlarged box, gives $\operatorname{osc}_{Q_L}\theta\le C_2 L$.

Define
\[
 B_L=\inf_{\alpha,\beta\in\mathbb R}
                 \sup_{Q_L}|\theta-\alpha x-\beta| .
\]
The minimum exists with bounded slopes and $B_L\le C_2L$. For any $L\to\infty$ with $B=B_L\ge1$, the functions
\[
                \psi(z,s)=\frac{\theta(Lz,L^2s)-\alpha Lz-\beta}{B}
\]
are locally uniformly precompact on $Q_1$ with limits solving $\psi_s=3\psi_{zz}$, uniformly over solutions with common bounds (1). Pass to a subsequence with $B/L$ convergent.

For a positive limit, the preceding modulus applies on compact subsets. Along a uniformly converging subsequence, integration by parts against cutoff differences and the second-derivative bounds give strong $L^2_{\rm loc}$ convergence of spatial derivatives. By (2), rescaled $A$ also converges strongly to $a=\alpha_\infty+\lim(B/L)\,\psi_z$ with $c\le a\le C$ and $a_z\in L^2_{\rm loc}$. Writing $\varphi=(B/L)\psi$, (2) becomes
\[
               (A^4/4)_z=I\varphi_s+(uv/3)_s/L.
\]
Boundedness of $uv$ removes the last term distributionally. Strong-weak convergence in the product gives $a^3 a_z=(a^3/3)\varphi_{\infty,s}$ almost everywhere, as claimed.

If $B/L\to0$, testing the first identity in (2) against a fixed smooth nonnegative probability density inside the scaled box gives $\alpha\in[c/2,2C]$ eventually. We claim
\[
             [P]_2\le C_3 B/L^2,\qquad
                         [A-\alpha]_2\le C_3 B/L                    \tag{3}
\]
on each fixed smaller box. Put $d=I-\alpha^3/3$ and $\phi=\theta-\alpha x-\beta$. Then
\[
 E_0=d\theta_x-A^4/4+\alpha^4/4,\quad
        (E_0)_t=(d\theta_t)_x-u_t^2,\quad
        |E_0|\le C_4(d^2+|d|P).
\]
Also $\phi_x=c_1 d+O(P)$ with $c_1$ bounded between positive constants, and $|d_x|\le C_4P$. With $\chi$ supported inside $Q_L$ as in \S\ref{p07}, put $D=[\chi^{j-1}d]_2$, $S=[\chi^j P]_2$, $j=4$. Test $\phi_x$ against $\chi^{2j} d^3$. Integration by parts and $|\phi|\le B$ give
\[
     [\chi^j d^2]_2\le C_4(B S+B^2/L^2).
\]
The cutoff term costs a small multiple of $[\chi^j d^2]_2^2$ plus $C B^4/L^4$, the rest $C B S[\chi^j d^2]_2$. Thus $D^2\le C_4(B S+B^2/L^2)$. Testing the energy identity against $\chi^{2j}$ and applying (7) of \S\ref{p07} gives $S^2\le C_4(L^{-2}D^2+L^{-2j})$, hence (3) and the scaled $L^2$ bounds for the modulus.

By (2), (3) and $B\ge1$, $\theta_x=\alpha+(A^4-\alpha^4)/(4\alpha^3)+E$ with mean absolute error $O(B^2/L^2)$. Thus on smaller scaled boxes (2) gives distributionally
\[
        \alpha^3\psi_{zz}=I\psi_s+(uv/3)_s/B
                                  +O_{\mathcal D'}(B/L).
\]
Since $uv=(u^2/2)_x$, two integrations by parts bound the second term by $O(1/(B L))$. Replacing $I$ by $\alpha^3/3$ costs $O(B/L)$ in absolute mean, proving the claim.

\paragraph*{Iteration.}

Each caloric limit has sup norm at most one. Interior heat estimates and Taylor's formula approximate it on $Q_\eta$ by a spatial affine function within $C_5\eta^2$ for $0<\eta<1/4$. Fix $\eta$ with $2C_5\eta^2<\eta^{3/2}$. Compactness gives a uniform $L_0$ such that
\[
       B_{\eta L}\le\eta^{3/2} B_L
                    \quad\text{if }L\ge L_0,\quad B_L\ge1 .
\]
If $B_L\ge1$ once for $L\ge L_0$, monotonicity and iteration on expanding boxes contradict linear growth. Hence $B_L<1$ there. The proof of (3) with the minimizing slope and allowance $B=1$ gives $\int_{Q_{L/2}}u_t^2\le C_6/L$. Exhaustion forces stationarity, and the first integral and (1) give the oscillator.

\subsection{Comparison at a fixed level and uniform bounds on widths}\label{p20}

For comparison with \S\ref{p18} take the regular solution of \S\ref{p05} and put $W_*(z)=6e^z p(6e^z)$. This stationary drift profile starts positively at $-\infty$ with successive absolute peak heights $m_i^0\asymp i$ by the large-$X$ estimates. Fix $0<\delta<1$ and prescribe
\[
                   m_i=\delta m_i^0,\quad i=1,\ldots,n.            \tag{1}
\]
These heights are admissible in \S\ref{p18} on any finite $(a,b)$. The resulting history satisfies
\[
    \delta m_i^0\le M_i(h)\le m_i^*,\qquad
             M_i'(h)<0\quad(-\infty<h\le0) .                     \tag{2}
\]
Here $M_i$ is the $i$th absolute peak height. At fixed regular level on each branch,
\[
      \delta^2 P_0(y/\delta)\ \le\ P(h,y)\ \le\ P_*(y)
               \quad(y\text{ in the smaller range}).              \tag{3}
\]
The absolute slope $P$ decreases in time at common regular levels. Here $P_0,P_*$ correspond respectively to the singular and finite stationary branches. The lower bounds are independent of lobe count and interval length.

\paragraph*{Stationary comparison.}

Reverse signs as needed to orient each branch increasingly. Write $y$ for signed height and $P>0$ for slope. On stationary branches
\[
                  P_y=3-y^3/P .                                  \tag{4}
\]
Initially $P_*(0)>P_0(0)=0$. Their difference solves a linear equation with coefficient $y^3/(P_0P_*)$, hence increases for $y>0$ up to the first singular peak. The finite peak is strictly higher. The next finite branch thus has positive slope at the singular branch's negative extremum. Again (4) strictly orders slopes throughout, giving a strictly higher next absolute peak. Induction includes the last half branch to the right zero. Thus $m_i^*>m_i^0$, and \S\ref{p18} gives the upper bound in (3).

At common interior levels $P_0(y)>\sigma^2 P_0(y/\sigma)$ for $0<\sigma<1$, excluding the zero at $-\infty$. Indeed the $\sigma$ derivative has the sign of $2P_0^2-y P_0 (P_0)_y=2P_0^2-3 yP_0+y^4$ at the rescaled level, positive for $y\le0$. On a positive rise $r=w_z/w$ satisfies $r'=3r-r^2-w^2$. Initially $r'<0$ by $r\sim1/(z-z_0)$ at a simple zero or $w\sim c_1 e^{3z}$ with negative $e^{9z}$ correction at $-\infty$, from the stationary equation or integration for $p/X^2$ in \S\ref{p05}. A zero of $r'$ would have $r''=-2ww_z<0$. Thus $r'<0$ throughout, and the expression divided by $y^2$ is $r^2-r'>0$.

\paragraph*{Comparison up to a first meeting.}

By stationary comparison the minimum $\sigma\le\delta$ of $M_i(h)/m_i^0$ over all labels and $h\le0$ is positive, attained and below all initial ratios. Up to its first attainment $t_0\le0$, $P$ dominates $P_\sigma(y)=\sigma^2 P_0(y/\sigma)$ on the fixed smaller branches. Indeed $A=P^2/2$ satisfies at fixed level
\[
             A_h=2A A_{yy}-A_y^2-y^3 A_y+6y^2 A .                \tag{5}
\]
The drift cancels in $P_h=P^2P_{yy}-y^3P_y+3y^2P$. Since $P_\sigma$ satisfies (4) with drift $3\sigma$, $A_\sigma=P_\sigma^2/2$ is stationary for (5). Before $t_0$, $A>A_\sigma=0$ at smaller peak levels and at the first left zero \emph{because the comparison wave starts at negative infinity}. At the last right zero the boundary equation gives $A_y=3\sqrt{2A}$ against $3\sigma\sqrt{2A_\sigma}$. As the interior has $y<0$, the strictly positive difference derivative at equality excludes a first zero minimum there. Start sufficiently early with strict stationary comparison. On compact time intervals before $t_0$ the strict peak margins allow truncation near those levels, leaving a smooth uniformly parabolic difference equation. Strict comparison follows, extending weakly to $t_0$ by continuity and strictly at common interior levels.

\paragraph*{No turn at the first contact.}

Orient a minimizing peak positively at $t_0$ and compare with
\[
             \sigma W_*(\sigma(z-3(1-\sigma)h-c_0))
\]
choosing sign and translation $c_0$ to align the peaks at $t_0$. This solves the drift equation with constant peak height. Integrating the strict inverse slope comparison down from the common peak puts the actual graph strictly below it nearby on \emph{both} sides. If $M_i'(t_0)=0$, the equation gives equal second derivatives there. The one-signed spatially analytic difference has an even zero of order at least four, hence at least four local crossings shortly before contact by parabolic splitting. Yet every such crossing of the actual profile with the comparison wave is upward left of the actual peak and downward right of it. Outside both peaks this follows from strict slope comparison with $\sigma$. Between them the profiles have opposite monotonicities, giving downward crossings if the actual peak is leftmost and upward crossings otherwise. At the comparison peak alone the actual slope gives the same orientation, and the actual peak remains strictly higher before contact. Thus at most two crossings are possible. Consequently $M_i'(t_0)\ne0$, forcing $t_0=0$ and strict negativity there for \emph{each} peak since all attain the same ratio.

Now $Y=-w_h$ gives strictly positive terminal increments in absolute heights. Applying (2) of \S\ref{p18} proves (2) throughout the past and the slope decrease. The singular comparison avoids the wrong boundary derivative at a finite left wall.

\paragraph*{Uniform cell widths.}

For initial stationary slopes at $a$ at most one, $m_i^*\asymp i$ and adjacent absolute slopes are at most $C i^2$, uniformly in both endpoints. The singular wave gives the lower bound. For the upper bound compare by (4) to the shot with slope one. Between extrema $dH_*/dy=12P$ in increasing orientation, so $\sqrt{H_*}$ changes by at most $C$ times the level range. This gives $m_{i+1}^*-m_i^*\le C$ and the slope bound. For the singular wave $m_i^0/i\to d_*$ by the estimates on $p$ and its zeros. Choosing finite slopes tending to zero sufficiently fast with $n$ gives $m_i^*/m_i^0=1+o(1)$ uniformly through $n$. Indeed (4) gives $P\ge P_0$ on the first rise. Near zero $P_0\ge2y$, bounding the difference coefficient by $y/4$ and giving convergence. From a fixed positive level ordinary dependence extends convergence through any finite number of simple extrema. Translation places the $n$th zero at the desired right endpoint.

On each interior branch oriented from $-M_i$ to $M_{i+1}$, $V=-w_h/w_z$ increases strictly in position by (2) of \S\ref{p18} with $Y=-w_h$. The equation gives
\[
                  P_y=3-V-y^3/P .
\]
At zero $|3-V(0)|\le C_\delta i$. For $3-V(0)>0$ integrate $P_y\ge 3-V(0)$ from $-M_i$ to zero, otherwise the reverse inequality from zero to $M_{i+1}$. Apply (2)--(3) and the upper slope bound. Hence interior zero speeds are at most $C_\delta i$. On the last half branch $V(0)=0$.

Each adjacent extremum lies between $c_\delta/i$ and $C_\delta/i$ from this zero. Heights and upper slopes give the lower distance. For small $c_\delta'$, (3) gives $P\ge c_\delta i^2$ for $|y|\le c_\delta' i$. Indeed mechanical energy and heights give singular slope of order $i^2$ at zero, persisting nearby by $d\sqrt{H_*}/dy=O(1)$. For $y\ge c_\delta' i$, once $P\le c_0 i^2$ with $c_0$ small, $P P_y\le C_\delta iP-y^3\le-c_1 i^3$. Hence up to $m=M_{i+1}$ we have $P\ge c_2 i^{3/2}\sqrt{m-y}$, giving the required integral bound on $1/P$. Reverse signs at the negative end. These arguments also give $c_\delta i\le (2w_z^2+w^4)^{1/4}\le C i$ on these branches, including the last right half branch but excluding the first branch to the left wall.

At centers on branch $i$ with $i\to\infty$ and $i^2 |h|\to\infty$, dilate length by $i$, time by $i^2$ and height by $1/i$. Zero speeds and lower distances restrict each fixed space-time box to labels $i+O(1)$, eventually giving the same annulus constants regardless of box size. The left end escapes. If the right wall stays at bounded distance, extract its scaled limit and extend the limiting solution oddly. Interior or Dirichlet compactness and vanishing drift give an entire solution satisfying the annulus bounds. By \S\ref{p19} every such limit is a stationary nonzero cubic oscillator with amplitude bounded above and below. Thus the scaled time derivative tends to zero even up to the right wall. Amplitude and phase offset remain undetermined.

\subsection{Macroscopic location of the zeros}\label{p21}

In (1) of \S\ref{p20} fix $\delta$, take $n\to\infty$ with initial slopes at most one and translate so $e^b=n d_*/6$. There exist $C_\delta>0$ and $\alpha>0$ such that the $i$th zero $z_i(h)$ satisfies, throughout $h\le0$,
\[
                    |6e^{z_i(h)}-i d_*|\le C_\delta i^{1-\alpha}
                              \qquad(i\text{ large}).             \tag{1}
\]
This holds uniformly up to the right boundary for arbitrarily small initial equilibrium slopes.

\paragraph*{A fixed space-time neighborhood.}

Near a large index $i$ set
\[
    u=w/i,\qquad v=w_z/i^2,\qquad A^4=2v^2+u^4,\qquad
    f=\theta/i,\qquad (u,v)=(A q(\theta),A^2 q'(\theta)).
\]
Lift from $\theta=0$ at the left wall. Alternating signs and monotone branches put the $i$th zero at angle $i d_*$ and keep each lobe's angle between its endpoint values. In a fixed small neighborhood of any center in or next to lobe $i$, truncated at the right wall, the lower width bound keeps labels comparable to $i$. Thus $c\le A\le C$ on that slice and
\[
  c(z'-z)-C/i\le f(h,z')-f(h,z)\le C(z'-z)+C/i
                        \qquad (z'\ge z) .                         \tag{2}
\]
Constants may depend on $\delta$. The first inequality uses the upper width bound.

To extend these estimates to a fixed backward cylinder, stop after one time unit or when the center label first leaves $[3i/4,5i/4]$, tracking the zeros backward. Choose $r>0$ fixed so the bounds with enlarged constants hold up to radius $5r$ until stopping. Put $D=\partial_h+3\partial_z$. The energy density $e=w_z^2/2-w^4/4$ satisfies
\[
               e_h=(w_z w_h)_z-w_h^2-3w_z w_h .
\]
Integrate from the initial slice against a squared spatial cutoff. Since $|e|+w_z^2\le C i^4$ and flux vanishes at $b$, we obtain
\[
                  \int\!\!\int |w_h|^2\le C i^4,\qquad
                  \int\!\!\int |w_{zh}|^2\le C i^6               \tag{3}
\]
on radius $3r$. For the second estimate localize the differentiated equation with potential $3w^2\le C i^2$ from a slightly larger interval. To bound its initial cost, $|z_j'|\le C j$ from \S\ref{p20} preserves comparable labels another $c/i^2$ into the past (even $c/i$ with margins). Parabolic estimates in units $1/i,1/i^2$ give $|w_h|\le C i^3$ initially up to the right wall and $|f_z|\le C$ inside. By (3), $\int\!\!\int |f_h|^2\le C$. Averaging over length $\Delta^{1/3}$, one-sided at a wall, gives time modulus $C\Delta^{1/3}$ for small differences $\Delta$. This prevents early stopping. Thus (2)--(3) and the derivative bounds hold on a fixed backward neighborhood without any future margin.

\paragraph*{An effective heat estimate.}

The rescaled quantities satisfy
\[
  A_z=v D w/(i^2 A^3),\qquad f_z=A-\frac{u}{A^3}\frac{D w}{i^3},
 \qquad (A^4/4)_z=(A^3/3)D f+\frac{1}{3i}D(uv).                  \tag{4}
\]
Indeed $(w_z^2/2+w^4/4)_z=w_z D w$ and $w_z D w=i^3(A^3/3)D\theta+D(w w_z/3)$. The first two identities also follow from (4) of \S\ref{p07} at microscopic scale. Hence $\|A_z\|_2\le C$ and $\|f_z-A\|_2\le C/i$.

For tests compactly supported in the open cylinder at distance at least $2i^{-1/2}$ from the right wall,
\[
   |\langle D f-3 f_{zz},\phi\rangle|\le C i^{-1/2}\|\phi\|_{C^1}.   \tag{5}
\]
Convolve $f_z$ in space at scale $l=i^{-1/2}$ with a fixed smooth probability kernel supported on $[-1,1]$ at unit scale. The result $\bar A$ satisfies $\|A-\bar A\|_2\le C(l+i^{-1})$ there by (4), and $\|D\bar A\|_2\le C/l$ by differentiating $f$ with $D$ and the kernel in space. Multiply the last identity in (4) by $3\phi$ times a smooth bounded function of $\bar A$ agreeing with $A^{-3}$ on $[c,C]$, with bounded derivative. Cauchy's inequality controls errors against $A_z,Df$. Integrate the last term by parts at cost $C/(il)$ and replace $A_z$ by $f_{zz}$ distributionally to obtain (5). Smooth $f$ in space and \emph{earlier time} with smooth nonnegative mollifiers of widths $l_0=i^{-1/20}$ and $l_0^2$, staying a fixed fraction of the time width before evaluation. Then
\[
 \|f_{\rm sm}-f\|_\infty\le C i^{-1/30},\qquad
          \|D f_{\rm sm}-3(f_{\rm sm})_{zz}\|_\infty\le C i^{-1/4}. \tag{6}
\]
These bounds hold on a smaller backward cylinder at distance at least $2l_0$ from $b$, since the test norm in (5) costs $C l_0^{-5}$.

\paragraph*{Barriers for the lift.}

Take $\alpha=1/1000$ and $T$ a sufficiently large fixed number. Use, on $\theta\ge T$,
\[
 g_-(s)=s-s^{1-\alpha}-A_0,\qquad
 g_+(s)=s+s^{1-\alpha}+A_0,\qquad A_0=K_0 T ,
\]
where $K_0$ is a sufficiently large fixed constant. We prove
\[
                  g_-(\theta)\le 6e^z\le g_+(\theta)              \tag{7}
\]
on this set, with strict slack at $b$. Otherwise maximize the offending ratio $g_-(\theta)/(6e^z)$ or $6e^z/g_+(\theta)$, compactifying time by the stationary past limit. A maximum there permits the same estimates for the stationary solution. In the first case $g_->0$ implies $\theta>A_0$. In the second, $|\theta_z|\le C\theta$ makes the ratio strictly increasing in $z$ on $T\le\theta\le 2T$ for large fixed $K_0$. Choose $T$ a large integral multiple of $d_*$ after fixing $K_0$. At $\theta=T$ the field vanishes, so (4) gives $\theta_z>0$, allowing motion to the right. Hence the maximum has $\theta\ge 2T$.

Let $(h_0,z_0)$ be either maximum with lobe index $i$ and $s_0=\theta(h_0,z_0)$. We have $g_\pm(s_0)\asymp i$ for the corresponding sign. For $g_+$ use $A_0\le K_0s_0$. For $g_-$ only the lower bound needs proof. At small fixed $r'>0$, maximality gives $g_-(\theta(h_0,z_0+r'))\le g_-(s_0)e^{r'}$, while (2) and $g_-'\ge1/2$ give an increase of at least $c i r'$. If the wall is closer, take $r'=b-z_0$. This works since $r'\gg1/i$ by
\[
                             b-z_0\ge c i^{-\alpha} .              \tag{8}
\]
Indeed near $b$ we have $n\asymp i$, $|\theta_z|\le C i$ and $6e^z\le n d_*$. Thus the additive slack of order $n^{1-\alpha}$ at $b$ in (7) gives (8), automatic farther away.

On a fixed small spatial neighborhood define $F$ by
\[
                     g_\pm(i F(z))=g_\pm(s_0)e^{z-z_0}.
\]
Use the inverse near $s_0$. By decreasing the fixed radius, $i F\asymp i$ there, $c\le F'\le C$ and
\[
           D F-3 F''=3 i\,\frac{g_\pm''(iF)}{g_\pm'(iF)}(F')^2 .
\]
This is at least $c i^{-\alpha}$ for the minus sign and at most $-c i^{-\alpha}$ for the plus sign. Accordingly $f-F$ or $F-f$ vanishes at the center and is nonpositive on a backward cylinder of radius $r_0=c_0 i^{-\alpha}$ by maximality. For small $c_0$, (8) keeps it inside and the center margin and modulus of $f$ ensure $\theta\ge T$. Replacing $f$ by $f_{\rm sm}$ costs $O(i^{-1/30})$ by (6), leaving heat residual with drift at most $-c i^{-\alpha}$. Subtracting a small multiple of $i^{-\alpha}(h-h_0+r_0^2)(1-(z-z_0)^2/r_0^2)$ from the constant upper bound gives a supersolution. Comparison forces a center loss $c' i^{-\alpha}r_0^2$, impossible for large $T$ since $3\alpha<1/30$. This proves (7) and (1).

This bounds macroscopic losses of cells near the high end. Power accuracy for the field and its derivatives on individual cells remains open at this stage.

\subsection{Amplitude in the early microscopic limit}\label{p22}

In \S\ref{p21} take the histories of \S\ref{p20} with fixed $0<\delta<1$. For $z_c$ on lobe $i\to\infty$ at $h_c\le0$, $k=6e^{z_c}\sim i d_*$. Use variables
\[
       U=w/k,\qquad y=k(z-z_c),\qquad s=k^2(h-h_c)
\]
If $k^2|h_c|\to\infty$, every local limit is a stationary cubic oscillator of \emph{unit} amplitude. Convergence along subsequences is smooth on compact subsets of the limiting open domain and one-sided at a fixed wall, recentered as needed. The microscopic phase remains undetermined.

\paragraph*{Uniform estimates through the last time.}

In $(s,y)$ extend the lift of \S\ref{p21} and $U$ across the right wall by odd reflection about $n d_*$ and zero respectively. On $Q_L=\{-L^2\le s\le0,\ |y|\le L\}$ for $10\le L\le L_0=k^{1-\alpha/2}$, with $\alpha$ from \S\ref{p21}, put
\[
                   B_L=\min_{a,b}\|\theta-a y-b\|_{\infty,Q_L}.
\]
For any minimizing slope $a_L$, uniformly in location, interval and $h_c$, we claim
\[
                 |a_L-1|+ B_L/L\le C(k^{-\alpha/2}+L^{-1/30}).     \tag{1}
\]
At $L=L_0$ expand $k e^{y/k}$ in (7) of \S\ref{p21}. Reflection uses the estimate on the original side and the exact wall angle.

Use variables $(t,x)=(s/L^2,y/L)$, and set $f=(\theta-\theta(0,0))/L$, $A=(2U_y^2+U^4)^{1/4}$, $v=U_y$. The bounds $c\le A\le C$ hold on $Q_{4L}$ by the fixed neighborhood estimate of \S\ref{p21}. In microscopic variables
\[
           U_s=U_{yy}+U^3-(3/k)\,\varepsilon U_y,
\]
where $\varepsilon=1$ up to the wall and $-1$ on the reflected part. All unit derivative estimates needed on each side are uniform. In normalized root mean square on $Q_{2L}$,
\[
                     [U_s]_2+[U_{ys}]_2\le C/L .
\]
Use the energy identity with a cutoff on the larger cylinder as in (3) of \S\ref{p21}, with drift cost $O(k^{-1})$ and a backward time cutoff inside $Q_{4L}$ for the differentiated estimate. Both sides have zero wall flux. The reflected field, $U_y,U_s$ and lift are continuous, with bounded microscopic spatial derivative of the lift.

Thus (4)--(5) of \S\ref{p21} apply in $(t,x)$ with $i,w$ replaced by $L,L U$ and $D=\partial_t+(3L/k)\varepsilon\partial_x$. The identities hold on each side, $A^4/4$ is continuous and $Uv$ vanishes at the wall, eliminating jumps in $D(Uv)$. For $D\bar A$ use $\|f_t\|_2+\|f_x\|_\infty\le C$ and put one spatial derivative on the convolution kernel. Tests may therefore cross the wall. In the smoothed residual, discarding drift costs $O(L/k)$ in sup norm by $|f_x|\le C$ and bounded kernel mass. On a fixed smaller backward unit cylinder,
\[
  \|f_{\rm sm}-f\|_\infty\le C L^{-1/30},\qquad
    \|(\partial_t-3\partial_{xx})f_{\rm sm}\|_\infty
                    \le C(L^{-1/4}+L/k).
\]
Earlier-time mollification includes $t=0$. The caloric solution with these smoothed parabolic boundary values differs from $f_{\rm sm}$ by at most $C(L^{-1/4}+L/k)$ throughout. Subtract the normalized minimizing affine function and apply interior derivative estimates up to the top. Taylor expansion through the spatial linear term there gives, for $0<\rho<1/8$,
\[
        B_{\rho L}/L\le C\rho^2 B_L/L+C(L^{-1/30}+L/k).
\]
Fix $\rho$ with $C\rho<1/2$. Successive slopes differ by at most $C_\rho B_L/L$. Summing normalized errors on geometric scales from $L_0$ down to $L$ costs at most a constant times
$B_{L_0}/L_0+L^{-1/30}+L_0/k$. Comparing intermediate scales to the next larger ones proves (1), enlarging constants for bounded $L$.

By \S\ref{p20} and \S\ref{p19} every local limit is stationary. Passing to angle differences in (1), its lift on each fixed $Q_L$ differs from $y+$constant by at most $C L^{1-1/30}$. Sending $L$ to infinity fixes unit amplitude.

\section{Lowering the terminal peaks and controlling the mass}\label{sec7}
A small terminal slice requires lowering a growing number of peaks far below proportional heights. We keep the \emph{earlier} oscillations nondegenerate, then vary two heights to meet the scalar decay condition.

\subsection{A family of lower barriers for the earlier slopes}\label{p23}

On the ordered terminal manifold of \S\ref{p18} we bound earlier heights and slopes from below by barriers on whole monotone branches. A third-derivative inequality joins them at each peak. The drift below enters only the comparison ODE.

Fix $p>10$, $J\gg1$ independent of $n\ge 2J$, and a small $c_0>0$. Set $d_i=3c_0(i+1)/(J+i+1)$ for $i=0,1,\ldots$. Define positive $K_i$ starting with $K_1=d_0 m_1^0/3$ in the notation of \S\ref{p20}. For $i\ge1$ start at $-K_i$ with zero velocity and solve
\[
                 U''=d_i U'-U^3
\]
to the next positive peak $K_{i+1}$. Then
\[
 K_i\asymp c_0 i^2/(J+i),\qquad
 K_{i+1}/K_i=1+O(1/i),\qquad
 \frac{d_i-d_{i-1}}{K_i}\ge c i^{-3}.                              \tag{1}
\]
On the rise from $-K$ the energy $H=2(U')^2+U^4$ satisfies $H_y=4d_i U'$ in level $y$. At zero the positive slope allows forward comparison with the singular branch of drift $d_i$ in \S\ref{p20}, giving $K_{\rm next}\ge d_i m_1^0/3$ for every $K$. Thus $K_i\ge d_{i-1}m_1^0/3$ and $d_i/K_i$ stays bounded. For bounded $d_i/K$, integration on $[-K/2,K/2]$ gives $K_{\rm next}^4-K^4\ge c d_i K^3$, hence a gain of at least $c d_i$. The upper bound $C d_i$ follows from $|(\sqrt H)_y|\le C d_i$. Summing and using the formula for $d_i$ gives (1). Take $c_0$ small enough that $K_i\le m_i^0/10$ for all $i$.

For sufficiently small \emph{fixed} $\ell>0$, set
\[
 L_i=\ell+(p+2)\max(0,\log(i/J^{1/4})),\qquad
                       \underline m_i=K_i e^{-L_i}.               \tag{2}
\]
Thus $\sup_i\underline m_i\le C J^{-1/2}$ and $\underline m_i\ge c i^{-p-1}$ for $i\ge J$. Prescribe any $m_i\in[\underline m_i,m_i^*]$ at time zero. On the history of \S\ref{p18}, uniformly in both boundaries and $n$, for $i\ge J$ and
\[
                           h\le-C\log i/i^2,                       \tag{3}
\]
the $i$th peak has magnitude at least $c i$, with adjacent absolute slopes at least $c i^2$ for $|y|\le c i$, up to level zero on the branch ending at the right wall. No time sign condition is required.

\paragraph*{The comparison criterion.}

Prescribe smooth positive peak curves $m_i^b(h)$ and rates $\mu_i$ with $(m_i^b)'=-\mu_i m_i^b$. Orient each branch increasingly and seek a positive interior slope $P(h,y)$ vanishing at $-m_i^b,m_{i+1}^b$, with $A=P^2/2$ satisfying
\[
 A_h\le2A A_{yy}-A_y^2-y^3 A_y+6y^2 A .                             \tag{4}
\]
Require $P=0$ at the first unpaired end $y=0$ and $P>0,\ P_y<3$ at the last $y=0$. Near each peak require on both incident branches
\[
           P_y=d-(y^3+\mu_i y)/P ,                                 \tag{5}
\]
with $d$ smooth in \emph{distance} along the branch. Its limits at each peak must satisfy
\[
                        d_{\rm left}<d_{\rm right},               \tag{6}
\]
in spatial order, with increasing levels on each branch as in \S\ref{p20}.

Suppose heights and slopes start strictly below the true ones in the remote past. While absolute heights remain strictly ordered, the true absolute slope dominates $P$ at common regular levels by (5) of \S\ref{p20} and comparison on truncated branches. Strict height margins on compact time intervals justify truncation. The true slope is positive at the left zero. At the last zero the difference of squared slopes cannot first attain a minimum of zero, since its derivative would be positive at the right endpoint in level. Dominance extends by continuity to first peak contact.

At a tangency of peak heights in time, the true and comparison branches share the limiting $A_y=-(y^3+\mu_i y)$ on each side. For the true slope write (5) with $d=(w_{zz}+\mu_i w+w^3)/w_z$. By the equation its numerator vanishes at the peak, so the quotient extends continuously with one limit, unchanged by orientation. Both slopes have the same positive leading coefficient times the square root of level distance. Integrating $A_y=dP-y^3-\mu_i y$ gives a next term in $A$ proportional to $-d$ on the incoming branch and $+d$ on the outgoing branch, with positive factors. Dominance thus forces $d_{\rm true}\le d_{\rm left}$ and $d_{\rm true}\ge d_{\rm right}$, contradicting (6).

Scale the barriers on the entire past ray to $\lambda m_i^b(\lambda^2 h)$ and $\lambda^2P(\lambda^2h,y/\lambda)$ for $0<\lambda\le1$. This preserves (4)--(6) and $P_y<3$ at the last wall. We construct barriers with terminal heights (2), past limits $K_i$ and strict stationary slope ordering at every scale. For small $\lambda$ the heights are ordered by time compactness for the finite history, including its past limit. As $\lambda$ increases, first contact at $\lambda<1$ would occur at a finite negative time by strict inequalities at both time endpoints. This would be the tangency just excluded. Let $\lambda$ tend to one.

\paragraph*{Clock for the barriers.}

Set $\gamma=1/20$. Take $B$ smooth and positive on $(0,\infty)$, equal to $\eta f^{1+\gamma}$ for $0<f<1/4$ and $\eta(1+1/(1+f))$ for $f>2$. Fix the positive interpolation of $B/\eta$, then choose $\eta>0$ so small that
\[
                  e^{-2f}-B'(f)\ge c(1+f)^{-2}.
\]
Set
\[
    f_i'=K_i^2 B(f_i),\qquad f_i(0)=L_i,\qquad
    m_i^b=K_i e^{-f_i},\qquad \mu_i=K_i^2 B(f_i).
\]
These functions exist for $h\le0$, with $f_i(-\infty)=0$. For $i\ge J$ under (3), $m_i^b\ge c i$ since $L_i=O(\log i)$ and $\inf_{[1/4,\infty)}B>0$. Write
$\epsilon_i=C(1+\log i)^C/i$, enlarging constants as needed. Taking $J$ large after fixing $\ell$ makes the following constants independent of small $\ell$. For $j=i+1$,
\[
 \begin{aligned}
 |f_j-f_i|&\le\epsilon_i\min(f_i,1),\\
   |\mu_j-\mu_i|&\le\epsilon_i\mu_i,\qquad
   |\mu_j'-\mu_i'|\le\epsilon_i K_i^2\mu_i .
 \end{aligned}  \tag{7}
\]
Interpolate in $\log K,L$ between neighbors in
$\int_f^L B(v)^{-1}dv=K^2|h|$. The derivative of $f$ in $\log K$ has magnitude $2 B(f)\int_f^L B(v)^{-1}dv\le C(1+L)\min(f,1)$, and its $L$ derivative is $B(f)/B(L)$. Where $L$ changes, $i\gtrsim J^{1/4}$, so $C(1+\log i)^C$ absorbs $B(L)^{-1}\le C\ell^{-1-\gamma}$. The bounds on $B$, $B B'$ and their derivatives give (7).

To find the margin in (4), set $m=m_i^b$, $\mu=\mu_i$, $K=K_i$, $f=f_i$ and first take equal neighbors. With zero drift and constant $\mu$, (5) on $[-m,m]$ gives
\[
           P^2=(m^2-y^2)(\mu+(m^2+y^2)/2).
\]
At fixed $r=y/m$,
\[
 \partial_h\log(A(h,mr)/m^2)
    =\frac{\mu'-\mu m^2(1+r^2)}{\mu+m^2(1+r^2)/2}
                      \le -c\mu(1+f)^{-2}.                        \tag{8}
\]
For variable $\tilde\mu$ and drift $d$ in (5), (4) becomes
\[
 \frac{A_h}{A}+2(\tilde\mu+y\tilde\mu_y)
             -\tilde\mu y\frac{A_y}{A}\le 2P d_y.                  \tag{9}
\]
Here $A_h$ holds $y$ fixed. Near each peak the left side is the log derivative in (8) using that peak's moving scale and rate, evaluated inside the branch where $A>0$.

\paragraph*{Branch construction at large labels.}

On the branch from $-m_i^b$ to $m_j^b$, $j=i+1$, use units $m=m_i^b$, $mK$, $K$, $K^2$ for height, slope, drift and $\tilde\mu$, respectively. In $r=y/m$,
\[
       S_r=D(r)-\{\alpha r^3+B_1(r)r\}/S,\qquad
          \alpha=e^{-2f},\quad S=P/(mK),\quad D=d/K .              \tag{10}
\]
On $[-1,R]$, $R=m_j^b/m=1+O(\epsilon_i)$, interpolate $B_1$ smoothly between $\mu_i/K^2,\mu_j/K^2$ only on $[-1/3,1/3]$. Fix a smooth nonzero $\zeta\ge0$ compactly supported in this middle third and take
\[
 D(r)=d_i/K+e\{\chi(f i^5)\zeta(r)+1-\chi(f i^5)\},
\]
with $\chi$ smooth, zero through 1, one from 2 on and between zero and one. Choose $e$ to match at $r=0$ the slopes obtained from the two extrema.

For smooth dependence at the extrema solve
\[
 r''=D(r)r'-\alpha r^3-B_1(r)r
\]
from horizontal tangents in either direction to $r=0$, with $r'>0$ in the interior. On the compact family of equal branches in (8), $\alpha+B(f)$ stays uniformly positive, as do the absolute endpoint curvature and middle crossing speed. At zero drift the variation of $S^2/2$ in $e$ integrates $S(\chi\zeta+1-\chi)$ from each end. The opposite orientations give a uniformly positive derivative of the left minus right matching difference, even as the cutoff varies. Near either endpoint, in its own units, level distance factors as squared spatial distance times a smooth positive function, and $r'$ as spatial distance times a smooth nonvanishing function. Inverting the square root of level distance shows that $S^2$ divided by level distance depends smoothly on this square root and the parameters in a uniform neighborhood. Compactness and the implicit function theorem now give $e=O(\epsilon_i)$ with bounded derivatives in the normalized parameters, including the cutoff value, for $i$ above a fixed $i_*$.

At early times we need the sharper bounds
\[
                |e|\le C\epsilon_i\min(f,1),\qquad
                         |\partial_h e|\le C\epsilon_i\mu .        \tag{11}
\]
For small $f$ compare with $\alpha=1$, $B_1=0$, $R=K_j/K$, keeping $d_i/K$ and the cutoff value fixed. Then $e=0$ by construction of $K_j$. The deviations $(R-1,(\mu_j-\mu_i)/K^2,d_i/K)$ from equal branches are $O(\epsilon_i)$ with time derivatives $O(\epsilon_i\mu)$ by (7) and $R'/R=\mu_i-\mu_j$. They change by $O(\epsilon_i f)$ from their stationary values for small $f$. The common parameters $(\alpha,B(f))$ have time derivatives $O(\mu)$, and the corresponding partial derivatives of $e$ are $O(\epsilon_i)$ since $e$ vanishes at zero deviations for every cutoff value. This gives the size bound and the time derivative at fixed cutoff. The cutoff enters only multiplied by $e$, so its contribution is $O(|e|)$ times its speed $O(\mu/f)$ on the transition, proving (11).

In the middle and toward the negative end, (7), (10) and (11) give an $O(\epsilon_i\mu)$ difference between the left sides of (9) and (8). In the middle use
\[
 \partial_h\log(A(h,mr)/m^2)
       +2(\tilde\mu-\mu+y\tilde\mu_y)
       -(\tilde\mu-\mu)y A_y/A
\]
and smooth parameter dependence. The time derivative of the normalized drift is $O(\epsilon_i\mu)$ including the cutoff term. Near each endpoint use its moving scale and constant $\tilde\mu$. At the positive end compare with (8) for $j$. In those units the normalized parameters still differ by $O(\epsilon_i)$ and their derivatives by $O(\epsilon_i\mu)$ by (7), (11). The endpoint distance factor in $A$ is now time independent, giving the same log derivative bound up to either peak.

The right side of (9) vanishes outside the middle third or for $f\le i^{-5}$. Elsewhere its magnitude is at most
\[
 C K^2\epsilon_i\min(f,1)
                \le C\epsilon_i i^{5\gamma}\mu .
\]
Thus (8) implies (9) for large $i$ since $5\gamma<1$ and $f\le C(1+\log i)$. At either peak $d$ can differ from $d_i$ only for $f\le 2 i^{-5}$, by at most $C K_i\epsilon_i i^{-5}$, preserving (6) by (1). On the last branch start at the negative peak with $\tilde\mu=\mu_n$, $d=d_n$ constant and stop at zero. Smooth perturbation of (8) by a constant normalized drift $O(1/n)$ gives the same estimate, and $P_y(0)=d_n<3$.

\paragraph*{Finitely many smaller labels.}

Fix $i_*$ large enough for these estimates, with endpoint errors below one tenth of each adjacent stationary gap even at $i_*$. Take $J$ large enough that $L_i=\ell$ for $i\le i_*+1$. For $1\le i<i_*$, in units of $K_i$, (1) places stationary branches and relative drift gaps in compact families with simple turns and positive gaps uniformly for large $J$. Interpolate $\tilde\mu$ as in (10) and use
\[
                       d=d_{\rm base}+b_i K_i^2 x
\]
with $x$ the spatial distance from the negative peak and $b_i>0$ small. Adjust $d_{\rm base}$ near $d_i$ to reach the prescribed positive peak. At the stationary parameters the variation in constant drift solves $(\delta A)_y=P+d_i(\delta A)/P$ with zero initial value at the negative peak. Since $1/P$ is integrable, $\delta A$ has a positive limit at the positive peak, where $A_y<0$. Thus the attained height has positive derivative in the drift. Smooth spatial dependence gives the adjustment uniformly for small $b_i,\ell$, preserving (6). In (9) the right side is $2 b_i K_i^2$ throughout. By the endpoint factorizations and (7), the left side is $O_i(K_i^2\sup_{0<f\le\ell} B(f))$, the bound on time derivatives of normalized parameters and relative height. Fix the finitely many $b_i$ before decreasing $\ell$ to obtain (9).

From $y=0$ to $m=m_1^b$ take $\mu=\mu_1$ constant in space and use the singular solution of
\[
                       U''=d U'-\mu U-U^3
\]
rising from zero with the fast positive exponent at $-\infty$. Choose constant $d$ to reach $m$. In units $m$ of height and inverse length the drift depends smoothly on $\nu=\mu/m^2$ near zero, taking value $d_0/K_1$ at zero. For normalized drift $D$ near this value the fast slope is $P_{\rm norm}=y(\lambda_++O(y^2))$ with $\lambda_+=(D+\sqrt{D^2-4\nu})/2$. Indeed setting $P_{\rm norm}=y(\lambda_++r)$ gives
$y r_y=-(1-\nu/\lambda_+^2)r+O(r^2+y^2)$ with smooth parameters. Integration with the positive indicial power gives a contraction in $r=O(y^2)$ and smooth dependence, also under parameter differentiation. Continue to the first simple peak. At $\nu=0$ its height is linear in $D$ by dilation, so the implicit function theorem applies. The endpoint factors at zero and one give $A=m^4 F(y/m,\nu)$ with $|\partial_\nu F|\le C F$. Thus the left side of (9) is
\[
                    -2\mu+O(|\nu'|)<0 ,
\]
since $\nu'=(\mu'+2\mu^2)/m^2=o(\mu)$ uniformly as $\ell\downarrow0$. The stationary drift limit gives (6) at the first peak for small $\ell$.

For every scale up to one, the stationary barrier slopes lie strictly below the true stationary slopes. On full interior branches and the final half branch the former are bounded by $C K_i^2$ independently of $c_0$, which cancels from the normalized stationary ratios and gaps. The latter are at least $c i^2$ for $|y|\le c i$ by \S\ref{p20}. Take $c_0$ sufficiently small, also ensuring the last wall inequality. On the first segment apply the scaled singular profile comparison of \S\ref{p20}, with initial drift $d_0$ before scaling. Finally, under (3) at large labels, $\alpha$ stays bounded below, so (8) and (10) bound the normalized slope below on a central interval. The comparison criterion proves the assertion.

\subsection{Counting zeros with small terminal heights}\label{p24}

Take arbitrary terminal heights as in \S\ref{p23}, $n\ge 2J$, $b=\log(n d_*/6)$ and stationary initial slope $\le1$. With $C,C_0$ independent of $J,n$, for $i\ge C_0 J$ and $h\le0$,
\[
                |6e^{z_i(h)}- i d_*|
                         \le C(J+i^{1-\alpha}),\quad \alpha=1/1000.       \tag{1}
\]
After increasing $C_0$ if necessary, all such lobes lie at $\log i+O(1)$ uniformly. For
$h\le-C_1\log i/i^2$ with $C_1$ fixed sufficiently large, their widths are comparable to $1/i$, and later at most $C(\log i)/i$. We require no monotonicity in time when changing the first two heights.

\paragraph*{Speed in a space-time region of comparable labels.}

Lobe $i$ has magnitude at most $C i$ by \S\ref{p18}. From a point of magnitude at least $\xi i$ at time $h$, $0<\xi\le c$, the distance to the closed lobe at any earlier $s$ satisfies
\[
         {\rm dist}\le 3t+C\sqrt{t(1+i^2t+\log(1/\xi))},
                          \qquad t=h-s.                           \tag{2}
\]
Orient the moving lobe positively and extend its earlier data by zero. Compare across its zero sides with the full-line heat evolution with drift $-3\partial_z$ and potential $C^2 i^2$. A Gaussian tail bound gives (2) without differentiating zero positions.

Call $h\le-A\log i/i^2$ early for $i$, taking $A$ from (3) of \S\ref{p23}, enlarged if needed. For $i\ge 2J$ both half-widths are then at least $c/i$ by peak height $\ge c i$ and slope bound $C i^2$. On each half up to a small fixed level $c i$ the slope magnitude is at least $c'i^2$, giving length $\le C/i$. The rest also has length $O(1/i)$.

Otherwise, in units $1/i,1/i^2,i$ of length, time and height, arbitrarily long intervals have magnitude at least $c$ at observation. Over any fixed preceding duration $T$, (2) places interior points near the two ends within $C_T$ of the earlier lobe. Removing $C_T+C$ at each end thus leaves an interval inside that lobe with magnitude at least $c$ throughout, by the small-level length bound. The drift speed is $3/i$. In translating coordinates an arbitrarily long fixed subinterval carries the positive cubic evolution with nonnegative boundary data and initial value at least $c$. Pairing with the positive first Dirichlet mode of integral one gives $m'\ge m^3-\lambda_1 m$, impossible for $\lambda_1<c^2/2$ and $T>2/c^2$.

For $i\ge 10J$ use the common early threshold $h_*=-C_1\log i/i^2$ for existing labels from $i/4$ to $4i$. Up to $h_*$ the first two parts of \S\ref{p21} apply at $i$, even near the wall. Indeed the widths give (2) there. Over any preceding $1/i^2$ time interval, (2) here at adjacent maxima and the width bounds give displacements $\le C/i$, with the wall fixed. This provides the extra label margin for unit parabolic estimates, hence (3) of \S\ref{p21} and the time modulus with fixed constants. Reduce the spatial radius as before to keep available labels within the chosen factors. The small-level bounds give $|w|+i^{-1}|w_z|\ge c i$, so the lift and averaging estimates through (6) of \S\ref{p21} follow.

\paragraph*{Comparison past the common threshold.}

For $h_*\le h\le0$ and $i\ge 10J$, peaks of index $i$ and comparable indices have magnitude at least $c i^{-p-1}$ by \S\ref{p23}. Applying (2) back to $h_*$ with the earlier widths bounds their displacements by $C\log i/i$. Bracketing zeros by peaks gives the same bound for zeros, hence for the width of lobe $i$ and the distance of each of its points to that lobe at $h_*$. By the width lower bound at $h_*$, in a fixed neighborhood of each such point
\[
             |\theta(h,z)-\theta(h_*,z)|\le C\log i .            \tag{3}
\]
Indeed the margins at $h_*$ and the two outer bracketing peaks confine labels to the chosen factor range. Apply the displacement bound to each intervening label, using the fixed wall at $b$.

For the two-sided comparison (7) of \S\ref{p21} put $g_\pm(s)=s\pm(s^{1-\alpha}+K_0T)$ and test maxima of $g_-(\theta)/(6e^z)$ and $6e^z/g_+(\theta)$ on $\theta\ge T$. Take a multiple $T$ of $d_*$ between $C_2J$ and $C_2J+d_*$ with $C_2$ sufficiently large. By (3), the spatial bounds (2) there hold at all times with $C\log i/i$ replacing $C/i$. A maximum of $6e^z/g_+$ with $T\le\theta\le2T$ would admit a fixed small interval to the right for $n$ sufficiently large relative to $C_2J$. For smaller $n$ increase $C_0$ to make (1) vacuous. Moving a fixed small distance right raises the angle while increasing $g_+$ by at most $C i$ times that distance. The choice of $K_0$ in that proof forces a strict increase in the ratio. Thus $\theta>2T$ at the center. The additive wall margin still gives (8) of \S\ref{p21} with the new $O(\log i)$ error. The same spatial bounds on a right interval of length at least $c i^{-\alpha}$ give $g_\pm(s_0)\asymp i$.

For a maximum at $h_0>h_*$ keep the model $F$ but shift the comparison top to $h_*$. Global maximality preserves the one-sided bound against $F$ throughout the earlier cylinder, where $\theta\ge T$ by (3) and the time modulus. By (3) equality at the top center incurs only $C(\log i)/i$ error, below the smoothing error. Cylinder comparison gives the same contradiction, proving (1).

Thus for fixed $J$, as the center index tends to infinity with $h\le-2 C_1\log i/i^2$, the unit-amplitude conclusion of \S\ref{p22} holds. Its backward cylinders remain early, including the extension across a right wall. The forward margin diverges in microscopic time, so local limits are entire and \S\ref{p19} applies. This leaves the microscopic orbit in the last logarithmic window unspecified.

\subsection{The nonlinear condition on the mass}\label{p25}

For decay as in \S\ref{p64} it suffices to reach a small point on a codimension-one graph at any fixed later time of smooth bounded existence. Write
\[
   G_t(x)=(4\pi t)^{-1/2}e^{-x^2/(4t)},\qquad
   \|f\|_D=\|f\|_\infty+\int(1+|x|)|f(x)|\,dx.
\]
Take bounded continuous data of finite $D$ norm. Assume also bounded $(1+|x|)(|f|+|f'|)$ for the spatial tails. The graph and smallness test use only $D$.

For small zero-mean $g$ there is an analytic scalar $m(g)$ such that the solution from $g+m(g)G_1$ has
\[
   \|U(t)\|_1\le C\|g\|_D(1+t)^{-1/2},\quad
   \|U(t)\|_\infty\le C\|g\|_D(1+t)^{-1},\quad
          \int |x U(t,x)|\,dx\le C\|g\|_D .
\]
Moreover
\[
 m(g)=-\int_0^\infty\!\int (G_s*g)^3\,dxds+O(\|g\|_D^5) .          \tag{1}
\]
Thus the scalar condition includes a nonlinear correction to the integral at a slice.

In the norm $Z$ given by the three estimates solve
\[
 U(t)=G_t*g+
    \int_0^t[G_{t-s}*U(s)^3-G_{t+1}\int U(s)^3]\,ds
                    -G_{t+1}\int_t^\infty\int U(s)^3\,ds .
\]
For $t\ge1$, zero mean gives the linear bound since $G_t(\cdot-y)-G_t$ costs $C|y|$ times $t^{-1/2},t^{-1},1$ in $L^1,L^\infty,L^1(|x|dx)$ respectively. For the last, integrate the translated derivative for $|y|\le\sqrt t$ and use the triangle inequality otherwise. For $t\ge2$, $s\le t/2$, the bracket has the same translation costs plus $C(1+s)$ times $t^{-1},t^{-3/2},t^{-1/2}$ per unit absolute mass from the kernel time derivative. The cube has $L^1$ norm $O(\|U\|_Z^3(1+s)^{-5/2})$, first absolute moment $O(\|U\|_Z^3(1+s)^{-2})$ and sup $O(\|U\|_Z^3(1+s)^{-3})$. Integration gives the required bounds. For $s\ge t/2$ use heat contraction and the input moment plus $C\sqrt t$ times absolute mass. Direct integration handles the subtracted Gaussians there and all short times. The same trilinear bounds give contraction and analytic dependence by iteration. This is the heat formula with $m(g)=-\int_0^\infty\int U(s)^3 ds$. Substituting the linear part gives (1).

For (3) of \S\ref{p64}, differentiate the heat formula from one unit earlier, using the smooth initial bound on the first unit. First bound $\||x|U\|_\infty$ by $|x|\le |y|+|x-y|$, the initial first absolute moment on each unit interval, and convolution of the cubic moment with $C(t-s)^{-1/2}$, using also the sup bounds. This controls the weighted sup of the cube, so the integrable derivative kernel gives the weighted derivative estimate as well.

Thus for $g=f-G_1\int f$ sufficiently small in $D$, the single test
\[
                   \mathfrak m(f)=\int f-m(g)=0                    \tag{2}
\]
suffices for decay. The functional is continuous on this neighborhood.

\subsection{A small terminal slice obtained by varying two heights}\label{p26}

On the entire past ray we construct solutions $w$ of
\[
                    w_h=w_{zz}-3w_z+w^3,\quad z\in\mathbb R
\]
such that, writing $W(h,z)=w(h,z+3h)$, we can arrange for arbitrarily small fixed $\varepsilon>0$ that
\[
 \|W(0)\|_D<\varepsilon,\quad
 \sup_{h\ge0}\{(1+h)\|W(h)\|_\infty+
                    (1+h)^{1/2}\|W(h)\|_1\}\le C\varepsilon        \tag{1}
\]
under ordinary unforced continuation on the line, with $D$ from \S\ref{p25}. The past satisfies the count and amplitude estimates of \S\ref{p24} with the right wall at infinity. High oscillations have unit amplitude in local units before the last logarithmic window. For large $z$, $|w(0,z)|\le C_J e^{-p z}$ with fixed $p>10$ from \S\ref{p23}. As $z\to-\infty$, $|w(h,z)|\le C_{J,\delta}e^{(3-\delta)z}$ for $h\le0$, $0<\delta<1$, also in all fixed derivatives. We compare with the stationary solution in the remote past in \S\ref{p29}.

In (2) of \S\ref{p23} allow either of the first two terminal heights to increase continuously up to
\[
                           b_0=J^{-1/10}.
\]
Take $J$ and $n/J$ sufficiently large, with $b=\log(n d_*/6)$ as in \S\ref{p24}. Choose the stationary starting slope at most one and small enough for $a<-n$. Indeed the first positive peak is bounded below, while shots with positive starting derivative tending to zero converge to zero on fixed initial intervals by smooth dependence. For each choice the family in \S\ref{p18} depends continuously on the terminal heights.

\paragraph*{A bound on the unobserved left end.}

For $C_0$ large, \S\ref{p24} confines labels to fixed multiples of $J$ near $r=\log J+C_0$ with a fixed further margin. The height bounds and interior estimates on scales $1/J,1/J^2$ thus bound $w,w_z,w_h$ there by a polynomial in $J$ throughout the past, uniformly in $n$. Label ordering extends $|w|\le C J$ to $a$. On $(a,r)$ set $\rho=e^{-3z}$ and
\[
       M=\int\rho w^2,\quad A=\int\rho w_z^2,\quad B=\int\rho w^4,
       \quad D_1=\int\rho w_h^2,\quad E=A/2-B/4.
\]
Let $P(J)$ denote a polynomial bound that may increase. The left Dirichlet condition and integration of $(\rho w^2)'$ give $9M\le4A$. Testing gives
\[
 \begin{aligned}
 E'&=-D_1+\rho(r)w_z(r) w_h(r),\\
 4E-A&=\rho(r) w(r)w_z(r)-\int\rho w w_h,\\
 \int\rho w_h w_z&=
       [\rho(w_z^2/2+w^4/4)]_a^r-3E .
 \end{aligned}                                                         \tag{2}
\]
Hence $A\le C(E_++D_1)+P(J)$, and the left boundary sign gives
$3E\le P(J)+\sqrt{A D_1}$. Absorbing a small multiple of $A$ gives $E\le P(J)+C D_1$, hence $E'+cE\le P(J)$. Since each finite problem has bounded past energy, $E\le P(J)$ everywhere. At time zero all heights are at most $b_0$, so $B\le b_0^2 M$ and $M(0)\le P(J)$. Since
\[
                    M'=2A-8E+2\rho(r)w(r)w_z(r)
                           \ge (9/2)M-P(J),
\]
backward integration gives $M\le P(J)$ throughout the past. Only the fixed low section enters here, as the full stationary energy can grow with $n$.

At $h=0$, Cauchy--Schwarz with $\rho^{-1}$ bounds the absolute integral weighted by $1+|z|$ on $z<-C_2\log J$ by $J^{-10}$ for fixed large $C_2$. For $z>\log J+C_0$, labels satisfy $i\asymp e^z$ by \S\ref{p24}. Their terminal heights are at most $C i(e^{(\log J)/4}/i)^{p+2}$ by (2) of \S\ref{p23}, giving weighted integral $O(J^{-2})$ since $p>10$. Extend terminal profiles by zero and use the height bounds in between to obtain
\[
   \|w(0)\|_D\le C b_0(1+\log J)^2,\qquad
   \int_{\text{all unraised lobes}}(1+|z|)|w(0,z)|\,dz
                  \le C J^{-1/2}(1+\log J)^2.                    \tag{3}
\]
An unraised lobe retains its original prescribed height regardless of position.

\paragraph*{Tuning one sign and passing to the line.}

Start with only the first lobe raised to $b_0$, lower it continuously to its original height, then raise only the second to $b_0$. At either endpoint the raised lobe has absolute integral at least $c b_0^2$ by the uniform slope bound in \S\ref{p18}. Thus by (3) the integrals have opposite signs and magnitude at least $c' b_0^2$. For the terminal value $u$ consider
\[
                \int u - m\big(u-G_1\textstyle\int u\big),
\]
where $m$ is the graph in \S\ref{p25}. By (1) there the second term is $O(b_0^3(1+\log J)^6)=o(b_0^2)$. Finite-interval continuity and the small norm bound give continuity along the path, hence a zero of the corrected integral for every sufficiently large $n$.

Fix $J$ and let $n\to\infty$ along a subsequence. Local upper label bounds and parabolic smoothing give smooth local convergence through time zero. The bound on $M$ and the terminal right tail give uniform tightness in weighted absolute integral. On $[a,r]$, \S\ref{p18} and stationary comparison bound the first derivative by $P(J)$. A magnitude $l>0$ persists at least at level $l/2$ over length $l/(2P(J))$ to the left. Thus $M\le P(J)$ forces $|w(h,z)|\to0$ as $z\to-\infty$ uniformly in past times and $n$. The terminal profiles converge in $D$, so the limit lies on the graph and satisfies (1) for arbitrarily small $\varepsilon$ by choosing $J$ large.

For the left estimate on the line choose $r_0<0$ with $w^2<\min((3-\delta)\delta,1)$ on $z\le r_0$. There $C e^{(3-\delta)z}$ is a supersolution with potential $w^2$. The uniform $M$ bound and local parabolic smoothing from spacetime $L^2$ with bounded potential first give $|w|\le C_J e^{3z/2}$. Thus adding the supersolution $C_J e^{3z/2-(h-h_1)}$ for $h\ge h_1$ covers the initial data. Compare both signs using vanishing at the left end and let $h_1\to-\infty$. Unit cylinders give the derivative bounds. On the right, upper label bounds and microscopic estimates bound each spatial derivative of order $j$ by $C_{j,J}e^{(j+1)z}$ through time zero. Interpolating the terminal second-derivative and value bounds gives exponential decay of the first derivative. This verifies the weighted sup condition of \S\ref{p25} and ordinary continuation in \S\ref{p64}. For the polynomial bound there one may also propagate $1+|z|$ by the heat formula since the potentials $W^2$ for $W$ and $3 W^2$ for $W_z$ have time-integrable sup.

For each sufficiently large fixed label the finite peaks and adjacent zeros identify their limits. At each fixed time, \S\ref{p23} and the slope bound keep adjacent peak samples separated and their magnitudes positive, while \S\ref{p24} keeps positions tight. At early times (3) of \S\ref{p23} also gives simplicity of zeros by the slope bounds. Thus the past oscillation and count estimates persist with their early uniformity. We modify these heights in \S\ref{p34}.

\section{Absolute phase and quantitative approach to the oscillator}\label{sec8}
The zero count gives the local frequency, but prescribing a terminal law for numbered peaks requires the phase including its integer multiple of the period. Near the last time high oscillations have only a logarithmic future margin in local units. We adapt the action estimate accordingly.

\subsection{A logarithmic margin after a backward cylinder}\label{p27}

Use $u''+u^3-wu=bu_t$ with $b\asymp1$, $w=O(L^{-2})$ and the derivative bounds of \S\ref{p07} on a backward box of length comparable to $L$ and duration comparable to $L^2$. Add $H\log L$ time beyond the top for fixed sufficiently large $H$. Write $d=(A^3-1)/3$, $\psi=\theta-X-c_0$. Assume the same annulus and uniform unit derivative bounds throughout the enlarged box. On smaller backward boxes through the \emph{original top}, with constants allowing fixed interior ratios, we have the following estimates.

1. If $|\psi|\le B$, $1\le B\le C L$, then
\[
 [P]_2+[\psi_t]_2+[\psi'']_2\le CB/L^2,\qquad
                         [d]_2\le CB/L,                            \tag{1}
\]
and $[\psi']_2\le CB/L$. The scaled test estimate (10) of \S\ref{p07} has right side $CB^2/L$.
2. For bounded $B$, let a Jacobi field $y$ and its first derivative be bounded by $C$ through the top $t=0$ and by $C e^{\beta t}$ afterwards. Assume the corresponding unit derivative bounds through the enlarged end, possibly dropping its last unit. For sufficiently small fixed $\beta>0$, (3), (10) of \S\ref{p07} hold on the smaller backward box through zero. Only the fixed coefficient and annulus bounds govern $\beta,H$, uniformly on translating to higher frequencies.

As in \S\ref{p07}, $P=|u_t|+|u_{Xt}|$, $Q=|y_t|+|y_{Xt}|$. Normalize $L^2$ norms by the square root of the backward box volume.

\paragraph*{The extra cutoff.}

Multiply the spatial and earlier time cutoff $\chi^{2j}$, $j\ge4$, by $\sigma(t)=e^{-\kappa t_+}$ for small $\kappa>0$. Keep $\chi$ time independent from near zero through the added interval. Integrate to the new end, taking $\beta<\kappa/20$ and then $H$ large so all normalized end terms are $O(L^{-20})$. Cutting off over the last unit with bounded derivative works too. Take $j=4$. In (7) of \S\ref{p07} the extra derivative on the displayed cutoff is nonpositive and elsewhere bounded in magnitude by $C\sigma$. Thus (7) holds with weight $\sigma$, using bounded weighted integrals of $1+|y|^2$ for the $L^{-j}$ remainder.

Differentiating $\sigma$ in the action identity for $E_0$ costs at most
\[
  C\kappa\int_{t\ge0}\chi^{2j}\sigma(P^2+L^{-2})
\]
in this normalization. Indeed strict convexity of $H_0$ on the annulus and the angle equation give $E_0\ge c d^2-C(P^2+L^{-2})$. The $L^{-2}$ term integrates to $O_\kappa(L^{-4})$ since $\sigma$ is integrable after zero. Absorb the first term for small $\kappa$. Testing $\psi'$ with $\chi^{2j}d^3$ gives
$\|\chi^j d^2\|\le C(B\|\chi^j P\|+B^2 L^{-2})$ in the weighted measure as in \S\ref{p19}, with extra $O(L^{-2})$ terms from \S\ref{p07}. The same energy argument gives $\|\chi^j P\|\le CB/L^2$, hence (1) as in \S\ref{p07}. Any smaller fixed $\kappa$ works upon increasing $H$. In (11) of \S\ref{p07}, undifferentiated spatial errors cost $O(B^2/L^2)$ in mean and the two scaled derivatives in $(I-I_0)\psi_\tau$ cost $O(B^2/L)$ by (1). The remaining integrated fluxes cost $O(1/L)$, giving the test bound.

\paragraph*{The linear estimate.}

Write $R=e^{\beta t_+}$. Keeping its powers in \S\ref{p07} gives
\[
 \begin{aligned}
 |\xi|&\le C R,\quad |\xi_t|\le C(Q+RP),\\
 |a'|+|\beta_{\rm ang}'-A^{-2}a|&\le C(Q+RP+R L^{-2}),\\
 E_1&\ge c a^2-C(Q^2+R^2P^2+R^2L^{-2}),\\
 |\mathcal R|&\le C\big\{R P(Q+R P)+P(a^2+R^2L^{-2})\big\}.
 \end{aligned}
\]
The subscript in $\beta_{\rm ang}$ distinguishes the angle variation of \S\ref{p07} from the growth exponent. For $|E_1|$ use (6) of \S\ref{p07} with $RP$ for $P$ and $R^2L^{-2}$ for $L^{-2}$, bounding the mixed spatial potential term by $|a|\le C R$. These bounds follow from (4)--(5) of \S\ref{p07} by homogeneity in $y$ and its derivatives. In (7) of \S\ref{p07} for $y_t$, control the extra source $O(R P)$ by (1) with exponent $\kappa-2\beta$. For the test $\chi^{2j}a^3$ in the variation formula use
\[
              D_2=\|\chi^j a^2/R\|_{L^2(\sigma)}
\]
and multiply the test by $R^{-2}$. Since $|\beta_{\rm ang}|\le C R$, spatial integration gives
\[
             D_2\le C(\|\chi^j Q\|_{L^2(\sigma)}+L^{-2}).
\]
Indeed differentiating $a^3$ costs at most $C D_2\|\chi^j(Q+RP+RL^{-2})\|_{L^2(\sigma)}$. Absorb the cutoff term with normalized remainder $O(L^{-4}\int \sigma R^2)$. Thus $\|\chi^{j-1}a\|_{L^2(\sigma)}^2\le C D_2$. The integrated residual costs at most $C L^{-2}(\|\chi^j Q\|_{L^2(\sigma)}+L^{-2})$ by (1) with $\sigma R^2$, including for $P a^2$. By the lower bound on $E_1$, differentiating $\sigma$ costs a small multiple of $\|\chi^j Q\|^2_{L^2(\sigma)}$ plus $O(L^{-4})$. The last energy estimate in \S\ref{p07} therefore gives $\|\chi^j Q\|_{L^2(\sigma)}\le C L^{-2}$. The estimates hold through zero since the Hölder bound uses only earlier times in the heat formula. On units ending anywhere in the inner box the unnormalized $L^2$ norm of $y_t$ is $O(L^{-1/2})$. Interior linear smoothing gives
\[
                        |y_t|\le C L^{-1/2}                       \tag{2}
\]
since (1) controls the source $6u u_t y$ in the same norm. Applying unit smoothing to the differentiated equation with (1) gives $|u_t|+|u_{Xt}|\le CB L^{-1/2}$.

\subsection{A bounded discrepancy in the lifted angle}\label{p28}

Take a solution of \S\ref{p26} with $J$ fixed and set
\[
       X=6e^z,\qquad v(h,X)=w(h,z)/X,\qquad
       v_h=X^2(v_{XX}+v^3)-2v .
\]
As $X\to\infty$ on $\mathcal E_a=\{h\le-a\log X/X^2\}$ with fixed sufficiently large $a$, we have a lift
\[
       (v,v_X)=(Aq(\theta),A^2q'(\theta)),\qquad
       c\le A\le C,\qquad |\psi|=|\theta-X|\le C .                 \tag{1}
\]
On $\mathcal E_{a_0}$ for fixed $a_0$, \S\ref{p24} first gives discrepancy at most $C X^{1-\alpha}$. Indeed labels are comparable to $X$, so height and slope in units $X,X^2$ lie in the corresponding annulus, and recovering $v_X$ changes normalized slope by $O(1/X)$. Set the angle at each zero to its label times $d_*$. The sign within each lobe bounds the intervening angle and the lift is continuous throughout the early region. On comparable intervals about $X=L$, microscopic time $t=L^2 h$ gives $b=L^2/X^2$ and linear potential coefficient $2/X^2$ in \S\ref{p27}. Smoothing gives all fixed unit bounds, in particular $|\psi_t|\le C$.

Suppose $|\psi|\le B$, $1\le B\le C L^{1-\alpha}$, on a backward box about $L$ of width comparable to $L$ with the forward margin of \S\ref{p27}. On a smaller box in $(h,r)$, $r=\log(X/L)$, the function $g=\psi/B$ satisfies
\[
 \|g\|_{C^{1/2,1/4}}\le C,\qquad
 |\langle g_h-3(g_{rr}-g_r),\zeta\rangle|
                           \le C (B/L)\|\zeta\|_{C^2}.             \tag{2}
\]
Here the Hölder exponents refer to space and time, respectively. Apply (1) and the test bound of \S\ref{p27} through the original top after the smooth change of variables. Smooth from earlier times in $(h,r)$ at spatial scale $L^{-\alpha/20}$ and its square in time. Both uniform error and heat residual are $O(L^{-\nu})$, $\nu=\alpha/40$, since the transformed operator has constant coefficients and the scaled test kernel costs at most $C L^{7\alpha/20}$ in $C^2$.

First $|\psi|\le C X^{1/4}$ on the high tail of $\mathcal E_{a_0}$. Otherwise the finite suprema $M$ of $|\psi|/g_\delta$ there for $g_\delta(X)=X^{1/4}+\delta X^{1-\alpha/2}$ diverge as $\delta\downarrow0$. Approach them within $o(M)$ with one sign at $X=L\to\infty$, time $h_c$. Then $M g_\delta(L)\le C L^{1-\alpha}$. Shift the top back by $C_1\log L/L^2$ with $C_1$ large enough to keep a box of fixed relative width, fixed duration and its forward margin in $\mathcal E_{a_0}$. This changes the center value by $O(\log L)=o(M g_\delta(L))$. Use (2) with $B=C M g_\delta(L)$ and compare the signed $\psi/(M g_\delta(L))$ to
\[
                    g_\delta(L e^r)/g_\delta(L).
\]
This ratio has residual uniformly bounded below by a positive constant, since $x^d$ has residual $3d(1-d)x^d$ in logarithmic coordinates for $0<d<1$. The signed smoothed difference is at most $o(1)$ on a fixed smaller backward cylinder and tends to zero at its top center, contradicting comparison for its strictly negative residual as in \S\ref{p21}.

On $\mathcal E_{a_1}$ for larger fixed $a_1$, the last estimate of \S\ref{p27} with $B=C L^{1/4}$ and the two-component angle formula now give $|\psi_t|\le C L^{-1/4}$ in microscopic units at $X=L$. Repeat the argument there with
\[
                g_\delta(X)=1-X^{-\nu/2}+\delta X^{1/2}.
\]
On a sufficiently high tail $g_\delta\ge1/2$, and the previous bound gives finite suprema for every $\delta>0$. If they diverge as $\delta\downarrow0$, approach each within relative error $\delta^4/M^4$. Since $M g_\delta(L)\le C L^{1/4}$ implies $L\le C(\delta M)^{-4}$, this error is $o(L^{-\nu/2})$. The same time shift now costs only $O(L^{-1/4}\log L)$. Subtracting the negative power gives normalized comparison residual at least $c L^{-\nu/2}$ on the relative box, while (2) after smoothing costs $O(L^{-\nu})$. Fixed-cylinder comparison again contradicts near-maximality, proving (1).

\subsection{Rate of approach on the incoming interval}\label{p29}

For the trajectory of \S\ref{p26} in the variables of \S\ref{p28}, we prove with $p_1=21/20$ that
\[
       |v-p|+|v_h|\le C_J e^{7h}
      \begin{cases}
          X^{1.9}, &0<X\le1,\\
          X^{-p_1}, & X>1,\quad h\le-a\log X/X^2
      \end{cases}                                                 \tag{1}
\]
for sufficiently large $a$. On fixed compact sets off zero the bound is $C_J e^{7h}$ throughout the past. The estimates include any fixed number of spatial derivatives on the tail, increasing $a$ if needed, and derivatives in $X\partial_X$ near zero. This fixes the incoming phase up to the last logarithmic window, before the final peak motion. We use that 7 dominates the growth rate associated with $p_1$.

\paragraph*{Limits in the remote past.}

Any limit $u$ of translates of $v$ to the remote past solves the same equation for all time. Compactness off zero and $|u|+|u_h|\le C X^{1.9}$ near zero follow from \S\ref{p26}. On $X\ge X_0$ the annulus and bounded discrepancy in (1) of \S\ref{p28} hold at all times, with lift anchored at zeros.

In fact $|u_h|\le C$ on this tail. Otherwise $|u_h|/(1+\delta X^3)$ has finite but diverging suprema as $\delta\downarrow0$, since $|u_h|\le C X^2$. Near maximizers with $X=L\to\infty$, divide $u_h$ by its absolute center value. This Jacobi field is bounded on fixed relative spatial boxes with bounded time differences. In microscopic time $L^2 h$, (3) of \S\ref{p07} for the background bounds the root mean square of $u_h$ by a constant. Thus the normalized field tends to zero in squared mean, as does its spatial derivative by local linear energy estimates on nested boxes. Both variations therefore vanish in squared mean. As in \S\ref{p08}, the angle variation is uniformly equicontinuous in macroscopic variables, hence tends uniformly to zero on smaller boxes. For the action variation, (3) of \S\ref{p07} bounds the microscopic \emph{integral} of its fourth power by $C/L$, so unit derivative bounds give uniform convergence to zero as well. This contradicts the nonzero center.

Let $F=(u_X^2/2+u^4/4-u^2/X^2)$. Then
\[
               F_X=X^{-2}u_X u_h+2X^{-3}u^2.
\]
Thus $F$ has a limit at infinity with uniform remainder $O(1/X)$. Unit amplitude on early patches, or the angle derivative formula with bounded discrepancy, fixes it at $1/4$. Hence $d=I-1/3=O(1/X)$ in \S\ref{p07}, and the bound on $u_h$ and unit derivative estimates for its equation bound $\theta_h$. Form the energy
\[
 \mathcal E(h)=
 \int_0^{X_0}\big(u_X^2/2-u^4/4+u^2/X^2\big)dX
   +\int_{X_0}^\infty E_0\,dX
                      -\theta(h,X_0)/3-u(h,X_0)u_X(h,X_0)/3,     \tag{2}
\]
with $E_0=d\theta_X-F+1/4$. By the action identity the physical energy density is
$E_0+(\theta+u u_X)_X/3-1/4$, giving the \emph{negative} boundary term at $X_0$ on integration to $R$. Thus
\[
           \mathcal E(h_2)-\mathcal E(h_1)
                         =-\int_{h_1}^{h_2}\int_0^\infty u_h^2 X^{-2}.
\]
Indeed the residual flux is $d\theta_h=O(1/R)$ at $R$ and vanishes at zero. The estimates of \S\ref{p07} yield $E_0=O(X^{-2})$ by the cancellation in (6) of \S\ref{p07} with time term $X^{-2}u_h$. Thus $\mathcal E$ is bounded, both tails are tight, and energy passes to smooth local limits of time translates with the lift at $X_0$.

At either end of time the energy identity forces each subsequential limit of translates to be stationary. For any finite initial set of labels, \S\ref{p23} bounds peak magnitudes uniformly below, while the left estimate in \S\ref{p26} and higher zeros in \S\ref{p24} confine their positions to a compact set. Ordered sign samples persist and approximation precludes extra strict sign changes. Thus the first sign is positive and each large zero has angle exactly its label times $d_*$. The stationary profile is $p$ of \S\ref{p05}. Indeed integrating $(X^4 (p/X^2)')'=-X^2p^3$ with $p=O(X^{1.9})$ at zero excludes the $X^{-1}$ term. The integral equation determines the shot from its leading coefficient. Positive shots differ by dilation, fixed by unit limiting amplitude. Both time ends thus have equal energy including the lift in (2), so $u$ itself is stationary. This proves local convergence to $p$ as $h\to-\infty$.

\paragraph*{Two linear exclusions.}

The singular equation
\[
 Y_t=X^2(Y''+3p^2Y)-2Y,\qquad
 |Y|\le C(1+e^{7t})\min(X,(1+X)^\gamma),\qquad
                  0<\gamma<1/2
\]
has no nonzero entire solution. To handle the mixed time bound, mollify in time as in \S\ref{p08}, obtaining $f$ with the same spatial bounds on compact time intervals. In $H=L^2(X^{-2}dX)$ set $A_0=X^2(\partial_{XX}+3p^2)-2$. The Wronskian estimate gives the norm derivative identities of \S\ref{p08}, including $\langle f_{tt},f\rangle_H=\|f_t\|_H^2$. For $0<\eta<8$,
\[
        \|(A_0-\eta) f\|_H\ge\min(\eta,8-\eta)\|f\|_H .              \tag{3}
\]
At zero, $f=O(X), f'=O(1)$ give vanishing cutoff error. At infinity use the corrected cutoff $\chi f+\chi' p\,\vartheta$ of \S\ref{p09} with angle variation $\vartheta$ for $f$. Indeed $j'=X^{-2}p'f_t+O(X^{\gamma-3})$ is integrable, and $\vartheta'=j+O(X^{\gamma-2})$ with $\vartheta=O(X^\gamma)$ forces $j(\infty)=0$. Thus $\vartheta'=O(X^{\gamma-1})$, $\vartheta''=O(X^{\gamma-2})$ and $f'+p^3\vartheta=O(X^{\gamma-1})$ as there, using $f',f_t'=O(X^\gamma)$ from \S\ref{p08} when differentiating. The corrected error in $H$ is $O(R^{\gamma-1/2})$. Apply the finite-interval gap of \S\ref{p09} beyond the cutoff and pass to the limit.

Wherever $f\ne0$, $r=\langle f_t,f\rangle_H/\|f\|_H^2$ satisfies $r'=2\|f_t-rf\|_H^2/\|f\|_H^2$. A supporting line for the convex $\log\|f\|_H$ precludes finite endpoints of a nonzero interval. Growth then gives $0\le r\le7$. If $r>0$ anywhere, monotonicity and (3) at $\eta=r$ bound $r'$ away from zero thereafter. Thus $r=0$ and $f$ is stationary, excluded by \S\ref{p08}. Take a time approximate identity.

For the unit oscillator there is likewise no nonzero solution of
\[
            y_t=y''+3q^2 y,\qquad |y|\le C e^{\beta t}
                \ \text{on the line for all }t\in\mathbb R             \tag{4}
\]
for all sufficiently small $\beta>0$. For each period-$d_*$ twist, the Dirichlet trial $q$ between consecutive zeros bounds the top eigenvalue of $\partial_{xx}+3q^2$ uniformly below by a positive constant. The second is nonpositive by imposing zero trace between consecutive extrema and using the fixed-sign $q'$ there. Quasiperiodic continuation preserves the twisted spectrum under interval shifts. Thus $\partial_{xx}+3q^2-\beta$ controls the $L^2$ norm of compact tests by integrating twisted estimates via Fourier series in the period index. Squaring and integrating in time preserves this control upon adding $-\partial_t$. Apply it to $e^{-\beta t}y$ cut off on $[-R,R]^2$, with cutoff one on the half-size box and derivatives $O(1/R)$ through order two. Unit smoothing gives bounded $L^2$ error, hence $e^{-\beta t}y\in L^2$ globally. Its spatial derivative also lies in $L^2$ by unit energy estimates, so the error tends to zero. This proves the exclusion (4) for every phase of $q$.

\paragraph*{A terminal weight.}

Take $0<\gamma<1/2$, $\beta>0$ small enough for (4) and for \S\ref{p27} even with growth exponent $2\beta$, and $M$ fixed large. Set
\[
       G=X^M e^{\beta X^2h}\mathbf1_{X\ge R_0},\qquad
           H_0=e^{7h}(1+X)^{-p_1},
\]
where $\beta R_0^2>8$. We prove
\[
                         |v_h|\le C(H_0+G).                        \tag{5}
\]
Choose $M$ so that for $L\to\infty$, $G(h,L)\le C L^2$ forces $h\le-A\log L/L^2$ with $A$ large enough for (1) of \S\ref{p28} on comparable boxes, including the logarithmic margin of \S\ref{p27} and spare units. First prove the bound $C(1+G)$, then (5). Regularize the respective denominators by adding $\delta(1+X)^3$ and $\delta(1+X)^\gamma$. Both suprema are finite, the second by the first bound. Suppose either diverges as $\delta\downarrow0$ and take $(h_c,L)$ attaining at least half the supremum. In the second case near zero compare both signs with a constant times the supremum times $(e^{7h}+\delta)X$. On a fixed small interval $3X^2 v^2-2< -1$, and the norm controls the right boundary. Add a fixed constant decaying exponentially from a past cutoff to cover the original uniform bound, then remove the cutoff. This keeps $L$ away from zero. Bounded positive $L$ is impossible in the first case. In the second it forces $h_c\to-\infty$. Translate time and divide by the supremum times $(e^{7h_c}+\delta)$. The background tends locally to $p$, and $G/e^{7h_c}$ vanishes locally by the choice of $R_0$, giving a nonzero limit contrary to the first linear exclusion.

For $L\to\infty$ let $B_c$ be the full regularized denominator at the center and put
\[
       Y=v_h/(\text{supremum}\cdot B_c).
\]
The crude bound $|v_h|\le C L^2$ puts the center in the early region with the chosen margin. If $G/B_c\to1$ there, comparison with 1 or $H_0$ gives $L^2|h_c|=O(\log L)$. Thus on fixed microscopic boxes the exponential has negligible spatial variation and the limiting bound is $e^{\beta t}$ in time $t=L^2(h-h_c)$. The limiting background is a unit oscillator by \S\ref{p24}, contradicting (4) since the center value persists.

Otherwise pass to a subsequence where the remaining terms of the denominator are comparable in sum to $B_c$. To obtain a phase limit \emph{through the top}, first take radius $r=L/(1+\log L)^2$ and duration $r^2$ in microscopic time. Then $Y$ is bounded on this backward box and by $C e^{2\beta t}$ on its forward margin. Indeed if $L^2|h_c|\le C_2\log L$, varying $X$ over distances $O(r)$ costs a bounded factor in $G$ at the center time. Otherwise $C_2$ sufficiently large depending on $M$ and the margin makes $G$ throughout the enlarged box at most 1 in the first case and $H_0(h_c,L)$ in the second, retaining $e^{7h_c}$ even for unrestricted negative $h_c$. Unit estimates give the same bounds for fixed derivatives, losing a unit. The background has bounded phase discrepancy, and scale-$L$ coefficient bounds suffice in \S\ref{p27} at length $r$. Thus (2) of \S\ref{p27} lets us shift the top back by any fixed $C_3\log L$ microscopic units, changing $Y$ at $L$ by $o(1)$.

On any fixed compact spatial interval in $0<X/L<\infty$, choose $C_3$ large enough that $G$ is negligible relative to $B_c$ throughout the shifted backward box \emph{and its logarithmic margin}. Use the positive lower bound on $X/L$ and, in the second case, $B_c\ge H_0(h_c,L)$. Apply \S\ref{p27} at length comparable to $L$. In the first case the background estimate for $v_h$ in (1) of \S\ref{p27} and diverging normalization force the mean square of $Y$ to vanish. The action and angle argument for $u_h$ again contradicts the nonzero center.

In the second case pass to the phase limit as in \S\ref{p08} on compact relative boxes $(x,t)=(X/L,h-h_c)$ below $t=0$. The limiting angle variation $Z$ extends continuously to the top with $Z(1,0)\ne0$. Indeed near $x=1$ the shifted top for any sufficiently large fixed $C_3$ retains the normalized center value. Action variation vanishes uniformly by the fourth power estimate and unit smoothing, while $Y$ is the value component of the variation. The backward Hölder modulus identifies the limit there with the extension from $t<0$. Larger compact sets may use different $C_3$ since each shift vanishes on this scale. By (10) of \S\ref{p07},
\[
                  Z_t=3x^2 Z_{xx},\qquad
          |Z|\le C(e^{7t} x^{-p_1}+x^\gamma),\quad t\le0.
\]
Unit derivative bounds at the local time speed as in \S\ref{p08} give a common constant on the half-plane. For the growth bound first pass to the limit below the top, where $G/B_c$ vanishes and the remaining denominator terms give the two powers. Evolving the majorant from $t_0<0$ multiplies them by $\exp(3p_1(1+p_1)(t-t_0))$ and $\exp(-3\gamma(1-\gamma)(t-t_0))$ respectively, with initial coefficient $e^{7t_0}$ on the first. Compare on the positive half-line by adding larger powers with sufficiently large common exponential and truncating as in \S\ref{p08}. Since $3p_1(1+p_1)<7$, both terms vanish as $t_0\to-\infty$, contradicting $Z(1,0)\ne0$ and proving (5).

Integrate (5) from $-\infty$ at fixed $X$, increasing $a$ in (1) to absorb $G$. Near zero the same barrier works with exponent $1.9$ since $1.9(1.9-1)<2$. Unit smoothing of the difference equation with stationary $p$ and the linearized equation for $v_h$ gives spatial derivatives, on intervals comparable to $X$ near zero and using only a slightly larger early region on the tail.

\section{Departure from the periodic oscillator}\label{sec9}
For large labels we approximate the peak motion, including its leading time shift, to arbitrary algebraic accuracy on bounded microscopic cells. We correct a periodic solution leaving the oscillator, fixing the free coefficients by the terminal heights. Comparison of slopes at equal levels then identifies the actual motion.

\subsection{The descending periodic solution}\label{p30}

Translate the oscillator of \S\ref{p01} by half a lobe. With $d=d_*$ we have $q''+q^3=0$, $q(0)=1$, $q'(0)=0$, $q(x+d)=-q(x)$ and $q>0$ on $I=(-d/2,d/2)$. Set $k=\pi/d$. We construct a smooth entire solution of $Y_t=Y_{xx}+Y^3$ satisfying
\[
 Y(t,-x)=Y(t,x),\qquad Y(t,x+d)=-Y(t,x),\qquad
       Y(-\infty)=q,\quad Y(+\infty)=0
\]
where both limits are exponential in smooth periodic norms. We require $0<Y<q$, $Y_t<0$ on $I$ and $p=Y_x<0$ on $(0,d)$.

Start from $c q$, $1/2<c<1$, with zero ends on $I$, extending by odd reflection and periodicity. Initially $Y_t=-(c-c^3)q^3$. Comparison, symmetry and the maximum principle for $Y_t$ give global bounded evolution strictly decreasing on $I$. Apply the same principle to $p$ on $(0,d)$ with zero ends. By compactness at positive times the monotone limit is stationary, hence zero since oscillator scaling gives $q$ as the only positive equilibrium on $I$. Translate to $Y(0,0)=1/2$. Continuous dependence at $q$ gives arbitrarily long pasts as $c\uparrow1$. A smooth local limit has the stated end states by monotonicity and the same classification. Their distinctness, symmetry and the strong maximum principle give strict signs. By Hopf's lemma $p_x(t,jd)$ has sign $(-1)^{j+1}$.

For $t\le0$, positivity and Hopf's lemma at time zero give $Y\ge c_0 q$ on $I$ for some $c_0>0$. Thus $u=q-Y$ satisfies $u_t\ge u_{xx}+(1+c_0+c_0^2)q^2u$. Testing with $q$ gives a positive principal Dirichlet eigenvalue $\zeta$ by the Rayleigh quotient. Against its positive eigenfunction $\phi$ we obtain $\int u(t)\phi\le C e^{\zeta t}$. Unit-time heat comparison gives the same sup rate since the sine expansion bounds the kernel by $C\phi$ in the initial variable, $\phi$ being comparable to boundary distance. At $+\infty$ eventual smallness and the Dirichlet heat formula give decay $O(e^{-(k^2-\epsilon)t})$ for every $\epsilon>0$. Periodic smoothing and the equation preserve both rates for fixed derivatives.

Let $w=-Y_t$. Then
\[
  v_t=v_{xx}+3Y^2 v,\qquad J(p,v)=p v_x-p_x v                         \tag{1}
\]
gives the common equation and Wronskian for $p,w$. We claim $J(p,w)>0$ everywhere. Initially for the approximants it equals $c(c-c^3)(3q^2 q'^2+q^6)\ge0$. At $0,d$ it remains positive by the signs of $w$ and the Hopf inequalities for $p$. Between them $Z=(w/p)_x$ satisfies
\[
 Z_t=Z_{xx}+2(p_x/p)Z_x+2(p_x/p)_x Z .
\]
On each compact time slab of an approximant, strict endpoint positivity, including initially, permits truncation just inside both ends. Comparison gives $Z=J(p,w)/p^2\ge0$. Pass to the entire limit and use the interior equation and strict endpoint signs for positivity.

\subsection{A finite expansion for a slowly varying family}\label{p31}

Consider any exact smooth solution $u$ of
\[
               u_\tau=u_{rr}+\Delta_z u+u^3                         \tag{1}
\]
in microscopic coordinates. As in \S\ref{p07} write $u=Aq(\theta)$, $u_r=A^2 q'(\theta)$, returning to the zero-centered phase $q(0)=0$, $q'(0)=1/\sqrt2$, with $q''+q^3=0$, $2q'^2+q^4=1$. Assume $0<a_*\le A\le a^*<\infty$ and, on the region considered, through all needed orders,
\[
  A_\gamma=\partial_{(\tau,z)}^\gamma A,\quad
  \theta_\gamma=\partial_{(\tau,z)}^\gamma\theta,\qquad
        |A_\gamma|+|\theta_\gamma|\le C_\gamma K^{-|\gamma|}
                         \qquad(|\gamma|\ge1).                     \tag{2}
\]
Angles lift locally, with global derivatives and periodic functions. We take $K$ large.

For each prescribed integer $N$ a smooth expression $v_N$ in finitely many jets of $u,u_r$ satisfies, with $c_*>0$ depending only on the amplitude bounds,
\[
 \begin{aligned}
 |(\partial_\tau-\partial_{rr}-\Delta_z)v_N-v_N^3|
                         &\le C_N K^{-N} e^{-c_*|\tau|},\\
 |v_N-u|&\le C_N e^{c_*\tau}\quad(\tau<0),\\
 |v_N|&\le C_N e^{-c_*\tau}\quad(\tau>0).
 \end{aligned}                                                         \tag{3}
\]
Given enough orders in (2), the estimates in (3) persist under any fixed number of microscopic derivatives, with $c_*$ chosen \emph{independently} of $N$ and derivative count. Uniformly for fixed $N$, $|v_N|\le a^*+o(1)$. We use only $|\tau|\le C\log K$. Anti-periodicity excludes slowly decaying Fourier components after departure.

\paragraph*{An exact differentiation rule.}

In polynomials in positive-order jets $A_\gamma,\theta_\gamma$, give each such factor weight $|\gamma|$. Coefficients are smooth in $(\tau,A,\theta)$ and periodic in $\theta$. The derivation $D_j$ advances the corresponding $(\tau,z)$ index, including on $A,\theta$, holding explicit $\tau$ fixed. It raises weight by one. With $D_0$ the time direction, put
\[
                    G=(D_0-\sum_{j>0}D_j^2)(Aq(\theta)).
\]
On actual solutions it equals $u_\tau-\Delta_z u=u_{rr}+u^3$. Differentiating the defining pair gives
\[
       A_r=q'G/A,\qquad \theta_r=A-qG/A^2 .
\]
Define $\mathscr R$ by these formulas on $A,\theta$, applying $D^\gamma$ to their right sides on the corresponding jets and holding explicit time fixed. This derivation gives exact normal differentiation on (1). It never lowers weight and has weight-preserving part
\[
            \mathscr R_0=A\partial_\theta+\mathscr J,\qquad
       \mathscr J=\sum_{|\gamma|\ge1} A_\gamma\partial_{\theta_\gamma}.
\]
The summands commute and $\mathscr J$ is nilpotent at fixed weight. Shifting by one consecutive-zero length $d_*$ negates $q,G$ and preserves the coefficients of $\mathscr R$, so normal and slow derivatives preserve anti-periodicity.

For a polynomial $V$ let its residual be
\[
 \mathscr P(V)=(\partial_\tau+D_0-\mathscr R^2-\sum_{j>0} D_j^2)V-V^3 .
\]
It evaluates to the microscopic residual. In particular $\mathscr P(Aq)=0$ identically since $\mathscr R(Aq)=A^2 q'$ and $\mathscr R(A^2q')=G-A^3q^3$, without further jet compatibility.

\paragraph*{Solving each coefficient.}

Translate the descending orbit $Q(\tau,\theta)$ of \S\ref{p30} in angle to match $q$ at $-\infty$. It is anti-periodic and tends to zero at $+\infty$. Unit-interval smoothing and the equation give a common exponential rate at both ends for all fixed derivatives. The term
\[
                 V_0=A Q(A^2\tau,\theta)
\]
solves the weight-zero equation and is bounded by $a^*$ by \S\ref{p30}. For $j\ge1$ find $V_j$ homogeneous of weight $j$ successively from
\[
   (\partial_\tau-\mathscr R_0^2-3V_0^2)V_j
                  =-[\mathscr P(V_0+\cdots+V_{j-1})]_j .           \tag{4}
\]
Brackets extract homogeneous weight. The source has anti-periodic coefficients. If earlier positive weights decay exponentially at both ends, so does the source, since $V_0$ approaches $Aq$ and zero exponentially with derivatives and $\mathscr P$ annihilates both limits.

Ordering monomials by decreasing number of $\theta_\gamma$ factors makes (4) triangular, with off-diagonal terms only from $2A\partial_\theta\mathscr J+\mathscr J^2$. Each scalar equation reads
\[
       (\partial_\tau-A^2\partial_{\theta\theta}-3V_0^2)w=g .
\]
At fixed $A$, setting $\zeta=A^2\tau$ gives $A^2$ times the parameter-independent operator $\partial_\zeta-\partial_{\theta\theta}-3Q^2$. On the anti-periodic subspace of the $2d_*$ circle the past operator $\partial_{\theta\theta}+3q^2$ is self-adjoint with discrete spectrum bounded above. Choose $0<\beta$ below its finitely many positive eigenvalues, both orbit decay rates and the heat gap $(\pi/d_*)^2$. For sources bounded in circle $L^2$ with weight $e^{\beta|\zeta|}$ we obtain a solution in the same norm. On a sufficiently negative ray integrate nonpositive modes from $-\infty$ and positive modes backward from zero data at its finite end. The reciprocal distances from $\beta$ to these spectral sets bound the integrals even with neutral modes, so $3(Q^2-q^2)$ gives a contraction there. Continue by the heat formula across the bounded middle interval. The same forward formula gives the weighted estimate on a late ray by the heat gap and smallness of $3Q^2$. When all source derivatives satisfy the same bounds, unit-interval interior regularity from weighted $L^2$ gives the corresponding solution bounds. The fixed linear choice commutes with parameter derivatives at fixed $\zeta$.

Work with coefficients satisfying the bounds for \emph{every} positive rate below $\beta$, including all fixed $\zeta,\theta,A$ derivatives. The strict spectral inequalities allow one past endpoint for $[\beta/2,\beta]$. Contraction uniqueness at the weaker rate identifies the solutions on common sources, and stronger bounds imply the remaining smaller rates. Differentiation at fixed $\tau$ introduces only polynomial factors in $\zeta$ on the compact range $[a_*,a^*]$, $a_*>0$, preserving this class. Thus induction solves (4) at every finite order with a uniform rate.

Evaluate $v_N=V_0+\cdots+V_{N-1}$ on the actual jets. Its finite polynomial residual has weights at least $N$ and exponentially decaying coefficients by the same cancellation. Physical derivatives preserve decay without lowering weight. Hence (2) gives (3) with $c_*=\beta a_*^2/3$. The positive weights contribute $O_N(K^{-1})$ in sup.

\subsection{Matching the heights in the local expansion}\label{p32}

Assume the early estimates of \S\ref{p29}, uniformly also for the variant of \S\ref{p26} below with larger terminal peaks on a high tail. In physical line coordinates $W(h,z)=w(h,z+3h)$ solves $W_h=W_{zz}+W^3$, with zero labels transported unchanged. Near a high label $i$ let $m(j)>0$ prescribe the \emph{absolute} peak heights, with
\[
 c i^{-P}\le m(i)/i\le c_0,\qquad
       |\partial_i^k m(i)|\le C_k i^{-k}m(i)                        \tag{1}
\]
for fixed $P$, sufficiently small $c_0$ and all needed finite orders of a smooth interpolation to nearby real indices. We use the known one-peak geometry at these labels.

Set $L=i d_*$, $s=L^2h$, $y=L(z-z_c)$, $\eta_i=(-1)^i$ and $U=\eta_i W/L$. Choose $z_c$ at the zero of label $i$ at $s=-T=-D\log L$. The first lobe is positive, so $\eta_i$ is the sign just to the right of this zero. Oddness preserves the equation, and returning to physical height requires the same sign. For each integer $l$ in the patch the peak near $y=(l+1/2)d_*$ has label $j=i+1+l$. The microscopic equation is
\[
                         U_s=U_{yy}+U^3.
\]
For fixed $C_1,b>1$ and any \emph{preassigned} $m_0$, we construct $V$ on $|s|\le C_1 T$, $|y|\le(\log L)^b$ with residual, initial discrepancy and errors in the prescribed absolute terminal heights all $O(L^{-m_0})$. Take $D$ sufficiently large depending on the precision and $P$. On this box $V$ is close to
\[
                   Q(s+\sigma,y),\qquad
             Q(\sigma,d_*/2)=m(i)/L,\qquad 0\le\sigma\le C_P\log L.       \tag{2}
\]
Here $Q$ is the anti-periodic orbit of \S\ref{p30} in odd orientation with fixed time origin. With $H(t)=\min(1,e^{-k^2 t})$, $k=\pi/d_*$, the difference is $O(L^{-c} H(s+\sigma))$ for fixed $c>0$, and residual and terminal errors can be made $O(L^{-m_0}H)$. All needed fixed derivatives use the same undifferentiated weight. We compare $V$ more precisely in the past with a polynomial in $s$ independent of the descent. \S\ref{p33} proves approximation to the true field through time zero.

\paragraph*{Early slow derivatives.}

For fixed derivative orders, $D$ need not grow with the fixed logarithmic powers in space or time. First $U=q(y)+O(L^{-1/2})$ with all fixed derivatives on a box of radius $T_0=L^{1/8}$ in \emph{both} $s+T$ and $y$, truncated at $s=-A\log L$ for sufficiently large fixed $A$. Fixed enlargements backward and in space are harmless. Indeed (1) of \S\ref{p29} approximates $U$ by $\eta_i Xp(X)/L$ to $O(L^{-21/20})$ since $X=L+O(1+|y|+|s+T|/L)$ by \S\ref{p28}. The stationary angle derivative is $1+O(X^{-2})$, the starting zero fixes the oriented phase, and variation of the spatial slope of $X$ costs $O(T_0^2/L)$. Likewise (1) of \S\ref{p29} and $X_s=3X/L^2$ give $U_s=O(1/L)$ with fixed spatial derivatives.

For every finite number of time orders,
\[
       |\partial_s^j U|\le C_j L^{-1}T_0^{-(j-1)/3},\qquad j\ge1,       \tag{3}
\]
with fixed spatial derivatives on smaller boxes, shortening the forward interval by $C_j\log L$ per order for sufficiently large $C_j$. On the line $\mathcal L=\partial_{yy}+3q^2$ has positive spectrum bounded above and separated from zero by (4) of \S\ref{p29}. For $Z=\chi\partial_s^j U$ with a spatial cutoff in the preceding box, write
$Z_s=\mathcal L Z+G$. Put $B_j=L^{-1}T_0^{-(j-1)/3}$. By the approximation to $q$, cutoff derivatives and products of two or more positive time orders ($B_l B_{j-l}=B_j L^{-1}T_0^{1/3}$), $G$ through two spatial derivatives is $O_j(B_j/T_0)$, hence $O_j(B_j/\sqrt{T_0})$ in $L^2(\mathbb R)$. On the nonpositive spectrum integrate from $c_j T_0$ earlier. For $\mathcal L Z$ the source costs this last bound times $C_j(1+\log T_0)$, using the $C/t$ semigroup derivative for delays above one and moving $\mathcal L$ onto $G$ for shorter delays. Initial data cost $C_j\sqrt{T_0} B_j/T_0$. On the positive spectrum integrate backward from the upper end. The fixed gap gives the same bound after losing $C_j\log L$ in time. Thus $\|Z_s\|_2\le C_j B_{j+1}$ inside. Unit interior estimates on the differentiated equation give sup and spatial derivative bounds since the remaining products of positive orders are $O_j(B_{j+1})$ with these derivatives by induction. This proves (3) for $D$ chosen large after the orders.

\paragraph*{Incoming polynomial.}

At $(-T,0)$, $U=0$. Give $U_y(-T,0)-q'(0)$ and $L^{-1}$ weight one, and the $j$th time derivatives of $U,U_y$ there weight $j\ge1$. By (3) and profile comparison a weight-$r$ product is $O_r(L^{-r/24})$. Take the grading cutoff $N$ sufficiently large compared with $24m_0$, increasing it for fixed derivative losses. We allow fixed powers of $\log L$ throughout. Construct
\[
              F=q+\sum_{r=1}^N F_r(s,y)
\]
to satisfy $(\partial_s-\partial_{yy})F-F^3=0$ through weight $N$ with these graded Taylor data in $s+T$ at $y=0$. Each $F_r$ is polynomial of degree at most $r$ in $s+T$, and polynomial in $y$ with smooth anti-periodic coefficients. Solve at weight $r$ in descending time degree using $q'$ and $q+yq'$ as spatial fundamental solutions. Variation of parameters preserves this form since primitives of polynomials times periodic functions have the same form by successive mean subtraction. The response is linear in the data of weight $r$, with total weight $r$ throughout. Fixed derivative bounds may depend on $N$.

At $s=-T$ compare the time derivatives of $U,F$ through order $N$ on the full patch. The next derivative is $O(L^{-(N+1)/24})$ by (3). At each order $j\le N$, the spatial equation for the error has principal operator $\mathcal L$, forcing from order $j+1$, and coefficients $O(L^{-1/30})$ on errors through $j$ by closeness to $q$ and smallness of positive-order time derivatives. The residual is $O_N(L^{-(N+1)/24}(1+\log L)^{C_N})$ even after fixed differentiations. The differences have zero Cauchy data at $y=0$. The two fundamental solutions bound spatial integration by a polynomial in $\log L$. Descend from $N$ to zero, summing and absorbing the small coefficients to control errors through one spatial derivative. Further spatial derivatives follow from the equations and (3). Increasing $N$ gives any prescribed power.

\paragraph*{Terminal interpolation.}

At the positive time end of $Q$ we have
\[
 Q(t,y)=a_+ e^{-k^2t}\sin(ky)+O(e^{-(k^2+\delta)t}),\qquad a_+>0
\]
in all fixed derivatives by \S\ref{p30}, the heat formula and the higher-mode gap. Testing against the positive first mode on the lobe gives $a_+>0$. Thus peak heights, absolute curvatures there and absolute slopes at zeros are comparable to $H(t)$, as are absolute peak time derivatives for $t\ge0$. Use compactness and the strict signs of \S\ref{p30} on bounded intervals and its past limit for the shape at negative times. This proves (2), including the shift range.

Write $t=s+\sigma$. At weight zero replace $q$ by $Q(t,y)$. At every successive weight seek
\[
                V_r(t,y)=\sum_{d=0}^{D_r} y^d v_{rd}(t,y)
\]
with the coefficients anti-periodic in $y$ at shift $d_*$. Solve the graded equation
\[
      (\partial_t-\partial_{yy}-3Q^2)V_r
                         =\big[\big(\textstyle\sum_{j<r}V_j\big)^3\big]_r .
\]
Here $V_0=Q$ and brackets extract weight $r$. Match $F_r(t-\sigma,y)$ coefficientwise up to exponentially small errors at $-\infty$. Descend in spatial degree, subtracting each incoming coefficient cut off to the past. The remaining anti-periodic equation has exponentially decaying past source since higher spatial degrees already match and $F$ satisfies the graded equations with $q$ replacing $Q$. Use the past inverse of \S\ref{p31} with one rate $\kappa>0$ below the orbit's past rate and all positive spectral values. Products with incoming time polynomials may introduce powers of $1+|t|$. For bounds $e^{\kappa t}(1+|t|)^b$ both spectral integrals still cost a finite constant depending on $b$ by the exponential gaps. Move the ray end farther left to absorb the potential difference. Continue across bounded times by the heat formula. At positive times coefficients and fixed derivatives are bounded by polynomials in $1+t$ times $e^{-k^2t}$. Indeed Duhamel's formula with the anti-periodic heat semigroup propagates this source bound with at most one extra degree since $3Q^2$ is integrable there. Unit smoothing and the differentiated equations give the derivative bounds. At each weight $T,\sigma$ add at most fixed powers of $1+\log L$.

By the period argument of \S\ref{p29}, the past limiting operator on anti-periodic functions has a one-dimensional positive spectral subspace. Thus homogeneous solutions for $Q$ decaying exponentially in the past are multiples of $Q_t$. The weighted inverse leaves at most the positive projection free at the finite endpoint and $Q_t$ is nonzero. At each degree $d$ the triangular recursion completes $y^d Q_t$ by lower powers to a homogeneous solution. These span all choices by descent in degree.

At $y=(l+1/2)d_*$ the leading value times $(-1)^l$ equals $m(i)/L$. Expand the nearby extremum position using the derivative equation, then its absolute height. Divide the field by $H(\sigma)$ for the implicit expansion so curvature stays away from zero. Anti-periodicity makes each height coefficient polynomial in $l$ after removing the alternating sign. The current weight's position correction contributes nothing to the value since the leading spatial derivative vanishes. Subtract the Taylor polynomial of $m(i+1+l)/L$ in $1+l$, giving $m^{(j)}(i)/m(i)$ weight $j$ for $j\ge1$. On polylogarithmic patches (1) bounds the remainder relative to $H(\sigma)$ to the required order. A degree-$d$ homogeneous solution changes this height coefficient by a degree-$d$ polynomial with leading coefficient
\[
                   d_*^d Q_t(\sigma,d_*/2).
\]
Dividing by $H(\sigma)$ bounds its magnitude away from zero at each fixed degree. Descending in degree therefore matches the prescribed polynomial uniquely. Allow enough spatial degrees at each weight to cover the known discrepancy. This costs only powers of $1+\log L$.

Sum the terms through sufficiently high weight. The residual contains only higher weights with a common factor $H(t)$ and fixed polynomial losses on the box. The derivative bounds give the same relative accuracy for the implicit height expansions. At $s=-T$ choose $D$ so $T-\sigma$ is a sufficiently large multiple of $\log L$, giving arbitrary accuracy against $F$ with the required spatial derivatives. Once the grading order is fixed, any strict weakening of the exponent absorbs the logarithmic losses. The estimates hold for fixed spatial and time derivatives on enlarged patches, as needed for translations and differentiations in \S\ref{p33}.

\subsection{Comparison of the monotone branches}\label{p33}

Under \S\ref{p32} and the peak and slope bounds of \S\ref{p23} and \S\ref{p18}, we prove $U-V=O(L^{-m})$ through one spatial derivative on $-T\le s\le0$. For any prescribed $m$, choose the accuracy, $D$ and patch sizes in \S\ref{p32} for a fixed number of central cells or any polylogarithmic spatial width. For further fixed derivatives use unit parabolic smoothing away from the first slice and the initial comparison with enough spatial derivatives there. The initial discrepancy suffers no exponential loss in $T$. The proof covers finite intervals with strictly internal patches and the same incoming estimates.

Keep the odd $Q$ of \S\ref{p32}. We bracket the two outer peaks of a finite label window throughout and construct lower and upper peak and slope functions satisfying \S\ref{p23} and its reverse. Since translations preserve slopes at fixed levels, comparison requires no alignment of peaks.

\paragraph*{Strict comparison on one branch.}

Set $B=\log L$. For $r\in[L^{-M},1]$ with $M$ large for the desired accuracy, put $\nu=r B^{-10}$ for lower and $\nu=-r B^{-10}$ for upper comparison. Require residual $O(L^{-M-10} H)$ or better in \S\ref{p32}. Choose
\[
 \begin{array}{c|cc}
    &\lambda_0&\tau(0)\\ \hline
  \text{lower}&1-r/2& 8rT\\
  \text{upper}&1+2r &-8rT .
 \end{array}
\qquad
 \lambda(s)=\lambda_0 e^{-\nu s},\qquad \tau'=\lambda^2.
\]
Use $C_1=40$ in \S\ref{p32}, with $D$ large so $\sigma<T/10$. Take a smooth anti-periodic solution $Z(t,y)$ of
\[
                   Z_t-Z_{yy}-3Q^2 Z=Q .
\]
Choose $Z$ odd about $y=0$, hence even about each peak. It and its required derivatives are bounded by $C(1+t_+)H(t)$. The past limiting operator has trivial odd anti-periodic kernel since $q'$ is even and the second Jacobi solution fails anti-periodicity. Correct the exponentially small error of a stationary particular solution as in \S\ref{p31}, then apply the positive-time heat estimate of \S\ref{p32}.

On a branch choose a reference zero $y_0$ of $q$, put $\xi=y_0+\lambda x$ and use the graph
\[
   R(s,x)=\lambda\left[V(\tau,\xi)+
                  \frac{\nu}{\lambda_0^2} Z(\tau+\sigma,\xi)\right].     \tag{1}
\]
Changing $y_0$ only translates the profile in space by a time-dependent amount. Relative to the height scale $H_*=H(\tau+\sigma)$ it slightly perturbs the corresponding scaled $Q$, preserving two simple critical points and monotonicity between them. With all required space and time derivatives on this bounded $x$ interval,
\[
       R_s-R_{xx}-R^3=-\nu x R_x+o(|\nu| H_*).                     \tag{2}
\]
Differentiating $\lambda$ gives $-\nu R-\nu x R_x$. The $Z$ equation contributes $\lambda^3\nu Q/\lambda_0^2$, canceling $-\nu R$ up to the relative errors in \S\ref{p32}, the $O(|\nu| T)$ scale change and the $O(|\nu|(1+T))$ correction. This proves (2) on each fixed enlargement uniformly in the labels and $r$.

For a smooth graph with simple critical points, suppose $F=R_s-R_{xx}-R^3$ vanishes there. Then $\mathfrak d=-F/R_x$ extends smoothly, and differentiation at fixed oriented level $y$ gives the slope equation
\[
           P_s=P^2P_{yy}-y^3 P_y+3y^2P-\mathfrak d_x P,            \tag{3}
\]
where $P$ is the slope at level $y$. At a peak $c(s)$ the endpoint value of $d$ in (5) of \S\ref{p23} is $\mathfrak d(c)-c'=R_{xxx}(c)/R_{xx}(c)$, using the peak rate $-\partial_s\log|R(c)|$ of either sign. Given $F=0$ at the peaks, it therefore suffices for strict comparison that $\mathfrak d_x$ and the right-minus-left jump of $R_{xxx}/R_{xx}$ at adjoining ends have sign $\nu$.

\paragraph*{Matching endpoint levels.}

Choose
\[
        r_j=\min(1,\rho+L^{-M}\exp(|j-i|/B^{20})),
                      \qquad 0\le\rho\le1 ,
\]
in a window of radius $\lceil 2M B^{21}\rceil$ about $i$, increasing radius and exponent 20 for wider polylogarithmic patches. The outer two labels have $r=1$. At each peak prescribe the signed value and reference third-to-second derivative ratio of (1) with $r_j$, independently of the reference zero. Build each branch using its left label. At the right end parameters differ by $O(r_j B^{-20})$. After centering at the respective critical points and dividing heights by $H_*$, the resulting peak and endpoint jet errors are $o(|\nu|)$ even after fixed time differentiations. Indeed $r$ differentiation of (1) costs $O(1+T)$ on a fixed branch patch with local origin, and relative curvature stays away from zero. Hence the endpoint scales are comparable.

Retain the old critical point positions on each branch. At each prescribe the required height, zero slope and second derivative equal to the height's $s$ derivative minus its cube. Add $c_*\nu_j$ to the reference third-to-second derivative ratio on the outgoing branch and subtract it on the incoming branch, with $\nu_j$ defined by $r_j$ and $c_*>0$ fixed small. This gives the required strict jump. Realize these changes by Taylor polynomials about the endpoints times smooth cutoffs equal to one nearby, supported in disjoint fixed small neighborhoods. Through all needed derivatives their size divided by $H_*$ is bounded by $o(|\nu|)+C c_*|\nu|$, using (2) at the old critical points for the second derivative and (1) for bounded time derivatives of their positions. Monotonicity, shape bounds and simplicity persist.

Both the new $F$ and the modified error in (2) vanish at the critical points. Division by $R_x$ at its simple zeros gives
\[
                    |\mathfrak d_x-\nu|\le|\nu|/2
\]
for $c_*$ small then $L$ large, using two spatial derivatives of the error, simple endpoint factorizations and uniform normalized curvature. This and the prescribed jumps give both strict criteria by (3). Only the \emph{level data} match, with no requirement on adjacent endpoint positions.

\paragraph*{Ordering on the ends of time.}

At $s=0$ the lower and upper peaks strictly bracket the prescribed heights. Indeed (1) at $r=0$ gives $V$ with relative terminal error $O(L^{-M-10})$. Its absolute peak heights are comparable to $H$ throughout the shifted interval and decrease strictly for $t=\tau+\sigma\ge0$ by \S\ref{p32} and the strict time derivative of $Q$. For $t<0$ their fixed positive lower bound exceeds the prescription for small enough $c_0$ in (1) of \S\ref{p32}. Hence $\lambda_0$ gives strict ordering despite the relative $o(r)$ errors from $Z$ and endpoint matching.

For $r=1$ the lower peaks have $\tau+\sigma\ge7T$, so increasing $D$ puts them throughout below even the polynomial lower bound of \S\ref{p23}. The upper peaks exceed the stationary bound of \S\ref{p18} since $\lambda\sim3$ and $\tau+\sigma\le-7T$. Here take stationary initial slopes small enough for each $n$ that $m_j^*/m_j^0\to1$ uniformly as in \S\ref{p20}, and use $m_j^0/L\to1$ on the window. This controls all outer labels and, when $\rho=1$, every label.

At $s=-T$ peak heights and squared slopes at common levels are strictly ordered. The squared slopes differ by at least $c r$ on a branch of parameter $r$. For $0\le r\le 1/100$ the shifted initial $t$ stays below $-T/2$. Before endpoint matching the $r$ derivative of half the squared slope at any fixed regular level, including one-sided limits at peaks, is
\[
                       \lambda_0^3\partial_r\lambda_0+o(1).
\]
For $\lambda_0 q(\lambda_0 x+y_0)$ we differentiate $(\lambda_0^4-y^4)/4$. At this slice (1) and \S\ref{p32} give $C^3$ convergence of the profiles to these models even with one $r$ derivative, since the $O(T)$ cost from $\tau$ multiplies a time derivative of size $O(e^{-cT}+L^{-c})$. At fixed level the derivative is $R_x R_{xr}-R_{xx} R_r$, using graph derivatives before changing to levels, and extends continuously to either end. Absolute peak heights have derivatives $\partial_r\lambda_0+o(1)$, so common levels persist along the interpolation from zero to $r$. Extend squared slopes by zero outside their range. For uniformly shaped branches this extension is Lipschitz in $C^2$ perturbations by the same derivative along a segment and vanishing at moving endpoints. At common levels lost under the initial perturbation, the strict height gap and endpoint curvature still give the required lower bound on the larger squared slope. Apply this to the high-precision initial error of $V$ and $o(r)$ endpoint corrections.

For $r\ge 1/100$ the initial upper profiles are uniformly close to stationary branches scaled to strictly larger amplitude, the lower to scaled $Q$ at possibly later times. At common levels $Q$ has absolute slope at most that of $q$ by the Wronskian and time monotonicity of \S\ref{p30}, as in \S\ref{p18}. The strictly smaller scale gives a uniform gap even for very small $Q$, since the larger branch retains strictly positive absolute slope on the smaller range.

Decrease $\rho$ continuously from one. First contact of absolute heights must be interior in time and off the outer labels. On both incident branches (3) gives fixed-level comparison through contact since height ordering supplies all peak boundary inequalities. At lower tangency the third-derivative test of \S\ref{p23} requires $d_{\rm right}\le d_{\rm true}\le d_{\rm left}$ for the ratios of third to second derivatives, contrary to the positive jump. Upper tangency reverses both inequalities and the jump. Thus ordering persists to $\rho=0$. This applies directly to limiting histories. Lower bounds, compactness, alternating samples and slope bounds preserve positive heights and strict spatial ordering for the finitely many labels. Each zero and critical point is simple by the earlier-side multiple-zero test, applied also to the spatial derivative. A multiple zero would force extra local strict sign changes just before it, impossible by smooth convergence from finite trajectories with one sign change or turn on that segment. Starting at $-T$, overlapping short time patches with alternating strict samples identify labels on the compact interval. No uniform lower bound on true peak curvatures is needed.

\paragraph*{Recovering spatial positions.}

At $\rho=0$ and $|j-i|\le B^{20}$ we have $r_j\le e L^{-M}$. Up to translation, both comparisons on each branch agree with $V$ through fixed derivatives to $O(L^{-M+1})$. True peak heights and squared slopes at common regular levels have the same accuracy. For slopes use fixed-level comparison below both lower peaks and the preceding Lipschitz estimate in relative height with zero extension beyond the lower range. Actual and comparison slopes at reference zeros have modulus at least $c H(s+\sigma)\ge c' L^{-P}$.

Align at a zero and normalize by $H(s+\sigma)$, losing at most $C L^P$ per division. Stop at level distance $\eta=L^{-a}$ from each normalized model peak. Up to there the model slope has modulus at least $c\sqrt\eta$ and reciprocal slopes differ by $O(L^{-M+1+2P}\eta^{-3/2})$. Choose $a$ large for the precision and $P$, then $M$ large for this loss. Integrating reciprocal slopes from zero and using model derivative bounds gives arbitrary accuracy of aligned profiles and slopes. At the last retained level take inward slope differences of step $L^{-2a}$. The true third derivative is bounded by $C L^P$ in these units by unit interior estimates from $|U|\le C$ on an enlarged patch in \S\ref{p24}. Hence actual curvature has the model's sign and stays away from zero there for $a>P+10$, retaining this sign for distance at least $c L^{-P}$. The remaining slope is $O(\sqrt\eta)$, so the peak lies within $C\sqrt\eta$ for $a>2P+10$. Repeating from the adjacent zero controls both half lengths and profiles. Increasing the powers propagates alignment across any polylogarithmic number of cells.

Microscopic zero velocities are $-U_{yy}/U_y$ and $-V_{yy}/V_y$, the latter up to residual divided by slope. Alignment and spatial interpolation give arbitrary power accuracy for their difference. Since positions agree to this accuracy at $-T$ by \S\ref{p32}, integration over time $T$ removes the translation. At incident branches only the jump of the third-derivative ratio and smoothness of true solutions enter.

\section{A line solution with a decaying future}\label{sec10}
Keeping a small positive fraction of each large peak at time zero bounds local time shifts as frequency increases. Since the resulting line profile is unbounded, we impose the mass condition at positive time. A separate smooth field agreeing with this solution in the past supplies the background during departure.

\subsection{Positive continuation and the choice of the trajectory}\label{p34}

\begin{proposition}\label{orbit} Use the family in \S\ref{p26} with the change
\[
           m_i=i d_* (\delta+i^{-6}),\qquad i\ge J^2,               \tag{1}
\]
where $0\le\delta\le\delta_0$ is small. For some fixed $\delta>0$ this gives a genuine line solution through $h_0=\delta$ with future satisfying (3) of \S\ref{p64}. We ultimately take $U_B(h,z)=W(h+h_0/2,z)$, using boundedness from $h_0/2$ to $h_0$ before the decay estimate. The full incoming estimate (1) of \S\ref{p29} holds. On the last logarithmic window of each high patch, \S\ref{p32} and \S\ref{p33} hold with the smooth law (1), extending to any fixed positive multiple of $\log L$ in local time. For $s\ge0$ beyond a sufficiently large such multiple, the field and its fixed derivatives on the patch are smaller than any prescribed inverse power of $L$ through $h_0$, with the multiple chosen for that power. \end{proposition}

\paragraph*{The past as a continuum.}

Take $p>10$ in \S\ref{p23}. By (1)--(2) there and stationary height asymptotics, (1) is admissible for large $J$. The localized proof of (2) in \S\ref{p26} uses terminal bounds only on $[a,r]$, where the uniform count at zero allows only labels $\le C J$. Thus the left estimates, tightness of each high label and smooth local compactness of pasts persist. For fixed $J$ the incoming estimates through \S\ref{p29} hold uniformly in line limits. All amplitude, count and phase bounds are uniform, so the contradictions in \S\ref{p29} apply also to sequences of limits. Translation to minus infinity preserves the limiting energy identity and count anchor. Take regularized suprema separately along a violating sequence, with near maximizers giving divergent quotients. Positive lower peak bounds persist through terminal time for each fixed sufficiently high label, giving the geometry of \S\ref{p33}. On the high tail (1) satisfies (1) of \S\ref{p32} uniformly with $P=6$.

For fixed $\delta$ take the connected paths of finite trajectories in \S\ref{p26} with modified heights and two marked endpoints. Extend continuously by zero beyond the walls and use uniform convergence on exhausting compact rectangles in the closed past. The family is relatively compact, with smooth local convergence in limits as $n\to\infty$. Include as coordinates the drift positions of each sufficiently high label's zero at its starting time in \S\ref{p32}. These vary continuously along finite paths in label-dependent compact sets by \S\ref{p24}, using fixed dummy values for the finitely many unavailable $n$. In a metric for this product topology, extract a Hausdorff-convergent subsequence of compact path images with both marked members converging. Indeed take successively finer finite nets of the compact closure and diagonalize on occupied balls. The compact limit contains both marked limits and is connected, since a separation would put all nearby images in disjoint neighborhoods a positive distance apart, meeting both. No continuous selection of limiting histories is needed.

As $\delta\to0$, every sequence of histories has a subsequential past limit with the small terminal bounds (3) of \S\ref{p26}, up to an absolute constant. For each fixed $z>\log J+C_0$, hence uniformly in the limit, modified labels give $C e^{-5z}$ and lower labels the earlier bound. Use the same $M$ on the left. At each marked limit the integral has the prescribed strict sign and magnitude $\ge c b_0^2$. The raised peak is tight by $M$ and slope bounds on the left and the count on the right. Its signed contribution survives local convergence, with the rest bounded as in (3) there. Equivalently, diagonalize on finite paths with $\delta\to0$, integrating first on fixed compact sets. We make no assertion about convergence in $D$ of the unbounded time-zero profiles with $\delta>0$.

\paragraph*{Positive continuation.}

Choose large finite $M$ and arbitrarily higher precision in \S\ref{p32}. For large $x=6e^z$, $|6e^{z_c}-i d_*|\le C$ by \S\ref{p28} and $|s|=D\log L$. A smooth partition on bounded intervals centered at $i d_*$ in $x$ thus stays within bounded microscopic distance of the centers, with bounded microscopic derivatives. Undo the orientation of \S\ref{p32} on every patch. The physical field $\eta_i L V$ has residual $\eta_i L^3(V_s-V_{yy}-V^3)$ and initial error $O(L^{1-m_0})$ against $W(0)$. Cut this field smoothly to zero between $D\log L$ and $2D\log L$ in $s$, with arbitrary power accuracy by \S\ref{p32} for large $D$. On bounded overlap neighborhoods the approximations agree to arbitrary powers with derivatives. At zero both approximate $W(0)$ by \S\ref{p33} on patches of radius at least $(\log L)^3$ in common microscopic units. Subsequently their difference solves a linear heat equation with equally small forcing and potential bounded by $C e^{-c s}$ since the scales have ratio $1+O(1/L)$. Through the later cutoff, time integrability of this sup bound limits comparison losses on data and forcing to $C(1+D\log L)$. The Gaussian boundary contribution is $O(\exp(-c_D(\log L)^5))$ by summing two exponentials of inward distance with optimized common heat time factor. Local smoothing gives derivatives, using initial derivative bounds at short times.

Patch in $x$, joining to the time-independent $W(0,z)$ on the left at a fixed large threshold. Denote the result by $A$. For $l_M=x^{2.7}(1+x)^{-2.7-M}$,
\[
 \begin{aligned}
 |A_h-A_{zz}-A^3|+|A(0)-W(0)|&\le C_M l_M,\\
 |A|&\le C x(\delta+x^{-6})e^{-c x^2 h}\qquad(x\ \text{large}).
 \end{aligned}  \tag{2}
\]
Allow extra powers for physical differentiation and the cubic. Fixed residual derivatives satisfy corresponding bounds with reduced order as needed. Constants may depend on $J$ but are uniform in path and $\delta$, here and below. Use \S\ref{p26} on the left and uniform derivative bounds by construction on compact sets.

Solve for the error by exhaustion with zero distant boundary data, cutting off $W(0)-A(0)$ near the endpoints for initial compatibility. We claim
\[
   |W-A|\le C'_M l_M
          \exp\{C_1 h+C_2(1-e^{-c x^2h})\},\qquad 0\le h\le h_* .       \tag{3}
\]
The proposed bound has bounded logarithmic spatial derivatives through order two for fixed $C_2$. Choose $C'_M$ for initial errors and residuals, then $C_2$ large to absorb $C x^2 e^{-2cx^2h}$ in the potential. Under $C_1 h_*\le1$, large $C_1$ dominates the remaining bounded potential, spatial derivatives, forcing and cubic after division by the bound. This works for either sign by $|(A+e)^3-A^3|\le C(A^2+e^2)|e|$. Interior estimates give a smooth limit through the initial slice. For derivatives use initial and residual bounds on unit cylinders at the left and scales $(x^{-1},x^{-2})$ at the right.

For uniqueness, even approximations of different orders or centers agree to the lower accuracy by overlap comparison. Thus two continuations in this class differ by $O(l_{M'})$, $M'>1$, with zero initial trace. For their linear difference use (3) with slower decay at both ends, say $x^2/(1+x)^3$, times any positive constant. This dominates both distant boundary values on sufficiently large intervals, proving uniqueness in the limit. Higher orders therefore yield the same continuation on the common short interval. Over any remaining fixed positive interval, comparison with an exponential spatial weight and bounded potential, then smoothing, propagates any required right-hand power. Hence orders may increase after fixing $h_*$. For fixed $0<h\le h_*$, the map from the compact pasts to $W(h)$ in $D$ is continuous. For convergent pasts, extract subsequences converging locally through zero. Patch bounds persist since retained starting zeros are simple with fixed labels, and (2)--(3) give uniform tails at $h$. Equivalently, subsequential limiting patches retain their initial accuracy, residual and decay and hence agree to that accuracy with the limiting history's patches by positive-time comparison on enlarged patches.

\paragraph*{The mass condition.}

Take $h=\delta\downarrow0$ in this common interval. By $dz=dx/x$, the right-hand $D$ norm of $C x\delta e^{-c x^2\delta}$ in (2) is at most $C\sqrt\delta(1+|\log\delta|)$. All other $D$ tails vanish uniformly as the spatial cut tends to infinity. Thus local convergence through zero gives $W(\delta)$ converging in $D$ to the small terminal limit along the above subsequences. First fix $J$ large for the bounds and strict signs of \S\ref{p26}. For all sufficiently small fixed $\delta>0$ the entire compact connected image at $\delta$ then lies in the graph neighborhood of \S\ref{p25}, with opposite strict signs of the same scalar functional at the marked points. Connectedness gives a zero. The selected profile has weighted derivative bounds by positive-time smoothing and (2)--(3), so \S\ref{p25} gives the desired future decay. This full nonlinear mass condition allows $h_0=\delta<1/32$ and continuation for any further fixed positive time.

\subsection{Separating the slow motion from the departure}\label{p35}
Fix the selected $\delta$. To localize departure in time we extend the slow motion with particularly small forcing near the start of the change.
For the genuine solution of \S\ref{p34} set $X=6e^{z+3h}$, $v=W/X$, $\mathcal P_\infty v=v_h-X^2(v''+v^3)+2v$. Through time 3, for any given finite orders and power $M$, we construct smooth $v_e$ and set
\[
      F=\mathcal P_\infty v_e,\qquad \pi=v-v_e,\qquad
                        \mu=1/100.
\]
Increasing the powers first if needed, we obtain the following bounds.

\par\smallskip\noindent\(\bullet\)\enspace $v_e=v$ for $X<R$ and for $h<-1/8$, with $R$ fixed sufficiently large. With fixed scaled derivatives $v_e-p$ and $(v_e)_h$ are $O(e^{7h}X^{1.9})$ on $X\le1$ and $O(e^{7h})$ on bounded intervals off zero. At the large end
\[
       |v_e-p|+|(v_e)_h|+|F|\le C e^{7h} X^{-1.05},                \tag{1}
\]
with fixed unit derivatives in $\partial_X,X^{-2}\partial_h$. There $F=O(X^{-M})$ with these derivatives through $h\le \tfrac12 X^{-2+\mu}$.
\par\smallskip\noindent\(\bullet\)\enspace At the large end $\pi=0$ for $h\le -X^{-2+\mu}$. Throughout $h\le0$ there we have
\[
       |\pi|\le C(e^{-\kappa X^2|h|}+X^{-M})                       \tag{2}
\]
with the same unit derivatives. Replacing $W$ by $Xv_e$ and using the same orientation $\eta_i$ on the high-label boxes of \S\ref{p32} gives positive time derivatives of order $j$ bounded by $C_j L^{-j/24}$ with fixed spatial derivatives through the requested orders. On $|s|\le D\log L$ and polylogarithmic spatial patches the scaled field agrees with the incoming polynomial there to any prescribed power, choosing finite degree, derivative orders and $D$ accordingly.

\paragraph*{Slow extrapolation.}

Put $y=X-L$, $s=L^2h$, $T_0=L^{1/8}$ at a large position $L$. In the region of \S\ref{p29},
\[
             v_s=(1+y/L)^2(v_{yy}+v^3)-2v/L^2.
\]
For each fixed $j\ge1$ and $s\le -C_j\log L$,
\[
       |\partial_s^j v|\le C_j e^{7h}L^{-2-1.05}
                                      T_0^{-(j-1)/3}.              \tag{3}
\]
This includes fixed spatial derivatives. For $j=1$ use \S\ref{p29}. For higher orders repeat the proof of (3) of \S\ref{p32} on boxes of width and backward duration $T_0$. Translate the oscillator to the central phase of $p$. By (1) of \S\ref{p29} and stationary estimates, $v$ differs from it by $O(1/T_0)$ with fixed spatial derivatives. The coefficient of $v_{yy}$ differs from one by $O(T_0/L)$ with derivatives. Thus the localized $j$th derivative has source against the frozen operator bounded through two spatial derivatives by the right side of (3) divided by $T_0$, reserving enough spatial orders per step. The spectral estimates of \S\ref{p32} apply unchanged, since exponential weights have bounded ratios on the enlarged time interval. Unit estimates for the next derivative follow from its variable-coefficient equation with bounded smooth coefficients and lower-order products.

For $t_X=X^{-2+\mu}$ extrapolate at fixed $X$ from $-t_X$ through $2t_X$ by a time Taylor polynomial of sufficiently high degree $N$. Cut smoothly from $v$ to it between $-t_X$ and $-t_X/2$. At positive times evaluate it at $t_X\varphi(h/t_X)$, with $\varphi(t)=t$ for $t\le1$, constant for $t\ge2$, and $1\le\varphi(t)\le2$ between. Use this only where (3) holds with margins, joining to $v$ by a fixed smooth spatial cutoff on $[R,2R]$. Constants may depend on all fixed choices. On the left use \S\ref{p26} and (3) of \S\ref{p34}, raising the left exponent to $2.95$ by the same argument. At later strictly positive times the exponential weight for the bounded solution preserves the estimate, including fixed derivatives by smoothing.

On a unit box centered near $X\sim L$ fix the time scale $L^2$. Then $L^2t_X=O(L^\mu)$ with spatial derivatives of order $k\ge1$ bounded by $C_k L^{\mu-k}$. A Taylor term of degree $j\ge1$ costs
\[
                C_j L^{-2-1.05} L^\mu L^{-(1/24-\mu)(j-1)} .
\]
Its first $s$ derivative costs the same without $L^\mu$. Spatial differentiation with fixed starting time preserves the bounds. Differentiating the Taylor center cancels consecutive terms except the last. Thus before reparametrization the extra spatial terms are arbitrarily small powers by (3), also after fixed $s$ differentiations with degree reduced accordingly. On $-t_X\le h\le -C\log X/X^2$, Taylor's remainder and (3) give agreement with $v$ to arbitrary powers for sufficiently large $C$. On the full polynomial interval the residual has arbitrarily high order. At fixed center its Taylor coefficients through degree $N-1$ vanish by the equation, and higher products satisfy the geometric bound above, allowing $O(L^2)$ on returning to original time. Center derivatives remain negligible, and the overlap estimate covers the negative cutoff. Beyond $h=t_X$ reparametrization changes the time derivative by a bounded factor. Its spatial derivatives in $s$ units cost $O_k(L^{\mu-k})$ for $k\ge1$, always multiplying a positive time derivative of the polynomial. These product rules give (1) with unit derivative bounds throughout and the higher accuracy in the stated region.

On logarithmic patches physical scaling multiplies height by $X/L$ and uses $L^{-2}(\partial_h+3X\partial_X)$ in time and $X\partial_X/L$ in space. By (3) and the polynomial bounds each time differentiation gains at least $L^{-1/24}$ even on the stationary part. At $-D\log L$ with $D$ fixed sufficiently large, the jets of $\eta_i Xv_e/L$ match the oriented jets to arbitrary precision. Thus the incoming polynomial of \S\ref{p32} represents $\eta_i Xv_e/L$ on the patch to the prescribed power. Indeed the starting-slice comparison through the grading order there needs only starting data and the next time derivative bound. Apply Taylor's formula in microscopic time with that bound, increasing the grading order also for fixed derivatives. Since $m(i)/(i d_*)=\delta+i^{-6}$ with fixed $\delta>0$, the shift in \S\ref{p32} stays bounded. On the negative patch the descending and incoming polynomials differ by $O(e^{\kappa s})$ for some fixed $\kappa>0$, by orbit decay at weight zero and positive power gains against logarithmic losses at higher weights. This and \S\ref{p33} give (2) there. Taking $D$ larger than the Taylor comparison constant covers the remaining negative region since $X=L+O(1)$, without solving a backward heat problem.

\paragraph*{A cutoff preserving the equation at its natural weight.}

For use on a long finite interval write $(v_e,v_e')=(A_e q(\theta_e),A_e^2 q'(\theta_e))$ and similarly for $p$ with subscript $p$. On a high tail set $b_0=e^{7h}X^{-1.05}$ locally, $\alpha=A_e-A_p$ and $\psi=\theta_e-\theta_p$ with small phase difference. Then
\[
 |\psi|\le C b_0,\qquad |\alpha|+|\psi'|\le C b_0/X,\qquad
 |\alpha'|+|\psi'-\alpha|\le C b_0/X^2.                            \tag{4}
\]
Indeed $\partial_X (2u'^2+u^4-4u^2/X^2)=4u'(u_h-\mathcal P_\infty u)/X^2+8u^2/X^3$. Subtract the stationary identity and integrate from infinity, where the difference vanishes by (1), to bound $\alpha$. The angle and amplitude formulas of \S\ref{p31} with $u''+u^3=(2u+u_h-\mathcal P_\infty u)/X^2$ give the rest, including fixed spatial derivatives in the last bound. Unit time derivatives obey the same estimates by this force formula and (1), using $(A_e)_h=O(b_0)$ for undifferentiated amplitude. With $\theta_p$ anchored at numbered zeros, the large-zero lift agrees with the small phase difference by continuity from the stationary past and subsequent extrapolation.

For large $R_1$ take $\chi=\chi(X/R_1)$ with bounded scaled derivatives, one below $R_1$ and zero above $2R_1$. Interpolate on the annulus by
\[
              U=(A_p+\chi\alpha+\chi'\psi)\,
                                q(\theta_p+\chi\psi),               \tag{5}
\]
keeping the respective fields elsewhere. In (5) the prime differentiates the whole cutoff in $X$. Then
\[
       |\mathcal P_\infty U|\le C b_0
\]
on the annulus with the required unit derivatives. Write the arguments as $A,\theta$ and set $D=\theta'-A$. By (4) the variations from stationarity are $O(b_0/X)$ in $A$, $O(b_0)$ in $\theta$ and $O(b_0/X^2)$ in $A',D$, with fixed further spatial derivatives. In particular $\chi'\psi$ cancels exactly in $D$. Substituting $Aq(\theta)$ gives
\[
             U''+U^3=A'' q+(2 A'\theta'+A\theta'')q'
                                 -A(2A D+D^2)q^3 .
\]
Since stationary $A_p',D_p$ and their derivatives are $O(X^{-2})$, this differs from its stationary value by $O(b_0/X^2)$. Both arguments in (5) have ordinary time derivative $O(b_0)$ with required spatial and unit time derivatives, proving the bound. Without the correction, $X^2$ times the phase cutoff gradient would be too large.

\subsection{A periodic solution for the outgoing mean}\label{p36}

The smooth spatial target $g$ left behind need not change sign on the oscillation scale. We therefore add a periodic term to the anti-periodic expansion of \S\ref{p31}. Only in the derivatives of $g$ below, $v$ is a normal coordinate and $p$ the tangential coordinates before rescaling by $K$.
On the period $d_*$ of $3Q(\zeta,\theta)^2$ in \S\ref{p31}, there is a smooth strictly positive solution
\[
 b_\zeta=b_{\theta\theta}+3Q^2 b,\qquad
     b(-\infty)=0,\qquad b(+\infty)=1
\]
with exponential limits in all fixed derivative norms. The largest eigenvalue $\lambda$ of $\partial_{\theta\theta}+3q^2$ on this period is positive by testing the constant, with simple strictly positive eigenfunction $\phi$ by the maximum principle or the one-dimensional variational argument. Normalize $\|\phi\|_2=1$. On a sufficiently negative ray write $e^{-\lambda\zeta}b$ as $\phi$ plus the integral from $-\infty$ of $3(Q^2-q^2)e^{-\lambda\zeta}b$ against the limiting semigroup shifted by $-\lambda$. The perturbation has small time integral, giving contraction in bounded $L^2$ and exponential closeness to $\phi$ also in sup by unit smoothing. Forward continuation preserves positivity. At $+\infty$ exponential decay of the potential in sup gives bounded $b$ and, by the equation, a finite strictly positive limiting mean. The heat gap and Duhamel's formula give exponential decay of the mean-free part. Divide by the limiting mean. Local smoothing gives all fixed derivative estimates with a common smaller rate.

\paragraph*{Additional variables and secular terms.}

Give the formal variables
\[
       g_\alpha=K^{-1-|\alpha|}(\partial_{v,p}^\alpha g)(v,p)
\]
weight $1+|\alpha|$, including $g_0$. Extend $\mathscr R,D_j$ by advancing the normal and tangential jet indices respectively, so $\mathscr R g_0=K^{-2}\partial_v g$, with $D_0 g_\alpha=0$. These exact microscopic rules raise weight by one. Keep $V_0$ and add $g_0 b(A^2\tau,\theta)$ to $V_1$ of \S\ref{p31}. Since $\mathscr J g_0=0$ this solves the homogeneous leading equation. It is the only weight-one term surviving at $+\infty$.

Allow periodic and anti-periodic coefficients on the full $2d_*$ circle. In higher equations (4) of \S\ref{p31} require exponential decay in the past and polynomial bounds in $\zeta$ in the future, including fixed derivatives. Use the same past inverse with rate below all positive eigenvalues of the enlarged limiting operator and the available past rates. This rate stays uniform in the triangular recursion since positive weights vanish in the past and $V_0$ tends to $Aq$. Forward propagation on the positive ray is bounded in $L^2$ by integrability of the potential and the full-circle heat estimate. Integration raises polynomial source growth by at most one degree. Smoothing gives derivative estimates, with the same inverse for parameter derivatives at fixed $\zeta$.

The residual thus loses only fixed powers of $1+\log K$ at positive times on the required window. Increase $N$ before fixing the incoming regularity count.

\section{Inverting the equation near the stationary oscillations}\label{sec11}
To construct the solution on a ball, we first add a smooth background to stationary oscillations in similarity variables. A later correction permits departure. Since tangential diffusion depends on similarity time, its multiplier on each mode may cross positive normal eigenvalues. We choose an explicit inverse at such crossings and a variational one for spatially varying diffusion.

Start on a flat product with normal coordinate $X$, tangential variable $p$ and tangential Laplacian $\Delta_p$. On the $2\pi$ torus integrate against $e^{-i\xi\cdot p}$ with probability measure and invert by summation against $e^{i\xi\cdot p}$. We use individual modes and convolution for products. \S\ref{p42} gives the corresponding spherical degree estimates.

\subsection{A right inverse at the turning frequencies}\label{p37}

Specialize \S\ref{p16} to the signed stationary state $U(X)$ of \S\ref{pin}, normalizing $A(N)=1$ with $N=K\sqrt{3\pi}$, $A^4=2(U')^2+U^4$. Thus $K=K_1$ of \S\ref{pin}. For similarity variable $x$ recall $X=K d_0(x)$, $\sigma=e^{-x^2/12}$ and $\rho=e^{x^2/4}$. Set
\[
 \begin{gathered}
 \Lambda=\log K,\quad \ell_X=1+\log(N/X),\quad
 b=1/(K^2\sigma^2)=1/m,\\
 w=K^{-2}W_{\rm pot}(X/K),\qquad L y=y''+(3U^2-w)y .
 \end{gathered}
\]
Here $W_{\rm pot}=-h$ in \S\ref{p03}. The Gaussian formula gives $b\asymp 1/(X^2\ell_X)$, $|b'|\le C b/X$, $|\partial_X^j w|\le C_j X^{-2-j}$. For $X\ge R$ with $R$ fixed large, $A=1+O(X^{-2})$ by the stationary $J$ equation. On compact intervals in $X>0$, $U\to p_0$, the regular oscillator $p$ of \S\ref{p05}. For small $X$, $w-3U^2\ge X^{-2}$ and $|U|\le C X$. The change of variables with multiplier $\sqrt\rho\,\sigma K$ takes the normal space with measure $b\,dX$ to the oscillator space up to norm factor $K^{3/2}$. Hence $m L$ has the spectrum in \S\ref{p04}, with least positive eigenvalue tending to infinity by \S\ref{p11} and \S\ref{pin} and largest negative eigenvalue $-1$.

Transform in $p\in\mathbb R^d$ (or on a flat torus) at frequency $\xi$. Write
\[
 d_\xi=e^s|\xi|^2,\quad \omega=1+\sqrt{d_\xi},\qquad D=\partial_s+d_\xi .
\]
Thus $D=\partial_s-e^s\Delta_p$ in physical variables. Use $\mathcal H=L^2(ds\,b\,dX)$, $\|\cdot\|_0$ for $L^2(ds\,dX)$ and
\[
             H_\xi=\sum_{j=0}^r\|\omega^{r-j}\partial_s^j F\|_{\mathcal H},
                         \quad r=22 .
\]
At each frequency we construct a right inverse
\[
                         (D-m L)y=F                               \tag{1}
\]
satisfying, for $y_j=\omega^{r-j}\partial_s^j y$, $0\le j\le r$,
\[
 \|\partial_s y_j\|_{\mathcal H}+\|\omega y_j\|_{\mathcal H}
              +\|(mL-d_\xi)y_j\|_{\mathcal H}\le C H_\xi .          \tag{2}
\]
Constants are uniform for large $k$ at this derivative count.

\paragraph*{Integration from the crossing.}

For a normal eigenvalue $\lambda$ solve $z'+(d_\xi-\lambda)z=f$, with prime temporarily denoting time differentiation. For $\lambda<0$ integrate from $-\infty$. For $\lambda>0$ solve both ways from zero data at $d_\xi(s_*)=\lambda$, integrating instead from $+\infty$ at zero frequency.

For a positive eigenvalue and arbitrary trace $c$ at $s_*$,
\[
 \sqrt\lambda\|z\|_2+\|z'\|_2+\|(d_\xi-\lambda)z\|_2+
       \|\sqrt{d_\xi}z\|_2\le C(\|f\|_2+\lambda^{1/4}|c|).          \tag{3}
\]
Omit the trace at zero frequency. For elapsed time $h\ge0$ in either allowed direction, the kernel is bounded by $e^{-c_0\lambda\min(h^2,h)}$ since the absolute multiplier has smallest integral starting at the crossing. The trace contribution has this envelope times $|c|$ for $h=|s-s_*|$. Convolution and integration give the first term. Squaring the equation and integrating gives the sum of squared derivative and multiplier norms as $\|f\|_2^2+\int d_\xi|z|^2$. Absorb using $d_\xi\le\lambda+1+(d_\xi-\lambda)^2/2$, initially with smooth compact forcing and matching traces. Replacing $z$ by $\omega^l z$, $0\le l\le r$, adds at most $(r/2)\|\omega^l z\|$ on the right, absorbed for large $k$.

For $\lambda<0$ use $\sqrt{|\lambda|}$ in the first term and omit the trace. The forward kernel $e^{-|\lambda|h-(d_\xi(s)-d_\xi(s-h))}$ absorbs the weight ratio to power $l$, bounded by $(1+\sqrt{d_\xi(s)-d_\xi(s-h)})^l$, up to a constant in the second exponential. This controls $\omega^l z$ even with factor $|\lambda|$. Squaring as above gives the other terms.

After $j$ time derivatives and multiplication by $\omega^{r-j}$ the extra sources $\omega^{r-j}d_\xi\,\partial_s^i z$, $i<j$, are controlled by preceding $\sqrt{d_\xi}$ estimates. For $\lambda>0$ and $j\ge1$, the crossing trace of $\partial_s^j z$ is bounded by
\[
                C_j\sum_{i<j}\lambda^{(j-1-i)/2}|\partial_s^i f(s_*)|.
\]
Indeed $z(s_*)=0$, the multiplier vanishes there and each positive derivative contributes $\lambda$, giving the bound recursively. The weighted trace in (3) thus costs a constant times the sum of $\lambda^{(r-i)/2-1/4}|\partial_s^i f(s_*)|$. On an interval of radius $\lambda^{-1/2}$ the one-dimensional trace inequality bounds each by $C(\|\omega^{r-i}\partial_s^i f\|_2+\|\omega^{r-i-1}\partial_s^{i+1}f\|_2)$. This closes induction. Sum squares in the normal basis and complete from finite smooth expansions to obtain (2). The inverse preserves reality in physical variables.
\paragraph*{Additional norms.}

Apply \S\ref{p16} to each angular frequency by using a plane wave on a suitable torus or putting $|\nabla_* y|=\sqrt{d_\xi}|y|$ in the proof. For each $Y=y_j$,
\[
 \begin{aligned}
 \|Y/X\|_0+\|Y'\|_{0,X<3R}+
    \|a\|_{0,X\ge R}+\|\beta'\|_{0,X\ge R}
                 +\|Ly_j\|_{0,X\ge R}&\le C_R H_\xi,\\
 \|\omega Y'\|_{\mathcal H,X\ge R}+
                 \|D Y/\sqrt m\|_{\mathcal H,X\ge R}
                                            &\le C_R H_\xi.
 \end{aligned}  \tag{4}
\]
Here $a,\beta$ are variations of $I,\theta$ at $U$ along $Y$. Use (3)--(8) of \S\ref{p16}, $Ly_j=b[(mL-d_\xi)y_j+d_\xi y_j]$ and the time derivative bound in (2). On compact intervals $Y/X$ controls the missing $L^2$ norms. Local smoothing and the normal operator core justify these estimates for spectral solutions. For fixed $k,d_\xi$ truncate oscillator eigenfunctions at large $x$ retaining zero trace at zero. Graph convergence follows from the product rule and $L^2(dx)$ control of values and first derivatives. This handles finite sums and weak lower semicontinuity gives the completion.

For $0\le i\le r-1$ we also have uniformly
\[
 |Y|+|Y'|\le C_R\sqrt X H_\xi\quad(X\ge R),\qquad
 |Y|\le C_R\sqrt X H_\xi\quad(0<X\le R),\quad
                    Y=\omega^{r-1-i}\partial_s^i y .              \tag{5}
\]
With one spare order, time Sobolev gives the first line of (4) in spatial $L^2$ uniformly in time for this $Y$. On the initial compact interval integrate $Y'$ from zero. For $X\ge R$ start with local $H^1$ bounds on $\beta,a$ at $R$ from control of $Y''$ there. Integrating $\beta'$ gives $\sqrt X$ growth. The formula of \S\ref{p16} and (4) bound $a'$ in spatial $L^2$, hence $a$ is bounded. Inverting action coordinates gives (5). The first bound extends to $X\ge\delta$ with constant depending on $0<\delta<R$.

\subsection{Pointwise bounds on the inverse}\label{p38}

Use \S\ref{p37} with $l=14$ and fixed large $R_0$. At each frequency assume for some $B_\xi$ that
\[
 H_\xi\le B_\xi/\sqrt\Lambda,\quad
   \omega^{l-i}|\partial_s^i F|
      \le B_\xi\omega\left(
              \frac{1}{\sqrt\Lambda\, X^{1/4}}+\frac1\Lambda\right)
                     \quad(X\ge R_0,\ 0\le i\le l).               \tag{1}
\]
Put $S=(1+\log\Lambda)/\Lambda$. For $Y_i=\omega^{l-i}\partial_s^i y$ the solution of \S\ref{p37} satisfies, for every fixed $\delta>0$,
\[
 \sup_{s\in\mathbb R,\,\delta\le X\le N}(|Y_i|+|Y_i'|)\le C_\delta S B_\xi .           \tag{2}
\]
This is uniform in frequency. We treat $X<\delta$ separately.

Normalize $B_\xi=1$ and replace $\omega$ in $Y_i$ by the equivalent $\Omega=(1+d_\xi/(4r))^{1/2}$ so $(l-i)\partial_s\log\Omega\le d_\xi/4$. Fix $i$, set $Y=Y_i$ and write
\[
  \mathcal D=\partial_s+d_\xi-(l-i)\partial_s\log\Omega,\qquad
       LY=b(\mathcal D Y-F_*),\quad
 F_*=\Omega^{l-i}\partial_s^i F
      -\sum_{j<i}\binom ij d_\xi\Omega^{j-i}Y_j .
\]
Induct on $i$ assuming (2) at lower orders. On $X\ge R_0$,
\[
 |F_*|\le C(d_\xi S+\Lambda^{-1}+X^{-1/2})                       \tag{3}
\]
by Young's inequality on $\omega/(\sqrt{\Lambda}X^{1/4})$. Independently, the extra orders in (2)--(5) of \S\ref{p37} give
\[
 \begin{aligned}
 |\mathcal D^jY|+|\partial_X\mathcal D^jY|
                  &\le C_\delta \sqrt X/\sqrt\Lambda
                                  \quad (X\ge\delta,\ j=0,1,2),\\
 \sup_s(\|F_*\|_b+\|\mathcal D F_*\|_b)&\le C/\sqrt\Lambda.
 \end{aligned}  \tag{4}
\]
For the second line use time Sobolev in the normal Hilbert norm. Each $d_\xi$ or time derivative thereof costs two powers of $\omega$, covered by $r-l=8$. The first line without the prime extends to small $X$.

\paragraph*{A primitive correction.}

Fix large $R\ge R_0$ in the amplitude annulus. For the variations $(a,\beta)$ at $U$ along $Y$ put
\[
  j=U'Y'+(U^3-wU)Y=A a-wUY,\qquad
         j'=U'b(\mathcal D Y-F_*)-w' UY .
\]
Use (6) in \S\ref{p16}, $A=1+O(X^{-2})$ and $U'Y=I\beta+(UY)'/3$ by the canonical one-form identity of \S\ref{p07}. Then
\[
 \begin{aligned}
     \beta'&=j+J_1,\qquad
       J_1=C_1Y+C_2Y'-\mathcal U_I b(\mathcal D Y-F_*),\\
 j'&=(b/3)\mathcal D\beta+J_2'+H_1-bU'F_*-w' UY,\qquad
                 J_2=(b/3)U\mathcal D Y ,                         \\
 H_1&= b(I-1/3)\mathcal D\beta-(b'/3)U\mathcal D Y .
 \end{aligned}  \tag{5}
\]
The stationary $C_1,C_2$ are $O(X^{-2})$ and commute with $\mathcal D$. For $T=\int_N^X(J_1+J_2)$, $B=\beta-T$ solves
\[
               (b/3)\mathcal D B-B''=
             bU'F_*+w'UY-H_1-(b/3)\mathcal D T .                  \tag{6}
\]
The corrected variable vanishes at $N$ by the Dirichlet condition.

Let $Z=\sup_{X\ge R}(|Y|+|Y'|)$ over all times, finite for fixed $k$ by (4). Uniformly for large $R$ and $X\ge R$,
\[
 \begin{aligned}
   |T|&\le C Z/X+C/\Lambda,\\
   |\mathcal D T|&\le C/\sqrt{\Lambda X}+C/\Lambda,\qquad
   |H_1|\le C b/\sqrt{\Lambda X}.
 \end{aligned}  \tag{7}
\]
The integrals involving $F_*$ or $\mathcal D F_*$ cost
$C/\sqrt{\Lambda X\ell_X}$ by Cauchy and $\int_X^N b\le C/(X\ell_X)$. For $\mathcal D^jY$, $j=1,2$, use $\int_X^N b\sqrt v\,dv\le C/(\sqrt X\ell_X)$ with $b=b(v)$. Both follow by dyadic summation or $v=N e^{-q}$. The $C_i$ terms cost $CZ/X$ before and $C/\sqrt{\Lambda X}$ after applying $\mathcal D$. Since $X\ell_X\ge c\Lambda$, these give (7).

By (3) and (7) the right side of (6) has modulus at most
\[
       C\{ b(d_\xi S+\Lambda^{-1}+X^{-1/2})+Z/X^3\}.
\]
Compare both signs of each real component with $C(S+\sup_s|B(s,R)|)$ plus a nonnegative concave function vanishing at $R$, with derivative zero at $N$ and second derivative $-C(b(\Lambda^{-1}+X^{-1/2})+Z/X^3)$. The function is bounded by $C(S+Z/R)$ since $\int_R^N X b\le C(1+\log\Lambda)$ and $\int_R^N\sqrt X b\le C/\Lambda$. By the choice of $\mathcal D$ the constant covers the $d_\xi$ term. Boundedness and Dirichlet decay on fixed $[R,N]$ allow comparison for all times. Indeed from a finite earlier start add a decaying exponential times a positive cosine on an enlarged interval, taking the decay rate sufficiently small for these fixed parameters, then send the start to $-\infty$. The corrected variable allows weak spatial derivatives in (5), or one may approximate. Thus
\[
            \sup|\beta|\le C(S+Z/R+\sup_s|\beta(s,R)|).
\]
Also $\int_R^N |j'|\le C(\Lambda^{-1}+Z/R^2)$ by (4) and the same integrals. Averaging $\beta'=j+J_1$ with $N\ge2R$ gives this bound for $\sup|j|$ plus $C\sup|\beta|/N$. Since $|Y|+|Y'|\le C(|\beta|+|j|)$ on the annulus, large $R$ absorbs $CZ/R$, giving
\[
            Z\le C(S+\sup_s|\beta(s,R)|).                          \tag{8}
\]
\paragraph*{The regular end condition and the refined amplitude.}

Choose small $\delta$ with $w-3U^2\ge X^{-2}$ on $(0,\delta)$. At each time
\[
 \|Y'\|_{L^2(0,\delta)}+\|Y/X\|_{L^2(0,\delta)}
                      \le C_\delta(|Y(\delta)|+\Lambda^{-1}).      \tag{9}
\]
Subtract $Y(\delta)X/\delta$ and test weakly with zero endpoint values, using the positivity above and $|w|+3U^2\le C/X^2$. The dual norm of $b(\mathcal D Y-F_*)$ against the derivative norm is at most $C/\Lambda$. Indeed the high estimates give $\|\mathcal D Y\|_b+\|F_*\|_b\le C/\sqrt\Lambda$ uniformly in $s$, and Hardy gives $\|v\|_{b,(0,\delta)}\le C\|v'\|_{L^2(0,\delta)}/\sqrt\Lambda$.

If (2) failed on $X\ge\delta$, normalize by its left side along a sequence where this exceeds $S$ by a divergent factor. By (8) some normalized time slices stay away from zero in $C^1[\delta,R]$. On compact intervals off zero the normalized forcing tends to zero in $L^2$ by the same estimates and $b\le C/\Lambda$. A locally $C^1$ subsequential limit solves the regular Jacobi equation at $p_0$, is bounded at infinity and by (9) has finite derivative norm and zero trace at zero. By \S\ref{p08} it is a multiple of $p_0+Xp_0'$, hence zero by growth. This contradiction proves (2) inductively. Also (9) gives $|Y|\le C S\sqrt X$ on $X\le\delta$.

For the nonlinear estimates keep $B_\xi=1$, take $Y=Y_i$ and enlarge $R_0$ into the annulus if needed. For $X\ge R_0$, $0\le i\le l$,
\[
 |a|\le C(S/X+(\Lambda X\ell_X)^{-1/2}),\quad
  |LY|\le C b\left(\sqrt{X/\Lambda}
          +\omega(\Lambda^{-1/2}X^{-1/4}+\Lambda^{-1})\right).      \tag{10}
\]
Indeed (4), (2) and $1/\ell_X\le1/\sqrt{\ell_X}$ give $\int_X^N|j'|\le C(S/X^2+(\Lambda X\ell_X)^{-1/2})$. Averaging $j=\beta'-J_1$ over the last half bounds $j(N)$ by $C(S/N+(\Lambda N)^{-1/2})$. Now use $A a=j+w UY$. By (1) of \S\ref{p37}, $LY=b(\Omega^{l-i}\partial_s^i D y-\Omega^{l-i}\partial_s^i F)$, with first term controlled by (4). For $i\le l-1$ the weight $\Omega^{l-1-i}$ removes $\omega$ from the second term. For $i\le l-2$ with weight $\Omega^{l-2-i}$,
\[
 |LY|\le C b(S+\Lambda^{-1/2}X^{-1/4}),\qquad
                    |a|\le C S/X .                               \tag{11}
\]
Apply (2) to both derivatives in $D$ and integrate $j'$ using
$\int_X^N b(v)v^{-1/4}\,dv\le C/(X^{5/4}\ell_X)$ and $\sqrt\Lambda X^{1/4}\ell_X\ge c\Lambda$ for $X\ge R_0\ge1$. On fixed nonsingular intervals the bounds persist with changed constants if the source bound holds there. Restore $B_\xi$ throughout by linearity.

\subsection{A change of position preserving the contact form}\label{p39}
Adding a multiple of the phase derivative alone produces large quadratic errors after multiplication by $m$. Moving the evaluation point as well gives a cancellation in the slope equation.
Return from \S\ref{p37} and \S\ref{p38} to tangential variables, with $\nabla_*=e^{s/2}\nabla_p$, $D=\partial_s-e^s\Delta_p$. For $X\ge R_0$ outside the lift (supported in $X\le2$) we seek at normal point $T$
\[
              D\widetilde U=m(T)(\widetilde U_{TT}
                                   +\widetilde U^3-w(T)\widetilde U).
                                                                    \tag{1}
\]
A local change preserving the normal contact form avoids third derivatives. Its coefficients can be used in a tangential Fourier algebra.

On the core take the stationary angle $\theta$ as normal coordinate, with $h=1/A$ and $q=q(\theta)$ of \S\ref{p07}. For large $R_0$ and $X\ge R_0$, $\theta'=A-w\mathcal U_I U$ is bounded above and below by positive constants. For the stationary inverse $X=X(\theta)$ put
\[
 Z_0=q'X+q h,\qquad
 Z=Z_0-h^2 y(s,X,p),\qquad
 T=2q'Z-q Z_\theta,\quad H=q^3 Z+q' Z_\theta .
\]
Primes on $q$ refer to angle. Then
\[
 J=Z_{\theta\theta}+3q^2Z,\qquad
      T_\theta=H-qJ,\quad H_\theta=q'J,\qquad
              \widetilde U(s,T,p)=q/H .                            \tag{2}
\]
Stationary identities give $T=X,H=h$ at $y=0$. With only $H,T_\theta$ bounded away from zero we have
\[
 \widetilde U_T=q'/H^2,\quad
 \widetilde U_{TT}+\widetilde U^3=-J/(H^3T_\theta),\quad
          \partial_j\widetilde U|_T=-Z_j/H^2
\]
where $j$ is tangential or temporal and $Z_j$ is taken at fixed angle. Use $2q'^2+q^4=1$ and $q'T_j+q H_j=Z_j$. Applying $\partial_j|_T=\partial_j|_\theta-(T_j/T_\theta)\partial_\theta$ again gives
\[
 \begin{aligned}
 0={}&H T_\theta D Z
       +2T_\theta\nabla_*Z\cdot\nabla_* H
       +H\nabla_*T\cdot(\nabla_*Z_\theta-2\nabla_* Z H_\theta/H)\\
     &-m(T)\{J+w(T)q H^2T_\theta\}.
 \end{aligned}  \tag{3}
\]
All tangential derivatives here hold $\theta$ fixed. Divide by $-h^3 X_\theta$ and multiply by $m(X)/m(T)$ to obtain exact linear part $P y=(D-mL)y$. Indeed before normalization (3) equals $-H^3 T_\theta$ times the physical residual of (1) at $T$, and $\widetilde U$ has first variation $y$ at fixed $T$.

The variations $\eta=T-X$, $\delta h=H-h$ and $\delta J=J-J_0$ are linear. On $X\ge R_0$,
\[
 |\eta|\le C(|y|+|y'|),\quad
 |\delta h|\le C(|a|+X^{-2}(|y|+|y'|)),\quad
 |\delta J|\le C(|Ly|+X^{-2}(|y|+|y'|)),                           \tag{4}
\]
where $a=\delta I$ and primes on $y$ denote $X$ derivatives. At fixed angle $\delta h=-A^{-4}a+h_X\eta$ by physical first variation, with $h_X=O(X^{-2})$. The last brace in (3) varies by $-h^3 X_\theta Ly$ since the background solves the spatial equation. Apart from $\delta J$ the variation is $O(X^{-3}|\eta|+X^{-2}(|\delta h|+|\delta J|))$, giving (4) by absorption. These identities also bound the linear coefficients. At $N$, $y(N)=0$ implies $Z=Z_0$ and $T=N$, fixing the Dirichlet wall.

\paragraph*{The transition.}

Use the core change for $X\ge2R_0$ and $T=X,\ \widetilde U=U+y$ for $X\le R_0$. To interpolate on $R_0\le X\le2R_0$ by a generating function, treat $v=y'$ as a free variable. For the core change put
\[
                       Y=q/H-U(T),\qquad Q_1=q'/H^2-U'(T).
\]
In variables $X,y,v$ we have
\[
             dY-Q_1\,dT=(h^2/H^2)(dy-v\,dX).                      \tag{5}
\]
At fixed $X$ use $q'\,dT+q\,dH=-h^2 dy$. Along $y'=v$ the left side vanishes by (2) for arbitrary derivative of $v$. At zero jet $T=X$ and $Y=Q_1=0$. Linearization gives $Y=y+O_2$, $Q_1=v+O_2$, where $O_2$ denotes terms of order at least two in the jets. The latter expansion follows also by differentiating $Y$ along graphs, since $T'=1$ on the zero graph.

Solve locally for $v$ as a function of $X,y,Q_1$, and set
\[
 S=Y-Q_1(T-X),\qquad
        dS=(h^2/H^2)\,dy+(Q_1-(h^2/H^2)v)\,dX-(T-X)\,dQ_1 .
\]
Thus $S=y+O_2$. With $\chi(X)$ smooth, zero near the left endpoint and one near the right, set $S_c=y+\chi(X)(S-y)$. Solve $Q_1=v(S_c)_y+(S_c)_X$ implicitly, with linear part $Q_1=v$, and put
\[
             T=X-(S_c)_{Q_1},\qquad
       \widetilde U=U(T)+S_c-Q_1(S_c)_{Q_1}.
\]
This gives (5) with multiplier $(S_c)_y$, agreeing with both end formulas on open overlaps. Along a graph put $\mathcal T=\partial_X+v\partial_y+y''\partial_v$. Then $\widetilde U_T=U'(T)+Q_1$, $\widetilde U_{TT}=U''(T)+\mathcal T Q_1/\mathcal T T$ and $\partial_j\widetilde U|_T=(S_c)_y\partial_j y$. Apply $\partial_j|_X-(T_j/\mathcal T T)\mathcal T$ to the last identity for tangential second derivatives. Only jets through $y''$, first tangential derivatives of $y,y'$ and $Dy$ enter. Multiply the physical residual on the transition by $1+\chi_1(X)(H^3 T_\theta m(X)/(h^3 X_\theta m(T))-1)$, with $\chi_1$ rising smoothly from zero to one strictly inside the core overlap. This multiplier stays near one and matches the end normalizations, leaving linear part $P y$.

On the fixed transition all coefficients are analytic in small jets with uniform radii and bounds for large $K$, including fixed required $X$ derivatives. Throughout the core $m(X)/m(X+\eta)$ and $X^2 w(X+\eta)$ are bounded analytic functions of $\eta/X$ on a uniform disk. Indeed take complex increments $z/(1+x)$ in the entire primitive $d(x)=\int_x^\infty\sigma$. At zero the $z$ derivative of $Kd$ has size comparable to $X$, with relative change $O(|z|)$ by the Gaussian formula. Invert on a fixed small disk, extending evenly about $N$ as needed. On the transition the bounded-data equation for $U$ then gives a uniform analytic extension by integral contraction, and the implicit inversions have uniformly nonzero linear derivative at zero. Cutoffs need only smoothness since evaluated at the original $X$.

\subsection{A smooth exterior lift and the stationary fixed point}\label{p40}

Use \S\ref{p37}, \S\ref{p38} and \S\ref{p39} for the free focusing cubic heat equation with normal variable $r_{\rm ph}>0$, tangential variable $p\in\mathbb R^d$ or on a fixed flat torus, and zero Dirichlet trace at $r_{\rm ph}=0$. For real smooth $f$ of arbitrary size, compactly supported in $p$ with normal support in $0<a\le r_{\rm ph}\le B<\infty$, we construct the reference equation and prove fixed point estimates. We use a short physical time interval away from the singular initial source at the wall.

Normalize Fourier transforms so products become convolutions. On the Euclidean product a tangentially constant profile may be added. With $X,x,\ell_X,\Lambda,m,b,w$ as in \S\ref{p37}, the similarity profile is
\[
     W(s,x,p)=\sqrt t\,Y(t,\sqrt t x,p)=K\sigma(x)(\widetilde U(s,X,p)+g_*(s,X,p)),
                      \qquad t=e^s .
\]
Construct $\widetilde U$ from $U,y$ by \S\ref{p39}. Where the contact map applies, $X$ on the right denotes the transformed coordinate $T$. Fix large $R_0$ independently of $k$.

\paragraph*{The exterior lift for smooth data.}

Extend $f$ by zero to negative normal arguments, solve the physical equation briefly on the full product and cut the solution smoothly to zero within a short fixed positive-time subinterval of existence. Call the result $P$. Put $G=\chi(X)\sqrt t\,P(t,\sqrt t x,p)$, where $\chi$ is smooth with values in $[0,1]$, one for $0<X<1$ and zero for $X>2$. Set
\[
         g_*=G/(K\sigma),\qquad
       R_G=DG-G_{xx}-x G_x/2-G/2-G^3.
\]
Here $D=\partial_s-e^s\Delta_p$. The exact equation for $\widetilde U$ on this region is
\[
 D\widetilde U-m(\widetilde U''-w\widetilde U+\widetilde U^3)
       =m(3\widetilde U^2 g_*+3\widetilde U g_*^2)-R_G/(K\sigma).    \tag{1}
\]
The right side vanishes elsewhere. Use the change of \S\ref{p03} with unscaled tangential heat. Either sign of the background similarity profile $K\sigma(x)U(X)$ from \S\ref{pin} preserves the prescribed data.

For $0<X\le2$, $0\le j\le r=22$, the Fourier coefficients satisfy, with integrable envelope $C_\xi$ (summable on the torus) independent of $k$,
\[
 \left\|\omega^{r-j}\partial_s^j g_*\right\|_{\infty,2}
           \le C_\xi/(X\ell_X),\qquad
 \left\|\omega^{r-j}\partial_s^j(R_G/(K\sigma))\right\|_{\infty,2}
           \le C_\xi X .                                           \tag{2}
\]
The norm sums $L^\infty_s$ and $L^2_s$ at fixed $X$. On the short interval all fixed physical derivatives have Gaussian tails outside the initial compact support. Indeed the heat kernel bound with bounded cubic coefficient controls the solution. Induct on spatial derivatives using the differentiated equation with bounded leading coefficient. By induction and uniform derivative bounds, lower products are dominated by a constant times the heat evolution of a common bounded compact majorant, preserved up to constants by the semigroup identity. The equation gives time derivatives. Integration in $p$ gives arbitrary polynomial Fourier decay even with fixed polynomial weights in $r_{\rm ph}$. Similarity derivatives of $\sqrt t P$ thus cost at most
\[
          C_\xi \sqrt t\,(1+\sqrt t\,x)^{-3}
\]
on its time support, with another bounded factor $\sqrt t$ for one $x$ derivative. Substitution of $\sqrt t x$ gives $s$ norms $O(C_\xi/x)$, proving the first bound since $x^2\asymp\ell_X$, $K\sigma\asymp X x$. On $1\le X\le2$, cutoff derivatives in $x$ cost $O(x)$ and $O(x^2)$, yielding $O(C_\xi)$ after division in the second estimate. For $X<1$ only the time cutoff of $P$ contributes. It stays at positive time, so bounded initial support gives a Gaussian bound $C_\xi e^{-x^2/5}$ at large $x$ even with fixed derivatives and polynomial factors. Since $X\asymp K e^{-x^2/12}/x$, this suffices. Only finitely many derivatives enter (2), with more allowing any fixed polynomial frequency weights.

\paragraph*{Source space.}

Let $l=14$, $S=(1+\log\Lambda)/\Lambda$, $E_X=\Lambda^{-1/2}X^{-1/4}+\Lambda^{-1}$. At each frequency let $B_\xi$ be the least constant such that
\[
 \sqrt\Lambda H_\xi\le B_\xi,\qquad
    \omega^{l-i}|\partial_s^i F|\le B_\xi\,\omega E_X
                  \quad(X\ge R_0,\quad 0\le i\le l).               \tag{3}
\]
Use essential suprema and norm $\int B_\xi\,d\xi$, summing for discrete modes and a constant part. The resulting space is Banach by completeness of the time Sobolev, weighted sup and $L^1$ norms, or by summable differences. The stationary inverse has the bounds of \S\ref{p37} and \S\ref{p38} and is measurable in $\xi$ by its Borel formulas on finite expansions and passage to limits.

For $X<R_0$ use $\widetilde U=U+y$ in (1), and for $X\ge R_0$ the normalized map of \S\ref{p39}. With $P_0 y=(D-mL)y$ and $y=P_0^{-1}F$, moving all other terms to the right defines $\mathcal N(F)$. We show
\[
 \|\mathcal N(0)\|\le C_f,\qquad
 \|\mathcal N(F)-\mathcal N(\widehat F)\|\le
             o_{k\to\infty}(1)\|F-\widehat F\|                       \tag{4}
\]
on each fixed ball for sufficiently large $k$. Constants may depend on data, normal support, fixed transition and dimension.

Only the right side of (1) contributes to $\mathcal N(0)$. By (2), $\sqrt m\asymp X\sqrt{\ell_X}$ and $U=O(X)$ on $X\le2$, its $H_\xi$ is at most $C_\xi/\sqrt\Lambda$, enlarging the integrable envelope for convolutions. Indeed $\sqrt m\,U^2 g_*=O(C_\xi X^2/\sqrt{\ell_X})$, $\sqrt m\,U g_*^2=O(C_\xi/\ell_X^{3/2})$ and $\sqrt b R_G/(K\sigma)=O(C_\xi/\sqrt{\ell_X})$ in these norms. The source vanishes in the pointwise region of (3), proving the first bound in (4).
\paragraph*{Product bookkeeping.}

For $Z$ the order-$j$ pointwise bound controls
$\max_{i\le j}\omega^{j-i}|\partial_s^i Z|$. The high bound controls the corresponding sum at $r$ in $\mathcal H$ or the indicated unweighted norm. Suppress $B_\xi$ on each linear factor. Products of $n$ factors convolve the envelopes at cost $C^n$. By Leibniz and multinomial expansion of $\omega(\xi_1+\cdots+\xi_n)\le\sum\omega(\xi_i)$, allocated orders sum to at most the tested order. Put the sole factor exceeding half that order, or any factor if none does, in the higher norm. Distribution constants grow at most polynomially in $n$ for fixed $r$. Longitudinal weights use the same $X$ throughout each pointwise product.

In the low estimate one factor may lose $\omega$ at order $l$ as in (3). Use its lossless bound through $l-1$ unless it receives all $l$ orders. Then use
$\omega(\xi_i)\le\omega(\sum\xi_j)+\sum_{j\ne i}\omega(\xi_j)$
and in the second term assign one order to an undifferentiated factor, using the bounds below through at least order one.

Apply these multilinear bounds termwise to power series in finitely many small jets with uniformly exponentially bounded coefficients. Each extra undifferentiated small variable contributes $O(S)$ at low order. Differencing replaces one input by a difference at cost at most $n$. Hence the series converge on fixed balls for large $k$. Time derivatives and Fourier products may first be taken on partial sums, then in the indicated norms by these majorants.

\paragraph{Plain and transition regions.}

For $X<R_0$ the varying nonlinear terms are $m(3U y^2+y^3)$ and products of (1) containing $y$. In high estimates put one $y/X$ in $\|\cdot\|_0$ by (4) of \S\ref{p37} and bound other $y$ factors by $C S\sqrt X$ at low order, enlarging constants on this bounded region. The remaining terms carry $\sqrt m X$, giving Lipschitz coefficients $O(\sqrt\Lambda S)$ for the cubic and $o(1)$ for lift terms by (2). Indeed $\sqrt m X |U g_*|\le C_\xi/\sqrt\Lambda$ and $\sqrt m X g_*^2\le C_\xi/\Lambda^{3/2}$ in products. With a single $y$ any derivative allocation works since the lift has time sup bounds through all required orders.

On $R_0\le X\le2R_0$ set $\mathcal Y=(y,y')$. The jets $\mathcal Y,Ly$ have high unweighted norm $O(\Lambda^{-1/2})$ by \S\ref{p37} and pointwise size $O(S)$ through $l-2$ by \S\ref{p38}. At $l$, $\mathcal Y$ retains this bound and $Ly$ costs $C\omega\Lambda^{-3/2}$ by (10) of \S\ref{p38}. Using $y''=Ly-(3U^2-w)y$, spatial nonlinearities have degree at least two in these jets with coefficients bounded by $C^n\Lambda$ at degree $n$. Since $\sqrt b=O(\Lambda^{-1/2})$ here, the high Lipschitz bound relative to the input scale is $O(\sqrt\Lambda S)$ and the low cost $O(\Lambda S^2\omega)=o(\omega E_X)$.

By the contact formula the remaining transition terms are $Dy$ times a vanishing analytic jet coefficient or two $\nabla_*\mathcal Y$ factors times analytic coefficients. By (2),(4) of \S\ref{p37}, $Dy/\sqrt m,\nabla_*\mathcal Y$ have high $\mathcal H$ norms $O(\Lambda^{-1/2})$. Commutation with $D$ produces lower-order $d_\xi$ terms covered by (2) and one spare frequency power per lower index. Angular differentiation needs only one $\sqrt{d_\xi}$ by (4) and (2). At order $l-2$, $Dy$ and $\nabla_*\mathcal Y$ both cost $O(S)$ pointwise, and at $l$ they cost $O(\Lambda^{-1/2})$ and $O(\omega S)$ by (5) of \S\ref{p37} and (2) of \S\ref{p38}. This gives the same smallness.

\paragraph{Core.}

On $X\ge2R_0$ put $\mathcal C=(\eta/X,\delta h,\delta J)$ as in \S\ref{p39}. By (4) there and \S\ref{p37} these linear quantities have high unweighted norm $O(\Lambda^{-1/2})$. By (10)--(11) of \S\ref{p38} the pointwise bounds are
\[
 \begin{array}{c|c|c}
      & l-2\text{ or lower}& l\\ \hline
 \mathcal C & C S/X &
    C\left(S/X+(\Lambda X\ell_X)^{-1/2}
                      +b\sqrt{X/\Lambda}+b\omega E_X\right)\\
 Dy & C S & C\sqrt{X/\Lambda}\\
 \nabla_*\mathcal Y & C S & C\omega S .
 \end{array}                                                        \tag{5}
\]
At $l-1$ omit the last-column $\omega$ losses in rows one and three. In row one use $b\Lambda^{-1/2}X^{-1/4}\le C S/X$ in the lower column. Bounds for $Dy$ include differentiation of $d_\xi$ in the physical combination.

With the normalization of (3) in \S\ref{p39}, nonlinearities have uniformly analytic coefficients in these variables and take the forms
\[
         O(\ell_X)\,O(\mathcal C^2),\qquad
         O(\mathcal C)\,Dy,\qquad O(1)\,O((\nabla_*\mathcal Y)^2).
                                                                    \tag{6}
\]
Indeed $m(X)J$ is affine. Spatial nonlinearities come only from varying $X^2 w(T)$ and $H^2 T_\theta$, with $m(X)/X^2=O(\ell_X)$. Angular gradients are bounded linear combinations of $\nabla_*y,\nabla_* y'$ multiplied by functions of $\mathcal C$. The time factor is $-h^2 D y$ times such a function.

For the high norm of the first type in (6) put one $\mathcal C$ in unweighted $L^2$, leaving $C\sqrt b\,\ell_X S/X\le C\sqrt\Lambda S$. For the second type put high $Dy/\sqrt m$ in $\mathcal H$ since $\sqrt m |\mathcal C|_{\rm low}\le C\sqrt\Lambda S$, or high $\mathcal C$ in the unweighted norm with $\sqrt b S$ for the remaining factor. For the third type a high gradient has the preceding $\mathcal H$ bound and the other costs $O(S)$. A high coefficient uses the unweighted estimate. All lower orders needed are at most $r/2=11\le l-2$.

At low order use the last column of (5) for one factor and the first for all others. The first type costs at most a constant times
\[
    \ell_X(S/X)\left\{S/X+(\Lambda X\ell_X)^{-1/2}
                          +b\sqrt{X/\Lambda}+b\omega E_X\right\}
                                  =o(\omega E_X).
\]
Indeed the first two terms divided by $E_X$ cost at most $C\Lambda^{3/2}S^2+C\sqrt\Lambda S$. For the second type $S\sqrt{X/\Lambda}/X=o(E_X)$, and $S$ times the last-column bound for $\mathcal C$ is $o(\omega E_X)$. The last type costs $C\omega S^2=o(\omega E_X)$ since $\Lambda S^2\to0$, with high coefficients also covered by (5). Convolution now proves (4).
\paragraph*{The selected trajectory.}

Choose source radius $2(C_f+1)$, then $k$ sufficiently large. The spatial Jacobian is uniformly positive. At order zero (5) controls $\delta h,\delta J,\eta/X$, so (2) of \S\ref{p39} bounds $dT/dX$ below on the core. Small jets suffice on the transition. On the initial portion $T=X$ and at $N$ we have $T=N$. Thus the normal coordinate change is invertible. On the ball it suffices to have an absolutely continuous increasing bi-Lipschitz map of the fixed interval, with constants depending on $k$ and analytic formulas valid almost everywhere. By (4) contraction gives a real fixed point of $\mathcal N$ since all operations preserve Fourier conjugate symmetry.

This gives a weak solution on each compact positive physical time interval. For fixed $k$ the low orders give locally bounded first time and second tangential derivatives of $y$, first normal derivatives of $y$ and of its first time and tangential derivatives, and locally bounded $y''$ where the change applies. Use (1) of \S\ref{p37}, (1) of \S\ref{p38} for $F$ and the Fourier bounds. On the plain region away from $X=0$, $y''$ is locally integrable already, hence locally bounded by the fixed point equation (1) above. The estimates hold up to $N$ with one-sided traces. The first jet thus has a locally Lipschitz representative. The contact identity and Lipschitz inverse give the first derivative formulas by the chain rule, with locally bounded weak derivatives for the next differentiation. In particular at fixed output coordinate the tangential derivative is a multiplier times the tangential derivative of $y$, avoiding third normal derivatives. Thus the transformed equations hold weakly without interface measures. Heat smoothing gives the classical equation, up to the Dirichlet wall by odd reflection at positive times.

\subsection{A spatially varying transverse shift}\label{p41}
For spherical angular eigenfunctions the shift varies also in the normal variable. We extend the estimates before passing to spherical coordinates.
Keep $b=1/m,\ \mathcal A=mL,\ \ell_X,\Lambda,\mathcal H$ and time $s$ of \S\ref{p37}. Here $D=e^s\nu$ denotes a scalar shift. Replace $d_\xi$ by $d(s,X)=D(s)a(s,X)$ and the differential combination by $\partial_s+d$. Assume
\[
 c_0\le a\le C_0,\quad d_s\ge c_0 D,\quad
   |\partial_s^j d|\le C_j D,\quad
       |\partial_X\partial_s^j d|\le C_j D/X .
\]
The constants are uniform. Let $\lambda>0$, with $\lambda-1$ supported in $D\le C_*\Lambda$ and all required $s$ derivatives of $\lambda-1$ and $X\partial_X\lambda$ bounded by $C_j/\Lambda$. Take $\omega=1+\sqrt D$ or smooth equivalent weights. We keep the high estimates through order $r=22$ in the $\omega$ scale and the pointwise estimates through $l=14$ under their respective source hypotheses. The bounds (2),(4),(5) of \S\ref{p37} and (2),(9)--(11) of \S\ref{p38} hold for a common right inverse of
\[
                  (\partial_s+d-\lambda\mathcal A)y=F             \tag{1}
\]
under the corresponding source assumptions. Use $\partial_s+d$ throughout, including (4) of \S\ref{p37}. In (2) of \S\ref{p37} either $\mathcal A-d$ or $\lambda\mathcal A-d$ is allowed. Constants may depend on $C_*$ and the finite derivative counts. The scalar crossing formula no longer applies.

\paragraph*{High derivatives.}

First take $\lambda=1$. In finite Galerkin truncations in the stationary eigenbasis compress $d$ by orthogonal projection in $b$, retaining notation. For $G=\partial_s+\mathcal A-d$ on time-compact tests,
\[
        \|G z\|^2=\|z_s\|^2+\|(\mathcal A-d)z\|^2+
                     \langle z,d_s z\rangle .
\]
In $\mathcal H$ these terms control $\|\omega z\|^2$ by the stationary spectral gap at small $D$. Put $P=\partial_s-\mathcal A+d$. Obtain $y=G z$, $P y=F$ by representing
$\langle Gz,Gv\rangle=-\langle F,v\rangle$
on the completion in $\|Gv\|$. For $F$ with norm $H_\xi$ of \S\ref{p37},
\[
 \|\omega^{r-j+1}\partial_s^j y\|+
             \|\omega^{r-j+2}\partial_s^j z\|\le C H_\xi
                                      \qquad(0\le j\le r).         \tag{2}
\]
To test at level $j$ put $u=\partial_s^j y$, $v=\partial_s^j z$. Then
\[
 u=Gv-\sum_{i<j}\binom ji d^{(j-i)} \partial_s^i z,\qquad
 Pu=\partial_s^j F-\sum_{i<j}\binom ji d^{(j-i)}\partial_s^i y .
\]
Take $w=(1+D/M)^{(r-j+1)/2}$ with $M$ fixed large depending on derivative counts and $c_0,C_0$, so $|w'|/w\le\delta(1+\sqrt D)$ for arbitrarily small $\delta$. Truncate $w$ above if needed. By induction the first error sum times $w$ and second right side times $w/\omega$ have norms at most $C H_\xi$, since $d^{(l)}$ costs $C\omega^2$ and the preceding order has one spare weight. Use
\[
   \langle Pu,w^2 v\rangle
            =-\langle wu,w Gv\rangle-2\langle wu,w'v\rangle ,
   \qquad
   \|\omega w v\|\le C(\|wu\|+C H_\xi+\|w'v\|).
\]
Absorb for small $\delta$ and remove truncation to prove (2), starting with empty sums. To justify differentiation take smooth time-compact sources at fixed Galerkin dimension. The test norm controls the unweighted $s$ derivative and $D z$, with dimension-dependent constant by boundedness of truncated $\mathcal A$ and $d\ge c D$. Conversely these norms and $\|z\|$ give membership in the completion by time cutoffs and approximation. On this fixed graph space the translated variational equation depends smoothly in operator norm on small translations since every derivative of translated $d$ costs $O(D)$. Coercivity persists, so differentiating the bounded inverse gives distributional derivatives of $z$ in the graph space and of $y$ in $L^2$. Density now justifies the tests.

Use now
$\|\partial_s U\|^2+\|(\mathcal A-d)U\|^2=\|P U\|^2+\langle U,d_s U\rangle$
for $U=\omega^{r-j}\partial_s^j y$ with an equivalent smooth weight. By (2) and the equation the right side is bounded, first inserting time cutoffs with errors controlled by the $L^2$ bound on $U$. This proves the high estimate of \S\ref{p37}. Pass by weak compactness, testing on time-compact finite spectral sums since multiplication by $d$ is locally bounded in time for fixed $\nu$. Countable dense sets in the separable Hilbert spaces of sources and estimated quantities give a common weak operator subsequence, hence a linear choice. Extend by density. The local graph bound gives membership in the stationary normal domain almost everywhere in $s$.

On the support of $\lambda-1$ write $\mathcal A=(\mathcal A-d)+d$. The extra $\omega$ in (2) leaves at most $O_{C_*}(\sqrt\Lambda)$ for $d$ acting on $y$, so $(\lambda-1)\mathcal A y$ has $H_\xi$ norm at most $C_{C_*}\Lambda^{-1/2}H_\xi(F)$. Neumann inversion gives (1) with the high bounds. For (4) of \S\ref{p37} apply the elliptic proof of \S\ref{p16} with $\mathcal A y_j=(\mathcal A-d)y_j+d y_j$. Test the spatial equation against a tail cutoff times $b(1+D)y_j$. By (2) and the graph estimate this controls $(1+\sqrt D)y_j'$ and $\sqrt b\, D y_j=D y_j/\sqrt m$ in $\mathcal H$ there. In unweighted spatial integration the latter uses the positive term $\int b^2 D d |y_j|^2$ and $d\asymp D$, with cutoff derivatives costing $C\int b(1+D)|y_j|^2$. Since $b$ is bounded on the tail, the graph bound for $\partial_s y_j$ now gives control of $(\partial_s+d)y_j/\sqrt m$ there. In (6) of \S\ref{p16} pairing with $b d y_j$ costs $\|\sqrt D y_j\|_{\mathcal H}$ times these weighted value and slope bounds. Compact-region estimates and time Sobolev for (5) of \S\ref{p37} are unchanged.

\paragraph*{Low derivatives.}

Follow \S\ref{p38} with $Y=\Omega^{l-i}\partial_s^i y$, $\Omega=(1+D/M)^{1/2}$, enlarging $M$ so the logarithmic weight derivative is at most $d/4$. For $\mathcal D=\partial_s+d-(l-i)\partial_s\log\Omega$ and $\widetilde b=b/\lambda$ we have
\[
                LY=\widetilde b(\mathcal D Y-F_*).
\]
The effective source $F_*$ now includes terms
$\Omega^{l-i}\partial_s^j\lambda\,\mathcal A\partial_s^{i-j}y$, $1\le j\le i$. The spare high orders give (4) of \S\ref{p38} for the new combination and source, including the spatial derivative on $\mathcal D^j Y$ since $|\partial_X d^{(k)}|\le C_k D/X$. At top pointwise order the extra source terms cost at most
\[
 C\Lambda^{-1}
   \left(Z_i+D S_1+\Omega E_X\right),\qquad
 Z_i=\sup_{s,X\ge R}(|Y|+|Y'|),\qquad S_1=(1+\log\Lambda)/\Lambda,
\]
on $X\ge R$ by substitution from (1) at lower orders, induction in \S\ref{p38} and its (1). Only one derivative on $\lambda$ followed by a time derivative of $\partial_s^{i-1}y$ reaches order $i$. All other terms satisfy the source bound or involve lower orders with spare weights. Thus add $C Z_i/\Lambda$ to (3) of \S\ref{p38}.

In (5)--(6) of \S\ref{p38} replace $b$ by $\widetilde b$. Rewriting $U'\mathcal D Y$ as $I\mathcal D\beta+(U\mathcal D Y)'/3$ incurs error $C D |Y|/X$ from differentiating the shift. Since the shift varies inside $T=\int_N^X(J_1+J_2)$, estimate $\mathcal D_X T$ at position $X$ by integrating $\partial_s(J_1+J_2)$ and $(1+D)|J_1+J_2|$ separately in the notation of \S\ref{p38}. For the stationary $C_i$ terms the spare orders bound $|\partial_s^j Y|+(1+D)(|Y|+|Y'|)$ and the required first spatial or ordinary time derivatives by $C\sqrt{X/\Lambda}$. For force terms use an extra $s$ derivative or two powers of $\Omega$ in the high norm. Also $|\widetilde b_s|\le C\widetilde b$. This yields (7) of \S\ref{p38}, including $C b/\sqrt{\Lambda X}$ for the new error in $H_1$ by spare weights. Comparison for $B$ uses $\widetilde b\asymp b$, $d\asymp D$ and adds only $C Z_i(1+\log\Lambda)/\Lambda$, absorbed for large $\Lambda$. The zero-end trace test uses $\widetilde b$ with unchanged high bounds. Compactness gives (2) of \S\ref{p38}, and the same integration gives (10)--(11) of \S\ref{p38} using (1) for differentiated $\lambda$ terms as above.

\paragraph*{Removing the restriction on the size of the shift.}

A reference without projection in the remote past requires \emph{all} $\nu$. Drop the support condition relating $\lambda$ to $D$. In (2) of \S\ref{p37} retain only the graph entry $\lambda\mathcal A-d$, sufficient for every other estimate.

Divide (1) by $\lambda$ and compress $B=1/\lambda$, $D_1=B d$ separately in Galerkin approximation. Both are positive for positive shift, with $B\asymp1$, $D_1\asymp D$, $D_1'\ge c_2 D$ (take $D_1=0$ for zero shift), and positive-order $s$ derivatives bounded by $C_j/\Lambda,C_jD$ respectively. Put
\[
 P=B\partial_s-\mathcal A+D_1,\qquad
                 G=B\partial_s+B_s+\mathcal A-D_1 .
\]
For $(G-B_s)z$ the square identity with additional matrix weight $B^{-1}$ has terms
\[
          \langle z_s,B z_s\rangle+
          \|B^{-1/2}(\mathcal A-D_1)z\|^2+
                          \langle z,(D_1)_s z\rangle.
\]
No spatial commutation with $B$ enters. The gap at small $D$ absorbs $B_s z$. For $P$ the last sign reverses with no $B_s$ term. Use $y=Gz$, $Py=B F$, compressing the source after multiplication. In the weighted proof of (2) the commutators with $w$ acquire only the bounded factor $B$. Differentiating the first equation also requires
$\|\omega^{r-i+1}\partial_s^{i+1}z\|$ for $i<j$ with bounded coefficients and actual weight at most $\omega^{r-j+1}$. The derivative term in the square estimate for $G(w\partial_s^i z)$ gives these stronger bounds at preceding orders. In the second equation one derivative on $B$ times $\partial_s^j y$ costs at most $C_j/\Lambda$ times the current weighted norm of $u$, hence is absorbed. Other terms use lower orders. The primal square gives the graph estimate and passage to the limit controls $(\lambda\mathcal A-d)y_j$. The test space at fixed truncation is unchanged and one may again truncate weights first.

For spatial estimates use $\mathcal A Y=B(\lambda\mathcal A-d)Y+D_1Y$ in the limit, with $D_1\asymp D$ and bounded $B$. In (4) of \S\ref{p38} the graph bound and two spare powers of $\omega$ per $D$ control differentiated $\lambda$ terms of $F_*$ in $\mathcal H$. Tail bounds for $\omega y_j'$ and $(\partial_s+d)y_j/\sqrt m$ in (4) of \S\ref{p37} persist.

\section{Spherical coordinates and a distant artificial boundary}\label{sec12}
For the local addition in Proposition~\ref{addition}, measure $r=|x-x_c|-R_c$ outward from the source sphere $R_c=a/2$. The thin remainder lies at $r=L=2a$. We construct inverses out to $r=L_o$, with $L_o/L$ large and fixed, leaving a fixed margin for joining to the exterior solution in the original domain (\S\ref{glue}). In dimension one use the same normal formulas on two rays without angular terms.

\subsection{Products and analytic functions on the sphere}\label{p42}

Write $n_d=d$ for the dimension in Theorem~\ref{main}. For $n_d\ge2$, let $Q_l$ project orthogonally onto degree $l=0,1,\ldots$ on the unit sphere, with eigenvalue $\nu_l=l(l+n_d-2)$ of $-\Delta_{\mathbb S^{n_d-1}}$. Normalize surface measure to mass one. For fixed $b_0>n_d+3$ use the majorant norm
\[
              \sum_l (1+l)^{b_0}e^{\rho l}
                        \|Q_l f\|_{\mathcal X(L^2_{\rm ang})},     \tag{1}
\]
where $\mathcal X$ is any scalar normal/time norm of \S\ref{p40}, \S\ref{p47} or \S\ref{p57}. Take the angular Hilbert norm \emph{before} spatial or time suprema. The infinitesimal rotations $L_{ij}$ preserve degrees, have norm at most $\sqrt{\nu_l}$ on degree $l$, and satisfy $\Delta_{\mathbb S}=\sum_{i<j} L_{ij}^2$. The product rule thus expresses angular gradient contractions as sums over matching rotations.

Polar differentiation gives the eigenvalues on restrictions of homogeneous harmonic polynomials $H_j$. Successive Laplacians decompose polynomials into terms $|x|^{2i}H_j$, since $\Delta(|x|^{2i}H_j)=2i(2j+2i+n_d-2)|x|^{2i-2}H_j$ for $i>0$. Polynomial approximation gives completeness and distinct eigenvalues give orthogonality. By rotation invariance the sum of squares of an orthonormal basis at degree $l$ equals the dimension, at most $C(1+l)^{n_d-1}$ by counting monomials. Products of degrees $i,j$ have only degrees $|i-j|\le l\le i+j$ by decomposition and testing against a third factor. Taking the lower degree in the sup norm bounds each projected product in $L^2$ by $C(1+\min(i,j))^{(n_d-1)/2}$ times the two $L^2$ norms. By the choice of $b_0$, the weights in (1) absorb this factor and the $2\min(i,j)+1$ possible degrees. In the remaining variables take both sup norms or pair one with the corresponding integral norm. In the dual argument of \S\ref{p57}, transpose the degree-$i$ coupling from test degree $l$ to field degree $j$. The map from $j$ to $l$ has unchanged norm, so the same estimate applies with $i,j$ as inputs. Scaled test derivatives are bounded multipliers in a fixed band. The high powers in \S\ref{p40} are admissible since $1+\sqrt{\nu_l}\asymp1+l$ and $1+\sqrt{e^s\nu_l}$ satisfies both triangle inequalities up to uniform constants. For many factors first use the unshifted degree triangle inequality, giving at most exponential growth at fixed derivative count.

Tensor each scalar linear operator with the identity on its degree space. Sum squares over components in Hilbert and single-frequency high norms before summing derivative orders. For pointwise estimates in \S\ref{p38} test against arbitrary unit vectors at the evaluation point with a common majorant. For the localized bound in \S\ref{p47}, apply this argument in (4) of \S\ref{p47} before the $\ell^2$ time sum. For the unprojected adjoint in \S\ref{p49}, Parseval with these eigenvalues controls $\sqrt D\,h_X$ and $D h/\sqrt j$, since two rotation derivatives have norm at most $\nu_l$.

\paragraph*{Analytic parameters.}

At positive radius (1) permits a fixed bounded number of small complex rotations at a smaller radius by the exponential series and generator bounds. Conversely suppose a scalar or normally Hölder-valued function and all its real rotations extend uniformly under an ordered product of coordinate-plane rotations, one per plane in a common small complex polydisk. These parameters give local analytic coordinates near each real rotation on the complex orthogonal group by the inverse theorem, since the skew generators span its tangent space at the identity in the exponential chart. A word of $m$ rotations with parameters of size $\delta/m$ stays within $O(\delta)$ of the identity by the product bound. For small $\delta$, Cauchy therefore bounds the derivative word by $(m/\delta)^m$ times the uniform bound. Thus $\|\Delta_{\mathbb S}^j f\|_\infty\le C_0 (C j)^{2j}$, including the indicated normal derivatives and differences. Projection with $j=\lfloor c l\rfloor$, $c$ small, gives exponential decay, hence (1) at positive radius. Uniform weighted suprema suffice for families of scaled estimates. For interpolation in \S\ref{p56} take the minimum of the real decay bound and the exponential coefficient bound.

Section~\ref{p58} applies these estimates near a shell point and specifies the rescaled coordinates and metric.

\subsection{A radial phase determined by a linear equation}\label{p43}

With outward normal distance $r$, source radius $R_c>0$, physical radius $R_c+\iota r$, $\iota=1$, and reference sphere $r=L>0$, the equation in dimension $n_d\ge2$ reads
\[
 Y_t=Y_{rr}+b_1(r)Y_r+a_1(r)\Delta_{\mathbb S^{n_d-1}}Y+Y^3,\qquad
 b_1=(n_d-1)\iota/(R_c+\iota r),\quad a_1=(R_c+\iota r)^{-2}.
\]
Allow the inner wall to move within the actuator. Extend $b_1$ smoothly to compact support on the line, preserving it on a fixed larger interval $[-\delta_0,L_o+\delta_0]$ of regular physical coefficients. The radial phase $\Phi$ solves
\[
 \Phi_t=3\Phi_{rr}+b_1\Phi_r,\qquad
 \Phi(0,r)=\sqrt{12\pi}\,\mathbf1_{r<0},\qquad
 \Phi=d_0(\psi(t,r)/\sqrt t),\qquad d_0(x)=\int_x^\infty e^{-z^2/12}\,dz.
                                                                    \tag{1}
\]
The heat integral with bounded drift gives the bounded solution. Its derivative is strictly negative by positivity of the differentiated equation's fundamental solution, or by monotone smooth approximation and the strong maximum principle. Comparison with translated drift-free steps preserves both limits at infinity, defining $\psi$ globally.

\paragraph*{Estimates at the step and off it.}

For small $t$ on a compact interval inside $(-\delta_0,L_o+\delta_0)$,
\[
 \psi=r+t h_1(r)+O(t^2),\qquad
         h_1(r)=\int_0^1 b_1(\theta r)\,d\theta .                   \tag{2}
\]
Any fixed orders of $\partial_r,t\partial_t$ preserve the error, even on complex disks of radius $c t/(|r|+\sqrt t)$ about real centers. A relative error in $\Phi$ alone could displace the phase substantially.

The equation for $\psi$ is
\[
        \psi_t-3\psi_{rr}-b_1\psi_r+
                         \psi(\psi_r^2-1)/(2t)=0 .                 \tag{3}
\]
Substitute $\psi_J=r+\sum_{j=1}^J t^j h_j(r)$. At order $t^{j-1}$ the new coefficient enters as $(j+r\partial_r) h_j$. The operator has inverse $g\mapsto\int_0^1\theta^{j-1}g(\theta r)\,d\theta$ on smooth bounded functions. By the chain rule this preserves all bounds on $(1+|r|)^i\partial_r^i$. Each explicit $r$ in the recursion multiplies a term containing a differentiated coefficient, giving residual $O(t^J)$ with these bounds on the whole line. On the smaller compact interval the same recursion with analytic $b_1$ gives analyticity in a fixed complex neighborhood. For large $C_J$, $\psi_J\pm C_J t^{J+1}$ have opposite residual signs in (3). Applying $d_0$ after scaling brackets $\Phi$ by linear comparison. Indeed the initial steps agree almost everywhere. Start at $\varepsilon$ and let it decrease to zero. Conjugation by the exponential of a bounded primitive of $b_1/6$ reduces the drift to a bounded potential, so heat comparison gives a Gaussian majorant at fixed positive elapsed times. The bounded differences at $\varepsilon$ tend pointwise to zero off the origin, so their propagated values vanish in the limit. Thus $|\psi-\psi_J|\le C_J t^{J+1}$.

At $(t_*,r_*)$ scale space by $l=c t_*/(|r_*|+\sqrt{t_*})$ and time by $l^2$, with $c$ small. On a fixed scaled box including a small complex spatial enlargement, $|\psi_J-r|\le C t$ and these scales make the Gaussian in $d_0'$ comparable in modulus to $G_*=\exp(-r_*^2/(12t_*))$. On the real box $\Phi-d_0(\psi_J/\sqrt t)$ is bounded by $M=C_J G_* t_*^{J+1/2}$. Its scaled linear equation has spatially analytic coefficients and a spatially analytic source bounded by $M$ on the enlargement by (3) and $l^2\le C t_*$. To extend the solution bound to a smaller complex disk over the central time interval, bound spatial derivatives of order $i$ by $M (C i)^i$ on a smaller real box. On nested boxes of margins $h=c_0/i$ in space and $h^2$ in time use
\[
 \|v_x\|_{\rm inner}\le C(h^{-1}\|v\|_{\rm outer}
                       +h\|v_t-3v_{xx}-b_2 v_x\|_{\rm outer})
\]
for bounded scaled drift $b_2$, by scaling the interior heat gradient estimate or by heat integration and absorption on small boxes. At step $i'<i$ the order-$j$ drift commutator contains the field derivative of order $i'-j+1$. Cauchy's coefficient bounds $(C j)^j$ and $\binom{i'}j j!\le i^j$ make their sum geometric relative to $M(C_1 i)^{i'+1}$ for large $C_1$. Source derivatives obey the same majorant. Taylor expansion proves the extension. For any fixed finite orders, time derivatives follow on fixed smaller disks by the equation, using spatial derivatives, explicit scaled coefficient derivatives and lower time derivatives of the source.

Invert $d_0$ near $\psi_J/\sqrt t$ on a smaller disk. Its derivative with respect to unscaled $\psi$ has magnitude comparable to $G_*/\sqrt{t_*}$ with small relative variation on disks of sufficiently small radius proportional to $l$. Hence $\psi-\psi_J=O_J(t_*^{J+1})$ there for $J\ge1$. Spatial Cauchy estimates and (3), or differentiated inversion, lose only fixed powers of $t_*^{-1}$ per order. Choosing $J$ above these losses proves (2) with the stated derivative bounds.

\paragraph*{Coordinates and coefficients.}

Write $G=-\Phi_r$, $X=K\Phi$, and use
\[
         \hat t=t L^2/\psi(t,L)^2,\qquad s=\log\hat t,\qquad
         \tau=M_0(s-s_*),\qquad Y=K G v .
\]
Keep $s_*=\log(L^2/\beta_*^2)$ and $M_0=\Lambda/3$ from \S\ref{p11}. Thus $X=d(\tau)=K d_0(\psi(t,L_o)/\sqrt t)$ at $r=L_o$ and $X=N$ at the moving wall $\psi=0$, $r=O(t)$. With $m=K^2 e^{-x^2/6}$, $x=\psi/\sqrt t$ and $w$ as in \S\ref{p37} (equivalently \S\ref{p11}), the normalized equation is
\[
          v_s=\lambda m(v''+v^3-wv)-V_1 v+
                                   \hat t\,a\,\Delta_{\mathbb S^{n_d-1}}v,
 \quad \lambda=\frac{dt}{ds}\frac{\psi_r^2}{t},\qquad
                  a=\frac{dt/ds}{\hat t}a_1(r).                    \tag{4}
\]
Here $v_s$ denotes differentiation, and $v_b$ in \S\ref{p51} denotes the forced scalar branch. The relation $X_t=3 X_{rr}+b_1 X_r$ cancels the cross derivative. Since $G_t-G_{rr}-b_1G_r=2G_{rr}+b_1'G$ and $G=t^{-1/2}\psi_r e^{-\psi^2/(12t)}$,
\[
      V_1=\frac{dt}{ds}
       \left(-\frac{\psi\psi_{rr}}{t}
                   +2\frac{\psi_{rrr}}{\psi_r}+b_1'\right).
\]
The Gaussian second derivative supplies $\lambda m w$ and the mixed derivative yields the displayed coefficient. Throughout the physical range
\[
 \begin{aligned}
 |\lambda-1|+|V_1|&\le C\hat t,\qquad a\asymp1,\qquad
       \partial_s\log(\hat t\,a/\lambda)\ge c_*>0,\\
           |\partial_X a|&\le C\sqrt{\hat t/\ell_X}/X .
 \end{aligned}                                                         \tag{5}
\]
For the logarithmic bound use $r_s=r/2+O(t)$ at fixed $X$ and
$1-\iota r/(R_c+\iota r)=R_c/(R_c+\iota r)>0$. This also gives a positive lower bound for $\partial_s\log(\hat t a)$. The first and last estimates persist under any fixed number of $s$ derivatives at fixed $X$, applied to $\lambda-1$ or, for positive orders, to $\lambda$. All bounded coefficients admit order-$i$ spatial bounds with factor $X^{-i}$. Indeed on $|\Delta X|\le c X$ the inverse Gaussian estimate of \S\ref{p39} gives $|\Delta x|\le Cc/(1+x)$, keeping $\psi$ in the analytic neighborhood of (2). Cauchy gives the stated factors, with an extra $\sqrt{\hat t/\ell_X}$ at every positive order for $a$. Bounds are uniform as $s\to-\infty$ and cover the small extension beyond the fixed time endpoint.

\subsection{The moving endpoint and analytic regularity of the ordinary evolution}\label{p44}

No symmetry is needed near the boundary of the smooth bounded domain $\Omega$. For $R_c>0$, $r=|x-x_c|-R_c$ and front length $L>0$, choose $L_o/L$ any sufficiently large fixed ratio depending only on dimension, with the closed ball of radius $R_c+L_o$ inside $\Omega$ by a positive margin. Retime as in \S\ref{p43} using \emph{$L$} for $t_*$, and truncate at $r=L_o$. Take $S=0$, $\tau\le0$. Tests and corrections vanish at the truncation, where the approximate state has free trace.

\paragraph*{Ray estimates.}

For $t\le t(0)$ the wall $X$ at $L_o$ moves right, remaining exponentially close to zero and below every contact and weight transition. The single Gaussian estimates, particularly \S\ref{p53}, apply. For $p_k$ the position map is the identity and uniform convergence of the left endpoint to zero preserves the small-end spectral gap. The moving trace in the square has favorable sign. At the wall $x=\psi(t,L_o)/\sqrt t$ has $(\log x)_s=-1/2+O(t)$ and bounded higher log derivatives. Thus $\tau$ derivatives of $\log X$ are $O_i(\ell_X/\Lambda)$, sufficient on boxes of duration $c\Lambda/\ell_X$. The full regular interval satisfies (5) of \S\ref{p43}. After short preliminary smoothing, use the ordinary free solution $P$ in $\Omega$ on the shell and a margin for the lift in \S\ref{p45}. Extend the equation as in \S\ref{p45}, cutting off beyond $L_o$. Initial data may be nonzero near the source sphere. Since the lift vanishes for $X>2$, only smooth bounded derivatives on a slightly enlarged regular annulus at nonnegative $r$ are needed. There the angular analytic norms of \S\ref{p42} hold even without rotational symmetry.

On a compact positive-time interval after smoothing, fix a closed interior annulus and an interior spatial cutoff equal to one near it. Multiply small rotation angles about $x_c$ by this smooth cutoff and a smooth time factor zero on an initial interval and one on the required interval. For real angles these maps are diffeomorphisms equal to the identity initially and near the boundary. Matrix exponentiation and inversion near identity give analytic parameter dependence of the pulled-back heat coefficients in parabolic Hölder norm. At zero angles the linearization about $P$ with zero initial and Dirichlet data is invertible from $C^{2+\alpha}_{\rm par}$ to compatible $C^\alpha_{\rm par}$ forcing by the heat estimate with smooth bounded potential. Restricting sources and perturbations to vanish on the initial interval ensures corner compatibility. Move small coefficient changes and quadratic and cubic terms to the right. The inverse and Hölder product bound give a contraction even for small complex parameters. Uniform iteration gives analytic dependence and real uniqueness identifies the pullback. Higher Schauder norms or degree interpolation in \S\ref{p42} give the required finite derivatives on a smaller annulus.

\subsection{The reference field with radial coefficients}\label{p45}

Use $P_{\rm ph}=P$ of \S\ref{p44} on a slightly larger closed shell than $0\le r\le L_o$. Let $z_f$ be the input $y$ of the stationary contact chart in \S\ref{p39} for the reference solution with the ordinary lift removed. In the plain region it is the unlifted normalized height minus $p_k$. Set $\epsilon=(1+\log\Lambda)/\Lambda$ and fix terminal fast time $S$, allowing a fixed enlargement.
\paragraph*{Extensions for the reference only.}

The stationary fixed point needs (4) of \S\ref{p43} extended to $0<X<N$ and all $s$. Put $s_f=s_*+(S+2)/M_0$. For $s<s_f+\delta$ with fixed small $\delta>0$, the Gaussian ratio gives $r<L+\delta_0/2$ for $X\ge a_0$, reducing $\delta$ if necessary. Choose $a_0>0$ small enough for the plain region independently of $k$. Below $a_0$ analyticity in $X$ is unnecessary. In $a,\lambda,V_1$ smoothly clip $r$ above $L_o+\delta_0/2$ to a constant below $L_o+\delta_0$, with concave clipping satisfying $0\le{\rm clip}'\le1$ and $r\cdot{\rm clip}'(r)\le{\rm clip}(r)$. Freeze the formulas spatially beyond the clipping, so inversion uses only bounded radii with bounded $s$ derivatives. The logarithmic derivative calculation in \S\ref{p43} then preserves (5) and the derivative bounds. In $a,\lambda$ replace $s$ by a smooth function equal to $s$ through $s_f$, with derivative in $[0,1]$ and constant after a fixed increment smaller than $\delta$. Keeping the explicit $e^s$ in the shift preserves the positive lower bound for $(e^s a)_s/(e^s a)$ and uniform smallness of $\lambda-1$ and its derivatives. Cut off other sources and nonlinearities smoothly past $s_f$ within this enlargement with fixed derivative bounds. Only the linear inverse extends to all later times.

Use $g_*=\chi(X) P_{\rm ph}/(K G)$ with $G=-\Phi_r$ of \S\ref{p43} and $\chi$ of \S\ref{p40} supported below $X=2$. For $r>L_o$ extend $P_{\rm ph}$ by reflections with fixed dilations and coefficients matching the required finite jets by a Vandermonde system. Cut off before $L_o+\delta_0/2$. This preserves angular analyticity. \emph{Extend the equation for the unlifted field}, retaining only the commutator with $\chi$ and the cutoff cubic difference as lift errors. The extension's equation error never enters the source on $X<d$. In the physical domain the ordinary solution satisfies the true equation, giving exactly the required residual and the prescribed physical lift with free trace at $L_o$.

For (2) of \S\ref{p40} use $K G\asymp X\sqrt{\ell_X}/\sqrt t$ on $X\le2$ and $\sqrt t\le C/\sqrt{\ell_X}$ on the support $|r|\le C$. Fixed $s$ derivatives at fixed $X$ of the smooth physical factor share an angular majorant since $r$ has bounded $s$ derivatives and $t_s=O(t)$. Use
$\|\sqrt t\,\mathbf1_{t\le C/\ell_X}\|_{L^2_s}\le C/\sqrt{\ell_X}$. On $1\le X\le2$ the physical commutator costs $C(1+\ell_X/t)$ in these majorants since $|\partial_r X|\le C X\sqrt{\ell_X/t}$. Multiplying by $(dt/ds)/(K G)$ gives bounded sup and $L^2_s$ norms, also for the required fixed derivatives. Decrease the angular radius as in \S\ref{p42} to absorb fixed polynomial factors. Bounds are independent of the finite physical maximum of $x=\psi/\sqrt t$ at each time.

\paragraph*{Fixed point with curved coefficients.}

Apply \S\ref{p41} at all frequencies, replacing $m$ by $\lambda m$ in the normalization of \S\ref{p39}. In $s$ units combine source space (3) of \S\ref{p40} with angular norm (1) of \S\ref{p42}. The combined derivative uses $d=e^s\nu_l a(s,X)$ on degree $l$. At chart position $T$ both the quadratic gradient terms in (3) of \S\ref{p39}, summed over rotations, and the linear angular term use $e^s a(s,T)$ without spatial differentiation of this coefficient. The linear operator with variable shift and mobility is (1) of \S\ref{p41} with $V_1$ treated on the right.

For (4) of \S\ref{p40}, the unweighted normal norm, both pointwise columns in (5) of \S\ref{p40} and high product estimates persist by \S\ref{p41}. On $X\ge2R_0$ the coefficients at $T$ are analytic in $\eta/X=(T-X)/X$ with bounded coefficients and fixed $s$ derivatives by \S\ref{p43}. On the fixed transition use unscaled displacement. Mobility normalization preserves affinity in $J$, hence the first two types in (6) of \S\ref{p40} up to bounded analytic factors. The gradient product gains bounded $a$. Two terms remain.

\par\smallskip\noindent\(\bullet\)\enspace On the time support $V_1$ and fixed scaled derivatives cost $C\hat t\le C/\Lambda$. At zero input $V_1 U$ has normal Hilbert norm $O(\hat t/\sqrt\Lambda)$ since the zero trace estimate, $\int_1^N b\le C/\Lambda$ and boundedness of the stationary profile give $\int b U^2\le C/\Lambda$. This yields time $L^2$ and lower pointwise bounds (3) of \S\ref{p40}. On the normalized core $V_1$ multiplies bounded analytic functions of $\mathcal C$. Use the variations' unweighted high norms and low columns for differentiated terms, full jets on the compact transition and a small multiple of the Hilbert norm in the plain region. The inhomogeneous cost stays bounded and the Lipschitz constant tends to zero.
\par\smallskip\noindent\(\bullet\)\enspace On the core $a(s,T)-a(s,X)$ equals $\sqrt{\hat t/\ell_X}\,\eta/X$ times a bounded analytic function of the small variables, also for fixed $s$ derivatives. It multiplies $e^s\Delta_{\mathbb S} y$ up to bounded chart factors. For high orders on the angular factor, the extension of (4) of \S\ref{p37} gives its high Hilbert norm with divisor $\sqrt m$. The remaining factor times $\sqrt m$ is bounded by $C\sqrt{\hat t}\epsilon$ by the first column in (5) of \S\ref{p40}. For high orders on the coefficient use the unweighted high norm of the jets in $\mathcal C$ and $e^s\Delta_{\mathbb S} y=O(\epsilon)$ at lower orders up to half the test count. For the upper pointwise column on the angular factor use the same spare-order bound $O(\sqrt{X/\Lambda})$ as for the combined derivative, multiplied by $C\sqrt{\hat t/\ell_X}\epsilon/X$, giving $o(E_X)$ with $E_X$ of \S\ref{p40}. For that column on the coefficient use the $\mathcal C\,D y$ estimate there with an extra bounded factor. On the fixed transition $\sqrt m=O(\sqrt\Lambda)$ while the displacement coefficient gains $O(1/\Lambda)$. In the plain region this term vanishes. Take angular gradients before multiplication by bounded coefficients and use the rotation algebra of \S\ref{p42} with its frequency weights.

At fixed chart angle, multiplication by $a(s,X)$ leaves the angular coefficients of the change undifferentiated. At the undisplaced position keep $\partial_s+d$ together in the high norm. The lift obeys the flat estimates by construction and boundedness of $\lambda$. The same contraction on a fixed ball yields a reference graph solving the unlifted radial equation exactly with the prescribed lift through $s_f$ on the physical ray. For $X<a_0$ one has $|z_f|+X|(z_f)_X|\le C\epsilon X^{1.8}$. The barrier and rescaled gradient bound (3) of \S\ref{p48} use the vanishing commutator, small lift bounds, strictly negative leading potential and bounded coefficient variations (5) of \S\ref{p43}. The new source $V_1 U$ is $O(\Lambda^{-1}X^{1.9})$ in $s$ units. Indeed $C X^{1.9}$ is a stationary barrier near zero since $X^2(w_k-p_k^2)\ge1.8$ by \S\ref{p12}, $1.9(1.9-1)<1.8$, and $p_k$ vanishes at the endpoint.

In particular $|z_f|+|(z_f)_X|\le C\epsilon$ on the tail. Estimates (1)--(2) of \S\ref{p48} persist. For the variation of $J$ and its first derivative the normalized normal forcing at $T$ gains $V_1/M_0=O(\Lambda^{-2})$ and terms with $\lambda-1=O(\Lambda^{-1})$ multiplying the flat normalized terms. Solving for the angular second derivative bounds these additions by $C\epsilon/j$, also after one spatial differentiation by (5) of \S\ref{p43}. The stationary spatial bracket cancels the large mobility term exactly. The same spare orders supply the required $s$ and angular derivatives. Only subsequent corrections have prescribed zero trace at the moving endpoint.

\section{Evolution on the shrinking normal interval}\label{sec13}
On $\tau\le S$ allow the scalar profile to vary. Corrections vanish at the physical inner and outer endpoints $X=N$ and $X=d(\tau)$, respectively, with free terminal trace. The lifted field may be nonzero at the outer endpoint.

Begin in the flat variables of \S\ref{p11}. Passing from $s$ to $\tau$ divides the generator and transverse shift by $M_0$ and multiplies the spatial density by $M_0$, giving $b=1/j$, $j=m/M_0$. Fix $S$ independently of $k$, allowing fixed upper margins before restriction. In \S\ref{p61} we start with $p_k$, invert first at an approximate scalar profile $v_0$, then with angular dependence at its correction $v_b$. We state the hypotheses here and verify them in \S\ref{p61}.

\paragraph*{Scalar hypotheses.}

First take a smooth unforced comparison $v$, $W=v_\tau$, as in (1) of \S\ref{p11}, continued oddly at $N$. This includes $v=p_k$. On $X\ge A$ set $b_v=e^{7\tau}X^{-21/20}$ and assume
\[
 |v-p_k|+|W|\le C_S b_v,\qquad
 |A_v-A_{p_k}|\le C_S b_v\Lambda/(X\ell)
\]
with the fixed spatial and microscopic Hölder bounds used below. Here $A_v=(2v_X^2+v^4)^{1/4}$ and the lifted angles agree at $N$. On compact intervals off zero assume $O(e^{7\tau})$ for the difference and its derivatives. Near zero assume
\[
    |v-p_k|\le C_S\min(X^{1.9},e^{7\tau}X^{-0.7}).
\]
With a prescribed residual, subtract it from $W$ in the normal force and subtract its differential in graph coordinates. Use the size and regularity hypotheses of \S\ref{p61}, with the weaker exponents of \S\ref{p51} and \S\ref{p52} for $v_b$. The unforced estimates require no existence assertion for a new scalar trajectory.

\subsection{The adjoint square with a free terminal value}\label{p46}

On the moving interval of \S\ref{p11} through fixed $\tau=S$ write
\[
    b=1/j,\quad \mathcal A_v=j(\partial_{XX}+3v^2-w),\quad
    \mathcal A_0=j(\partial_{XX}+3p_k^2-w),\qquad
    D=\nu e^s/M_0,\qquad 0\le\nu<\infty .
\]
Use $b\,dX\,d\tau$ unless specified. The estimate below is uniform for large $k$, all $\nu$ and all constants $c\ge0$. Take smooth time-compact Dirichlet tests $h$ up to both endpoints with $h(S)=0$. Put
$G=h_\tau+(\mathcal A_v-D-c)h$. Then
\[
 \|h_\tau\|+\|(\mathcal A_v-D-c)h\|
     +\|\sqrt{D/M_0}\,h\|+
        \|h/(1+S-\tau)\|\le C_S\|G\|.                            \tag{1}
\]
Complex tests follow by components from real ones. The last weight gives a uniform inverse for sources on bounded fast time intervals as specified below. The key gain comes from the \emph{derivative} of a phase change.

\paragraph*{Aligning the oscillators.}

Fix $p=21/20$ and $A$ sufficiently large depending on $S$ with $d\le A/4$. On $X\ge A$ define $T_0$ by
\[
               \theta_v(\tau,T_0)=\theta_{p_k}(X).
\]
The lifts agree at $N$. Both spatial angle derivatives tend uniformly to one at large positions by the scalar hypotheses and angle equations, allowing inversion from $N$. We have
\[
 \begin{aligned}
 |T_0-X|+|(T_0)_\tau|&\le C_S e^{7\tau}X^{-p},\\
 |(T_0)_X-1|+|(T_0)_{XX}|+
             |v(\tau,T_0)-p_k(X)|
       &\le C_S e^{7\tau}X^{-1-p}\Lambda/\ell .
 \end{aligned}  \tag{2}
\]
The scalar difference bound and smooth angle chart give the first line, using $W,W_X$ for time differentiation. At equal positions the amplitude hypothesis gives the second-line rate. Matching angles adds only the displacement times the stationary amplitude derivative $O(X^{-2})$ from the oscillator equations, yielding the value estimate. In $\theta_v'$ the correction to $A_v$ is a smooth bounded factor on the annulus times $w v+W/j$. At matched positions its difference from the stationary correction has the same rate since $w=O(X^{-2})$ with successive derivative gains and $1/j=O(\Lambda/(\ell X^2))$. Differentiating the matching identity gives the $T_0$ derivative estimate. Differentiate again using $A_v'=v_X(wv+W/j)/A_v^3$, the matched bounds and the $W_X$ estimate.

Cut $T_0-X$ smoothly to zero across $[A,2A]$ at scale $A$, obtaining a diffeomorphism $T$ with the same derivative bounds and value error $C_{S,A}e^{7\tau}$ on the splice. For $H=h(\tau,T)$ pull back the \emph{equation} without a Jacobian and compare with
\[
          H_\tau+(\mathcal A_0-D-c)H .
\]
The mobility estimates give uniform equivalence of the $b$ norms. The error $\mathcal E H$ satisfies
\[
 |\mathcal E H|
 \le C_{S,A} e^{7\tau}|H|
   + C_S e^{7\tau}\mathbf1_{X\ge A} X^{1-p}(|H''|+|H'|).          \tag{3}
\]
The second derivative coefficient $j(T)/T_X^2-j(X)$ satisfies (3) by (2) and $|j'|\le Cj/X$. The drift is $-T_\tau/T_X-j(T)T_{XX}/T_X^3$. For the potential on $X\ge2A$ multiply the second-line difference of (2) by $j$. On $X\le A$ the coordinates agree and the small-end hypothesis gives $j|v^2-p_k^2|\le C_{S,A} e^{7\tau}$ down to the wall. The shift is unchanged.

At fixed time, for every scalar $P\ge0$ and uniformly in large $A$,
\[
    \|H''\|_{b,X\ge A}+\|H'\|_{b,X\ge A}
          \le C\|H\|_b+\frac{C}{\inf_{X\ge A/2} j}
                               \|(\mathcal A_0-P)H\|_b .          \tag{4}
\]
Put $g=H''-P b H=b(\mathcal A_0-P)H-(3p_k^2-w)H$. Testing against a cutoff times $b H$ bounds $\int_{X\ge 2A/3} b(|H'|^2+P b|H|^2)$ by $C(\|g\|_{b,X\ge A/2}^2+\|H\|_b^2)$ since $|b'|\le C b/X$. Now test with $\chi^2 P b^2 H$, $\chi$ rising on $[2A/3,A]$. After integration by parts, multiplier derivatives cost half of $\int\chi^2 P b^2|H'|^2$ plus $C\int_{X\ge 2A/3}P b^2|H|^2$. Cauchy's inequality absorbs half of $\int\chi^2 P^2 b^3|H|^2$. This bounds $P b H$, hence $H''$, without differentiating any transverse frequency.

Fix $A$ large. Since $\inf_{X\ge A/2} j\ge c_1 A^2$ for $k$ large at fixed $A$, (3)--(4) give on each slice
\[
          \|\mathcal E H\|_b\le \tfrac14\|(\mathcal A_0-P)H\|_b
                           +C_S e^{7\tau}\|H\|_b                 \tag{5}
\]
for all $P\ge0$, allowing dependence on the splice. The error $\mathcal E$ contains no time derivative.

\paragraph*{Time and moving endpoint.}

Set $q=B e^{7\tau}$, $P=D+c+q$ and $H=e^{-q/7} Z$. Dividing the pulled-back expression by $e^{-q/7}$ gives
\[
               Z_\tau+(\mathcal A_0-P)Z+\mathcal E Z .
\]
The weight and reciprocal are bounded for fixed $B,S$. Since $\mathcal A_0$ is time-independent,
\[
 \|Z_\tau+(\mathcal A_0-P)Z\|^2
 =\|Z_\tau\|^2+\|(\mathcal A_0-P)Z\|^2+
        \|\sqrt{D/M_0+7q}\, Z\|^2
                +\int d'(\tau)|Z_X(\tau,d(\tau))|^2\,d\tau .     \tag{6}
\]
The wall term is favorable since $Z_\tau=-d' Z_X$ there and differentiation of the gradient integral subtracts $d' Z_X^2$. The test conditions eliminate both time endpoints. Choose $B$ large enough to bound the second term of (5) by $\|\sqrt{7q}\,Z\|_b/4$ on each slice. Absorbing (5) controls the right side of (6), hence $q Z$ since $q$ is bounded. Extend $H$ by zero past the moving endpoint without a jump. Hardy's inequality from the terminal trace at each fixed position gives $\|H/(1+S-\tau)\|\le 2\|H_\tau\|$. Use (2), (4) and the bound on $e^{7\tau}H$ to recover $h_\tau$, then the equation for the remaining term of (1).

\paragraph*{Consequence.}

If $(1+S-\tau)e^{-c\tau}f$ belongs to this Hilbert space, there is a linear choice of weak Dirichlet solution of
\[
           y_\tau=(\mathcal A_v-D)y+f,\qquad
     \|e^{-c\tau}y\|\le C_S\|(1+S-\tau)e^{-c\tau} f\| .           \tag{7}
\]
By (1) extend $G\mapsto-\langle e^{-c\tau}f,h\rangle$ continuously to the range closure and by zero on its orthogonal complement. Represent it by $e^{-c\tau}y$. The test class specifies weak Dirichlet data and leaves the terminal trace of $y$ free. For smooth sources on compact time intervals, straighten the wall and apply parabolic regularity and transposition. Starting at almost every earlier slice with its $L^2$ value, solve the ordinary Dirichlet problem. Testing the difference against backward solutions with zero terminal data identifies the representatives. On a transverse torus Fourier summation gives (7) in every fixed transverse Sobolev norm by uniformity.

\subsection{A localized inverse and the cost of a time moment}\label{p47}

In \S\ref{p46} fix $S$ and $0\le\nu\le C_0\Lambda^2$, so $0\le D(\tau)\le C$ through any fixed enlargement of the ray. Fix
\[
   c=6.6,\qquad m=1.03,\qquad \sigma=1.8,\qquad \delta_*=0.8 .
\]
In particular $3m(m+1)<c$, $c<7$ and $3(\sigma+\delta_*)>7$. Put
\[
 B(\tau,X)=
 \begin{cases}
   \min(X^\sigma,e^{c\tau}X^{-\delta_*}) & X\le1,\\
   e^{c\tau}X^{-m} & X>1 .
 \end{cases}
\]
On fixed intermediate intervals $B\asymp e^{c\tau}$ throughout the ray. Fix $a>0$ small enough that $X^2(w-3v^2)>1.8$ on $X\le4a$. Consider
\[
                 y_\tau=(\mathcal A_v-D)y+f                       \tag{1}
\]
with zero Dirichlet trace. On unit time intervals ending at $S-n$, $n=0,1,\ldots$, use the following bounds.

\par\smallskip\noindent\(\bullet\)\enspace Require $|f|\le F_n B$ for $X\ge a$ and $|f|\le F_n B\,\ell/\Lambda$ below $a$, where bounded measurable forcing with this weight suffices. For $X\ge a$ require unit parabolic $C^\alpha$ norm at most $C F_n B$, $0<\alpha<1$. Use spatial radius one and time speed $j(X)$ above fixed large $A$. On $a\le X\le A$ use equivalent ordinary units with constants depending on $a,A$. This regularity is only needed on a fixed enlargement of the derivative region below. Use continuous extension to the moving wall where applicable and odd extension at $N$.
\par\smallskip\noindent\(\bullet\)\enspace Require $|y|\le Y_n B$ everywhere, including up to the moving wall. For $X\ge a$ use also the unit $C^\alpha$ bound $Y_n B$ for $y$ in the interior. Require derivative estimates only at $X\ge2a$ with fixed small clearance from the moving wall, allowing odd extension at $N$. The unit $C^\alpha$ bounds there are $Y_n B$ for $y_X,y_{XX}$ and $Y_n B(1+\sqrt j)$ for $y_\tau$.

Take local suprema on overlapping pieces, for example including neighboring unit intervals within the ray. Finite overlap gives equivalent norms. For $\|F\|=(\sum F_n^2)^{1/2}$ and similarly $Y$, a single linear choice gives
\[
          \|Y\|\le C\sqrt\Lambda\|F\|,\qquad
          \|Y\|\le C\|(1+n)F_n\|_{\ell^2}.                        \tag{2}
\]
These bounds hold per Fourier mode, without loss for any fixed number of multipliers $\sqrt{e^s/M_0}\,\xi$ in this band.

\paragraph*{Two dual estimates.}

In \S\ref{p46}, for this fixed $c$ we also have
\[
                          \|h\|\le C\sqrt\Lambda\|G\| .            \tag{3}
\]
The square identity controls $\sqrt{D/M_0}\,Z$, $\sqrt q\, Z$ and $(\mathcal A_0-P)Z$. Only small $D,q$ at sufficiently negative $\tau$ remain. There $\mathcal A_0$ with Dirichlet wall at $d(\tau)$ has no spectrum in $[6,7.5]$ uniformly for large $k$. Otherwise along $k\to\infty,\tau\to-\infty$ apply the stationary gap proof of \S\ref{p11}. Freezing the wall on each slice strengthens the small-end comparison by its zero value, giving $CX$ by the elliptic sign. Other centers are unchanged. The large-center argument in \S\ref{p10} needs only a bounded nonnegative shift, and $7.5<8$ at the singular limit. The spectral theorem on each regular interval now gives (3).

Use the same Hilbert representative in (7) of \S\ref{p46} through $S+2$ for both functional bounds. Extend sources past $S$ by short time reflection at fixed $X$ and cutoff. The interval shrinks, weights remain comparable and local Hölder continuity persists.

\paragraph*{Near the moving wall.}

Cut $f$ smoothly to $X<5a/2$, keeping it unchanged through $2a$. While $d<3a$, solve with this source below $3a$ with zero data there and at the wall. Multiply the solution by a cutoff falling from one to zero strictly inside $(a,2a)$ and extend the lift by zero after the wall passes its support. This lift satisfies (2) with $C$ replacing $C\sqrt\Lambda$, even weighting both sides by $1+n$. Indeed start at finite times with zero data and split the source into unit time pieces. During its interval each piece gives $C F_n B$ by comparison with the two powers separately, since $1.8-\sigma(\sigma-1)>0$, $1.8-\delta_*(1+\delta_*)>0$ and $\ell/\Lambda$ is bounded below. These margins give additional exponential decay in elapsed time afterwards. Approximation allows bounded measurable sources. Summable exponential convolution gives convergence and the weighted bounds. The cutoff commutator uses only the solution and its gradient where both powers are comparable to $e^{c\tau}$. Bounded-source interior gradient estimates give $C^\alpha$ for $\alpha<1$, also near the wall after smooth straightening. Across $a$ use the extra regularity on the larger-position side. Across time divisions estimate derivatives of the sum on enlarged intervals using its sup and the original source.

Subtraction leaves a source zero below $a$ with the corresponding summation bounds. On $X\ge a$,
$\int_a^N(1+X)^{-2m}/j\,dX\le C$ uniformly by the Gaussian ratio. Thus both estimates (2) hold for the space-time norm of $e^{-c\tau} y$ in $b\,dX\,d\tau$ through $S+2$ by the Hilbert construction. On compact intervals off zero, local interior or smooth boundary estimates give sup from $L^2$ and bounded forcing by one-dimensional parabolic embedding of $W^{2,1}_2$, then derivatives by Schauder where needed. Finitely many neighboring time intervals suffice since $j\asymp1$ there and the nearby wall has bounded velocity and derivatives. Below $a$ the equation is homogeneous while $d<a$. Split the trace at $a$ into unit time pieces and use the same barriers. To exclude a contribution from the past, subtract the Dirichlet evolution with this trace constructed by comparison. The difference has nonincreasing $b$ energy by zero boundary values and $3v^2-w<0$. Its energy tends to zero on an early sequence by the weighted Hilbert bound and the constructed evolution's barrier, using $B\le X^\sigma$ and uniformly bounded $\int_0^a X^{2\sigma}/j$.

\paragraph*{Large positions.}

Put $Z=e^{-c\tau}y$ after lift subtraction. On a unit interval about $\tau_1\le S+1/2$ the tail sup of $(1+X)^m|Z|$ is bounded by
\[
    C \sum_{n\ge-2} e^{-\epsilon|\tau_1-(S-n)|}
             (\|Z\|_{b,I_n}+F_n)=:C H_1 ,                         \tag{4}
\]
where $I_n$ and the modified source bounds include the two extra intervals. Fix $\epsilon>0$ with $c-\epsilon>3m(m+1)$. The latest requested time is $S+1$ and the extension reaches $S+2$. Put the pole midway between them and use, for $\tau<S+3/2$,
\[
 E(\tau)=H_1 \exp\!\left(\epsilon\sqrt{1+|\tau-\tau_1|^2}
                                  +1/(S+3/2-\tau)\right).
\]
Suppose the maxima of $(1+X)^m|Z|/E$ on $X\ge A$ diverge along a sequence. For fixed $k$ this ratio vanishes at both time ends by local boundedness from the Hilbert estimate and compact spatial range. The maximizing positions $L$ tend to infinity by the local estimates. At each maximum $(\tau_0,L)$, $|Z|$ divided by $H_1\exp(\epsilon\sqrt{1+|\tau-\tau_1|^2})$ grows at most polynomially in $L$. Indeed the unit-radius interior $L^2$ estimate at speed $j(L)\le C L^2$ costs $O(j(L))$ to convert the weighted norm. Thus $1/(S+3/2-\tau_0)=O(1+\log L)$ near that endpoint.

Divide $y$ by its absolute value at $(\tau_0,L)$ and put $\lambda=c+(S+3/2-\tau_0)^{-2}$. Pass to a subsequence as in \S\ref{p10}, with length $R$, position $z$ and elapsed time $h$ as follows.
\[
 \begin{array}{c|ccc}
   & R & z & h\\ \hline
   \lim j(L)/(\lambda L^2)>0
     &L & X/L & \tau-\tau_0\\
   \lim j(L)/(\lambda L^2)=0
     &\sqrt{j(L)/\lambda} &(X-L)/R &\lambda(\tau-\tau_0)
 \end{array}
\]
On fixed rescaled boxes the ordinary source before normalization is bounded by $C e^{c\tau} E(\tau)(1+X)^{-m}$ with bounded local ratios. Thus the normalized source tends uniformly to zero, giving $o(R^{-2})$ after division by microscopic speed $j(L)$ in either case. In microscopic time $t$ the scalar hypotheses give $|v_t|+|v'_t|=O(R^{-2})$ there. The term $D y$ gives bounded killing with the required derivatives in scaled time. Section~\ref{p15} yields a nonzero limiting angle, allowing odd reflection at $N$.

In the first case pass to $b_0=\lim j(L)/L^2$, with $0<b_0\le1$ by the Gaussian formula. The phase equation has mobility $b_0 z^2$ in elapsed $\tau$, additional nonnegative killing and bound $C e^{(c-\epsilon)h}z^{-m}$ for $h\le0$. On the shorter scale we obtain ordinary heat with nonnegative killing and bound $C e^{c_1 h}$ for some $c_1>0$ in $h=\lambda(\tau-\tau_0)\le0$. Indeed for bounded $\lambda$ the envelope gives decay from $c-\epsilon$ alone, while for $\lambda\to\infty$ the change in $1/(S+3/2-\tau)$ tends to $h$ for fixed $h$. Compare as at the end of \S\ref{p29}. From $h_1<0$ to zero use a multiple of $e^{(c-\epsilon)h_1+3b_0m(m+1)(h-h_1)}z^{-m}$ in the first case, truncating by larger powers at both ends. A Dirichlet wall helps. In the second use $C e^{c_1 h_1}$. Both bounds vanish as $h_1\to-\infty$ since $3m(m+1)<c-\epsilon$, contradicting the nonzero limit. The pole term is at most two on $|\tau-\tau_1|\le1/2$, proving (4). With a shorter fixed extension use the same proportions and finitely many overlapping intervals. Shifting the center by a bounded amount changes the sum by at most a constant factor.

At large $X$ about any $\tau\le S$ use spatial radius a small multiple of $\sqrt{j(X)}$ and its square as microscopic time radius. Choose the multiple so the center lies in a fixed smaller box within the time margin of (4). Dividing by the weighted bound (4) gives a uniformly bounded field, so (4) of \S\ref{p15} gives the microscopic time derivative bound. Treat killing as a source with microscopic Hölder bound $O(1/j)$ by ordinary unit estimates on $y$. Unit Schauder estimates give the remaining bounds, including local time Hölder and unit gradient estimates uniformly in the interior. The convolution in (4) acts boundedly on $\ell^2$ of unit intervals, proving (2).

For $a\le X\le A$, \S\ref{p48} includes unit parabolic $C^\alpha$ control of $y$ up to the moving wall. Bounded-source estimates after straightening give this for the lift and after (3), without a boundary time derivative.

\subsection{The graph over the reference field and the finite-band correction}\label{p48}

Begin on a flat torus with a lift as in \S\ref{p40}, analytic in tangential variables at a common positive radius for all derivatives needed below. Use $\tau,j,d,b,w$ of \S\ref{p11} and set
\[
 \nabla_\#=\sqrt{e^s/M_0}\nabla_p,\quad
 D_\#=\partial_\tau-\Delta_\#,\qquad \epsilon=(1+\log\Lambda)/\Lambda.
\]
Here $p$ is transverse position. For fixed finite $S$ and $P>0$ we construct approximations through $\tau=S$ with normalized residual exponentially small in $\Lambda$. The correction vanishes at both endpoints and the initial error vanishes off the source. We keep $P,S,f$ fixed throughout.

Take $B$ from \S\ref{p47}. In the original flat coordinate $X$, let $\mathcal U$ be the approximate field divided by $K e^{-x^2/12}/\sqrt t$. Its normalized residual is
\[
          D_\#\mathcal U-j(\mathcal U_{XX}+\mathcal U^3-w\mathcal U).
\]
We bound this by $C K^{-P} B$ on $X\ge a$ and $C K^{-P} B\ell/\Lambda$ below $a$. Interpolating the two powers in the minimum gives $B\ell/\Lambda\le C e^{\kappa\tau}$ there for some fixed $\kappa>0$ on the whole ray. We estimate the true linearization below.

\paragraph*{The reference on the half-line.}

Write $z_f$ for the chart perturbation, excluding the lift, of the full solution of \S\ref{p40} in the stationary contact chart of \S\ref{p39}. Orient $p_k$ of \S\ref{p11} consistently. It satisfies the large-count estimates of \S\ref{p37}. Its amplitude at $N$ need only be $1+O(1/K)$. To apply \S\ref{p40} rescale $K,X,N$ by this amplitude and undo afterwards. The normalized profile scales reciprocally, the angle is unchanged, inverse amplitude scales with position, and the spectrum is invariant. The lift cutoff may occupy slightly enlarged or reduced fixed intervals.

Sum Fourier bounds with weight $e^{\rho|\xi|}$ for small fixed $\rho>0$, reducing the radius for fixed unscaled transverse derivatives. Torus heat contracts this sum and products obey the algebra bound by the triangle inequality, giving the short ordinary evolution by contraction on a fixed short interval. Scalar normal heat convolution propagates the Gaussian majorants of \S\ref{p40} since the absolute cubic sum is bounded by the cube of the sum. Normal differentiation to fixed order and time differentiation by the equation preserve the corresponding Gaussian bounds. Submultiplicativity applies throughout the Fourier contraction, including time $L^2$ estimates. Choose a fixed large stationary transition radius $A$ after $S$, with plain addition for $X\le A$.

For $X\ge a$ we use
\[
 |z_f|+|(z_f)_X|+|D_\# z_f|+|\partial_X D_\# z_f|\le C\epsilon .
                                                                    \tag{1}
\]
We use the weighted coefficient sum, with spare derivatives in $s,p$. On $X\ge2A$ write $\eta=T-X,\ \delta h=H-h_0,\ \delta J=J-J_0$ for the linear contact variations of \S\ref{p39}, with $h_0$ the stationary inverse amplitude. Then
\[
  |\eta_f|\le C\epsilon,\qquad
  |\delta h_f|+|\delta J_f|\le C\epsilon/X,\qquad
   |(\delta J_f)_X|+|\delta J_f|
            \le C\epsilon (X^{-2}+1/j).                           \tag{2}
\]
The first bounds follow from (2),(11) of \S\ref{p38} with spare orders. For the last, divide (3) of \S\ref{p39} by $M_0$, subtract the stationary equation and solve for $\delta J$. After division by mobility its coefficient is $1+O(X^{-2}+O(\epsilon)/j)$ by affinity of $T_\theta,H_\theta$ in $J$. The rest is $O(\epsilon/X^2+\epsilon/j)$ since $T_\theta,H$ are bounded, $T_\theta-H=-qJ$, and transverse and time derivatives of $Z-Z_0$ and its angle derivative are $O(\epsilon)$. Differentiating once in angle preserves the bound by substituting $Z_{\theta\theta}=J-3q^2Z$ under transverse derivatives, using $|(\delta h_f)_X|\le C|\delta J_f|$ and $(\eta_f)_X=O(\epsilon/X)$. Spare time and spatial derivatives give unit parabolic Hölder bounds on the tail. For another spatial derivative repeat the substitutions in the exact reference equation. On fixed intermediate intervals the same equations give $O(\epsilon)$ for the required chart jets by solving the transition equation for its highest normal derivative near the nonzero linear coefficient. On compact subsets of the plain region use the equation and lift bounds directly.

Write $g=g_*$ for the ordinary lift in this estimate. On $X<4a$ we need
\[
    |z_f|+X |(z_f)_X|\le C\epsilon X^\sigma,\qquad
                       |g|\le C/(\Lambda X).                     \tag{3}
\]
In fact $|g|\le C/(X\ell)$ by \S\ref{p40}. Near zero $p_k+z_f$ solves the plain equation with cubic cross terms from $g$ and no cutoff error. The preliminary bounds are $|z_f|\le C\epsilon\sqrt X$ by \S\ref{p38} and $p_k=O(X^{1.9})$. In the difference inequality for the weighted sum of Fourier moduli, absorb terms containing $z_f$ into the potential and drop nonnegative transverse killing. After division by $j$ the perturbation of $w$ costs $C(X^{3.8}+\epsilon^2 X+1/(X\ell)^2)$ and pure sources cost $C\epsilon X^{\sigma-2}$. Thus $C\epsilon X^\sigma$ is a barrier by the strict sign for $a$ small. The $\sqrt X$ bound allows truncation at zero and comparison from arbitrarily early times with an added decaying constant. Smooth convex approximation and finite Fourier sums justify the inequalities in distributions by absolute summability. On boxes of radius comparable to $X$ and time $\Lambda/\ell$, use two spare transverse derivatives to put the transverse Laplacian on the right and apply scaled interior gradient estimates. For (3) as \emph{sums of mode suprema}, apply scalar barriers mode by mode with the weighted convolution majorants. Divide by $X^\sigma+\delta X^{1/2}$, both powers having strict margin. Terms containing $z_f$ on the right cost a small multiple of the resulting sum of suprema by the original $\sqrt X$ envelope on spare factors. Absorb uniformly and let $\delta$ decrease to zero. Repeat on scaled boxes for gradients.

\paragraph*{Adding the scalar change in the stationary chart.}

In the contact map of \S\ref{p39} take $A,2A$ well above $\sup_{\tau\le S+3}d(\tau)+10$. Let $\mathcal R(z)$ be the normalized chart residual without lift, including division by $M_0$. The lift adds the terms of (1) of \S\ref{p40} in these units on the plain region. On the tail the residual consists of a linear expression and analytic terms of three types
\[
     O(\ell/\Lambda)\mathcal C^2,\quad
     O(\mathcal C)D_\# z,\quad
             O(1)(\nabla_\#(z,z_X))^2,\qquad
  \mathcal C=(\eta/X,\delta h,\delta J).                            \tag{4}
\]
This is the normalization of (6) there. Analytic factors in the small tuple $\mathcal C$ have uniformly bounded derivatives. On the fixed transition use full jets without the $1/X$ distinction. The multiplier $\mathfrak n(z)$ of the physical residual at $T$ is bounded away from zero and infinity.

The unforced scalar $v$ gives an exact graph $z_v$, equal to $v-p_k$ below $A$. On the core use phase matching (2) of \S\ref{p46}. On the transition invert the contact map near the zero perturbation jet. By (5) of \S\ref{p39} the value and slope map is the identity to first order, and the position changes by a smooth linear combination of jets plus quadratic errors. The small scalar value and slope bounds and their spatial derivative estimates from the equation give positive coordinate derivative for the inverse graph when $A$ is large, since stationary coefficients and cutoff derivatives have uniform unit-scale bounds through the required orders. Denote the resulting position by $T_v$ and the positive multiplier of $dz-z_X\,dX$ in the contact identity by $\mathfrak m_v$. On the core $\mathfrak m_v=h_0^2/H_v^2$. The exact derivative of $\mathcal R$ at $z_v$ in direction
\[
   \mathcal I y=\mathfrak m_v^{-1}y(\tau,T_v,p)
\]
is $\mathfrak n(z_v)[(D_\#-\mathcal A_v)y](\tau,T_v,p)$ by the contact identity and vanishing scalar residual. The pullback is independent of $p$.

On the large tail put $b_v=e^{7\tau}X^{-p_0}$, with $p_0=21/20$ used here only as an exponent. Then
\[
  |z_v|+|(z_v)_X|+|D_\# z_v|\le C b_v,\qquad
                 |\mathcal C_v|\le C b_v\,\Lambda/(X\ell).
                                                                    \tag{5}
\]
These bounds persist under one spatial derivative, with only $O(b_v)$ needed for $(\eta_v)_X$. Use (2) of \S\ref{p46}, $T_\theta=H-qJ$, $H_\theta=q'J$ and $J=-H^3 T_\theta(wv+W/j)$ at $T_v$, together with $z_v=-(q'(T_v-X)+q(H_v-h_0))/h_0^2$ and $W(T_v)=\mathfrak m_v(z_v)_\tau$. The product and chain rules give unit parabolic Hölder bounds, with $W_X$ controlled by the homogeneous microscopic equation for $W$ in \S\ref{p11}. On compact positive $X$ intervals the variations and required derivatives are $O(e^{7\tau})$ by smoothing on earlier windows and smooth bounded-time estimates. Only such intervals are used for derivatives at the moving wall.

For $y$ of \S\ref{p47} in $|\xi|\le C_1\Lambda$ require an extra unit Hölder bound for $\chi f_X$, where $\chi$ rises from zero to one on a fixed compact subinterval of $(A/2,3A/4)$. The last paragraph of \S\ref{p15} gives corresponding bounds on $\chi y_{X\tau},\chi y_{XXX}$ on the full tail. Across the rise apply Schauder to $\chi y_X$ using $y_{XX},y_\tau$ and the weighted source derivative. Use the cutoff in the \emph{physical flat} coordinate throughout, hence $\chi(T_v)$ in the chart. From $a$ to the rise require only undifferentiated Hölder bounds on sources. Second normal derivatives enter the jets only above $A$. Shrinking $a$ and using smooth estimates on both sides of intermediate cutoffs supply the required margins.

Write $h=\mathcal I y$. Take the per-mode majorant $Y_n$ of \S\ref{p47} over a fixed number of neighboring intervals. On the core in unit Hölder norms,
\[
 \begin{aligned}
   |h|+|h_X|+|h_{XX}|+|\mathcal C_h|+
            |\nabla_\#(h,h_X)|&\le C Y_n B,\\
              |D_\# h|&\le C Y_n B(1+\sqrt j).
 \end{aligned}                                                         \tag{6}
\]
The bounds include one spatial derivative multiplied by this cutoff. On the core the angle map and equations bound spatial derivatives of $g_1=\mathfrak m_v^{-1}=H_v^2/h_0^2$ through order three in unit norms. Its time derivative uses $W,W_X$ and one further spatial derivative uses $W_{XX}$, bounded by unit smoothing for the homogeneous linear equation. This also bounds $(T_v)_\tau$ with one spatial derivative. No second time derivative of $y$ occurs. On fixed transitions use fixed constants, omitting the extra derivative where unnecessary. Unit time speeds are comparable under pullback and motion over a unit box is bounded. In differentiated angular products the coefficients use only the first weighted derivative of $\delta J$. In the plain region $h=y$. At $N$ reflect values oddly and slopes evenly. The stationary contact formulas preserve this parity by oddness of the oscillator about a zero, giving an odd residual.

\paragraph*{The approximate equation.}
Use the chart input
\[
                z=z_v+z_f+\mathcal I y
\]
and add the original lift $g$ after the chart in the plain region. Only $\mathcal I y$ must vanish at the moving endpoint.
From the full normalized residual subtract $\mathfrak n(z_v)[(D_\#-\mathcal A_v)y](\tau,T_v,p)$, divide by $\mathfrak n(z_v)$ and pull back by $T_v^{-1}$. Let $F(y)$ be the negative of the result. Write $\mathcal F,\mathcal Y$ for the sums with weights $e^{\rho|\xi|}$ of the source and solution norms of \S\ref{p47} including the extra weighted derivative. In $\mathcal F_1$ add interval weights $1+n$ to $\mathcal F$. Scalar coefficients are independent of $p$, and (2) there acts mode by mode in the band.

For a sufficiently small constant $r_*$ and $y_i$ in the band with $\|y_i\|_{\mathcal Y}\le r_*$, we claim
\[
 \|F(0)\|_{\mathcal F_1}\le C\epsilon,\qquad
 \|F(y_1)-F(y_2)\|_{\mathcal F}
       \le C(\epsilon+\|y_1\|_{\mathcal Y}+\|y_2\|_{\mathcal Y})
                                         \|y_1-y_2\|_{\mathcal Y}. \tag{7}
\]
On the tail subtract both exact equations at zero correction. By (1)--(5) only mixed products remain, bounded with weighted derivatives by
$C\epsilon b_v(1+\Lambda/(X\ell))\le C_S\epsilon e^{(7-c)\tau}B$ since $\Lambda/(X\ell)$ is bounded. On the fixed transition the bound is $C\epsilon e^{7\tau}$. For differences, subtraction of the exact linearization at $z_v$ leaves $D_\#\mathcal I(y_1-y_2)$ multiplied by $O(\epsilon/X+(Y_{1,n}+Y_{2,n})B)$ from $\mathcal C$, absorbing $1+\sqrt j$ in (6). The same estimate handles $D_\#\mathcal I y_i$ times coefficient differences. All other terms of (4) follow directly from (6). By (2) the spatial derivative of $\mathcal C_f$ remains $O(\epsilon/X)$. Use weighted convolution and $\ell^2\subset\ell^\infty$ on one factor in the interval indices. Uniform analytic expansion on a smaller fixed ball absorbs polynomial factors in series degree. On the fixed transition $j$ is bounded and the calculation is unchanged.
The plain region contributes only cubic cross terms. Near zero put $z_*=z_f$ and use (3). The alternating sum of cubes at $v+z_*+g,v,p_k+z_*+g,p_k$ in the zero-correction source costs $C\epsilon(\ell/\Lambda)|v-p_k|$ since $j\lesssim X^2\ell/\Lambda$, $|g|\le C\epsilon/X$ and other factors are bounded. Moreover
\[
 |v-p_k|\le C\min(X^{1.9},e^{7\tau}X^{-0.7})
                 \le C_S e^{\kappa_1\tau} B
\]
for some $\kappa_1>0$. For the first power in $B$ interpolate a small fraction of the second bound into the first. For the other use $7>c,\ 0.7<\delta_*$. This proves the first estimate near zero. For differences the remaining mixed factors cost $C(\epsilon+\|y_1\|+\|y_2\|)\ell/\Lambda$ after extracting the field difference. No derivatives are needed there, proving (7).

Let $\Pi$ project onto $|\xi|\le C_1\Lambda$. Seek $y$ as the image of $\Pi F(y)$ under the linear solution operator, choosing conjugate coefficients to preserve reality. By (2) of \S\ref{p47}, using its second bound at zero and first on differences, this contracts on a ball of radius $C'\epsilon$ for large $k$ since $\sqrt\Lambda\epsilon\to0$. Iterate on the complete source space keeping the image solution in this ball by both bounds, or on the closed class of jets with the listed weak derivatives and bounds. Near zero bounded local forcing gives ordinary interior and Dirichlet regularity for positive time. Small jets on the transition and tail give positive coordinate derivative. The contact rules give first field derivatives. For the chain rule use the extra weighted derivative on the tail with $A/2$ above $2\sup d+4$. On the transition differentiation uses only $\chi y_{XXX},\chi y_{X\tau}$ and lower jets, with small coefficients on the highest derivatives after linear subtraction. Across the rise only algebraic products occur in the residual. The cutoff argument supplies the same linear estimate on this fixed enlargement, hence all needed derivatives are bounded. The remaining residual in chart coordinates is $-\mathfrak n(z_v)[(1-\Pi)F(y)](\tau,T_v,p)$. By (7) its sup gains $e^{-\rho C_1\Lambda}$. Returning to physical flat positions and dividing by the bounded normalization preserves the bounds by comparability of positions. Take $C_1>P/\rho$ then $k$ sufficiently large. At fixed $k$ the unlifted normalized field stays bounded on the initial ray, so the single Gaussian formula gives vanishing physical difference from the short ordinary evolution initially off the source.

\subsection{Removing the residual in all modes}\label{p49}

Given precision $O(K^{-P})$ in \S\ref{p48} for sufficiently large fixed $P$, we seek a normalized height correction $O(K^{-J}e^{0.8\tau})$ for any prescribed $J$. Cost exponents in $K$ depend only on dimension. Constants may depend on the data, $S$ and the transverse cutoff ratio.
\paragraph*{Robust adjoint bound.}

Use the real approximation $\mathcal U$ of \S\ref{p48}, including ordinary measure on the transverse torus in all space-time norms. For
\[
        G=h_\tau+\big(j(\partial_{XX}+3\mathcal U^2-w)
                                      +\Delta_\#-c_0\big)h,\quad c_0=1,
\]
on the test class in \S\ref{p46}, we claim
\[
                      \|h\|_{b}\le C_S\sqrt\Lambda\,\|G\|_{b} .      \tag{1}
\]
Constants may include the data. Use the full chart position $T$, the identity in the plain region. The scalar position $T_v$ agrees on the large tail with the alignment of \S\ref{p46}. The transition cutoff differs, but the relative principal coefficient error remains small. On $[A,2A]$ scalar displacement and spatial derivatives through order two are $O_S(e^{7\tau} A^{-21/20})$ by the graph construction and scalar bounds, with higher spatial derivatives from the equation. The transition and its inverse have uniform unit-scale derivative bounds. In (3) of \S\ref{p46} lower-order constants may thus depend on $A$, while the second derivative coefficient need only be small \emph{relative to $j$}. For the transition drift use interpolation
$\|H_X\|_b\le\delta\|H_{XX}\|_b+C_{\delta,A}\|H\|_b$
with the second derivative on a slightly enlarged interval, and (4) of \S\ref{p46}. Choosing $A$ large and then the interpolation parameter gives (5) of \S\ref{p46} with $1/3$ in place of $1/4$ if needed. The zeroth-order term retains $e^{7\tau}$. Increase $B$ in $q=B e^{7\tau}$ if necessary before choosing the cutoff ratio. For (3) of \S\ref{p47} at $c_0=1$ the same argument uses spectral exclusion on $[1/2,2]$ at early times.

For the full pullback $H=h(\tau,T,p)$ the additional coefficients satisfy, on $X\ge2A$,
\[
 \begin{aligned}
 |T-T_v|+|\partial_\tau(T-T_v)|
   +|\partial_p T|+|\partial_p^2 T|+|\partial_X\partial_p T|&\le C\epsilon,\\
 |T_X-(T_v)_X|&\le C\epsilon/X,\\
 j\,|T_{XX}-(T_v)_{XX}|&\le C\epsilon,\\
 j\left|\left(\mathcal U(T)^2-\frac{p_k^2}{T_X^2}\right)
     -\left(v(T_v)^2-\frac{p_k^2}{(T_v)_X^2}\right)\right|&\le C\epsilon.
 \end{aligned}  \tag{2}
\]
Time and mixed derivatives use (6) of \S\ref{p48} and its weighted extra derivative with cutoff one on the tail. The exponential Fourier norm permits fixed unscaled $p$ derivatives. Increase the uniform cutoff here and below to work above the entire contact transition.

For the last line denote the chart's inverse amplitude by $H_1$. By (2),(5),(6) of \S\ref{p48} the nonscalar perturbations in $H_1,T_X$ are $O(\epsilon/X)$. For $J_1=Z_{\theta\theta}+3q_{\rm osc}^2 Z$ and its first derivative the perturbations are $O(\epsilon/j)$ on the tail. For the flat contribution use (2) there since $j/X^2$ is bounded. For $\mathcal I y$ use the last bound of (4) of \S\ref{p39} with $L$ at $p_k$. At fixed time
\[
   |L(\mathcal I y)|+|\partial_X L(\mathcal I y)|
                                                    \le C\epsilon/j .
\]
Indeed substitute $\mathcal I y=g_1\, y(T_v)$, $g_1=H_v^2/h_0^2$ as in \S\ref{p48}. By (1) of \S\ref{p47} and its derivative the leading $L_v y$ term before composition costs $C\epsilon B(1+\sqrt j)/j=O(\epsilon/j)$ since $m>1$. Remaining zeroth and first derivative coefficients are $O(1/j)$ even after one spatial derivative. In fact $|(T_v)_X-1|,|(T_v)_{XX}|,|(T_v)_{XXX}|$ and derivatives of $g_1-1$ through order three are bounded by $C_S\Lambda X^{-1-21/20}/\ell$. Differentiate $J_v=-H_v^3(T_v)_\theta(w v+W/j)$ up to twice in angle, subtract the stationary identity and use $H_\theta=q_{\rm osc}' J,\ T_\theta=H-q_{\rm osc} J$. The highest derivative of $J_v$ on the right is absorbed since its coefficient is small by $w+O(|W|/j)=O_S(X^{-2}+\Lambda X^{-2-21/20}/\ell)$. The homogeneous microscopic equation in \S\ref{p11} bounds $W$ through two spatial derivatives. This proves the coefficient bounds including the matched potential difference and its first derivative by $\mathcal U_{\rm scalar}(T_v)=q_{\rm osc}/H_v$. Differentiating the same brace in \S\ref{p39} with these coefficient bounds gives the differentiated linear estimate, hence the assertion for $J_1$. Now $T_X=(H_1-q_{\rm osc}J_1)/X_\theta$, $\mathcal U(T)=q_{\rm osc}/H_1$ and the derivative of $X_\theta$ is $O(X^{-2})$. Write $J_0$ for stationary $J$, so $X_\theta=h_0-q_{\rm osc}J_0$. With $q=q_{\rm osc}$, the cancellation in (2) follows from
\[
 \begin{aligned}
 \mathcal U(T)^2-\frac{p_k^2}{T_X^2}
   &=q^2\left(\frac1{H_1}+\frac1{h_0 T_X}\right)
                   \left(\frac1{H_1}-\frac1{h_0 T_X}\right),\\
 h_0 T_X-H_1
   &=\frac{q}{X_\theta}(H_1J_0-h_0J_1).
 \end{aligned}
\]
Subtract the scalar identities before multiplying by $j$ to retain the small difference in $J$. Estimating either potential by absolute displacement would give a growing error.

In the plain region the lift may be large near zero, but
$j|\mathcal U^2-v^2|\le C\epsilon$ by (3) of \S\ref{p48}, $j\asymp X^2\ell/\Lambda$ and $|g|\le C/(X\ell)$. The extra cutoff gives $O_{S,A}(\epsilon)$ for additional transition coefficients and required derivatives. Near zero the coordinates are unchanged.

\paragraph*{Absorption in the stationary estimate.}

After pullback set $H=e^{-q/7}Z$ as in \S\ref{p46}. On each Fourier mode write $P=D+c_0+q$, $E=(\mathcal A_0-P)Z$. Besides (4) there, on the tail and fixed transition we have
\[
 \|\sqrt D\, Z_X\|_b+\|(D/\sqrt j) Z\|_b
       \le C_A(\|E\|_b+\|\sqrt D Z\|_b+\|Z\|_b).                  \tag{3}
\]
Multiply $Z''+(3p_k^2-w)Z=b(E+PZ)$ by a cutoff times $b D Z$ and integrate. Put the gradient square and $D P b^2 Z^2$ on the same side. The mixed source costs half the latter plus $C\int b^2 E^2$, controlled on the support. After integration by parts cutoff and coefficient derivatives cost half the gradient term plus $C\int b D Z^2$. Restrict the left side past a fixed cutoff above all wall positions and strictly below $A$. Sum by Parseval.

By (2) the normal second derivative and potential differ from their scalar pullback by $O(\epsilon/X)\mathcal A_0 Z$ and $O(\epsilon)Z$. Indeed subtract the scalar coefficient from $j(T)/(j(X) T_X^2)$ and use $j|w|\le C$ on the tail for the remaining $w$ errors. The remaining drift and time-change errors have $O(\epsilon)$ coefficients. Transverse differentiation at fixed output position uses $\partial_{p_i}-(T_{p_i}/T_X)\partial_X$, giving errors bounded by $C\epsilon$ times $|Z_X|+|Z_{XX}|+|\nabla_\# Z_X|$. Allow fixed constants on transitions. By (3), (4) of \S\ref{p46} and $1/X\lesssim 1/\sqrt j$ here, the total additional error in norm is bounded by
\[
          C\epsilon\big(\|E\|_b+\|\sqrt D Z\|_b+\|Z\|_b\big).
\]
Apply Fourier multipliers before bounded physical coefficients, avoiding commutation with $D$. In (6) of \S\ref{p46} the last two norms cost $O(\sqrt\Lambda)$ by the preceding spectral estimate for small shifts. Since $\epsilon\sqrt\Lambda\to0$, absorption proves (1). At the finite regularity of \S\ref{p48}, straighten the wall and use space-time Sobolev approximation on compact test supports for pullback and integration by parts, with zero test values at both endpoints. This never differentiates a projected Fourier tail of the residual.

\paragraph*{Correcting the residual.}

Set $\|f\|_{\mathcal B}=\|e^{-\tau}f\|_b+\sup e^{-\tau}|f|$. Duality as in (7) of \S\ref{p46} gives a linear choice of weak Dirichlet solution of
\[
       (D_\#-j(\partial_{XX}+3\mathcal U^2-w))y=f,\qquad
                         \|e^{-\tau}y\|_b\le C\sqrt\Lambda\|f\|_{\mathcal B}.
\]
We also have
\[
        \sup e^{-0.8\tau}|y|\le C K^{P_1}\|f\|_{\mathcal B}        \tag{4}
\]
with $P_1$ depending only on dimension. For $X\ge a$ take backward time $\delta=c/(1+j(X))$ with small $c$, normal radius comparable to $\sqrt{j(X)\delta}$ and transverse radius comparable to $\sqrt{e^s\delta/M_0}$. The scaled unit box has uniformly smooth and uniformly elliptic principal coefficients and bounded lower-order coefficient since $\mathcal U$ is bounded here. Any moving boundary has a uniformly smooth scaled graph. For $X<a$ use normal radius comparable to $X$, $\delta=cX^2/j(X)$ and the same transverse formula. The near-zero bounds control the scaled potential and \S\ref{p11} and \S\ref{p44} bound wall motion in these units whenever the wall meets the box.

The parabolic $L^2$ to sup estimate with bounded potential and forcing gives a constant times the root mean square plus $C\delta\sup|f|$, up to zero Dirichlet boundaries. In divergence form extend the absolute subsolution by zero across the smooth boundary using its nonpositive outward derivative, then apply local heat iteration with bounded scaled drift. Alternatively use finite-slab smoothing and the ordinary boundary estimate. The squared cost of converting the $b$ norm to the root mean square is bounded by
\[
      C\frac{j}{\delta\sqrt{j\delta}}
             (M_0 e^{-s}/\delta)^{d_p/2},
\]
where $d_p$ is the torus dimension. For $X\ge a$ this is bounded by a fixed power of $K$ times $e^{-d_p\tau/(2M_0)}$ since $j\le C K^2$ and $e^{-s_*}=O(\Lambda)$. Below $a$ substitution gives an extra spatial factor at most $C X(\ell/\Lambda)^{2+d_p/2}$, uniformly bounded. Since $d_p/(4M_0)<0.2$ for large $k$, this proves (4) through the final time by backward boxes. The finite-time Dirichlet realization follows by transposition as in \S\ref{p46} since the potential is bounded on compact time intervals at fixed $k$.

By \S\ref{p48} the residual satisfies $\|f_0\|_{\mathcal B}\le C K^{-P}$. Near zero interpolate $B\le e^{1.65\tau} X^{1.15}$, sufficient with factor $\ell/\Lambda$ and density $1/j$. Above $a$ use $\int_a^N (1+X)^{-2m}b\,dX\le C$ as in \S\ref{p47}. On balls of radius $\eta\le1$ in the norm on the left of (4), the map
\[
                   y\longmapsto j(3\mathcal U y^2+y^3)
\]
has Lipschitz constant $C K^{P_2}\eta$ into $\mathcal B$ for a dimensional power $P_2$. The weight $e^{-\tau}$ leaves $e^{0.6\tau}$, and $\sup j(1+|\mathcal U|)$ and $\int j(1+|\mathcal U|^2)\,dX$ grow at most polynomially, including below $a$ by (3) of \S\ref{p48}. Take $\eta=K^{-\max(J,P_1+P_2+2)}$ and then $P>P_1+\max(J,P_1+P_2+2)+1$. With right side $-f_0$ plus this map, (4) gives the exact solution by contraction. The off-source Gaussian bound persists. Local boundedness and the cubic heat equation give smoothness at positive times.

\section{Weighted estimates during the departure}\label{sec14}
During departure a potential change of order frequency squared lasts locally for the reciprocal time. Bounded conjugation exploits this for the full adjoint. A smoothed phase variation also permits a spatial weight at bounded scaled angular frequencies. We use the estimates for different corrections in \S\ref{p63}.

\subsection{Two adjoint estimates with a changing potential}\label{p50}

Use the Gaussian interval, stationary $\mathcal A_0$, $D$ and $b=1/j$ of \S\ref{p46}. Pull back the test equation, placing density changes on the source or primal side. Fix $S$ and put $J_*=1+S-\tau$. Write $\|\cdot\|$ for $L^2(b\,dX\,d\tau)$ with square summation over transverse Fourier modes. Start with real scalar coefficients independent of transverse position and one $D=\nu e^s/M_0\ge0$. On the preceding test class vanishing at $\tau=S$ take
\[
 G h=h_\tau+(\mathcal A_0-D-c)h
          +\alpha\,\mathcal A_0 h+\beta h_X+(\gamma+V)h.           \tag{1}
\]
Assume for a fixed sufficiently large $R_0>2+2\sup d$ and $\lambda>0$,
\[
\begin{aligned}
 &\alpha,\beta \text{ vanish for }X<R_0,\quad \sup|\alpha|\le1/16,\\
 &j|\alpha|+|\beta|+|\gamma|\le C_S e^{\lambda(\tau-S)},\\
 &|V|\le C_S j e^{-\delta j(S-\tau)}
                  \mathbf1_{X\ge R_0,\ S-1\le\tau\le S}.
\end{aligned}                                                          \tag{2}
\]
Take the lower cutoff where $j\ge1$ and the stationary potential divided by $j$ stays bounded on the support. Moving the transition out gives the strict margin $1/16$, even with large constants. The proof allows compactly supported first derivative terms away from the small end.

The first conclusion is (uniformly in all $\nu$)
\[
              \|h/J_*\|\le C_S\|G h\|.
\]
For $c=1$ or any fixed $c>0$ outside the positive singular levels of \S\ref{p09},
\[
                     \|h\|\le C_{S,c}\sqrt\Lambda\,\|G h\|.        \tag{3}
\]
The $J_*$ estimate holds for every fixed $c\ge0$. For the weighted estimate assume fixed $p>0$, $D\le D_0$ throughout, and put
\[
  W=(1+e^{a(\tau-S)}X)^p,\qquad a>0\text{ fixed}.
\]
For all sufficiently large fixed $c$ outside the singular levels,
\[
 \|W^{-1} h/J_*\|+\Lambda^{-1/2}\|W^{-1}h\|
                                \le C_{S,c,p,D_0}\|W^{-1}G h\|.    \tag{4}
\]
Section~\ref{discrete} allows arbitrarily large $c$. Taking $c>ap$ pays for forward growth of $W$ in the primal estimate.

\paragraph*{A bounded conjugation through departure.}

Take $q_0=B e^{\lambda_0(\tau-S)}$, $0<\lambda_0\le\min(\lambda,a,1)$, with $B$ chosen below. Write $u=j(S-\tau)$ and let
\[
 Q=H\chi(X)e^{-\delta_1 u},\qquad
 q=Q_\tau=H\chi\delta_1 j e^{-\delta_1u},\qquad 0<\delta_1<\delta .
\]
Let $\chi$ rise smoothly from zero to one on $[R_1,2R_1]$ at scale $R_1$. Set $h=e^{-q_0/\lambda_0-Q} Z$. The square identity (6) of \S\ref{p46} for
\[
             Z_\tau+E,\qquad E=(\mathcal A_0-P)Z,\quad
                      P=c+D+q_0+q
\]
persists by differentiating the multiplier. The square controls
\[
  \mathcal L^2=\|Z_\tau\|^2+\|E\|^2+
             \int b (D/M_0+\lambda_0 q_0+\delta_1 j q)|Z|^2.      \tag{5}
\]
Choose $H$ large so the last term bounds $\|VZ\|$ on the tail by $\mathcal L/100$. Increase $B$ later for fixed intervals. Also $\|qZ\|\le C_H\mathcal L$.

The spatial commutators with $Q$ on $X\ge2R_1$ have coefficients bounded by
\[
   C_H(j/X)(1+u)e^{-\delta_1 u}\quad\text{on }Z_X,\qquad
   C_H(j/X^2)(1+u)^2 e^{-\delta_1 u}\quad\text{on }Z,
\]
by the derivatives of $j$ and bounded $\alpha,\beta$. Together these terms cost $(C_H/R_1)\mathcal L+C_{H,R_1}\|e^{\lambda_0(\tau-S)}Z\|$, decreasing $\lambda_0$ if needed and taking $R_1$ large after $H$. Indeed multiply $Z''+(3p_k^2-w)Z=b(E+PZ)$ by $b Z$ times the squared derivative majorant, smoothly cut on between $2R_1$ and $3R_1$. Keep the favorable sign of $P$. The unsquared majorant has derivative bounded by $C_H j(1+u)^2e^{-\delta_1u}/X^2$ including the cutoff. Integration by parts and Cauchy give squared derivative cost at most $C_H/R_1^2$ times $\|E\|^2+\int b\,j q Z^2$. For the mixed term the extra $b$ on $E$ bounds the squared multiplier times $b$ by $C_H j(1+u)^2 e^{-2\delta_1u}/X^2$. On fixed intervals off zero through $3R_1$ use interpolation as in \S\ref{p49}. Testing with localized $bZ$ bounds the gradient by $\epsilon\|E\|+C_\epsilon\|Z\|$ uniformly in $P\ge0$. Apply the common time factor on both sides. The same integration on the tail with $|b'|\le Cb/X$ handles $\beta Z_X$ as well.

For the remaining $\alpha\mathcal A_0Z$ use $E_0=E+qZ$, $P_0=c+D+q_0$ constant in space. We have
\[
                 \|\alpha\mathcal A_0Z\|
                  \le \tfrac14\|E\|+
                       C_S\|e^{\lambda_0(\tau-S)}Z\|+
                         \tfrac1{100}\mathcal L .                  \tag{6}
\]
Majorize $|\alpha|$ off zero by smooth $\phi\le1/12$ bounded by $C_S e^{\lambda(\tau-S)}/j$. Smooth the minimum of $1/16$ and $C_S e^{\lambda(\tau-S)}/j$ with a cutoff before $R_0$, keeping $|\phi'|+|\phi''|\le C_S e^{\lambda(\tau-S)}/j$. Test $Z''-bP_0Z=b E_0-(3p_k^2-w)Z$ against $\phi^2 P_0 Z$. Keep the gradient sign and integrate the other gradient term again to obtain $(\phi^2)''P_0 Z^2/2$. Choose a flat cutoff giving $|(\phi^2)''|\le C_S b\phi\, e^{\lambda(\tau-S)}$. Thus
\[
 \|\phi P_0 Z\|\le \|\phi E\|+\|\phi q Z\|+
                                   C_S\|e^{\lambda(\tau-S)} Z\| .
\]
The Dirichlet trace kills the right endpoint term. Add $\alpha E_0$ to obtain (6) since $\phi q\le C_{S,H}e^{\lambda(\tau-S)}$. All preceding commutator and multiplier constants are independent of $B,c$. Increase $B$ to absorb fixed errors via $\sqrt{\lambda_0q_0}$ in (5), taking $\lambda_0\le 2\lambda$ and reducing it in preceding bounds as needed. Then $\mathcal L\le C_S\|Gh\|$ and Hardy on $Z$ yields the first assertion.

For small $D,q_0$ the proof of (3) of \S\ref{p47} places $P_0$ in a spectral gap around $c$ for the slice's stationary operator. For nonresonant $c>0$ use the singular-end asymptotics (3) of \S\ref{p09} and the exclusion at diverging centers of \S\ref{p10}, which persists under bounded nonnegative shifts as in \S\ref{p47}. With $\|qZ\|$ controlled, the spectral theorem bounds $Z$ there by $E_0$. Elsewhere (5) suffices at cost $O(\sqrt\Lambda)$, proving (3).

\paragraph*{Motion of a power weight.}

For (4) correct multiplication by a smoothed angle variation. Keep $B,H,R_0,R_1$ fixed, allowing constants to depend on them. For logarithmic derivative bounds uniform in large $R_2$ take $\chi_2$ rising smoothly from zero to one on $[1,2]$ and use
\[
     W_2=(1+e^{a(\tau-S)}\,\ell_2(X)/R_2)^p,\quad
     \ell_2=X\chi_2(X/R_2),
       \qquad \sigma=\frac{e^{a(\tau-S)}X/R_2}{1+e^{a(\tau-S)}X/R_2}.
\]
This is comparable to $W$ at fixed $R_2$. Positive-order logarithmic derivatives through order three cost $C_{a,p}\sigma$ times $X^{-1}$ per spatial derivative. Let $a_1,\beta_1$ vary the action and angle at $p_k$ in direction $(Z,Z_X)$ as in \S\ref{p16}. Let $S_1$ convolve in $X$ with a fixed smooth even unit bump, reflecting $\beta_1$ oddly at $N$. Set
\[
 U_1=Z+T Z,\qquad T Z=(W_2'/W_2)p_k S_1\beta_1,\qquad
                    h=e^{-q_0/\lambda_0-Q} W_2 U_1.                \tag{7}
\]
Moving the $Z$ derivative in $\beta_1$ to the kernel gives operator norm $O_{a,p}(1/R_2)$ for $T$ on spatial $L^2_b$, also with two output spatial derivatives or one time derivative on its coefficients. Stationary quantities have bounded derivatives there, and odd $p_k,Z$ give odd $\beta_1$ under reflection. Thus $1+T$ is uniformly invertible at each time and preserves the Dirichlet trace both ways since $p_k(N)=0$. Smooth tests retain enough regularity by inverting first in $L^2_b$ then substituting the smoothing term. The fixed tail avoids the moving wall.

\paragraph{The tail estimate.}

Here take $D\le D_0$. At a fixed time let $\|\cdot\|_b$ denote the spatial norm and write
$L_*=\|E\|_b+\|qZ\|_b+\|Z_\tau\|_b+\|\sqrt{jq} Z\|_b$,
$H_*=\|\sigma Z\|_{b,X\ge R_2/2}$ and $T_*=e^{a(\tau-S)}\|Z\|_b$. Extending the $H_*$ region a fixed distance left costs $CT_*$. Take $R_2$ so large that $j\gg1+\sup P_0$ throughout. With constants independent of $c,D_0$ we have
\[
 \|\sigma (|Z|+|Z'|)\|_{b,X\ge R_2/2}
                 \le C(H_*+T_*+R_2^{-1}L_*),
\]
\[
  \|\sigma a_1\|_{L^2(dX),\, X\ge 3R_2/4}^2+c H_*^2
               \le C\{ (H_*+T_*+R_2^{-1}L_*)^2+
                          (H_*+T_*+R_2^{-1}L_*) L_* +c T_*^2\}.   \tag{8}
\]
For the first estimate test with $b\sigma^2 Z$ cut on above $R_2/4$, keeping the sign of $P_0$. Differentiating the cutoff times $\sigma$ costs $O(\sigma/X)$. For the second use (6) of \S\ref{p16} at stationarity. It gives $(a_1\beta_1)^\prime=A_0^{-2}a_1^2+w(V_{\theta\theta}\beta_1^2-V_{II}a_1^2)+(Z-2\mathcal U_I a_1)LZ$ with $V=\mathcal U^2/2$. Multiply by $\sigma^2$ times a cutoff square rising on $[R_2/2,3R_2/4]$. The boundary term at $N$ vanishes. Pay for the differentiated multiplier with a small fraction of the action integral and $C\int b\sigma^2(|Z|+|Z'|)^2$ since $j\le CX^2$. The latter also covers $w$. In the last term pair $LZ=b(E_0+P_0 Z)$ with $Z-2\mathcal U_I a_1$. The $E_0$ contribution gives the mixed product in (8). Keep half the positive $bP_0 Z^2$ integral, using the rest and $C bP_0 a_1^2$ for the cross term. Absorb the latter in the action by $j\gg P_0$. Adding $cT_*^2$ for the transition proves (8).

Consequently for any $\epsilon_1>0$ we can choose $c$ sufficiently large, then $R_2$ sufficiently large, so that
\[
 H_*+\|\sigma a_1\|_{L^2(dX),\, X\ge3R_2/4}
                       \le \epsilon_1 L_*+C_{c,\epsilon_1} T_* .    \tag{9}
\]
To reduce transition losses replace $e^{a(\tau-S)}$ in $W_2,\sigma$ by $\varepsilon_2 e^{a(\tau-S)}$, $0<\varepsilon_2\le1$. By cutoff support every $T_*$ in (8)--(9) gains this factor without changing constants. Comparability to $W$ holds for each fixed $\varepsilon_2$.

\paragraph{Cancellation and absorption.}

The additional commutator of the main normal part is
\[
 \mathcal C Z=W_2^{-1}\mathcal A_0(W_2 U_1)-\mathcal A_0 Z.
\]
Since $(\partial_{XX}+3p_k^2-w)p_k=2p_k^3$, its terms with just one derivative of $W_2$ combine to
\[
        2 j(W_2'/W_2)\{Z'+p_k^3 S_1\beta_1\}.
\]
Terms with at least two weight derivatives cost $C_p(H_*+\varepsilon_2 T_*)$ in $b$ norm by the unit kernel bound and $j/X^2\le C$. Differentiation of $S_1\beta_1$ costs at most $C_p$ times the \emph{unweighted} spatial $L^2$ norm of $\sigma\beta_1'$ above $3R_2/4$ since $\sqrt j/X$ stays bounded. Replacing $S_1\beta_1$ by $\beta_1$ costs the same by the unit integral identity. For stationary amplitude $A_0$ we have
\[
 Z'=2p_k'a_1/A_0^3-p_k^3\beta_1/A_0,\quad
 |\beta_1'|\le C\{|a_1|+X^{-2}(|Z|+|Z'|)+b|E_0+P_0 Z|\}.
\]
Now $A_0=1+O(X^{-1})$ on the tail by $A_0(N)=1+O(K^{-1})$ and integrating the derivative. Thus the remaining norm of $\mathcal C Z$ costs at most
\[
   C_p\{\|\sigma a_1\|_{L^2(dX),X\ge3R_2/4}
          +H_*+\varepsilon_2 T_*+R_2^{-1}(L_*+P_0 H_*)\}.
\]
By (9), taking $R_2$ above a large multiple of $\sup P_0$, this is at most $\epsilon_3 L_*+C_{c,p,D_0,\epsilon_3}\varepsilon_2 T_*$ for any fixed $\epsilon_3>0$, also for $\alpha\mathcal C Z$.

Dividing (1) by the multiplier in (7) adds $T Z_\tau$, $(\partial_\tau T)Z$ and $(\partial_\tau\log W_2)U_1$ to the time term. The last coefficient is $O_{a,p}(\sigma)$ and all three obey the same small bound. Also $P_0 TZ$ costs $C_p P_0 R_2^{-1}(H_*+\varepsilon_2 T_*)$. Multiplying $TZ$ by $q,V$ costs $O_{H,S,p}(1/R_2)\|\sqrt{jq}\,Z\|_b$. Indeed $j$ varies relatively by $O(1/R_2)$ on tail unit intervals, so central $j e^{-\delta_1u}$ even times fixed powers of $u$ is bounded by a fixed multiple of $j e^{-\delta_1u/2}$ throughout. For $Q$ commutators use the preceding $Z,Z'$ estimates, the kernel bounds on $TZ,(TZ)'$ and the extra $(W_2'/W_2)U_1$ at the same cost. Increasing $R_2$ controls errors from bounded $\gamma,\beta$ on $TZ$ and the logarithmic derivative. Remaining terms use the unweighted proof. Integrate with $\|L_*\|_{L^2_\tau}\le C_H\mathcal L$. Choose $\epsilon_3$ small, then $c,R_2$ large, finally $\varepsilon_2$ small, paying for $T_*$ by (5) since $\lambda_0\le a$. This controls all of (5) on the transformed test. Hardy and the spectral argument for $Z$ yield (4).

\paragraph{Extra coefficients.}

For $c$ as in (3), both the $J_*$ estimate and (3) allow the $O(\epsilon)$ adjoint pullback errors of \S\ref{p49}. Indeed (4) of \S\ref{p46} for the first two spatial derivatives and (3) of \S\ref{p49} allow $P_0,E_0$. Spatial derivatives on $e^{-Q}$ cost bounded factors on the tail and vanish before transition. For an $O(\epsilon/X)$ coefficient of $\mathcal A_0$ as there, charge $D/X$ by (3) there, $q$ by (5), $q_0,c$ by fixed constants. Thus (3) here bounds extra cost by $C\epsilon\sqrt\Lambda\mathcal L$, absorbed for $\epsilon\sqrt\Lambda=o(1)$. Absorb potential changes $O(\epsilon)j e^{-\delta u}$ on the late slab by (5) and the compact estimate.

For (4) the same bounds hold at fixed $D\le D_0$ with bounded scaled transverse derivatives, even for matrix entries between these modes. Each extra term divided by $W$ costs at most $C\sqrt\Lambda$ times coefficient size in the indicated units times $\|W^{-1}Gh\|$ for the input mode. For second normal derivatives apply $\mathcal C$ and the $E_0$ bounds for $\mathcal A_0$ on (7), the $Q$ commutator estimates and division by $j$ on the tail for unscaled derivatives. Use the kernel and elliptic bounds for first derivatives. The same estimates with the extra time terms in (7) control $W^{-1}h_\tau$. These perturbations may lack the time decay of (2), hence the explicit $\sqrt\Lambda$ cost below.

\subsection{A gain for the amplitude and the time derivative}\label{p51}

This gain brings the coefficient of $\mathcal A_0$ in (1) of \S\ref{p50} into the required class independently of transverse frequency.

\paragraph*{Iteration of the phase estimate.}

With the scaled bounds of \S\ref{p15}, assume the same approach to the unit annulus, bounded phase discrepancy and source $g$ of norm $O(L^{-2})$ on each unit box. For $0<\vartheta<1$ on smaller boxes,
\[
                           |a|\le C_\vartheta L^{-1+\vartheta}.     \tag{1}
\]
For background $U$, the field $U_X$ has residual $b_X U_t+w_X U$ up to sign, $O(L^{-3})$ after division by microscopic mobility. Its action variation is the action derivative $O(L^{-2})$. On a centered interior box of large parabolic radius $r\le L$ let the linearized field $z$ have sup at most one and forcing at most $\delta r^{-2}$. For small fixed $0<\theta<1/4$ some uniformly bounded $d$ satisfies on radius $\theta r$
\[
                       |z-d U_X|\le \theta^{1-\vartheta}.
\]
Choose $\theta$ first, then small $\delta$ and large minimum $r$. Otherwise along $\delta\to0$, $r\to\infty$, phase compactness of \S\ref{p15} gives $z=\mathcal U_\theta\beta+o(1)$ uniformly on scaled interior boxes and $U_X=A_{\rm osc}\mathcal U_\theta$, $A_{\rm osc}\to1$. The universally bounded interior limit angle solves $b_\infty\beta_t=3\beta_{xx}$, with oscillation at most $C\theta$ on radius $\theta$ by smooth coefficient bounds. Take $d$ its central value and $C\theta<\theta^{1-\vartheta}/2$. Use odd extension at the wall when needed.

From a fixed smaller box iterate on radii decreasing by $\theta$, subtracting multiples of $U_X$ and dividing the remainder by $C_0(r/L)^{1-\vartheta}$. The accumulated coefficient is $O(C_0)$ by geometric summation, so normalized forcing times $r^2$ costs $C/C_0+C/L$. Iterate to fixed radius. A unit gradient estimate gives the same error for the central first derivative. Since the subtracted part has action variation $O(C_0 L^{-2})$, (1) follows.

Let $v_b$ solve with force $F_b$, and $v$ obey the pre-correction bounds for $v_0$ of \S\ref{p61}. In that application $v=v_0=p_k+(U-p)$ with $U$ the truncated incoming profile. In particular its graph satisfies (5) of \S\ref{p48} on the tail with $b_v=e^{7\tau}X^{-1.05}$, and $|v-p_k|\le Ce^{7\tau}X^{1.9}$ near zero. We take (2) below as hypotheses, including the indicated fixed unit derivatives. The normal force uses $(v_b)_\tau-F_b$, with $F_b=O(e^{6.6\tau}X^{-1.05})$ including unit spatial derivatives on the tail. We verify this setting in \S\ref{p61}.

Put $B_1=e^{6.6\tau}X^{-1.03}$ on the large tail. Then
\[
\begin{aligned}
 |v_b-v|+|(v_b-v)'|&\le C_S B_1 ,\\
 |\partial_\tau(v_b-v)|+|\partial_X\partial_\tau(v_b-v)|
                                         &\le C_S B_1\sqrt j ,\\
 |A_{v_b}-A_v| &\le C_S B_1 j^{-0.49}.
\end{aligned}                                                          \tag{2}
\]

\paragraph*{Consequences for the linear estimate.}

Apply the stationary chart of \S\ref{p48} to $v_b$ with fixed transition sufficiently remote after choosing $S$. Its input graph $z_s$ and position $T_s$ use equal oscillator angles on the tail. By (2), the comparison bounds above and \S\ref{p11},
\[
 \begin{aligned}
 |z_s|+|z_s'|+|T_s-X|&\le C_S B_1,\\
 |(T_s)_\tau|+|(z_s)_\tau|&\le C_S B_1\sqrt j,\\
 |(T_s)_X-1|+|(T_s)_{XX}|+
       |v_b(\tau,T_s)-p_k(X)|&\le C_S B_1 j^{-0.49}.
 \end{aligned}                                                         \tag{3}
\]
The last two lines retain their bounds under one $X$ derivative. Indeed the stationary amplitude derivative is $O(X^{-2})$ and the matched-angle difference costs $O_S(B_1 j^{-0.49})$ by (2) and the sharper comparison amplitude bound of \S\ref{p61}. The normal force $v_b''+v_b^3=w v_b+((v_b)_\tau-F_b)/j$ differs from the stationary one at equal or matched positions by $O_S(B_1/\sqrt j)$, also with fixed spatial derivatives at equal positions. Insert this into $T_\theta=H-q_{\rm osc}J_1$, $H_\theta=q_{\rm osc}'J_1$ with $J_1=-H^3 T_\theta(v_b''+v_b^3)$. Differentiate and absorb the small multiple of the highest derivative of $J_1$. For matched position in time use (2). For unit Hölder control of the amplitude gain use the spatial force identity and ordinary time derivative $O_S(B_1\sqrt j)$ on differences, hence $O_S(B_1/\sqrt j)$ on unit time scales. The remaining bounds follow as above.

Since $j\le CX^2$, $j B_1 j^{-0.49}\le C_S e^{6.6\tau}$. Thus the scalar adjoint pulled back to $T_s$ satisfies (1)--(2) of \S\ref{p50} initially with $V=0$. Indeed the relative principal change is $O_S(B_1/X+B_1 j^{-0.49})$, and the first-order coefficient is $-(T_s)_\tau/(T_s)_X-j(T_s)(T_s)_{XX}/(T_s)_X^3$. On the fixed transition the same formulas give fixed constants and small principal change by taking it remote. At the small end the potential difference times $j$ costs $C_S e^{6.6\tau}$. At exit \S\ref{p63} adds admissible $V$ and a bounded term on the last unit slab since $R^2\asymp j$ and $|h|\asymp S-\tau$ there. Include the bounded part below the tail in $\gamma$.

\paragraph*{A stronger local time estimate.}

The same argument leading to (1) gives for a unit bounded linearized field with source $O(L^{-2})$ in microscopic unit $C^\alpha$, including the first spatial derivative in that norm,
\[
                \|y_t\|_{C^\alpha_{\rm unit}}+
           \|y_{Xt}\|_{C^\alpha_{\rm unit}}\le C_\vartheta L^{-2+\vartheta}.
                                                                    \tag{4}
\]
Use the scalar backgrounds of \S\ref{p15} with $U_t,U_{Xt}$ and needed unit derivatives $O(L^{-2})$, smooth scaled coefficients and possible residual $O(L^{-5})$ with derivatives. For \emph{affine} limiting angle use the two fields at center $X_0$
\[
            U_X,\qquad S_0=U+(X-X_0)U_X .
\]
On radius $r\le L$ their residuals are $O(L^{-3})$ and $O(L^{-2})$ including one spatial derivative in unit Hölder norms. In the spatial operator minus $b\partial_t$ the terms free of $X-X_0$ give $2U^3+2U''=2(wU+b U_t)$ up to the small residual. On large scaled boxes $S_0/r=z U_X+o(1)$ for $z=(X-X_0)/r$. Interior heat estimates approximate the limiting angle on parabolic radius $\theta$ within $C\theta^2$ by its first spatial Taylor polynomial at the center. Subtracting bounded multiples of $U_X,S_0/r$ thus improves by $\theta^{2-\vartheta}$.

Iterate with divisor $C_0(r/L)^{2-\vartheta}$. Geometric summation gives accumulated coefficients $O(C_0)$ on $U_X$ and $O(C_0/L)$ on $S_0$, so the scaled source costs $C/C_0+C/L$. On the last fixed box the remainder and its source in the required unit norms cost $O_\vartheta(L^{-2+\vartheta})$. Apply interior Schauder to the remainder and its spatial derivative. The subtracted combination has time derivative $O(L^{-2})$ there including one spatial derivative, proving (4). Reflect at Dirichlet endpoints only for smoothly reflecting backgrounds and odd forcing. No smooth reflection of general geometric coefficients is needed.

\subsection{Prescribing the scalar force in the contact coordinates}\label{p52}

Fix $S$ and let $k\to\infty$. Use the flat torus, reference lift, Fourier norm and $\epsilon=(1+\log\Lambda)/\Lambda$ of \S\ref{p48}. The scalar output $v_b$, force $F_b$, graph $z_s$ and map $T_s$ of \S\ref{p51} may depend on $k$. Assume the fixed derivative and small-end bounds of \S\ref{p61}.

\subsubsection*{The modified band estimate}

\S\ref{p47} holds with potential $3v_b^2$ in place of $3v^2$ up to $S+1/10$, with exponents
\[
                  c_1=6.35,\quad m_2=1.02,\quad
                  \sigma=1.8,\quad \delta_*=0.8.
\]
Here $3m_2(m_2+1)<6.35$. Subdivide an extension of length $1/5$ in the same proportions as the previous length two. For both Hilbert estimates use \S\ref{p50} with $V=0$, the coordinate change of \S\ref{p51} and the spectral gap at $c_1$. The small-end comparison persists. On large-position boxes in \S\ref{p47} use $|(v_b)_\tau|+|(v_b)'_\tau|\le C_S$ by (2) of \S\ref{p51} and assume background force $O(L_{\rm box}^{-3})$ with fixed spatial derivatives in microscopic units. As checked in \S\ref{p61}, the energy identity of \S\ref{p15} adds only a force term without time differentiation. This includes the extra spatial derivative and cutoff of \S\ref{p48}. Write $B_2$ for this weight and $\mathcal I_s y=\mathfrak m_s^{-1}y(T_s)$ for the chart differential.

\paragraph*{Choice of incoming forcing in the chart.}

Use the stationary chart, normalization $\mathfrak n$ and lift of \S\ref{p48}. Place the contact transition beyond all moving boundaries through $S+1$, keeping the chart plain on the lift. Subtract in the normalized equation
\[
        \mathfrak n(z)
         \{ F_b(\tau,T_s)+F_b'(\tau,T_s)(T-T_s)\}.                 \tag{1}
\]
Here $T$ is the output position of $z$. Differentiating $F_b$ only at the scalar graph cancels changes in both evaluation and normalization of the scalar residual while retaining analytic dependence on graph jets for merely smooth forcing. At $z_s$ without lift the residual vanishes. Since variation at fixed output is $y$, its differential on $\mathcal I_s y$ equals $\mathfrak n(z_s)[(D_\#-\mathcal A_{v_b})y](T_s)$ even on the fixed transition. In the plain region (1) has zero differential.

Fix a band $|\xi|\le C_1\Lambda$, with $C_1$ any fixed constant. Use
\[
          z=z_s+z_f+\mathcal I_s y
\]
with $z_f$ the stationary flat reference for the given data, uncut at the distant end. We verify (6)--(7) of \S\ref{p48} in the new norms after subtracting (1). On the core let $B_1=e^{6.6\tau}X^{-1.03}$. Then
\[
 \begin{aligned}
 |z_s|+|z_s'|+|\eta_s|&\le C_S B_1,\\
 |\delta h_s|+|\delta J_s|&\le C_S B_1 j^{-0.49},\\
 |(z_s)_\tau|&\le C_S B_1\sqrt j .
 \end{aligned}                                                         \tag{2}
\]
Here $\eta_s,\delta h_s,\delta J_s$ measure differences from stationarity as in (2) of \S\ref{p48}. The extra spatial derivative follows by (3) of \S\ref{p51} and the angle identities. The coefficients of $\mathcal I_s,T_s$ in (6) of \S\ref{p48} likewise satisfy the bounds including time derivatives of first spatial derivatives. At $y=0$ pair the flat reference factor $O(\epsilon/X)$ with $O_S(B_1\sqrt j)$ to get $C_S\epsilon B_1$, also sufficient for the remaining terms of (4) of \S\ref{p48}. Here $B_1/B_2\le C_S e^{(6.6-c_1)\tau}$. On the transition use $O_S(\epsilon e^{6.6\tau})$. In (1) terms without graph variation cancel. Terms with a flat-reference factor gain $O(\epsilon)$ and lie on the late slab with force and spatial derivatives $O(X^{-1.05})$. These estimates persist under required spatial differentiation in unit norms. At the small end use
\[
 |v_b-p_k|\le C_S\min(X^{1.86}, e^{6.6\tau}X^{-0.75})
            \le C_S e^{\kappa_0\tau}B_2
\]
for some $\kappa_0>0$ by (7) of \S\ref{p61} and interpolation. After removing the differential, new differences from (1) carry the perturbation size and bounded coefficients with the required tail decay. This gives (7) of \S\ref{p48}, including summation with the time moment at zero.

Band contraction gives $\|y\|_{\mathcal Y}\le C_{S,C_1}\epsilon$ and real values on the real torus. The graph, $T$ and $\mathcal U(\tau,T,p)$ are analytic in the transverse input variable with these bounds on a smaller strip. The reference fixes the radius before choosing $C_1$. The normalized output residual evaluated at $T$ is
\[
        F_b(\tau,T_s)+F_b'(\tau,T_s)(T-T_s)+\mathcal E_{\rm hi}.   \tag{3}
\]
In \emph{input} coordinates on a smaller fixed strip the last term costs $C_{S,C_1}e^{-\rho C_1\Lambda} B_2$ in source regularity, with $\ell/\Lambda$ at the small end. Use the spare radius for $(1-\Pi)$ before multiplying by bounded analytic normalizations. We may decrease $\rho>0$ independently of $C_1$. The extra spatial derivative cutoff may start in any fixed plain interval above the wall.

\paragraph*{Coefficients of the adjoint.}

At stationary input the change from scalar adjoint pulled back by $T_s$ to full adjoint pulled back by $T$ obeys the final perturbation estimates of \S\ref{p50} at size $C_{S,C_1}\epsilon$ in exponentially weighted sums of Fourier coefficient suprema. Pull back the test without density. On the tail use (2) of \S\ref{p49} with $v_b,T_s$ replacing $v,T_v$. This uses bounded derivatives of $T_s$ and inverse amplitude from (2) above and the stronger estimate
\[
 |\delta J_s|+|\partial_X\delta J_s|
           \le C_S B_1/\sqrt j
\]
from the matched force of \S\ref{p51}. Thus scalar distortions of $T_X,H_1$ from stationarity are $O_S(1/j)$ with one spatial derivative. Apply (2) of \S\ref{p48} to the flat core perturbation. For $\mathcal I_s y$ the substitution of \S\ref{p49} gives $|L(\mathcal I_s y)|+|\partial_X L(\mathcal I_s y)|\le C_{S,C_1}\epsilon/j$ since $B_2\sqrt j\le C_S$. Thus $j$ times the extra second derivative of $T$ and the extra matched potential difference are $O_{S,C_1}(\epsilon)$ as in (2) of \S\ref{p49}. Relative principal coefficients differ by $O_{S,C_1}(\epsilon/X)$, with transverse cross derivatives and time change bounded as there. Use the smooth chart on compact ranges and (3) of \S\ref{p48} at the plain end. We compare at equal input positions without complex inversion for both the band and unweighted corrections.

\subsection{Inverses with the radial coefficients}\label{p53}

In \S\ref{p43} take $s=\log\hat t$, $\tau=M_0(s-s_*)$, $d_\nu=\nu\hat t a/M_0$, $\nu\ge0$ with $a$ from (4) there. Use $j,w$ of \S\ref{p11}, the endpoint of \S\ref{p44} and $b_\lambda=1/(j\lambda)$. Uniformly to fixed $S$ with a slight fixed incoming enlargement,
\[
 |\partial_\tau\log b_\lambda|\le C\Lambda^{-2},\qquad
  \partial_\tau(b_\lambda d_\nu)\ge c_0 b_\lambda d_\nu/M_0,\qquad
       d_\nu\asymp D=\nu\hat t/M_0 .
                                                                    \tag{1}
\]
Indeed $(\log\lambda)_s=O(\hat t)$ and $s$ has been chosen by the front location. The curvature term of \S\ref{p43} in fast time is $V_1/M_0=O(\Lambda^{-2})$.

\paragraph*{Weighted adjoint.}

Use (3)--(4) of \S\ref{p50} with $\lambda\mathcal A_0,d_\nu,b_\lambda$ replacing $\mathcal A_0,D,b$. The primal density $b_\lambda$ adds $\partial_\tau\log b_\lambda$ to the test equation. In the square take $E=(\lambda\mathcal A_0-P)Z$, $P=c+d_\nu+q_0+q$. The gradient and stationary potential cross terms persist since $b_\lambda\lambda j=1$, with favorable moving trace. Multiplication gives $\partial_\tau(b_\lambda P)$, controlling a fixed fraction of the positive terms in (5) of \S\ref{p50} minus $Cc\Lambda^{-2}b_\lambda$ by (1) and the lower bound on $j$ on the support of $q$. For the slice spectral estimate write
\[
        (\mathcal A_0-c)Z=\lambda^{-1}(E+qZ)
                    +[(c+d_\nu+q_0)/\lambda-c] Z .
\]
For sufficiently small $D,q_0$ on the early ray and large $\Lambda$ absorb the last term by the flat spectral estimate at nonresonant $c$. Elsewhere use (1) and the $q_0$ term. Thus $\|Z\|\le C_c\sqrt\Lambda\,\mathcal L$ before charging the negative error, which can now be absorbed together with both small zeroth-order terms, retaining the time moment.

For (5)--(6) of \S\ref{p50} use the same logarithmic derivative bounds for $b_\lambda$. In (6) there use $P_0(X)=c+d_\nu(X)+q_0$, replacing $(\phi^2)''P_0$ by $(\phi^2P_0)''$. Division by $P_0$ gives the same bound since $|\partial_X^i d_\nu|\le C_i d_\nu X^{-i}$ for $i=1,2$. Constants remain independent of $B,c$. For transverse derivatives use spatially constant multiplier $D$ as in (3) of \S\ref{p49} since $P\ge c_0D$. With the power weight $D$ is bounded, so use $b_\lambda P_0$ in the action identity for (8) of \S\ref{p50}. Other commutators change only by bounded $\lambda$, proving the nonresonant estimates.

\paragraph*{Pulling back the test equation.}

Retain the \emph{flat} scalar background $v_b$ and position $T_s$ of \S\ref{p51} with exit additions when needed. In input variables use $\lambda(X)\mathcal A_0$ and shift $d_\nu(X)$. In the core the extra relative normal coefficient costs $C_S\hat t B_1/X$, hence $O_S(e^{6.6\tau})$ even multiplied by $j$. Place the transition far enough for relative smallness. The potential comparison gains the factor $\lambda(T_s)$, with $-V_1/M_0$ and the extra density derivative small. For the shift use
\[
 |d_\nu(T_s)-d_\nu(X)|
        \le C_S D\,\sqrt{\hat t/\ell_X}\,/X                        \tag{2}
\]
from the transition onwards and zero before it. For $T-T_s$ the corresponding estimate gains $O(\epsilon)$ in analytic coefficient sum. Since $\sqrt j\asymp X\sqrt{\ell_X/\Lambda}$, (2) costs $O_S(D/(\Lambda\sqrt j))$, absorbed by (3) of \S\ref{p49} and $\|\sqrt D Z\|\le C\sqrt\Lambda\mathcal L$. For bounded $D$ with power weight absorb directly. Rotational cross derivatives as in \S\ref{p49} carry bounded outside factor $a(T)$, whose change on pure angular second derivatives is included in (2). Taking the adjoint in Gaussian coordinates before pullback avoids differentiating $a$.

This covers the scalar comparison and its transverse perturbation under \S\ref{p52} and \S\ref{p56}. For (1) of \S\ref{p57} pair in reference measure $b(X)$ with $m_T=b_\lambda(\tau,T)T_X/b(X)$ and its scalar counterpart. Include the density derivative at output. Its analytic chart difference obeys the same perturbation bound. The scalar comparison need not solve the curved equation.

\paragraph*{Pointwise estimates for bounded shifted frequencies.}

Use the primal equation with principal $\lambda j$, potential $\lambda j(3v_b^2-w)-V_1/M_0$, shift $d_\nu$ and flat forced background. The modification of \S\ref{p47} in \S\ref{p52} holds for $c_1=6.35$, $m_2=1.02$ or $1.01$. Use both Hilbert estimates above with $c=6.35$ before exit. Near zero $\lambda=1+O(\Lambda^{-1})$ and the negligible extra potential preserve the sign estimate. Below the small cutoff the strict potential margin keeps the homogeneous energy with density $b_\lambda$ decreasing despite its small density derivative. At compact centers use regularity with uniform scaled coefficients.

For \S\ref{p15} at large centers the time factors for linearized and background normal forces are $b/\lambda$ and $b$. By \S\ref{p43} their ratio tends smoothly to one on scaled boxes with bounded scaled derivatives. In microscopic time $v$ the variation energy identity pairs the varied force $B y_v+g$, with smooth scaled $B\asymp1$, against $D\mathcal U\,\xi_v=y_v-D^2\mathcal U[(I_v,\theta_v),\xi]$. This preserves the time square sign and error bounds, with the original coefficient on background terms. Derivatives on $B$ satisfy the scaled bounds above. The stress mismatch times length squared is $o(1)$ by $[y_v]_2=O(R^{-2})$. Killing has a locally constant scaled limit since $D$ is bounded, $X|a_X|=o(1)$ and $|\partial_\tau a|\le C/M_0$. Under odd extension at $N$ the extra coefficients need only spatial Lipschitz bounds and bounded time derivatives. Energy uses at most one spatial derivative, and the primitive for the limit uses the smooth background coefficient. Use one-sided boundary estimates for unit regularity. For the extra derivative take forcing with zero trace and first spatial derivative in $C^\alpha$, so $y''=0$ at the wall. In the time-difference proof of \S\ref{p15} variable principal coefficient adds a unit coefficient difference $O(R^{-2})$ times $y_v$ in the divided equation, bounded by unit Schauder. In time convolution use also its spatial derivative, bounded by unit $C^{3+\alpha}$ on the half box with smooth one-sided coefficients and homogeneous Dirichlet data. This preserves the unit $O(1/R)$ bounds on $y_v,y_{Xv}$ and proves the pointwise assertions with the same cutoffs.

\subsection{The geometric error and the incoming graph}\label{p54}

In \S\ref{p43} fix $S$ and the \emph{flat} comparison of \S\ref{p61}. Use common inputs $X,\tau$ and wall $d(\tau)$ despite different physical maps. Write $v_b,F_b$ for the normalized flat incoming field and residual, $z_s,T_s$ for graph and position. Assume (3) of \S\ref{p61} with first power large enough for \S\ref{p55}. On the band $l\le C_1\Lambda$ of \S\ref{p42}, $D=\nu_l\hat t/M_0$ stays bounded on the ray.

\paragraph*{The time derivative needed for the linear geometry error.}

On the large tail assume
\[
     |\partial_\tau v_b|+|\partial_X\partial_\tau v_b|
       +|\partial_X^2\partial_\tau v_b|
                 \le C_S e^{6.6\tau} X^{-1.02} .                   \tag{1}
\]
This includes unit Hölder bounds and follows with a fixed margin at the endpoint by (6) of \S\ref{p61} since $j^{0.005}\le CX^{0.01}$.

\paragraph*{The forced radial graph.}

From the normalized residual of \S\ref{p45} divided by $M_0$, subtract (1) of \S\ref{p52} with $F_b$ and the new normalization. For output position $T$ the requested \emph{output} forcing is
\[
                     F_b(T_s)+F_b'(T_s)(T-T_s).                   \tag{2}
\]
At the scalar graph, without lift, the output residual after this subtraction equals
\[
     E_b=-(\lambda-1)((v_b)_\tau-F_b)+(V_1/M_0)v_b .
\]
At stationarity the residual is $(V_1/M_0)p_k$ \emph{before} subtracting the force. In combining perturbations charge only the geometric difference since \S\ref{p45} already accounts for this stationary defect.

Take $z=z_s+z_f+\mathcal I_s y$ as in \S\ref{p52} with radial $z_f$. Use the inverse and image pullback of \S\ref{p53} at $v_b$ with $c_1=6.35$, $m_2=1.01$. Beyond this linear part the base differential on $\mathcal I_s y$ contains only
\[
    \delta\mathfrak n\, E_b(T_s)+\mathfrak n_s E_b'(T_s)\delta T .
\]
The $F_b$ terms cancel. These extras cost $C_S\Lambda^{-1}$ times the unit solution source majorants of (6)--(7) of \S\ref{p48}, including one weighted spatial derivative. Indeed by (1) and \S\ref{p43}, $E_b$ is $O_S(\Lambda^{-1})$ with two spatial derivatives from the transition onward, and the graph terms vanish below it.

Two further changes to (7) of \S\ref{p48} matter.

\par\smallskip\noindent\(\bullet\)\enspace At $y=0$ subtract the exact $z_f$ equation and stationary residual. In the core $E_b(T_s)$ differs from $(V_1/M_0)p_k$ in unit norms through one spatial derivative by at most
\[
                C_S\Lambda^{-1}e^{6.6\tau}X^{-1.02}.
\]
Use (1) on the first term and (3) of \S\ref{p51} including normalization and position changes on the second. Keep the time bound on the fixed transition. At the plain small end use $v_b-p_k$ and the bound on $(v_b)_\tau$
\[
 C_S(\ell_X/\Lambda)
          \min\{ X^{1.86},\,e^{6.6\tau}X^{-0.75}\}.
\]
This follows from (7) of \S\ref{p61} on boxes of radius comparable to $X$ and time radius $\Lambda/\ell_X$, with zero trace for $v_b-v_0$. These errors have summable time moment relative to $B_2$ by \S\ref{p52}. The lift solves its ordinary equation. Use the unlifted reference equation only above $d$, without cutoff commutator.
\par\smallskip\noindent\(\bullet\)\enspace Other mixed terms obey (4) of \S\ref{p48} with bounded analytic coefficients. Normalization keeps the $J$ term affine, while $V_1/M_0$ adds bounded zeroth-order terms with exponentially decaying differences between $z_s$ and stationarity. In angular second derivatives $z_s$ changes $a(T)$ by $O_S(B_1/X)$. Extra unscaled derivatives give $O(\epsilon)$ for fast transverse derivatives of $z_f$, and $z_s$ has none. At $y=0$ these products pay the time moment by $B_1/B_2\le C_S e^{0.25\tau}X^{-0.02}$. The largest remaining term, $(z_s)_\tau$ times a coefficient change from $z_f$, obeys the same bound by (2) of \S\ref{p52}. For differences, angular second derivatives are bounded band multipliers before coefficient multiplication. Bound coefficient variations by jet sizes ($\eta/X,\delta h,\delta J$ on the tail) and pay $1+\sqrt j$ on the time derivative as in (7) of \S\ref{p48}. Spatial differentiation preserves the geometric tail bounds. The source vanishes at $N$ since $q_{\rm osc}=0$, graph displacement and time and angular value derivatives vanish, and the remaining spatial expression is affine in $J$ with the same highest derivative as the subtracted linear part. Hence the source extends oddly in $C^{1+\alpha}$. Radial coefficients need only the one-sided regularity of \S\ref{p53}.

Contract as before in the norm of \S\ref{p42}. The zero-input term costs $O_{S,C_1}(\epsilon)$ with time moment, and the extra Lipschitz cost $C_S/\Lambda$ is absorbed even after $\sqrt\Lambda$. Thus (3) of \S\ref{p52} holds for the radial equation with (2), including exponential tail and coefficient bounds. Principal and matched potential cancellation uses the same oscillators since the $J-H$ identities are those of \S\ref{p39} and $\lambda(T)$ multiplies both second derivative and cube. The extra relative coefficient from $T_s$ to $T$ costs $C\hat t\epsilon/X$. Use (2) of \S\ref{p53} for the angular shift. This imposes no actuator phase normalization.

\subsection{Joining the inner equation to the exterior heat flow}\label{glue}
We join after finite-band correction, using radii and ordinary lift from \S\ref{p44}.

Fix $0<r_a<L_o/3$ in coordinate $r$, later $r_a=a/8$. Assume a real approximate radial-ray field $Y$ with this lift and zero artificial source trace, satisfying the full test estimate and conversion (4) of \S\ref{p49} via \S\ref{p53}. We need only $c=1$ with the same polynomial exponents, and the resulting inverse for arbitrary $\mathcal B$ sources with this potential. Omit a fixed residual part supported in $r<r_a$. Suppose the remaining normalized residual is $O(K^{-P_0})$ in $\mathcal B$ for arbitrarily large required $P_0$. Assume on $r\ge L_o/3$
\[
       |Y-P|+|\nabla(Y-P)|\le C K^{C_2}t^{-C_2}
                                  e^{-r^2/(12t)}.                 \tag{1}
\]
Here $C_2$ is dimensional and derivatives are ordinary. Assume also the correct initial trace and individual boundedness on $r\ge r_a$ and polynomial bounds on $\sup j(1+|Y/(KG)|)$ and $\int j(1+|Y/(KG)|^2)dX$ as in \S\ref{p49}. Then an exact solution on $r\ge r_a$ has this trace and true exterior Dirichlet data. For sufficiently large $P_0,L_o/L$ its physical sup error from $Y$ through $r\le L_o/3$ is $O(K^{-10})$, and from $P$ on the outer part $o(1)$.

Take smooth radial cutoffs $\alpha$ falling from one to zero on $[3L_o/4,4L_o/5]$ and $\beta$ rising from zero to one on $[L_o/3,2L_o/5]$. Seek
\[
             P+\alpha(Y-P+C_i)+\beta C_e,                          \tag{2}
\]
with physical corrections $C_i=KG\,v$ and $C_e$. Use (2) off the singular end but solve the inner equation on the full ray. Write $L_Y=\partial_t-\Delta-3Y^2$, $\mathcal N_Y(w)=3Yw^2+w^3$, similarly for $P$, and $E(Y)=(\partial_t-\Delta)Y-Y^3$ with the omission above. Taking the outer contribution zero before its inner cutoff, solve
\[
 \begin{aligned}
 L_Y C_i={}&-E(Y)+\mathcal N_Y(C_i)
     -[\partial_t-\Delta,\beta]C_e
     +3\beta((Y+C_i)^2-P^2)C_e\\
     &+3\beta^2(Y+C_i-P) C_e^2+(\beta^3-\beta) C_e^3
     +3(\beta^2-\beta)P C_e^2 \quad (\alpha=1),\\
 L_P C_e={}&\mathcal N_P(C_e)-[\partial_t-\Delta,\alpha](Y-P+C_i)\\
            &+3\alpha((P+C_e)^2-P^2)(Y-P+C_i)
             +3(\alpha^2(P+C_e)-\alpha P)(Y-P+C_i)^2\\
            &+(\alpha^3-\alpha)(Y-P+C_i)^3\quad (\beta=1).
 \end{aligned}                                                         \tag{3}
\]
Multiply the first equation's mixed terms involving $C_e$ by a smooth cutoff one through $2L_o/5$ and zero from $L_o/2$ onwards, and the second equation's mixed terms by its complement. Retain both commutators in full and keep $-E(Y)+\mathcal N_Y(C_i)$ and $\mathcal N_P(C_e)$ uncut on their respective domains. Where the split varies, $\alpha=\beta=1$ and the two mixed expressions coincide by expanding the cube. Thus (2) solves the physical equation also through all transitions. Solve the outer equation on $\Omega$ with zero initial and Dirichlet data and extra terms extended by zero.

For the outer norm weight the sup of $C_e$ and its first spatial derivatives by $e^{Q/t}$ with
\[
                 Q=(0.46)L_o^2/12,\qquad
               1.5(1/2)^2<0.46<(3/4)^2 .
\]
The heat inverse with zero data and potential $3P^2$ maps the same weighted source sup to this norm with fixed cost on the short interval. The weight favors forward propagation. Use the Dirichlet gradient estimate, or the local heat integral with integrable $(t-s)^{-1/2}$ on a compact annulus containing the cutoffs, where gradients suffice.

In the inner norm use $\sup e^{-0.8\tau}|v|$ as in \S\ref{p49}, including on the support of $\alpha'$ the extra derivative seminorm
\[
           \sup_{\operatorname{supp}\alpha'}
                            e^{Q_1/t}|\nabla C_i|,\qquad
                 Q_1=0.51 L_o^2/12.
\]
There $KG\le CKt^{-1/2}e^{-r^2/(12t)}$ gives the same weighted physical sup bound on $C_i$ with exponential gain. The inner inverse on $\mathcal B$ has the stated gradient bound too. On a slightly larger annulus $Y$ is bounded by (1) and normalized source $f$ has physical size $KG(d\tau/dt)|f|$, $d\tau/dt\asymp M_0/t$. Apply the interior heat gradient bound at radius $ct$ over time $c^2t^2$. The strict margin absorbs polynomial losses in $t^{-1},K$ including (4) of \S\ref{p49}. One may include this linear seminorm on a neighborhood of the commutator.

On unit balls the $C_e$ terms of the first equation lie in $[L_o/3,L_o/2]$ and cost $Ce^{-Q/t}$ times the outer norm in physical sup, also in Lipschitz estimates. By the lower bound on $G$ normalization costs a polynomial in $K,t^{-1}$ times $e^{r^2/(12t)}$. The spatial $L^2_b$ square-root density costs another polynomial times $e^{r^2/(24t)}$, since $b\,|dX|=(M_0/(K^2e^{-x^2/6}))KG\,dr$. Also $e^{-\tau}=(\hat t(0)/\hat t)^{M_0}\le\exp(CL^2/t)$ by $\log u\le u$ and $M_0\hat t(0)\asymp L^2$. The strict margin gives integrability in $d\tau$ and any fixed gain $K^{-J'}$ by taking $L_o/L$ large. Only dimensional powers enter. Other constants and angular radii may depend on the ratio. In the second equation (1) and $Q_1>Q$ give the same gain for the commutator and pure $Y-P+C_i$ terms at transition. Elsewhere on the mixed support $Y-P+C_i=O(K^{-J'})$ in physical sup by (1) and inner conversion, and one $C_e$ pays the weight. The pure $\mathcal N_P$ term is Lipschitz small on a small ball.

Apply both inverses simultaneously to (3) on the combined ball of radius $K^{-J}$, with $J>20$ exceeding the dimensional polynomial losses in \S\ref{p49} by more than five. Choose $J',P_0$ sufficiently large against these powers. Estimate the normalized inner nonlinearity $\lambda j(3(Y/(KG))v^2+v^3)$ as at the end of \S\ref{p49}. This gives contraction with image at zero $o(K^{-J})$. The finite length ratio can precede any angular cutoff. Since $KG=O(K\sqrt\Lambda)$ uniformly on $r\ge r_a$ by the Gaussian, (2) has the claimed bounds. Initial traces off the source persist and the joined solution has interior regularity.

\section{Local replacements and the correction on a finite band}\label{sec15}
The graph controls uniformly only finitely many normal derivatives. To obtain arbitrary fixed orders, with small time and angular derivatives as required in \S\ref{p31}, solve the unforced equation on overlapping boxes. Evaluate increment cutoffs at the scalar position and residuals with the physical operator.

Center departure at $S=0$, with the incoming solution on a small enlargement. Fix $r_a=a/8$. Make replacements at high frequency for $r\ge r_a/4$, allowing a margin to $r_a/8$, where the incoming residual satisfies the smallness condition below. \S\ref{p62} verifies it for all required orders. \S\ref{p63} treats the slowly varying part elsewhere.

\subsection{The scalar replacement and its time derivatives}\label{p55}

In the auxiliary flat variables let $t$ denote time ($\hat t$ in the comparison) and $r$ normal position. Put
\[
 \begin{gathered}
 t_0=e^{s_*+S/M_0},\quad B=\sqrt{M_0/t_0},\quad
 z=B(L-r),\quad h=B^2(t-t_0),\\
 Z=BL,\qquad R(z)=K\sigma(t_0,L-z/B)/\sqrt{M_0}.
 \end{gathered}
\]
Set $\sigma(t,r)=\exp(-r^2/(12t))$ and denote flat Gaussian position by $P_G=K d_0(r/\sqrt t)$. Let $U$ be physical height divided by $B$, so $U_h=U_{zz}+U^3+f$. On active boxes at bounded late times
\[
                   C(h,z)=K\sigma(t,r)/\sqrt{t B^2}
\]
is comparable to $R$. Both have bounded logarithmic derivatives of fixed positive orders since $h=M_0(e^{\tau/M_0}-1)$ and $r/\sqrt t=O(\sqrt{\Lambda})$. Thus $(P_G)_z=C$, $(P_G)_h=3 C_z$ give $|\partial_h^i P_G|\le C_i R$ for $i\ge1$, even after fixed spatial differentiations. At our fixed radii away from the source the Gaussian ratio gives
\[
                     R\asymp P_G,\qquad R^2\asymp j(P_G).             \tag{1}
\]
Fix a large integer $n$. Assume $|U|\le C_0R$ uniformly in frequency on enlarged active boxes, by the normalized height bound in \S\ref{p61}, (2) of \S\ref{p62} and $C(h,z)\asymp R(z)$. For (4) we need the full annulus condition on height and slope. Assume also
\[
       \|f\|_{C^{1+\alpha}_{\rm par},{\rm unit}}\le R^{3-n}         \tag{2}
\]
for fixed $0<\alpha<1/2$. Unit norms scale space, time and derivatives using radii $1/R$, $1/R^2$ with $R$ frozen at the center. Changes of unit box preserve these norms. Multiplying the physical equation by $t/(M_0 B C)$ gives normalized force $f e^{\tau/M_0}/C$ at the output.

\paragraph*{Smoothing without losing source derivatives.}

On smaller boxes there exists a smooth $\widetilde U$ satisfying
\[
 \begin{aligned}
  \|\widetilde U-U\|_{C^{2+\alpha}_{\rm par},{\rm unit}}&\le C_n R^{1-n},\\
  \|\widetilde U_h-\widetilde U_{zz}-\widetilde U^3\|_{C^i_{\rm unit}}
                                                 &\le C_{i,n} R^{3-n}.
 \end{aligned}  \tag{3}
\]
All fixed unit derivatives of $\widetilde U/R$ are bounded. Cover the slab by parabolic boxes a small fixed fraction of unit size. Choose a maximal separated family in these scales. Local comparability of $R$ ensures bounded overlap on fixed enlargements. Normalize scaled smooth bumps supported strictly inside the enlargements by their sum to obtain a partition with bounded unit derivatives. On each enlargement solve the unforced scalar equation with parabolic boundary values $U$. Comparison gives existence and uniform unit height for a short time chosen from $C_0$. Heat comparison with bounded potential gives discrepancy $O(R^{-n})$ after division by $R$, also in interior parabolic $C^{2+\alpha}$ by (2). Interior smoothing bounds every fixed derivative of each solution. Their homogeneous difference equation gives the same small discrepancy in all fixed interior derivatives on overlaps. Comparing the partition sum with any active solution jet proves (3). With boxes and partition fixed, uniform convergence of $U$ on compact sets including the parabolic boundaries gives smooth convergence of $\widetilde U$ on smaller compact sets by comparison and interior smoothing.

\paragraph*{Slow jets to arbitrary finite order.}

Freeze $\rho=R(z_{\rm center})$ and set $x=\rho(z-z_{\rm center})$, $\eta=\rho^2 h$, $u=\widetilde U/\rho$. At the centers in question,
\[
 a_*\le (u^4+2u_x^2)^{1/4}\le a^*,\qquad
 |\partial_x^i\partial_\eta^j u|
       \le C_{i,j,n}(\rho^{-j/8}+\rho^{-n+1}),\quad j\ge1.          \tag{4}
\]
For (4) assume, as verified in \S\ref{p61}, that the normalized incoming pair lies in a compact annulus with bounded $\tau$ derivative at fixed Gaussian position and bounded first spatial derivative. In terms of the normalized Gaussian height $U_{\rm norm}$, $U/\rho=(C/\rho) U_{\rm norm}$. Its microscopic spatial derivative is $(C/\rho)^2$ times the normalized slope up to $O(1/\rho)$. These estimates extend to $(x,\eta)$ boxes of equal side lengths $\rho^{1/8}$ (or smaller exponent below) wherever the incoming bounds do. By $(P_G)_h=3C_z$ and the time hypothesis, the first $\eta$ derivative is $O(1/\rho)$. The proof of (3) transfers this to each replacement, with all fixed spatial derivatives by interior estimates on the differentiated equation.

Let $T=\rho^{1/8}$ and $v_j=\partial_\eta^j u$. On nested inner boxes of space and time lengths comparable to $T$, with unnormalized space-time $L^2$,
\[
 \|v_j\|_2+\sum_{i=0}^{i_0}\|\partial_x^i v_j\|_\infty
      \le C_{j,i_0,n}\big(\rho^{-1} T^{2-j}+T\rho^{-n}\big).       \tag{5}
\]
This holds at order one. With $L_0=\partial_{xx}+3u^2$ apply the square identity of \S\ref{p13} to $v_j$ cut off inside the preceding box. After taking square roots the potential derivative costs $C\rho^{-1/2}\|v_j\|_2$. Cutoff derivatives cost $C_j/T$, even on the spatial derivative of $v_j$. On an intermediate box summed unit energy estimates bound its $L^2$ norm by the preceding $L^2$ bound plus the $L^2$ norm of $(\partial_\eta-L_0)v_j$. The latter is at most
\[
               C_{j,n}\big(\rho^{-2}T^{4-j}+T\rho^{-n}\big)
\]
by (3) and products with at least two positive orders, using $\rho^{-1}T^2\le1$ for three. This suffices for the next order, giving the $L^2$ estimate at $j+1$. In the differentiated equation at $j+1$, induction bounds the remaining source and its spatial derivatives, so the interior estimates of \S\ref{analytic} give the sup bounds on smaller unit boxes by applying them successively to spatial derivatives. Finitely many nested boxes with fixed margins prove (5) to any fixed order.

\paragraph*{Local choices used for the transverse extension.}

In each enlarged box with frozen microscopic units let $u_0$ be the incoming field divided by $\rho$ and $r_0$ its rescaled residual. The boundary construction of (3) admits an alternative. Add $v$ solving
\[
       v_\eta-v_{xx}=\chi_0\{(u_0+v)^3-u_0^3-r_0\},
\]
on the line with zero initial value. The smooth space-time cutoff $\chi_0$ inside the box equals one on a smaller box strictly containing the partition support. On a sufficiently short fixed interval heat comparison or sup contraction gives $|v|\le C\rho^{-n}$, also in $C^{2+\alpha}$ by interior regularity. Thus $u_0+v$ solves the unforced equation there and (3)--(5) follow as before.

In common microscopic units each unforced replacement $u_i$ differs from the smoothed incoming field $\sum_j\chi_j u_j$ by $O(\rho^{-n})$ in all required interior derivatives wherever $u_i$ is active. Here $\chi_i$ are the partition functions.

Evaluate the departure expansion $V_i$ on $u_i$ at explicit scalar time $\eta=\rho^2 h$. In common height units add $\sum_i\chi_i(V_i-u_i)$ to the actual incoming field. Smooth dependence on finitely many local derivatives transfers the overlap estimate to $V_i-u_i$. With $\Theta_t=R(z)^2 h$, multiply only the increment by a smooth cutoff vanishing for $\Theta_t<-2D_2\log R$ and equal to one for $\Theta_t\ge-D_2\log R$. Its unit derivatives are bounded. For sufficiently large $D_2$, \S\ref{p31} bounds the discarded terms by $O(\rho^{-n-5})$ while retaining half the exponential rate.

\subsection{Transverse variables and analyticity on the input side}\label{p56}

Fix the decay exponent $P_*>10$ and much larger approximation orders $M,n$. Let $d_p$ be the transverse torus dimension. For negative times we seek a radius independent of the band ratio $C_1$. A bounded analytic extension in transverse input variables and arbitrarily high inverse powers for the real unit residual give the tail bound
\[
               C_{S,C_1}(1+X)^{-P_*}                              \tag{1}
\]
in the analytic norm at a smaller radius, wherever the high-frequency formula applies.

\paragraph*{Local coordinates.}

In (3) of \S\ref{p52} on the slab of \S\ref{p55}, take the scaled physical position $z$ of the \emph{scalar} output $T_s$ and ordinary torus position $p$ as inputs. The real map is
\[
                    (h,z,p)\longmapsto (h,\Xi(h,z,p),p),
\]
where $\Xi$ is the scaled physical position of $T$. Thus $\Xi=z$ in the plain chart or without transverse perturbation. Complex $p$ enters only through input formulas, so no complex spatial graph needs inversion. To extend the inverse Gaussian map at $T_s$ uniformly when forming $\Xi$ from $T$, use scale $\rho=R(z_0)$, height $\rho$, time $\eta=\rho^2 h$, input $x=\rho(z-z_0)$ and transverse position $w=\rho B p$ on a box of \S\ref{p55}. The Gaussian position derivative in $z$ divided by $\rho$ is comparable to one, with bounded logarithmic derivatives in scaled physical units. Since the Gaussian is entire these bounds persist in a uniform small complex neighborhood in $x$. The analytic inverse theorem, or contraction after linearization at the center, gives a uniform radius. We obtain
\[
   x_{\rm out}=x+d,\quad d=\rho(\Xi-z),\quad
   \|d\|_{C^{2+\alpha}_{\rm par}}\le C_{S,C_1}\epsilon,\qquad
   \|u_0-u_{0,s}\|_{C^{2+\alpha}_{\rm par}}\le C_{S,C_1}\epsilon .   \tag{2}
\]
Here $u_0$ is incoming physical height divided by $B\rho$ in input coordinates, $u_{0,s}$ its scalar counterpart. On the whole microscopic torus (2) holds in a smaller fixed strip in $p$, with further ordinary $p$ derivatives on smaller strips. Use (6) of \S\ref{p48} with its extra derivative, the chart identities and the differences in \S\ref{p52}. The extra derivative controls $T_{XX},T_\tau$ on the core and enters the fixed-interval estimates across the transition. At fixed $z$ the scalar input moves a bounded distance in unit time since $|(T_s)_\tau|\le C_S$ and the Gaussian position has $h$ derivative $O(\rho)$.

The pulled-back $x_{\rm out}$ derivative is $\partial_0=(1+d_x)^{-1}\partial_x$, the others $\partial_j^{\rm out}=\partial_j-d_j\partial_0$ (including time). They commute for smooth coordinate changes. Put
\[
 \mathcal P=\partial_\eta^{\rm out}-\partial_0^2
                                      -\sum_i(\partial_{w_i}^{\rm out})^2 .
\]
By (3) of \S\ref{p52}, $r_0=\mathcal P u_0-u_0^3$ is $O_{S,C_1}(\rho^{-n})$ in unit $C^\alpha$ if the prescribed force has this accuracy in physical units. Require $e^{-\rho_1 C_1\Lambda}\le K^{-n-10}$ for the retained positive radius $\rho_1$. By (2) the difference from the scalar residual is $O_{S,C_1}(\epsilon)$ without a decay requirement.

\paragraph*{Local unforced replacements.}

Extend the last rule of \S\ref{p55} to the full transverse torus in microscopic input variables,
\[
  (\partial_\eta-\partial_x^2-\Delta_w)v
   =\chi_0\{(u_0+v)^3-u_0^3-r_0
               +(\partial_\eta-\partial_x^2-\Delta_w-\mathcal P)v\}. \tag{3}
\]
On a fixed smaller strip the solution is $O_{S,C_1}(\rho^{-n})$ in $C^{2+\alpha}_{\rm par}$ and differs from the scalar solution by $O_{S,C_1}(\epsilon)$. Use the heat operator with zero initial data on the line times the torus in exponentially time-weighted unit Hölder spaces. For the bounded Hölder potential $3\chi_0 u_{0,s}^2$, the heat integral gives existence in sup norm. Comparison and initial and interior Schauder estimates bound the inverse from $C^\alpha$ to $C^{2+\alpha}$ on the fixed slab, uniformly in the periods by periodic extension. Cutoff terms vanish near the initial time. The remaining linear coefficients are $O_{S,C_1}(\epsilon)$ by (2), and nonlinear Lipschitz constants are small. For uniform smallness of the source of order $\rho^{-n}$, make its scalar bound $C_n\rho^{-n}$ from (2) of \S\ref{p55} small before choosing $C_1$. The rest is $O_{S,C_1}(\epsilon)$. The inverse then gives the stated size. Contraction for all complex translations of $p$ in the smaller strip gives analytic dependence by uniform convergence. Real translation equivariance gives analyticity in input $p$. Uniqueness recovers the scalar rule at zero perturbation.

On smaller active boxes $u_i=u_0+v$ solves $\mathcal P u_i=u_i^3$. Every fixed physical derivative of $u_i$ pulls back to a bounded analytic function of the parameter within $O_{S,C_1,i}(\epsilon)$ of its scalar counterpart. Indeed the real solution is smooth in output coordinates. Each physical derivative satisfies the pulled-back equation with potential $3u_i^2$ and lower-order products as source. By (2) the nondivergence coefficients of $\mathcal P$ are close in $C^\alpha$ to the flat ones. The first derivative rules give analytic first derivatives, the spatial ones with another spatial derivative in $C^\alpha$. Multiply each new spatial derivative by a space-time cutoff supported inside its enlarged box and equal to one on a smaller box. The commutator involves only that derivative and its known first spatial derivatives. Extend the coefficients by a larger cutoff and use the linear inverse of (3) to obtain the analytic extension in $C^{2+\alpha}$ and the difference bound by subtraction. Uniqueness identifies the real derivative. This gain allows another spatial differentiation by the first derivative rule on nested boxes without higher chart derivatives. The physical equation expresses time and mixed derivatives by spatial derivatives and products. Cauchy's estimate gives the ordinary $p$ derivatives on smaller strips.

Comparable radii allow a common dilation on overlaps. For real $p$, interior estimates on the common output region bound replacement differences in unit height and all fixed physical derivatives by $O_{S,C_1}(\rho^{-n})$. For complex translations apply the cutoff induction to the homogeneous difference equation starting from the small $C^{2+\alpha}$ difference.

\paragraph*{Slow physical derivatives.}

At each real center the microscopic physical time derivative of $u_0$ is $O_{S,C_1}(1/\rho)$. At fixed output Gaussian position the normalized $\tau$ derivative is bounded by (6) of \S\ref{p48} with the new weight, $B_2\sqrt j\le C_S$, the reference time estimates and first-derivative contact identity. At fixed physical position the Gaussian position has fast time derivative $O(\rho)$, and microscopic time divides this by $\rho^2$. Late compact positions allow a fixed constant. Use (3) for $u_i$ and the homogeneous differentiated equation on active boxes for spatial derivatives.

Apply (5) of \S\ref{p55} in all physical spatial variables with
\[
        \delta_0=1/(10(d_p+3)),\qquad T=\rho^{\delta_0}.
\]
For these estimates alone form a \emph{temporary real} sum of replacements using the unchanged scalar partition at physical output positions. The displacement in (2) vanishes uniformly in the limit, leaving fixed overlap margins. On smaller boxes the sum differs from each active replacement by $O_{S,C_1}(\rho^{-n})$ in all fixed physical derivatives. Its residual has the same bound. Its first microscopic time derivative is $O_{S,C_1}(1/\rho)$ with all fixed spatial derivatives. By (2) and \S\ref{p55} its angular pair stays in a fixed real annulus. Heights remain comparable on boxes of radius $T$. Replace the right side of (5) of \S\ref{p55} by
\[
       C_{i,j,n,S,C_1}T^{(d_p+2)/2}
                       (\rho^{-1}T^{1-j}+\rho^{-n}).
\]
The square and cutoff estimates use the full gradient. The volume factor is the square root of the volume for equal space and time lengths $T$. Two positive time orders give the next bound since $T^{(d_p+2)/2+2}/\rho\le1$. Each further factor costs at most $C T^{(d_p+2)/2+1}/\rho$. Test the spatially differentiated equations on nested unit boxes to bound the spatial $L^2$ norms uniformly in time on smaller boxes. Taking more than $(d_p+1)/2$ spare derivatives gives the sup bounds by spatial Sobolev embedding. Hence
\[
      |\partial_\eta^{j,{\rm out}} u_i|
           \le C(\rho^{-\delta_0 j}+\rho^{-n+1}),\quad j\ge1       \tag{4}
\]
with all required fixed spatial derivatives, by the overlap estimates.

For any fixed physical derivative field, $\partial_{w_i}^{\rm out}$ gains $(B\rho)^{-1}$ by Cauchy's estimate since $\partial_{w_i}=(B\rho)^{-1}\partial_{p_i}$ at fixed input. Commutation with \emph{physical normal derivatives} lets us apply this rule outermost to each further normal derivative, avoiding higher chart derivatives. Reserve nested strips down to a common half radius for any fixed finite order. On the real torus, for $J=j+|\alpha_1|\ge1$ the mixed $(\eta,w)$ derivatives of order $(j,\alpha_1)$ of $u_i$ and its first physical normal derivative are bounded by
\[
                    C(\rho^{-\delta_0 J/2}+\rho^{-n+1}).
\]
Use (4) if $j\ge J/2$, the transverse gain if $|\alpha_1|>J/2$. This also bounds amplitude and angle derivatives. Initially choose the scalar order $N_1$ in \S\ref{p31} with $\delta_0 N_1/2>n+5$.

\paragraph*{Analyticity of the departure formula.}

For the finite jet include unit derivatives through order two in space and one in time. For negative $\zeta$, the circle coefficients of \S\ref{p31} and their fixed derivatives extend to a common small complex neighborhood in $\theta,\zeta$ and, at fixed $\zeta$, to a neighborhood of the amplitude interval in $A_{\rm osc}$. The positive-weight coefficients and $Q-q_{\rm osc}$ retain exponential decay toward negative infinity. Indeed the oscillator has a uniform analytic strip by its analytic equation and compact period. For $Q$ start the heat integral at real time $s$ in the circle Fourier $\ell^1$ algebra with weights $e^{a_0|\xi|\operatorname{Re} t}$ for $|\operatorname{Im}t|<\operatorname{Re}t$, $|t|<t_1$. Along each segment the heat multiplier covers the weight increase at cost $\exp(a_0^2\operatorname{Re}\Delta t/4)$. Uniform real smoothness bounds the initial unweighted norm, giving contraction for fixed small $t_1$ and agreement on the real line. Comparison with the stationary orbit from each $s$ preserves exponential decay. Iterate on the triangular linear equations, shrinking strips for previously obtained analytic sources and derivatives. At fixed $\zeta$ only finite sums of powers of $A_{\rm osc}$ and its reciprocal occur. The scaled inverses are fixed linear maps and differentiation at fixed physical time introduces only powers of $\zeta$ and amplitude. Polynomial factors in $\zeta$ allow any fixed smaller decay rate.

The jet multiplies explicit time by the \emph{square of the amplitude}. Compare with the scalar replacement at the same real input point. Before replacement the amplitude of $u_0$ differs from its scalar counterpart by at most $C_{S,C_1}\epsilon/X$ on the large tail in the complex strip. At matched angle the normalized pair is $(q_{\rm osc}/H_1,q_{\rm osc}'/H_1^2)$, with $H_1$ changing by $O(\epsilon/X)$ by \S\ref{p52}. In physical units the relative height factor changes by $O(\epsilon/X)$ by the Gaussian logarithmic derivative in $X$. Its derivative in the microscopic slope is $O(1/\rho)$ and changes by $O(\epsilon/\rho)$. The resulting bound with $1/\rho$ in place of $1/X$ suffices. Use (2) on compact positions. Replacements add at most $C_{S,C_1}\min(\epsilon,\rho^{-n})$. On $|\Theta_t|\le 2D_2\log R$ in \S\ref{p55} the arguments $\zeta$ therefore differ by $o(1)$ uniformly since $\min(\epsilon,\rho^{-n})\log\rho=o(1)$. By (2) and local analytic inversion on the annulus, the angle stays in the fixed strip and local lifts give a single periodic evaluation. Each increment is analytic in $p$ on a smaller common strip, using real cutoffs and partition in the scalar physical \emph{input} coordinate $z$.

For $\Theta_t\le0$ the increments divided by $\rho$ are bounded there by $C_{S,C_1} e^{-\kappa' |\Theta_t|}$, their differences from scalar increments by $C_{S,C_1}\epsilon e^{-\kappa' |\Theta_t|}$, including required unit derivatives. Use the cutoff induction and circle estimates, reducing $\kappa'>0$ to absorb powers of $|\Theta_t|$. The induction bounds all fixed physical jets in $C^{2+\alpha}_{\rm par}$ on input boxes, with differences $O(\epsilon)$, allowing Hölder product estimates. Physical output derivatives of the partition are bounded in unit scales with differences $O(\epsilon)$ from scalar derivatives by (2).

\paragraph*{Residual of the partitioned increments.}

Add the increments to the incoming field in output variables with the partition in input coordinates. Take orders allowing $O(\rho^{-M})$ accuracy in real microscopic units. On unforced replacements the real expansion, (4) and mixed bounds give unit residuals $O(\rho^{-n+1})$. By the homogeneous difference estimates overlapping increments differ by $O(\rho^{-n})$ in the required derivatives. Bounded physical cutoff derivatives act on these differences, preserving the residual bound. Using the actual incoming field in place of the replacement costs $O(\rho^{-n})$ by (3) and the regularity of $v$. This includes unit Hölder norms, with reduced exponent if necessary. All these quantities remain bounded in a fixed complex strip.

Each Fourier coefficient is bounded by both $C e^{-\rho_2|\xi|}$ and $C\rho^{-M}$ for fixed $\rho_2>0$. Their product with powers $4/5$ and $1/5$ respectively is summable at radius $\rho_2/3$. Normalization costs at most $C_S j$. Since $\rho\gtrsim_S(1+X)^{9/10}$, take $9M/50>P_*+4$ for (1). One may first separate the high modes estimated by (3) of \S\ref{p52}.

For negative times the potential change differs from its scalar counterpart on the tail by at most
\[
         C_{S,C_1}\epsilon\{j e^{-\delta_2 j(S-\tau)}
                                            +(1+X)^{-3}\}
\]
in coefficient sum for fixed $\delta_2>0$, by exponential comparison of increments and the $O(\epsilon)$ relative scale change. On compact positions $C_{S,C_1}\epsilon$ suffices.

\subsection{A projected inverse with a power weight}\label{p57}

Combine \S\ref{p56} with \S\ref{p50}, taking $p=16$ and $a=1$ in (4) of \S\ref{p50}, $P_*=30$ and the band $\Pi$ of \S\ref{p52}. Allow a fixed reduction in Fourier radius independent of $C_1$. Let $\mathcal V$ denote the approximate trajectory in normalized output variables. Evaluate fields and residuals in stationary chart coordinates $(\tau,X,p_{\rm tr})$ with Gaussian output $T$ and transverse position $p_{\rm tr}$. The actual and scalar densities are
\[
              m_T=b(T) T_X/b(X),\qquad m_s=b(T_s)(T_s)_X/b(X).
\]
Both are bounded above and away from zero, with $m_T-m_s=O(\epsilon)$ in Fourier coefficient norm by $|b'|\le C b/X$, small chart displacements and derivative differences, and the plain chart elsewhere.

Let $\mathscr P_T$ denote the linearization about $\mathcal V$ pulled back to fields $y$ in the chart, transforming time by $\partial_\tau-(T_\tau/T_X)\partial_X$ and other derivatives accordingly. Likewise pull back the \emph{adjoint test equation with opposite overall sign} in (1) of \S\ref{p50}, including the shift $-c$, to obtain $G_T$. For smooth Dirichlet fields $y,h$ with $h$ time compact and vanishing at $S$,
\[
          \langle m_T e^{-c\tau}\mathscr P_T y,h\rangle_b
                    =-\langle e^{-c\tau} y,m_T G_T h\rangle_b .     \tag{1}
\]
In output variables $b$ is independent of time and transverse position. Both fields vanish on the moving wall, and $e^{-c\tau}$ gives the shift on $h$. No third chart derivatives enter. On compact time intervals approximation or substitution extends (1) to strong $W^{2,1}_2$ functions.

\paragraph*{A projected inverse.}

With $S$ and $C_1$ fixed choose sufficiently large nonresonant $c>2p+10$ in (4) of \S\ref{p50}. For band sources $F$ in the norms below there is a linear band solution of
\[
                         \Pi(m_T\mathscr P_T y)= F
\]
with
\[
     \|W e^{-c\tau} y\|_{\rho,b}
                 \le C\|J_* W e^{-c\tau} F\|_{\rho,b}.             \tag{2}
\]
Here $\rho,b$ denotes the sum of $e^{\rho|\xi|}$ times per-mode $L^2_b$ norms. Constants may depend on $S,C_1,c$, uniformly for large $k$.

In mode $\xi$ complete the tests in $\|W^{-1}m_s G_s h\|$, where $G_s$ is the scalar test operator about the \emph{scalar departed trajectory} pulled back via $T_s$. By \S\ref{p51} and the scalar potential bounds of \S\ref{p63}, (4) of \S\ref{p50} controls $\|h/(W J_*)\|$ uniformly, with cost $O(\sqrt\Lambda)$ without $J_*$. For the pairing with $m_s G_s$, extend each bounded functional by zero on the orthogonal complement of the closed range of $W^{-1}m_s G_s h$ as in \S\ref{p46}. Hilbert representation gives, for norm $b_\xi$, a field $z$ with $\|W z\|\le b_\xi$ paired against $m_s G_s h$, linearly and with conjugate choices on opposite frequencies.

For input test mode $\xi$ the output mode $\xi+\eta$ of
$(m_T G_T-m_s G_s)h$ divided by $W$ has norm at most
\[
             C\sqrt{\Lambda}\,d_\eta \|W^{-1}m_s G_s h\|,
         \qquad \sum_\eta e^{\rho|\eta|}d_\eta\le C\epsilon.
\]
Apply the last coefficient estimate of \S\ref{p50} with the bounds of \S\ref{p52} and \S\ref{p56}. Use the multiplier norm of $m_T-m_s$ on $G_s$ and bounded scaled transverse derivatives on input modes elsewhere. Multiply before projection. By the frequency triangle inequality, pairing with $z$ gives functionals of summed norm at most $C\sqrt\Lambda\epsilon\|Wz\|_{\rho,b}$. Move this term to the right and solve mode by mode for $z=e^{-c\tau}y$ by the preceding representation. This contracts since $\epsilon\sqrt\Lambda\to0$. The right side of (2) bounds the summed functional norm for $-e^{-c\tau}F$, proving (2) by transposition in (1).

To identify the strong boundary problem, fix $k$ on a compact slab and straighten the wall to a fixed interval. The finite systems $\Pi m_T\mathscr P_T$ and $\Pi m_T G_T$ have bounded Hölder coefficients, except possibly a merely bounded zeroth-order term. The positive invertible time matrix compresses multiplication to the band. After time normalization the second normal derivative matrix is a small relative perturbation of a positive scalar matrix. Other spatial terms have interval order at most one. Indeed the scalar principal coefficient before straightening is $j(T_s)/(T_s)_X^2$, with uniformly small relative errors by (2) of \S\ref{p49} applied in \S\ref{p52}. The weighted Fourier bound implies the Hilbert operator bound, also for the adjoint in reverse time.

On compact slabs the zero-initial forward and zero-final backward Dirichlet problems have strong $W^{2,1}_2$ solutions with zero boundary data. After time normalization test finite sine Galerkin systems against the negative second derivative. Uniform positivity of the symmetric part at fixed parameters permits absorption of first derivatives. Gronwall bounds second spatial and hence time derivatives in space-time $L^2$. Weak compactness gives existence, the energy estimate uniqueness. Smooth approximation preserving zero traces gives (1). Multiply the weak solution by a smooth time cutoff rising from zero. The new source includes the projected product of its derivative with $m_T y$ in $L^2$. Subtract the strong zero-initial solution for this source. Test against strong adjoint solutions for arbitrary $L^2$ data, extending tests back across the initial zero interval if necessary. By (1) the difference vanishes, identifying the transposition solution and its traces.

\paragraph*{Local estimates at the endpoint.}

For $t'=\tau-S\le0$ put
\[
          H_0=e^{(c-p)t'}(1+X)^{2-p}.
\]
Add to the source norm in (2) the summed Fourier sup with denominator
\[
                        e^{c t'}(1+X)^{-p}.                        \tag{3}
\]
Impose the same bound in unit parabolic $C^\beta$ for $0<\beta<\min(1/4,\alpha/2)$ with time speed $1+j$ and small fixed spatial radius above a fixed positive threshold on the plain tail, just below the chart change and a fixed distance above all moving walls. Denote the combined norm by $\mathcal F$. The summed Fourier sup of $y$ divided by $H_0$ is bounded by $C\|F\|_{\mathcal F}$, also in unit $C^{2+\beta}_{\rm par}$ on the chart and $C^\beta$ from the source threshold. Include these norms of $y$ with the left side of (2) in $\mathcal Y$.

Above any fixed small $a_1>0$ use backward boxes of time length comparable to $1/(1+j)$ and sufficiently small fixed spatial radius. After division by the time speed, coefficient sums are uniformly bounded and principal coefficients differ from the scalar ones by $O(\epsilon)$, also in unit $C^\beta$ on the chart and a fixed margin. Use the extra spatial derivative in \S\ref{p52}, (2) of \S\ref{p56} and the unit profile estimates. Scaled transverse multipliers are bounded on the band. For time normalization invert $\Pi m_T$ by a series in the summed matrix norm after factoring out $m_s$. The principal coefficient is uniformly positive with scalar part uniformly Hölder on unit boxes. To obtain local one-dimensional $W^{2,1}_2$ bounds summed over modes, multiply by a smooth cutoff on the larger box. Apply the zero-initial energy estimate mode by mode with common scalar principal coefficient and absorb the small second-order perturbation on the cutoff field. Interpolate lower-order matrix terms and first derivative cutoff errors on a slightly enlarged interval against the undifferentiated norm and an arbitrarily small fraction of the second derivative. For nested gaps $\sim 2^{-i}$ the coefficients are $\delta$ on the next larger second derivative norm and $C_\delta 2^{4i}$ on the $L^2$ norms of field and forcing. Iterate with $16\delta<1$. Cutoffs vanish on the past face, requiring no future margin. This works at $N$ (also by odd reflection) and near the moving wall on compact plain intervals after straightening. One-dimensional $W^{2,1}_2$ embedding gives unit $C^\beta$. On the chart and its margin apply scalar Schauder estimates likewise, absorbing the principal perturbation in $C^\beta$ and interpolating lower derivatives. At fixed $k$ one can first freeze principal coefficients on boxes small enough for the higher exponent to give small scaled Hölder errors. The constant-coefficient zero-initial estimate yields contraction on a short interval for the localized system, with cutoff errors involving only $y,y'$. Alternatively use the time-cutoff equation above with cutoff one near boxes strictly inside the Hölder region. Smooth coefficients and sources in both variables there, preserving uniform bounds on a larger box, and approximate the remaining $L^2$ source smoothly in $L^2$. Solve the zero-initial systems on a finite slab. The same absorption and $W^{2,1}_2$ bounds give uniform interior estimates on smaller boxes for smooth solutions. Uniqueness identifies the limit. At $N$ reflection of the graph and band field extends the equations and the sources used below.

Passing from (2) to local square means costs $C(1+j)e^{c t'}/W$, at most $C H_0$. Use (3) for forcing. Below $a_1$ the chart is plain. Take normal radius comparable to $X$ and time length comparable to $X^2/j$. The lift bound of \S\ref{p48} gives $j|\mathcal V|^2\le C\ell/\Lambda$, and $X^2/j\le C$, so scaled potential and shifts are bounded. Scaled moving-wall charts are uniformly smooth. Conversion here costs $C\sqrt X(\ell/\Lambda)e^{c t'}$, again bounded by $C H_0$. For finiteness, first sum the local estimates on each box. The preceding conversions and (2) bound this sum after division by the local $H_0$ uniformly over centers, including as $X\to0$ or $\tau\to-\infty$. Each mode therefore has finite weighted supremum. At fixed $k$ their finite sum is finite, possibly with a loss of the band size.

For the uniform estimate return to the individual mode inequalities. Divide by the local weights and take suprema over centers \emph{before} summing modes. Each mode pays its own $L^2$ terms by the Hilbert and source bounds above. The remaining couplings are convolutions of the mode suprema with the coefficient majorants. Their weighted sum is bounded by the product of the two weighted sums. The small principal perturbation and interpolated terms thus absorb as on a single box, without a factor counting modes. This proves the $\mathcal Y$ estimate.

\paragraph*{Nonlinear correction and remaining high modes.}
Let $r_{\rm late}$ be the residual part supported on the terminal slab above a fixed positive $X$ threshold, bounded by $C\eta(1+X)^{-P_*}$ in summed norms including unit Hölder estimates. In \S\ref{p63} take $\eta=\Lambda^{-2\gamma}$, $\gamma=1/40000$. Multiplication by $m_T$ gives $\mathcal F$ norm at most $C\eta$ by support and $P_*>p+8$. Keep the remainder $r_{\rm hi}$ unprojected. Apply the inverse with
\[
   F=\Pi m_T\{-r_{\rm late}
                 +j(T)(3\mathcal V(T)y^2+y^3)\}.                 \tag{4}
\]
Before projection the nonlinear part has $\mathcal F$ norm at most $C\|y\|_{\mathcal Y}^2$ on the unit ball, with corresponding Lipschitz bound. Above $a_1$ use $j\le C X^2$ on the tail, boundedness on compact intervals and
\[
 (1+X)^2 H_0^2\le e^{c t'}(1+X)^{-p}
                     e^{(c-2p)t'}(1+X)^{6-p}.
\]
Since $W\le(1+X)^p$, this covers the first time moment in (2). Below $a_1$ include the factor $C X(1+\ell/\Lambda)$ from $j(1+|\mathcal V|)$, square integrable against $b\,dX$. Thus (4) followed by inversion contracts on a ball of radius $C'\eta$. Conjugate Fourier pairs give real fields.

The corrected field has exact residual at $T$
\[
  r_{\rm hi}
    +m_T^{-1}(1-\Pi)
       [m_T\{\mathscr P_T y+r_{\rm late}
                         -j(T)(3\mathcal V(T)y^2+y^3)\}].          \tag{5}
\]
For the bracket we bound the Fourier sum of $\|e^{-\tau}f\|_b+\sup e^{-\tau}|f|$ from \S\ref{p49}, with $f$ each coefficient, before taking physical suprema. On the chart the unit estimates bound the differentiated term by $C(1+X)^2 H_0$, admissible since $c-p>1$ and $p>8$. In the plain region all linear operator terms except the potential product are diagonal and drop out of the high output. Near the small end terms linear in the background gain $O(X(1+\ell/\Lambda))$. For its \emph{square}, the lift $g$ can reach $C/(X\ell)$, giving only bounded $j g^2$. We improve the Hilbert estimate for $y$ with factor $\sqrt X(\ell/\Lambda)$ by using the equation again.

For $X<a_1$ shrink $a_1$ so $r_{\rm late}=0$. Then (4) is bounded by $C e^{2(c-p)t'} X(1+\ell/\Lambda)$ in summed Fourier norm. By (3) of \S\ref{p48} and the small-end scalar estimates, $X^2(w-3p_k^2)>1.8$ and the absolute coefficient sum of $3X^2(\mathcal V^2-p_k^2)$ is small after further reducing $a_1$. For $0<\kappa_1<1$, say $0.8$, the bound
\[
              |y|\le C e^{(c-p)t'} X^{\kappa_1}
\]
holds in summed coefficients. Compare absolute values mode by mode, dropping the nonnegative killing and using the strict elliptic margin. First use $X^{\kappa_1}+\delta$ since the constant has the same margin and the global $H_0$ bound ensures finite quotient for fixed $\delta>0$. Bounded comparison from arbitrarily early times removes the past initial error since $c-p>0$. The trace vanishes at $d$ and is bounded at $a_1$. After taking scalar suprema absorb the small convolution on the right and send $\delta$ to zero. Thus $j\mathcal V^2 y$ is square integrable with the required weights including at $X=d$.

Hence (5) has $\mathcal B$ norm $O_{S,C_1}(e^{-\rho_3 C_1\Lambda})$ in real output variables for fixed $\rho_3>0$ independent of $C_1$. Apply the exponential tail factor before dividing by $m_T$ and compare real chart densities. This rate includes $r_{\rm hi}$. Norms and constants may depend on $c$ while the strip width stays fixed. The band perturbation is bounded by $C\eta H_0$. \S\ref{p63} uses the time decay of $H_0$ to pass to the full space.

\subsection{Local replacements with the radial metric}\label{p58}

In \S\ref{p54}, \S\ref{p42} and the local estimates of \S\ref{p56}, separate the deterministic radial change from the smaller angular perturbation. Impose zero values at both artificial walls only for corrections. Retain the first-order drift in the expansion.
\paragraph*{The late coordinates.}

Take scalar inputs $h=B^2(\hat t-t_0),z=B(L-\sqrt{\hat t}\,x(T_s))$ with $t_0=\hat t(S)$ and $x$ inverse to $K d_0(x)$. The output is
\[
     h_r=B^2(t-t(S)),\qquad z_r=\Xi=B(L-r(t,T)),\qquad
        \psi(t,r(t,T))=\sqrt t\, x(T).
\]
Replacing $T$ by $T_s$ gives $\Xi_0$. The maps agree at both ends. In the deterministic change
\[
 \psi(t,L-\Xi_0/B)=\sqrt{t/\hat t}\,(L-z/B)
\]
the right side equals $\psi(t,L)$ at $z=0$. By (2) of \S\ref{p43},
\[
 \Xi_0(h,0)=0,\quad |\Xi_0-z|\le C |z|/\Lambda,\quad
 |\Xi_{0z}-1|+|\Xi_{0h}|+|\partial_h h_r-1|\le C/\Lambda .
                                                               \tag{1}
\]
These last differences retain their bounds under all required derivatives, uniformly for fixed $S$ and large $k$. Indeed $\Xi_{0h}$ is $B$ times a bounded $t$ derivative times $O(B^{-2})$. The microscopic displacement itself may be large.

Freeze $\rho=R(z_c)$ at the center $(h_c,z_c)$ of a box in \S\ref{p55}. Use inputs $x_0=\rho(z-z_c)$, $\eta=\rho^2 h$ and outputs
\[
      x_r=\rho(\Xi-\Xi_0(h_c,z_c)),\qquad \eta_r=\rho^2 h_r .
\]
Then $d=x_r-x_0$ is $O_{S,C_1}(\epsilon)$ in unit parabolic $C^{2+\alpha}$ including analytic rotations of \S\ref{p42} on a smaller polydisk. Use (1), (2) of \S\ref{p56}, the inverse of \S\ref{p43} and $\rho/(KG/B)\asymp1$. We have $\partial_\eta\eta_r=1+O(\Lambda^{-1})$ but estimate $\eta_r-\eta$ only by $O(|\eta|/\Lambda)$. The comparison of incoming heights $u_0=Y/(B\rho)$ and $u_{0,s}$ in (2) of \S\ref{p56} follows from
\[
        G(t,r(t,T_s))\sqrt{\hat t}\,e^{x(T_s)^2/12}
                           =\sqrt{\hat t/t}\,\psi_r=1+O(1/\Lambda).
\]
Compare on the same scalar box through two physical derivatives, adjusting the derivative rule.

\paragraph*{Local replacements and derivatives.}

Work off both walls for $z\ge z_b$, $L-z/B\ge r_a/4$ with fixed positive $z_b$, say 2. Enlarge to $z\ge z_b/2$, $L-z/B\ge r_a/8$ for instance, using the scalar cover and replacements of \S\ref{p55}. The microscopic output operator is
\[
 \mathcal P=\partial_{\eta_r}-\partial_{x_r}^2
      -\mathfrak b\partial_{x_r}-\mathfrak a\sum_i D_i^2,\qquad
 \mathfrak b=-b_1/(B\rho),\quad \mathfrak a=a_1,\quad
 D_i=(B\rho)^{-1}L_i ,
                                                               \tag{2}
\]
where $L_i$ are plane rotations and coefficients are evaluated at $r=L-z_r/B$. Derivatives of order $j$ in $x_r$ cost $C_j(B\rho)^{-j}$ on $\mathfrak a$ and one further inverse factor on $\mathfrak b$. Pull back (2) as in \S\ref{p56} with time factor $(\partial_\eta\eta_r)^{-1}$. In (3) there use the heat operator on the line times the sphere with angular coefficient frozen at the center on the left and in the added term on the right. Subtract the full operator (2).

In (3) of \S\ref{p56} use the transverse metric at the center radius in unperturbed scalar radial coordinates. Its microscopic Laplacian is $(B\rho R_{\rm cpt})^{-2}\Delta_{\mathbb S}$ with physical center radius $R_{\rm cpt}$ in a fixed compact interval of positive radii. On fixed small scaled balls, charts have uniformly bounded derivatives since the unscaled angular radius tends to zero. One may use finitely many normal-coordinate chart types with the scaled sine formula. These charts and sup comparison on the line times the scaled sphere give uniform local estimates. Radial coefficients are rotation invariant, so uniqueness gives equivariance under real rotations and contraction extends the dependence to complex rotations. On the input graph each microscopic physical rotation pulls back to $(B\rho)^{-1}(L_{ij}-(L_{ij}d)\partial_0)$ up to the fixed center factor. Cauchy's estimate thus gains $(B\rho)^{-1}$ per rotation. Rotations commute with physical radial and time derivatives and the angular Laplacian, but need not commute with each other. Keep each word in its given order.

Linear differential terms change by $O_{S,C_1}(\epsilon)$ on the fixed box since the angular coefficient varies by $O((B\rho)^{-1})$. Conjugating infinitesimal rotations by the input rotation acts by a constant orthogonal matrix, preserving the contracted sum. Thus \S\ref{p42} gives the same contraction and analytic dependence. Fix high-degree precision first. As in \S\ref{p56}, (2) of \S\ref{p54} and uniform coordinate comparisons bound the incoming residual and its scalar difference. Individual replacements and overlap differences satisfy the microscopic bounds of \S\ref{p56}.

Physical rotations commute with (2). For $j$ normal derivatives of an angular word on an unforced solution the extra commutators are sums of
\[
 {\textstyle\binom{j}{i}}
   \{(\partial_{x_r}^i\mathfrak b)\partial_{x_r}
             +(\partial_{x_r}^i\mathfrak a)\sum_m D_m^2\}
                          \partial_{x_r}^{j-i},\qquad 1\le i\le j,
\]
applied to that word. Since the angular Laplacian commutes with it, first prove analytic cutoff estimates for pure angular words. Increase normal order reserving two rotations per remaining order. Besides the field, the cutoff equation needs only first derivatives from the preceding $C^{2+\alpha}$ bound and known lower normal orders in the commutators. Time derivatives follow from the stationary coefficients and physical equation. On overlaps the same argument gives differences $O_{S,C_1}(\rho^{-n})$ for all fixed microscopic physical derivatives. In comparison with the flat scalar rule the commutators are $O_{S,C_1}(\epsilon)$ and the angularly constant solution solves the frozen rule exactly. The higher derivative comparison thus requires only two chart derivatives.

\paragraph*{Slow derivatives and expansion.}

On the large tail the incoming field has microscopic physical time derivative $O_{S,C_1}(\rho^{-1})$, also on each replacement. Use \S\ref{p54} and the time estimate of \S\ref{p56} at fixed Gaussian output, and $|X_{h_r}|\le C\rho$ by differentiating \S\ref{p43} at fixed physical position. In the large-box proof of (4) of \S\ref{p56} transport the temporary real partition by the \emph{deterministic} map $(h,z)\mapsto(h_r,\Xi_0)$. Since $\rho(\Xi-\Xi_0)=O_{S,C_1}(\epsilon)$, overlap margins persist. By (1) the scalar cutoffs have bounded fixed microscopic derivatives. The spatial operator in (2) is stationary and self-adjoint for physical Euclidean volume with radial and spherical density proportional to $(R_c+\iota r)^{n_d-1}$. The square identity adds no time derivative. Energy and volume estimates on boxes of length $\rho^{\delta_0}$ persist up to constants since $\rho^{\delta_0}\ll B\rho$ ensures uniform scaled angular charts. As in \S\ref{p42}, Cauchy's estimate and the first derivative rule involving only $d$ and its first angular derivative give $(B\rho)^{-1}$ per physical rotation on physical derivative fields, including all normal derivatives by commutation. Thus (4) of \S\ref{p56} and the subsequent real mixed estimates hold for ordered words with $d_p=n_d-1$.

In \S\ref{p31} index jets by ordered words of time derivatives and the $D_i$ of (2). Replace $G$ by
\[
          (D_0-\mathfrak a\sum_i D_i^2)(A_{\rm osc} q)
                      -\mathfrak b A_{\rm osc}^2 q' .
\]
Here $D_0$ acts on jets at fixed explicit $\eta_r$. Assign the $j$th normal derivatives of $\mathfrak a,\mathfrak b$ weights $j,j+1$ respectively. Slow derivatives annihilate them and normal differentiation advances them. Differentiating the defining pair gives the same normal rule for amplitude and angle with this $G$. Commuting normal past slow derivatives extends it to words. Use the residual operator
\[
 \partial_{\eta_r}+D_0-\mathscr R^2-\mathfrak b\mathscr R
                             -\mathfrak a\sum_iD_i^2
\]
followed by subtraction of the cube. The identity at $A_{\rm osc}q$ remains exact. The weight-zero normal derivation is unchanged, so the triangular construction in (4) of \S\ref{p31} handles finitely many new monomials per weight. Even the weight-zero $\mathfrak a$ enters polynomially with finite degree at each recursive step. Anti-periodicity persists without interchanging rotations. Off the walls, zero drift and zero angular jets recover the scalar circle inverses. Under parabolic scaling drift has degree one and angular coefficient degree zero. Each scaled rotation or normal derivative adds one degree, giving at least the assigned slow gains in the real expansion.

\paragraph*{Evaluation on the analytic angular neighborhood.}

Use $\zeta=A_{\rm osc}^2\eta_r$ with physical microscopic amplitude, keeping the scalar input $\Theta_t=R(z)^2 h$ in cutoffs. An order-one shift in the real part of $\zeta$ for $|\Theta_t|\asymp\log R$ leaves the angular neighborhood intact. Before replacement the deterministic height and slope factors are real. Small complex rotations change the incoming pair relative to a real angle at the \emph{same input position} by $O_{S,C_1}(\epsilon/\rho)$ on the large tail. At matched oscillator angle the inverse amplitude changes by $O_{S,C_1}(\epsilon/X)$ by \S\ref{p54}. The physical height multiplier has logarithmic $X$ derivative $O(1/X)$ by \S\ref{p43} and enters squared in the main slope. Its logarithmic $x_r$ derivative in the lower slope term is $O(1/\rho)$, also after an $X$ derivative. These analytic norm bounds cover complex rotations. The replacement adds $O_{S,C_1}(\min(\epsilon,\rho^{-n}))$ by its size and scalar comparison. At bounded positions $O_{S,C_1}(\epsilon)$ suffices. Hence
\[
       |\operatorname{Im}\zeta|\le
        C_{S,C_1} \log(2+\rho)
              \{\epsilon/\rho+\min(\epsilon,\rho^{-n})\}=o(1)
\]
uniformly on the negative-time support after enlarging the constant on compact positions. Thus $\zeta$ stays in the strip of \S\ref{p56}. On the segment to the scalar argument the negative real part has size comparable to $|\Theta_t|$ for $|\Theta_t|\ge1$, with total difference at most $C_{S,C_1}\epsilon|\Theta_t|$. Exponential decay gives increment differences $O_{S,C_1}(\epsilon)e^{-\kappa'|\Theta_t|}$ from the flat rule, including required unit derivatives at a fixed reduced rate. For real angles and arbitrarily large positive times this exponential comparison holds for \emph{full jet fields} on replacements. The subtracted replacement admits only ordinary comparison. When adding the increment, bound the incoming field minus replacement separately by the minimum of replacement size and comparison cost. Spatial cutoffs require no holomorphic extension.

\paragraph*{Patching and the domain on which the residual is removed.}
At large positions use full partitioned increments for $L-z/B\ge r_a/3$, cutting off smoothly in input to zero for $L-z/B\le r_a/4$ in both geometries. Evaluate in $Y/B$ at output with input parameters. In Gaussian units the potential changes differ on the tail by at most
\[
       C_{S,C_1}\epsilon\{ j e^{-\delta_2 j(S-\tau)}
                                             +(1+X)^{-3}\}        \tag{3}
\]
in angular norm by \S\ref{p56} and relative scaling. \S\ref{p63} compares where large and small positions meet.

For $h\le0$ separate the high-degree residual of \S\ref{p54} on the whole ray. Define $r_{\rm late}$ by multiplying the additional residual, including prescribed forcing, by a smooth input cutoff $\gamma(L-z/B)$ zero for $L-z/B\le r_a/2$ and one for $L-z/B\ge2r_a/3$. With orders fixed for accuracy $O_{S,C_1}(\rho^{-M})$ the real unit estimate holds on the high side by (2) and the overlap and cutoff estimates with bounded metric and drift. By \S\ref{p42}, interpolation in \S\ref{p56} gives any prescribed smaller power at radius independent of $C_1$.

Correct $r_{\rm late}$ and the high residual, leaving the term with $1-\gamma$ unchanged. Use the \emph{entire} linearized potential everywhere and the \emph{entire} nonlinear perturbation in (4) of \S\ref{p57}. By (1) and microscopic displacement, omitted terms vanish near the physical region $r\ge r_a$ for sufficiently large $k$. Their size at the artificial end is irrelevant. Split in fixed input coordinates before solving, with no subsequent composition depending on the unknown.

\paragraph*{Projected and final inverses.}

Use the density of \S\ref{p53} in (1) of \S\ref{p57}, including its output logarithmic derivative in the test shift. Replace $j(T)$ by $\lambda(T)j(T)$ in (4) and (5) of \S\ref{p57}. By (3), \S\ref{p53} applies to both scalar comparison and transformed profile. Use the degree spaces of \S\ref{p42} and their transpose product bound in (2) of \S\ref{p57}. For the remaining local estimates apply Hilbert-valued scalar bounds per degree and sum by (1) of \S\ref{p42}. For sup and Hölder estimates take scalar products with constant unit vectors on each degree. In the plain region the output angular Laplacian coefficient acts diagonally in degree. Positive $\lambda$ and angular coefficient and bounded curvature preserve the small-end barrier. At $N$ localize and use one-sided homogeneous Dirichlet estimates including Schauder estimates. The time cutoff vanishes near the initial face, leaving only zero lateral data. Smooth approximation preserves an initial zero interval without odd extension of coefficients.

Under the source assumptions of \S\ref{p57} this gives the correction $O_{S,C_1}(\eta H_0)$ and exponentially small $\mathcal B$ bound for the retained residual (5) of \S\ref{p57}. The algebra of (5) of \S\ref{p57} leaves the omitted term unchanged. For full correction the densities $b,b_\lambda$ are equivalent. Spherical boxes in (4) of \S\ref{p49} retain volume bounds up to constants with uniformly bounded local scaled coefficients by \S\ref{p43}. At fixed parameters bounded potential on compact time intervals permits finite-time transposition by Dirichlet estimates.

\subsection{Retaining the prescribed mean after departure}\label{p59}

In the physical variables of \S\ref{p58} or their flat limit take an exact unforced incoming profile at high local frequency with the mixed slow bounds of \S\ref{p56} to every required order. Prescribe smooth bounded physical height $g_0$ on a regular annulus, polynomial in Cartesian coordinates for complex angular evaluation. At $h_r=0$ the target in $Y/B$ is $g_0/B$. Smooth compact extension and the heat formula give a smooth free continuation $g_+(t',x)$ starting from $g_0$ on a neighborhood for short positive physical times $t'=h_r/B^2$. Use it only on real variables.

In microscopic height units $B\rho$ introduce symbols for $g_0/(B\rho)$ and its spatial derivatives by $\partial_{x_r}$ and scaled rotations $D_i$ of (2) of \S\ref{p58}. Assign weight and dilation degree one plus spatial order as in \S\ref{p36}. Use ordered words, commuting normal derivatives with rotations. Time derivatives vanish. Denote the initial symbol by $G_0$. On these variables and metric symbols let $\mathcal L=\mathscr R^2+\mathfrak b\mathscr R+\mathfrak a\sum D_i^2$, with $\mathscr R$ advancing normal derivatives. This physical diffusion raises weight by two. The formal heat Taylor solution from $G_0$ has coefficients
\[
   P_1=G_0,\quad P_{2j+2}=0,\quad
   P_{2j+3}=\frac{\eta_r}{j+1}
     \left(\mathcal L P_{2j+1}+
                   \sum_{i+k+l=2j+3} P_iP_kP_l\right),\quad j\ge0 .
\]
All indices in the sum are positive. Inductively $P_{2j+1}$ is $\eta_r^j$ times an oscillator-independent homogeneous expression of weight $2j+1$. The product rule identifies this with the cubic solution's time Taylor expansion.

For new terms in the triangular equations of \S\ref{p31} use the full circle. Require exponential decay in the past and exponential approach to $P_m$ at weight $m$ in the future. Start at weight one with the positive periodic solution $b_{\rm per}=b$ of \S\ref{p36}, whose limits at $-\infty,+\infty$ are $0,1$ respectively, and proceed in triangular order. Each corresponding coefficient of $P_m$ solves the future equation up to exponentially small error by induction and the heat Taylor identity. Indeed the weight-zero triangular normal operator annihilates these polynomials, and amplitude or angle jets have zero outgoing polynomial. Subtract this particular polynomial only on a positive ray. The remaining forcing and potential $3Q^2$ are exponentially small there. As for $b_{\rm per}$, the full-circle heat formula and spectral gap off constants give exponential convergence to a constant. Subtract that constant times $b_{\rm per}$ globally, preserving the past condition and earlier entries. Terms independent of the new variables retain the anti-periodic inverses with zero polynomial. Each scalar choice is linear in source and prescribed polynomial and preserves dilation by the fixed solution and limit operators in $\zeta$. At fixed $\zeta$ amplitude dependence remains a finite sum of powers and reciprocal powers. The estimates and negative-time analyticity argument of \S\ref{p56} apply. Decrease the rate for fixed polynomial factors, using a common interval below the limiting gaps for all finite orders as in \S\ref{p31}.

As in \S\ref{p55} cut off to the incoming field for $\Theta_t<-D_2\log R$ and to $g_+(h_r/B^2,\cdot)$ in the appropriate height units for $\Theta_t>D_2\log R$. Keep the full jet between thresholds and finish both transitions by twice their magnitudes. For target accuracy $n$ use incoming order $n_{\rm in}\ge n+4$ in \S\ref{p56} to cover the $\rho^{-n_{\rm in}+1}$ error and logarithmic factors. Choose $N_1$ with $\delta_0 N_1/2>n_{\rm in}+10$, then $D_2$ sufficiently large. The microscopic residual is $O_n(\rho^{-n})$ in unit Hölder norm including fixed derivatives. Between thresholds use the weights of \S\ref{p56}, absorbing fixed powers of $\log\rho$ in one power of $\rho$. At the right transition exponential estimates bound the jet minus the sum of the $P_m$ by $O_n(\rho^{-n-3})$. This sum is the Taylor polynomial of $g_+$ with the same remainder bound by smooth physical derivatives, enlarging $N_1$ as needed. At the left transition use exponential comparison with the incoming field. These bounds include cutoff derivatives. For positive times the local size in $Y/B$ is bounded by
\[
            C\rho e^{-\kappa \rho^2 h_r}+C/B
\]
with uniform constants for fixed orders and data and no polynomial loss in $\rho$ at later times. Real estimates suffice on the right. For negative times the construction is analytic on the angular neighborhood of \S\ref{p58} with scalar input cutoffs. The extra jets are polynomial in radial position, angular variables and their derivatives. The proof of (3) of \S\ref{p58} applies to the increments including the new terms carrying $1/(B\rho)$.

\section{The incoming field and the prescribed peak heights}\label{sec16}
We must preserve the slow part of the incident line motion over many oscillations, then select the right phase at departure. We start with the common geometry and a short continuation past departure.

\subsection{The shell and its positive-time comparison}\label{p60}

We must add $F\in C_c^\infty(B(x_c,2a))$ to $g$ to arbitrary sup accuracy in arbitrarily short time by a bounded force inside $B(x_c,a)$ (Proposition~\ref{addition}). Set $R_c=a/2$, $r_a=a/8$, $L=2a$ and front radius $R_f=R_c+L=5a/2$, so $2a<R_f<Da$. Take $D$ large enough for the length ratio in \S\ref{p44}, with lift $P$ the ordinary solution from $g$ after preliminary smoothing. Before choosing large parameters fix a polynomial $g_0$ uniformly approximating $g+F$ on the closed ball through the front to any prescribed tolerance. Allow smooth interpolation in the control region. After subtracting $g+F$ and the signed front in (1) of \S\ref{p64}, we need a uniform error $d_B=o(1)$ and an annular error $e_B=O(B)$ with $\int\sup_p |e_B(q,p)|\,dq=o((\log B)^{-1/2})$. For $d_B$ we allow the tolerance plus $o(1)$ and send the tolerance to zero diagonally.

Use \S\ref{p43}, $\hat t(0)=t_*$, $S=0$, $M_0=\Lambda/3$, $B^2=M_0/t_*$, $\tau=M_0\log(\hat t/t_*)$. Put $h_r=B^2(t-t(0))$, $z_r=B(L-r)$ so $q=z_r/B$ in \S\ref{p64}.
Here and in \S\ref{p63}, $r$ measures distance from the source sphere. Use (5) below for $1\le X\le2\Lambda^{1/100}$, including up to $3A_B$ with $A_B=\Lambda^\xi$ for small fixed $\xi>0$. Compare the Gaussian input $X$ at stationary position. The height multiplier may use the output $T$ if $T-X=O(\epsilon)$ in the specified units, $\epsilon=(1+\log\Lambda)/\Lambda$. For a moving scalar position apply the rule there with the same proximity to $T$. Then
\[
 \left|j/X^2-1\right|+|X^2 w_k-2|+
 \left|\frac{K G}{B X}-1\right|\le C\epsilon
                                                               \tag{5}
\]
for bounded $\tau$, with all fixed scaled unit derivatives of deterministic coefficients. The last estimate uses $T$ with just two unit derivatives. Indeed $x^2=12\Lambda+O(\log\Lambda)$ and $e^{-x^2/12}/d_0(x)=x/6+O(1/x)$, so apply \S\ref{p43} and $T-X=O(\epsilon)$. For all $\tau\le0$ the first two estimates persist and $|\lambda-1|\le C/\Lambda$. For $X\le1$, $|j/X^2-1|\le C(\log\Lambda+|\log X|)/\Lambda$ and $|X^2w_k-2|\le C/\Lambda$. In comparing mobility this relative error always carries a positive power of $X$.

Freeze the microscopic scale at the central value of $X$. The model spatial and time derivatives are $X\partial_X$ and $\partial_\tau+3X\partial_X$, divided by the frozen scale and its square respectively. For the scalar Gaussian at physical position replace the spatial coefficient by $KG/B$. In the time rule $(\partial_{h_r}X)_r=3X+O(\epsilon X)$ by differentiating $K d_0(\psi/\sqrt t)$ at fixed $r$, using $x^2/(12\Lambda)=1+O(\epsilon)$ and $\psi_t=O(1)$. Also $\partial_{h_r}\tau=1+O(1/\Lambda)$ and $h_r-\tau=O(|\tau|/\Lambda)$. Gaussian differentiation gives the deterministic comparisons to all fixed scaled orders.

\paragraph*{Continuing a comparison in physical coordinates.}

For $r\ge r_a$ compare to $V$ in height units $Y/B$, space scaled by $B$ and time $h_r$. Pass smoothly to $P/B$ on the far exterior as in \S\ref{glue}. Put
\[
                R_*(r)=(1+K^2 e^{-r^2/(6t_*)}/M_0)^{1/2}
\]
on the annulus, cutting off the exponentially small second term smoothly in the far exterior. Then $R_*\asymp1+\sqrt j$ since the Gaussian exponents differ by a bounded amount by \S\ref{p43} for fixed $L_o/L$. All fixed logarithmic spatial derivatives are bounded in scaled units.

Suppose the true trace at $h_r=0$ differs from $V(0)$ by at most $C\Lambda^{-2\gamma}R_*^{-6}$ in these units for fixed $\gamma>0$, and for $0\le h_r\le h_0/2$
\[
 \begin{aligned}
         |V|&\le C(1+R_*e^{-\kappa R_*^2 h_r}),\\
         |V_{h_r}-\Delta V-V^3|&\le C\Lambda^{-2\gamma}R_*^{-9}.
 \end{aligned}  \tag{10}
\]

Evolve this discrepancy in the same scaled coordinates with zero data at $r=r_a$ and the physical boundary. The majorant
\[
     C_0\Lambda^{-2\gamma} R_*^{-6}
                  \exp(C_1 h_r+C_2(1-e^{-\kappa R_*^2 h_r}))
\]
bounds the absolute discrepancy through $h_0/2$. Its logarithmic spatial derivatives through order two are bounded for fixed $C_2$. Its logarithmic time derivative is $C_1+C_2\kappa R_*^2e^{-\kappa R_*^2h_r}$. By (10) choose $C_2$ to dominate the decaying part of the linearized potential, $C_0$ for initial discrepancy and residual, then $C_1$ for bounded terms. The majorant and its product with $V$ tend uniformly to zero, absorbing nonlinear terms. Apply comparison and bounded continuation. The mild equation with zero trace for positive time allows incompatible data at the inner corner. We use the solution only a fixed distance away.

\paragraph*{The terminal annulus.}

On $|z_r|\le C_3\log\Lambda$, at bounded $h_r$, we have
\[
 T=6e^{z_r+3h_r}\left(1+O_{C_3}((1+\log\Lambda)^2/\Lambda)\right)
                                                                  \tag{11}
\]
for the actual Gaussian position $T$. Indeed $K d_0(L/\sqrt{\hat t})=6e^{3\tau}(1+O(\epsilon))$. Differentiating $\psi$ and using the tail expansion gives $\partial_{z_r}\log T=1+O((1+\log\Lambda)/\Lambda)$ on this interval and the same estimate for $(KG/B)/T$. Formula (11) also holds for scalar $Z$ with $T-Z=O(\epsilon)$ off the plain region and $T=Z$ on it.

For $z_r>C_3\log\Lambda$ we have $R_*\ge ce^{c_1 z_r}$ for fixed $c_1>0$ by $L^2-r^2\ge L(L-r)$ and $K e^{-L^2/(12t_*)}=L/\sqrt{t_*}$. Thus for large $C_3$ the discrepancy is uniformly small even in physical units.

For $z_r\le0$, (10) and the discrepancy bound give bounded scaled height. Subtracting $P/B$ in the true equation gives a linear equation with bounded potential. Given initial difference bounded by $Ce^{c_2 z_r}+O(K^{-9})$ for fixed $c_2>0$, use the supersolution $Ce^{C_4 h_r}(e^{c_2 z_r}+K^{-9})$ for large $C_4$. The scaled radial drift is bounded throughout the exterior and the supersolution dominates the trace at $z_r=0$. Increasing $C_3$ gives physical error $o(1)$ from $P$ on $z_r<-C_3\log\Lambda$.

\subsection{Construction of the incident field in two steps}\label{p61}

Add a slow component to \S\ref{p60} with the distant cut of \S\ref{p44}. In ray estimates $d$ denotes this cutoff and stays uniformly small even on the extension of \S\ref{p47}. Use the same Gaussian boundary in the auxiliary flat problem without prescribing a physical wall radius. Only the \emph{correction} has prescribed zero trace there in the test and inverse estimates.

Write
\[
  \mathcal P_k v=v_\tau-j(v''+v^3-w_kv),\quad
  B_1=e^{6.6\tau}X^{-1.03}\quad(X\ge1),\qquad
  R_1=\Lambda^{1/100},\quad b_*=\Lambda^{-1/10000}.
\]
Near zero use the weight $B_1$ of \S\ref{p47} with $\sigma_1=1.86$, $\delta_1=0.75$. Both sign margins are strict and $3(\sigma_1+\delta_1)>7$ as needed there. Retain $1.8,0.8$ in the radial stage. At fixed $X$ put $h=\tau$ in \S\ref{p35}, where $\mathcal P_\infty v_e=\partial_h v_e-X^2(v_e^{\prime\prime}+v_e^3)+2v_e$. In (5) there, $U=(A_p+\chi\alpha+\chi^\prime\psi)q(\theta_p+\chi\psi)$ on the cutoff annulus, with $(\alpha,\psi)=(A_e-A_p,\theta_e-\theta_p)$ from $(v_e,v_e^\prime)=(A_e q(\theta_e),A_e^2q^\prime(\theta_e))$ and the analogous pair for $p$. With this $R_1$ set
\[
                   v_0=p_k+(U-p),\qquad F_b=\chi(X/R_1)\mathcal P_\infty v_e .              \tag{1}
\]
First we solve the flat equation with prescribed force \emph{at the output}
\[
                \mathcal P_k v_b=F_b,\qquad \tau\le 1/2.           \tag{2}
\]
We extend to positive times only to estimate departure near zero. On large $X$ the required fixed unit derivatives of $F_b$ satisfy
\[
 \begin{cases}
   O_M(X^{-M}) & \tau\le\tfrac12 X^{-2+\mu},\\
   O(X^{-1.05}) &\text{otherwise}.
 \end{cases}                                                       \tag{3}
\]
The force vanishes for $X>2R_1$. Choose arbitrarily large powers and orders before $\Lambda$. The second line suffices on the fixed slow extension.

\paragraph*{Error and inverse at the comparison graph.}

Use the norms of \S\ref{p47} with the extra spatial derivative of \S\ref{p48} and cutoff rising in the plain region. The defect $E=\mathcal P_k v_0-F_b$ is bounded by
\[
       C b_* e^{0.2\tau} B_1                                    \tag{4}
\]
through time $5/2$, including $\ell/\Lambda$ at the small end and further fixed unit derivatives above the transition, in particular two spatial derivatives. On $1\le X\le2R_1$ subtract the stationary equations for $p_k,p$. Replacing $\mathcal P_\infty U$ by $\mathcal P_k v_0$ costs at most
\[
        C \epsilon (1+X)^4 e^{7\tau}X^{-1.05},
                    \qquad \epsilon=(1+\log\Lambda)/\Lambda,
\]
by (5) of \S\ref{p60} and \S\ref{p12}. The derivatives of $U-p$ and its first ordinary time derivative obey the last two factors. The cubic cross difference gains $O((1+X)/\Lambda)$ before multiplying by $j$. Unit differentiation preserves the power. On the interpolation annulus the remainder $Ce^{7\tau}X^{-1.05}$ of \S\ref{p35} suffices since $X^{-0.02}\le b_*^2$. Beyond it $E=0$. Below one repeat the subtraction with $|j/X^2-1|\le C(\log\Lambda+|\log X|)/\Lambda$ and $F=0$. The extra $X^{0.04}$ for $v_e-p$ relative to the small-end power in $B_1$ absorbs the logarithm. The other bound at zero follows directly. This gives (4) including the time moment in (2) of \S\ref{p47}.

At $v_0$ the tail satisfies the stationary chart estimates (5) of \S\ref{p48} even on the enlargement, with $b_v=e^{7\tau}X^{-1.05}$. Indeed the slope of $U$ differs from the nominal pair of (5) of \S\ref{p35} by the change of $A' q+A D q'$ relative to stationarity, $O(b_v/X^2)$ by (4) there. Thus amplitude differs from that of $p$ by $O(b_v/X)$. Adding $p_k-p$ changes the difference relative to the new stationary pair by $O(b_v X/\Lambda)$ by annular smoothness and \S\ref{p12}, still admissible. For spatial derivatives use
\[
        v_0''+v_0^3=w_kv_0+((v_0)_\tau-E-F_b)/j ,
\]
which differs from the stationary force in the core by $O(b_v/X^2)$ on $X\le2R_1$ and by zero above, using the bounds before weakening (4) to $B_1$. The first time derivative with fixed spatial derivatives costs $O(b_v)$ by (1) of \S\ref{p35}. Apply $T_\theta=H-qJ$, $H_\theta=q'J$ and phase matching as in \S\ref{p48}. The coefficient calculation of \S\ref{p51} now gives the scalar unweighted test of \S\ref{p50} with $V=0$ for linearization at $v_0$. Near zero $v_0$ retains the potential gap and $|v_0-p_k|\le Ce^{7\tau}X^{1.9}$.

For the pointwise linear estimate at this approximate solution, take a large-position box of \S\ref{p47} of length $L_{\rm box}\le C\sqrt j$. The additional microscopic force $f_0$ with fixed unit spatial derivatives costs $O(L_{\rm box}^{-3})$, since $E+F_b=O(X^{-1.05})$ on its support and we divide by $j$. In microscopic time $t$, $|(v_0)_t|+|(v_0)'_t|\le C L_{\rm box}^{-2}$ also with fixed spatial derivatives. These bounds suffice in \S\ref{p15}. In (4) of \S\ref{p07} replace $b u_t$ by $b u_t+f_0$, keeping variation $b y_t+g$ since the force is prescribed. In (5) there the extra energy term is $-f_0 D^2\mathcal U[\xi,\xi_t]$. The mixed derivative identity for $a\beta'$ avoids differentiating $f_0$ in time. Apply the integral estimate of \S\ref{p15} for $b u_t D^2\mathcal U[\xi,\xi_t]$, including integration by parts against $y'_t$. The stress derivative term $f_0 y'$ vanishes after scaling by $L_{\rm box}^2$ in the limit. Time differences use the background time derivative bounds just given.

In (1),(4) of \S\ref{p51} the error on the field $u_X$ is still $O(L_{\rm box}^{-3})$ and on the dilation field $O(L_{\rm box}^{-2})$ with one spatial derivative. Indeed write $u=v_0$, $b=j(X_0)/j(X)$ in time $t=j(X_0)\tau$, $w=w_k$ and $f_0=-(E+F_b)/j$. For $\mathcal D=\partial_X^2+3u^2-w-b\partial_t$ one has
\[
\begin{aligned}
 \mathcal D u_X &= w'u+b'u_t+f_0',\\
 \mathcal D(u+(X-X_0)u_X)
   &=2(wu+b u_t)+3f_0+(X-X_0)\mathcal D u_X .
\end{aligned}
\]
In fact $\mathcal D u=2u^3+f_0$ and the commutator with $X-X_0$ gives $2u''$. The extra terms $f_0'$ and $3f_0+(X-X_0)f_0'$ have the stated orders also with a spatial derivative in unit Hölder norms by (3) and the unit bounds in the proof of (4), since $|X-X_0|\le C L_{\rm box}$ and $j\asymp X^2$ on the large-position support of this force. Thus those estimates apply as well. All these observations also apply in the smaller boxes and every ordinary inner enlargement. Odd reflection at $N$ occurs entirely in the stationary part for $v_0$.

Thus \S\ref{p47} applies at $v_0$ with unchanged time and position powers. Use the preceding test and unchanged stationary spectral gap in the Hilbert argument, then the above bounds for the small-end lift, large-position compactness and time smoothing. To reach $1/2$ extend to $5/2$ with $d$ uniformly small and speed as in \S\ref{p44}. The plain, fixed transition and core derivative variants of \S\ref{p48} apply. This scalar flat inverse needs no angular shifts.

\paragraph*{Solving the flat equation.}

In \S\ref{p48} take the input graph $z_0+\mathcal I_0 y$ with $z_0$ representing $v_0$. Subtract $\mathfrak n(z)F_b(\tau,T)$ in the chart using real scalar positions. Dividing by $\mathfrak n(z_0)$ and returning by $T_0^{-1}$ gives the linearization at $v_0$ acting on $y$, plus terms which before division are
\[
              \delta\mathfrak n\, E(T_0)
                 +\mathfrak n(z_0)E'(T_0)\delta T .
\]
These vanish on the plain region. Above it they cost $C b_*\|y\|_{\mathcal Y}$ with one spatial derivative in the time moment norm by (4). At zero correction the source costs $O(b_*)$ there, without separate reference commutators. In the spaces $\mathcal F_1,\mathcal Y$ of \S\ref{p48}, differences of the nonlinear remainder after all differentials are bounded by
\[
       C(\|y_1\|_{\mathcal Y}+\|y_2\|_{\mathcal Y})
                                      \|y_1-y_2\|_{\mathcal Y}
                  \quad\hbox{in }\mathcal F_1 .                    \tag{5}
\]
On the tail the products of (4),(6) there have two small factors with at most one time derivative cost $1+\sqrt j$. The extra $B_1(1+\sqrt j)\le Ce^{6.6\tau}$ pays the moment, with the same gain on fixed compact sets above zero. By (3) scalar composition with $F_b$ has bounded derivatives up to any prescribed finite order on the graph. Its Taylor remainder and derivative satisfy (5), using one extra spatial derivative for Hölder differences. Below the small cutoff the plain nonlinearities carry $j\lesssim X^2\ell/\Lambda$ and interpolating the two bounds on $B_1$ gains a uniform positive time exponent. This proves (5) even in the enlarged derivative norm of \S\ref{p48}. Contracting by the \emph{second} estimate in (2) of \S\ref{p47} gives
\[
                         \|y\|_{\mathcal Y}\le C b_* .
\]
This avoids any smallness requirement on $\sqrt\Lambda b_*$. The graph chain rule of \S\ref{p48} gives (2) with trace $v_0$ at the distant end and zero at $N$.

\paragraph*{Estimates for the resulting scalar background.}

On the tail, uniformly through $\tau\le 2/5$, we have
\[
 \begin{aligned}
 |v_b-v_0|+|(v_b-v_0)'|&\le C b_* B_1,\\
 |A_b-A_0| &\le C b_* B_1 j^{-0.49},\\
 |\partial_\tau(v_b-v_0)|+|\partial_X\partial_\tau(v_b-v_0)|
                                    &\le C b_* B_1 j^{0.005}.
 \end{aligned}                                                         \tag{6}
\]
Here $A_0$ is the amplitude of $v_0$. The linear source for $y$ costs $C b_* B_1$ on units including the extra spatial derivative. At length $\varepsilon_0\sqrt j$ apply (1),(4) of \S\ref{p51} with losses $0.02,0.01$ to $y/(C b_* B_1(\mathrm{center}))$, allowing this fixed enlargement at the ray endpoint. Use the chart passage before (3) of \S\ref{p51}. At fixed angle the inverse amplitude and position change linearly with the perturbation and its first derivative. The linear inverse amplitude variation equals that at fixed output plus the background spatial derivative times displacement. This derivative is $O(X^{-2})$, so returning to equal positions preserves (6). For time differentiation at fixed output use the contact identity with $\mathfrak m$ and differentiate at fixed input. This costs first spatial and ordinary time derivatives of $y$ and bounded time derivatives of background multipliers and position, also with one spatial derivative. Differentiate the changed time coefficient via inverse amplitude and its spatial identity through $J$. For unit Hölder and further derivative bounds subtract (2) at equal output positions against the approximate equation. By (4) the microscopic defect $E/j$ costs $C b_* B_1/j$ including fixed spatial and microscopic time derivatives. Differentiating once in ordinary time and dividing by $j$ leaves the same linearized equation with extra sources bounded by $C b_* B_1$ on units. Indeed $E_\tau/j$ satisfies this bound and $(v_0)_\tau$ has bounded unit derivatives. Smoothing gives the spatial derivatives in the last line of (6) through order two. At $N$ extend equation and force by parity. The spatial force and time derivative estimates give the unit Hölder amplitude gain as for (3) of \S\ref{p51}.

Below the small cutoff one has
\[
 |v_b-p_k|\le C B_1,\qquad
              |(v_b)_\tau|\le C(\ell/\Lambda)B_1.                 \tag{7}
\]
Indeed $v_b-v_0$ solves the plain difference equation with smooth defect $E$ and zero wall trace. On boxes of radius comparable to $X$ and duration comparable to $\Lambda/\ell$ the scaled defect costs $C b_* B_1$ with scaled derivatives by the small-end proof of (4). Wall straightening in \S\ref{p44} has uniform coefficients. Apply the inverse bound and local smoothing on smaller boxes up to the zero trace to get (7). On compact intervals off zero local estimates give (6) with fixed constants. For $R\le X\le R_1$, at equal positions and bounded $\tau$, $v_b-v_e$ and its fixed unit derivatives cost at most
\[
                    C_i(b_*+\epsilon(1+X)).                       \tag{8}
\]
Use (1), the difference equation with equal forcing and smoothing on enlarged unit boxes for higher orders. When using (8) below $R_1/2$ keep the enlargement within $X\le R_1$.

Combining (6) with the $v_0$ bounds gives the $B_1j^{-0.49}$ amplitude bound and the weaker $B_1\sqrt j$ time bound in (2) of \S\ref{p51}. Hence (3) there and the chart bounds (2) of \S\ref{p52} apply. For the normal force use (2) with $(v_b)_\tau-F_b$ and (3). The positive extension force $O(X^{-1.05})$ is divided by $j$. For (1) of \S\ref{p54} retain $B_1 j^{0.005}$, giving the time derivative bound $Ce^{6.6\tau}X^{-1.02}$ by $j^{0.005}\le CX^{0.01}$, always subtracting the reference equation in stationary potential terms. Near zero $B_1\le Ce^{\kappa_0\tau}B_2$ for some $\kappa_0>0$ with $B_2$ of \S\ref{p52}. Indeed $B_1\le (X^{1.86})^{0.98}(e^{6.6\tau}X^{-0.75})^{0.02}$ gains $e^{0.132\tau}$ against $X^{1.8}$ since $1.86(0.98)-0.75(0.02)>1.8$. The second bound gains $e^{0.25\tau}$ against $e^{6.35\tau}X^{-0.8}$.

\paragraph*{The actual incoming reference.}

Apply \S\ref{p54} and \S\ref{p53} on the remote interval of \S\ref{p44} with scalar comparison $v_b$ of (2), through $\tau\le1/10$ with linear enlargement within $2/5$. In the chart centered at $p_k$, let $T_s$ denote the graph position of $v_b$ and $T$ the actual position with ordinary lift $P$. Use $z_s+z_f+\mathcal I_s y_2$ with $z_f$ of \S\ref{p45} uncut at the distant end. Prescribe exactly
\[
                    F_b(T_s)+F_b'(T_s)(T-T_s) .                   \tag{9}
\]
For fixed angular band ratio $C_1$ this gives the $O_{C_1}(\epsilon)$ bounds there relative to $v_b$, including time and space derivatives in (2) of \S\ref{p49} in the angular norm of \S\ref{p42}. The residual is (9) plus an exponentially small error in $C_1\Lambda$ as in (3) of \S\ref{p52}. We check the modifications.

\par\smallskip\noindent\(\bullet\)\enspace In the large-position inverse at $v_b$, (3) controls the force on both time ranges as for $v_0$. Its microscopic size with spatial derivatives is $O(L_{\rm box}^{-3})$. By (6) and local estimates $(v_b)_\tau$ has bounded spatial derivatives to the required orders. Handle mobility differences and angular killing by \S\ref{p53}. Use the stationary spectral gap for uniformly small $d$, and (7) with the same strict potential inequality near zero.
\par\smallskip\noindent\(\bullet\)\enspace At zero correction subtract the stationary geometric defect in the $z_f$ equation. The geometric mismatch after (2) of \S\ref{p54} then has the required time moment by (3),(6),(7). In mixed terms with (9) use bounded spatial jets of $F_b$ on compact sets and $O(e^{6.6\tau}X^{-1.05})$ on the tail, including unit Hölder bounds. One $z_f$ variation thus costs $O(\epsilon)$ with the moment, and the remainder obeys the product estimate. Near $d$ there is no cutoff commutator. The lift extends through the plain region as in \S\ref{p44}, with only $y_2$ required to vanish at the cut. For small-end mixed terms use (7) and $B_1\le Ce^{\kappa_0\tau}B_2$. In the core pair $B_1\sqrt j$ on a time derivative with $O(\epsilon/X)$ on the other factor as in (2) of \S\ref{p52}. This gives (7) of \S\ref{p48} in the radial norms of \S\ref{p54}. In differences use $\sqrt\Lambda\epsilon\to0$ only for $y_2$ and time-independent reference bounds. The larger perturbation of (6) enters the linearization, where (9) cancels the scalar force derivative.
\par\smallskip\noindent\(\bullet\)\enspace The scalar force vanishes near $N$, preserving the geometry and odd linear source extension. For coefficient bounds use the end of \S\ref{p52} and (2) of \S\ref{p53} with the matched $J$ and first derivative from the normal force in (2) and (6). Extra coefficients for unbounded angular degrees in the full adjoint cost only $O(\epsilon)$.

Write $Y_e$ for this physical reference on the full region of \S\ref{p60} near departure and along the initial ray, with fixed positive angular radius independent of $C_1$. Beyond the contact transition (6) bounds velocity and derivatives of $T_s$ in input coordinates. Both pulled-back full and projected adjoints obey the pre-exit estimates of \S\ref{p53}. We still need to cancel (9) and match the departure.

\subsection{Using the number of each peak to select its departure}\label{p62}

Use $\delta>0$ from \S\ref{p34}. Divide the line height $W$ or annular height $Y/B$ by frozen frequency $\rho$ as in \S\ref{p58}. Orient $q(0)=0$, $q'(0)>0$ and orient $Q$ accordingly. Alongside the periodic arguments of \S\ref{p31} use the lifted angle $\Theta$ of the incident physical pair, fixed by numbered zeros on the line and by a small deformation of the stationary profile on the annulus.

At a zero with angle $\ell d_*$ the next extremum has label $\ell+1$. Define a smooth height law in the phase variable on the high tail by
\[
     m(a)=d_*\big(a/d_*+1/2\big)
                     \big(\delta+(a/d_*+1/2)^{-6}\big).            \tag{1}
\]
Thus $m((\ell+1/2)d_*)$ is the prescribed peak magnitude. At each point add symbols
\[
       M^{[j]}=\rho^{-1}m^{(j)}(\Theta),\qquad j\ge0 .
\]
Keep the fast angle $\theta$ algebraically independent of $M^{[j]}$. Give the latter weight $j$ and dilation degree one since only its height unit changes. In \S\ref{p31} or \S\ref{p58} impose
\[
        D_i M^{[j]}=M^{[j+1]}D_i\theta,\qquad
        \mathscr R M^{[j]}=M^{[j+1]}\mathscr R\theta .
\]
At evaluation these differentiate the actual angle, raising weight by two and at least one respectively. Hence the weight-preserving normal rule and its nilpotent action on time and angular jets persist. The recursive equations retain periodic or anti-periodic fast dependence despite the specified lift at evaluation.

\paragraph*{Bounds on the lifted symbols.}

Use this rule as $X\to\infty$ on the retained annulus with fixed margin $r\ge r_a/8$ of \S\ref{p60}, and for the line comparison. Then
\[
 c X\le \rho\le C X,\qquad
 \Theta=X+O(1),\qquad A\asymp 1,\qquad
         |M^{[j]}|\le C_j\rho^{-j}\quad(j\ge1),                   \tag{2}
\]
where $A$ is microscopic amplitude. Indeed $x=\psi/\sqrt t\ge c\sqrt\Lambda$ by \S\ref{p43}, so $KG/B\asymp X$ for bounded late times and $R\asymp KG/B$ by \S\ref{p58}, with constants for $r_a/L$ fixed before $\delta$. Before replacement obtain the normalized physical pair from $(u,u_T)$ at Gaussian output by first adding $(\partial_T\log(KG))u=O(1/X)$ to the slope and then multiplying height and slope by an amplitude factor and its square, since $\partial_{z_r}T=KG/B$ at fixed physical time. The input chart matches the core phase of $p_k$, equal to $X+O(1)$ by \S\ref{pin}. Lift by the small angular difference from it. Unforced replacements differ to arbitrary powers on active patches, so their lifts agree to that precision on overlaps. On the line use $X$ for $KG/B$ and (4) of \S\ref{p35} with the lift of $p$. Thus $\Theta=i d_*$ at a numbered zero of the true early line pair. In the matching region lifts agree within the comparison errors by (1) of \S\ref{p12} and common numbering at a fixed high zero.

Gaussian tail amplitudes tend to one with $o(1)$ perturbations as $X,\Lambda\to\infty$. Thus fix the bounds for $A$ before taking $\delta$ in \S\ref{p34} so small that
\[
             c\delta\le M^{[0]}/A\le C\delta<Q(0,d_*/2).
\]
This compact positive ratio range holds on all needed enlargements. By \S\ref{p58} and \S\ref{p61} the same annular inverse for local analytic angle differences extends the estimates to a fixed smaller complex rotation neighborhood. Derivatives of (1) retain their bounds there. For paired replacements the actual and scalar $M^{[0]}$ differ by $O(\epsilon/\rho)$ by the lift and (2), controlling the time shift below.

\paragraph*{Normalization by peak height.}

First omit every term involving the outgoing data of \S\ref{p59}. Use a weight-zero term
\[
 V_0=A Q(A^2 s+\sigma,\theta),\qquad
 Q(\sigma,d_*/2)=M^{[0]}/A,                                      \tag{3}
\]
where $s$ is explicit microscopic physical time. The strict time derivative at the peak and local analyticity of the orbit (heat argument of \S\ref{p56} on fixed extended intervals) give bounded positive $\sigma$ analytic near the ratio range. Use $\zeta=A^2s+\sigma$ in the scalar inversion (4) of \S\ref{p31}. Triangular orders and bounds persist with smooth bounded dependence on $(A,M^{[0]})$. Differentiating at fixed $s$ costs only powers of $\zeta$ and analytic coefficient derivatives. By \S\ref{p32} positive-time anti-periodic terms with fixed derivatives admit $e^{-(\pi/d_*)^2\zeta}$ times polynomials in $1+\zeta$. Use any sufficiently small fixed negative-time decay rate as in \S\ref{p31}.

In the polynomial algebra of positive-weight jets including the new symbols, write $V$ for the current sum. Determine a positive-weight series $\phi$ and impose through the working weight
\[
 \begin{aligned}
      (\mathscr R V)(0,d_*/2+\phi)&=0,\\
                V(0,d_*/2+\phi)&=
          \sum_{j\ge0}\frac{(-\phi)^j}{j!} M^{[j]} .
 \end{aligned}  \tag{4}
\]
Apply the normal derivation \emph{before} substitution, holding all slow arguments including $M^{[0]}$ fixed when evaluating the angle. The leading normal derivative has $\phi$-derivative $A^2 Q_{\theta\theta}(\sigma,d_*/2)$ bounded away from zero, so the first identity determines $\phi$ given $V$. At each weight the new part of $\phi$ drops out of the left height by $Q_\theta=0$ and enters only higher weights on the right since $M^{[j]}$ has weight $j$. Thus each new coefficient of $V$ has prescribed value at $s=0,\theta=d_*/2$. In the triangular order of \S\ref{p31} add at each monomial a multiple of the homogeneous $Q_\zeta(A^2s+\sigma,\theta)$, nonzero there with uniform margin by (3), including induced changes when solving subsequent equations. This gives (4) to any finite weight by finite Taylor operations and analytic divisions with strict margins. Dilation as in \S\ref{p58} preserves these choices. The ratio in (3) and position correction are dimensionless, both height expressions have degree one, and division by the corresponding power of $A$ leaves the same scalar inverse and height data. Thus conversion to common units removes the frozen scale.

The retained jets stay away from both walls, so need no wall parity. For outgoing polynomial data of \S\ref{p59} preserve all choices independent of their jets. Solve the remaining monomials on the full circle as there. The shifted inverse in $\zeta$ still uses the function of \S\ref{p36} tending to one to remove the final constant. Subtract the outgoing polynomial on a future ray using $s=(\zeta-\sigma)/A^2$ in its powers. This remains a particular polynomial since explicit time has speed one and the prescription is independent of oscillator and lift. Fixed linear choices in $\zeta$, including polynomial subtraction and limit functional, preserve analyticity in $A,M^{[0]}$ by (3). A smooth time cutoff may be confined to real $\zeta$ at a fixed location. The uncut parabolic equation gives strip analyticity of the full solution in $\zeta$ by \S\ref{p56}. Data jets retain a data factor under differentiation, so the outgoing prescription cannot affect (4) for the pure rule. On the physical matching strip the normalized change costs $O(1/(B\rho))$ up to bounded factors, since each term carries such a factor and explicit positive time polynomials are outgoing Taylor terms. Fixed powers of $1+\log\rho$ are harmless on a logarithmic strip.

\paragraph*{Checking the rule on the exact line connection.}

Apply the pure rule without metric or outgoing variables to the physical pair of $Xv_e$ of \S\ref{p35} on patches of \S\ref{p32}. Its small incoming residual adds a term in $G$ under normal differentiation of the basic pair, then differentiated terms under slow derivatives. Two normal and any fixed further derivatives of this finite expression cost finitely many unit derivatives of $F$ times bounded annular factors. Arrange arbitrary powers on enlarged patches by (1) of \S\ref{p35}. At positive times differentiated field coefficients also decay, retaining fixed polynomial factors times the orbit exponential.

Take $\rho=L=i d_*$, $s=L^2h$, $|s|\le40D\log L$, $|y|\le(\log L)^b$ with enlarged $b$. At the starting zero of $W$ labeled $i$ the incoming lift equals $i d_*$ to arbitrary precision by \S\ref{p35}. Throughout the patch $A=1+O(L^{-c})$, $\Theta=i d_*+y+O(L^{-c})$ for some $c>0$ absorbing logarithms, by the incoming polynomial bound and the starting lift, or (1) of \S\ref{p35} and slope $X/L=1+O((1+|y|)/L)$. Thus the shift in (3) differs from the constant $\sigma$ of \S\ref{p32} by $O(L^{-c})$. Slow derivatives cost $O(L^{-j/24})$ by \S\ref{p35}. The coefficient bounds now give the following in microscopic units with all needed fixed derivatives.
\par\smallskip\noindent\(\bullet\)\enspace With orientation $(-1)^i$ the field equals $Q(s+\sigma,y)$ up to $O(L^{-c'}H(s+\sigma))$ for some $c'>0$, with residual $O(L^{-m}H(s+\sigma))$ for any prescribed $m$ at sufficiently high orders. Indeed (2) bounds the new symbols to their weight even with fixed derivatives. Shift error $O(L^{-c}(1+|s|))$ preserves $H$, and spare weights absorb logarithmic losses. Increasing $D$ as in \S\ref{p32} gives agreement to arbitrary powers with oriented $W/L$ on the starting slice by negative exponential comparison.
\par\smallskip\noindent\(\bullet\)\enspace At each terminal extremum \emph{of the approximation} the magnitude equals $m((\ell+1/2)d_*)/L$ to the same precision. Indeed write the actual angle as $(\ell+1/2)d_*+\phi_*$ with $\phi_*=O(L^{-c'})$. Evaluate the first identity of (4) freezing slow arguments there. It represents the actual spatial derivative up to arbitrary residual precision, and its fast derivative stays uniformly away from zero near the peak. The mean value theorem and Taylor remainder thus give $\phi_*$ to the required precision from the formal solution. The second identity and anti-periodicity give the Taylor formula for $m(\Theta-\phi_*)/L$ with remainder controlled by (2). This avoids differentiating separate implicit shifts on individual lobes.

These verify the inputs on $V$ in \S\ref{p33}. Strict branch comparison and endpoint levels use relative agreement with $Q$ including derivatives and the residual. Bracketing uses also the starting comparison and terminal peaks. Position recovery uses the same bounds and starting positions. Hence
\[
      \big|\,W/L - V\,\big|\le C_n L^{-n}                           \tag{5}
\]
in original orientation through $-D\log L\le s\le0$ for any preassigned $n$ with these choices. Use the enlarged-patch comparison of \S\ref{p34} through positive logarithmic times. Thus the rule with the actual slow continuation and absolute numbering reproduces the line solution to this accuracy on both sides of departure, without invoking uniqueness from a single unbounded time slice.

\paragraph*{Accuracy on the annulus.}

Use rotation words of \S\ref{p58}, normalization (3)--(4) and cutoffs of \S\ref{p59} with time origin zero. On the active high annulus $r\ge r_a/8$ as $X\to\infty$ restrict the large slow boxes of \S\ref{p56} to
\[
            |\rho^2 h|\le c\,\rho^{\mu/2}.
\]
Here scalar physical time $h=B^2(\hat t-t_*)$ is comparable to $h_r$. Before the outgoing cutoff $|\rho^2 h|\le C\log\rho$ on the jet support. In (4) of \S\ref{p56} decrease $\delta_0$ if needed to $0<\delta_0<\mu/4$, preserving the power inequalities with equal spatial and temporal widths $\rho^{\delta_0}$. By (2) enlarged boxes satisfy $\tau\le\tfrac12 T_s^{-2+\mu}$ in (3) of \S\ref{p61} at large positions. Thus (9) of \S\ref{p61} gives arbitrary-power smallness of the incoming force in unit Hölder norm for local replacements including linearized chart evaluation. Elsewhere on the negative high tail use (3) there directly. Compare with the physical flat solution of (2) of \S\ref{p61} with the common scalar force $F_b$ at $T=T_s$. The curved equation uses the affine correction in (9) there and the high-mode residual following it. The flat solution and its $\tau$ derivative at fixed Gaussian output, each with one spatial derivative, are uniformly bounded on the tail by (6) there. Use the displacement and height comparisons (2) of \S\ref{p56} and (1)--(2) of \S\ref{p58} with deterministic position $z$ formed from $T_s$.

Thus the unforced replacements, slow derivative and overlap bounds of \S\ref{p58} apply. New positive-weight factors obey (2). The bounded analytic shift in (3) preserves the angular bounds for shifted circle arguments. Nearby lifts on overlaps share an angle interval after adding a multiple of the period, with derivatives of (1) bounded in the actual lifted variable. Through the negative logarithmic window use (3) of \S\ref{p58} for increment differences relative to the scalar counterpart, costing $O(B^{-1})$ for outgoing data before exponential decay. For the pure scalar increment subtract the unchanged incoming part, reducing the exponential rate for the bounded shift and enlarging constants on compact explicit times. At positive times use the full jet followed by the prescribed polynomial after cutoff. The weight, partition and cutoff arguments of \S\ref{p56} and \S\ref{p59} give arbitrary powers for the real microscopic residual. Uniform negative-time complex angular bounds then give any prescribed smaller power at fixed reduced radius by \S\ref{p42}. Fix orders and radii before taking $C_1$ large for omitted incoming modes. Choose the force power in \S\ref{p35} after the rule orders to absorb finite differentiation errors and allow local replacements. At the logarithmic edge only (2) and the bounded shift enter for the leading coefficient. Enlarging the domain of the finite-order estimates leaves the shift unchanged.

\section{Matching on the shell and null control}\label{sec17}
For Proposition~\ref{addition} we match a low-frequency formula at the scalar position to a high-frequency local departure with prescribed mean. We estimate the mismatch before correction and verify Lemma~\ref{thin} for the corrected trace.

\subsection{The low and high frequency expressions on the same domain}\label{p63}

As in \S\ref{p60} take $R_c=a/2$, $r_a=a/8$, $L=2a$, $R_f=R_c+L$ and a distant cut $L_o$. Let $P$ be the smoothed ordinary solution and $F_{\rm add}$ the increment of \S\ref{p65}. Fix a polynomial $g_0$ approximating $g+F_{\rm add}$ on the ball through the front as in \S\ref{p60}. Set $\Lambda=\log K$,
\[
       K e^{-\beta_*^2/12}=\beta_*,\qquad t_*=L^2/\beta_*^2,\qquad
           B^2=\Lambda/(3t_*),\qquad h_r=B^2(t-t(0)).
\]
Here $t(0)$ corresponds to $\hat t=t_*$, with $\tau=(\Lambda/3)\log(\hat t/t_*)$ as in \S\ref{p43}. Put $z_r=B(L-r)$. The input $X$ labels points of the stationary chart. We use height $Y/(KG)$ in the Gaussian equation and $Y/B$ for the physical comparison. Use the reference $Y_e$, scalar comparison $v_b$ and maps $T,T_s$ of \S\ref{p61}. Evaluate comparison formulas at
\[
                Z=T_s(\tau,X),
\]
which may differ by a fixed amount from stationary $X$ on bounded intervals. The actual Gaussian position is $T=Z+O(\epsilon)$ with the derivative and angular bounds there. Both maps are the identity in the plain region. The small position error in (11) of \S\ref{p60} concerns $Z$. Write $j_Z=j(Z)$ and $A_B=\Lambda^\xi$ for small fixed $\xi>0$.

Use the exact line $v$ of \S\ref{p34} and $\pi=v-v_e$ of \S\ref{p35}. On $Z\le A_B$ set
\[
                      Y=Y_e+K G\ \pi(\tau,Z),                      \tag{1}
\]
with actual output $KG$. On $Z\ge2A_B$ apply \S\ref{p62} with the outgoing rule of \S\ref{p59} for $g_0$ and its ordinary evolution $g_+$. Add negative-time increments to the actual reference as in \S\ref{p58}. At positive times through $h_r=h_0/2$ use the full patched fields, passing exactly to $g_+$ beyond the positive cutoff. For initial agreement on both sides use increments relative to individual replacements until the right cutoff, then interpolate the entire field to $g_+$. The incoming-minus-replacement error there is smaller than every prescribed inverse power in unit $C^{2+\alpha}_{\rm par}$, preserving the residual estimates. Interpolate on $A_B\le Z\le 2A_B$ by a smooth cutoff in $Z/A_B$. Near the artificial source follow \S\ref{p58}. In scalar physical position omit high increments before $r_a/4$, take them in full from $r_a/3$ and turn on the added residual from $r_a/2$ to $2r_a/3$. Keep both correction equations intact. Positive comparison needs only $r\ge r_a$.

All negative additions and $F_b$ vanish before a fixed late slab by $v_e=v$ for $\tau<-1/8$ and the logarithmic supports. There $Z\le2A_B$ implies $r\ge L-o(1)$, separating (1) from the omission. The high approximation starts with $r$ bounded away from zero as required in \S\ref{p62}. Retain the residual of $Y_e$ apart from (9) of \S\ref{p61} as the exponentially small angular error $r_{\rm hi}$ on the entire ray.

\paragraph*{Matching and residual.}

Use the scaled units and input angular radius of \S\ref{p56} and \S\ref{p60}. A generic power $C_*$ may increase finitely often independently of precision $n$. Derivative orders for inverses and cutoffs after jet evaluation are fixed. On $Z\le2A_B$ outside the region $Z<R$ of exact incoming agreement, the normalized residual of (1) minus $r_{\rm hi}$ is bounded by
\[
                       C b_* (1+Z)^{C_*},\qquad
               b_*=\Lambda^{-1/10000}.                            \tag{2}
\]
It vanishes for $Z<R$ (shrinking $R$ by a fixed factor if needed) and for $\tau<-1/8$. Take $3A_B\le R_1/2$ of \S\ref{p61}. In scalar output coordinates $(\tau,Z)$ subtraction of the incident equation gives the model difference
\[
 \pi_\tau-Z^2\{\pi''+(v_e+\pi)^3-v_e^3\}+2\pi=-F .
\]
This cancels the pure part of (9) of \S\ref{p61} since $\chi=1$. For the actual difference use $u_e=Y_e/(KG)$, the extra $F_b'(Z)(T-Z)$ and the geometry and derivative rules from (5) onward in \S\ref{p60}. In the local units of (2) of \S\ref{p56}, $T\circ T_s^{-1}$ is $O(\epsilon)$ from identity. Section~\ref{p61} controls scaled time and angular terms even after inverse scalar differentiation. Thus coefficient errors cost $O(\epsilon(1+Z)^{C_*})$. By (8) of \S\ref{p61} and its reference comparison, $|u_e-v_e|\le C(b_*+\epsilon(1+Z))$. The bounds for $\pi$ include all required fixed unit derivatives by \S\ref{p35}, \S\ref{p34} and the local normalized equation. This proves (2) with unit Hölder control. We use (9) of \S\ref{p61} literally, avoiding evaluation of scalar functions at complex normal positions. At positive times only real angles are needed.

For retained $Z\ge A_B$, \S\ref{p62} gives normalized residual $O_n(Z^{-n})$ apart from $r_{\rm hi}$ at negative times and through the positive cutoff where $r_{\rm hi}$ is negligible. For this normalized order use $P_{\rm jet}\ge\max(30,n)$ in place of $P_*$ in \S\ref{p56} and real accuracy $M$ with $9M/50>P_{\rm jet}+4$. At negative times use the interpolated angular analytic radius there. Before any increment, (3) of \S\ref{p61} gives arbitrary powers only for the force. Take $C_1$ large for the angular truncation error. Beyond the positive cutoff $g_+$ solves the physical equation exactly.

On $A_B\le Z\le2A_B$ the two expressions differ in normalized unit $C^{2+\alpha}_{\rm par}$ by at most
\[
                 C_n\{b_* (1+Z)^{C_*}+ Z^{-n}\},                 \tag{3}
\]
in the angular norm for negative times and on the real sphere for positive times. We track the power loss separately from derivative orders.

First take $|\tau|\le D_3\log Z/Z^2$ for fixed $D_3$ covering all local cutoffs and powers in (2) of \S\ref{p35} and \S\ref{p34}. Freeze frequency $Z$ at the center in physical microscopic units. The model uses $z=\log(Z/6)-3\tau$ and time $\tau$.

\emph{From the line to the flat solution.} At equal Gaussian position the two physical differential rules for the auxiliary flat solution differ from the model by $O(\epsilon)$ coefficients with all fixed unit derivatives, by the calculation after (5) of \S\ref{p60}. Indeed $\partial_{z_{\rm flat}} Z=K e^{-x^2/12}/\sqrt{B^2\hat t}$ in place of $Z$, $\partial_h Z=3Z+O(\epsilon Z)$ at fixed flat position, and $h-\tau=O(|\tau|/\Lambda)$ with the same relative height estimate. By (8) of \S\ref{p61} and the chain rule the normalized incoming jets differ by $C_i(b_*+\epsilon(1+Z))$ through every required fixed order. Local unforced replacements introduce errors of arbitrary inverse power in these derivatives by (2)--(3) of \S\ref{p61} for the inhomogeneity, the local difference equation and interior smoothing on the enlarged box.

\emph{From the flat solution to the shell.} The actual physical jet on paired unforced replacements differs from the auxiliary flat one by $O_{i,C_1}(\epsilon)$ by \S\ref{p58}. The explicit time argument changes by $O(\epsilon Z^2|\tau|)$ before amplitude factors and their variations. Section~\ref{p62} gives the normalized jet precision for lifted angles and $M^{[j]}$ as well.

\emph{Passing to the two expressions.} Finite products of bounded factors cost at most a constant times the largest individual error. Use bounded derivatives for shifted time and order-zero parameters in coefficients, absorbing time powers in oscillatory exponentials. Extra metric terms carry small drift, its derivatives or actual angular words. Pure scalar coefficients are independent of the angular metric. Outgoing terms cost $C/B$ at most. Thus (5) of \S\ref{p62} gives (3), since (1) differs from the model by the incoming comparison. Differentiating pulled-back values uses two spatial derivatives and one time derivative of the position change with parabolic Hölder bounds as in \S\ref{p58}, valid also at positive real times.

At local cutoffs the exponential and ordinary Taylor comparisons of \S\ref{p59} give arbitrary powers for discarded terms. Earlier than the central box in the fixed negative slab both additions are negligible by (2) of \S\ref{p35} for large $D_3$. Later on the positive side, (1) is small up to incoming error by the high powers of \S\ref{p34}, and $g_+$ costs $O(1/(BZ))$. This proves (3). Choose the outer powers first, then a sufficiently large fixed logarithmic box. Enlarge $D$ in \S\ref{p32} and \S\ref{p33} accordingly, preserving the fixed powers and slow estimates. A common $C_*$ suffices. At every finite order jet differences in frozen units retain the power in (8) of \S\ref{p61}, with undifferenced factors bounded. The final two derivatives, time and height conversions, cutoffs and residual cost a fixed power independent of order. Oscillatory exponentials absorb powers of logarithmic time. Other fixed logarithmic powers cost one power of $Z$ for large $Z$.

Take $p=16$ in the spatially weighted terminal inverse and $\gamma=1/40000$. Choose $\xi$ with $\xi(C_*+100)<\gamma$, then $n$ with $\xi(n-100)>1$. Increase fixed orders as needed, including the incoming precision of \S\ref{p35}. On the retained region the cutoff in $Z/A_B$ costs at most two further powers from $j_Z$ in the normalized equation and a fixed chart power included in $C_*$. Bounded normalized values give the same bounds for quadratic and cubic cutoff errors. Thus the retained new residual satisfies
\[
      |r_{\rm late}|\le C \Lambda^{-2\gamma}(1+X)^{-30},
            \qquad -1/8\le\tau\le0,                               \tag{4}
\]
with unit Hölder control in the analytic norm, vanishing near the small end. The same holds on $[-1/4,0]$ if needed. For the weight use comparability of $Z$ and $X$.

\paragraph*{The two negative-time inverses.}

For the comparison potential add $\pi(\tau,Z)$ to $v_b$ and use on the high part the pure flat rule of \S\ref{p62} on its replacements with the same input cutoffs. This scalar rule runs only through departure with zero increment near the source. Relative to the incoming scalar it obeys (2) of \S\ref{p50}, with compact additions on the late slab. Indeed for large $Z$ the new potential costs
\[
              C j\,e^{-\kappa j|\tau|}\mathbf 1_{\tau\ge-1/4}
                        +C(1+X)^{-3}\mathbf 1_{\tau\ge-1/4}
\]
by (2) of \S\ref{p35} and the negative-time exponential bounds of \S\ref{p62}. On the high support $j\asymp\rho^2$, and for $R\le Z\le2A_B$ we have $j\asymp Z^2$. By the end of \S\ref{p62} and (3) of \S\ref{p58} the actual and scalar changes differ in angular norm by at most this bound times $C_{C_1}\epsilon$. In (1) the normalized addition is identical, so use $u_e-v_b(Z)=O_{C_1}(\epsilon)$, $T-Z=O_{C_1}(\epsilon)$ and deterministic coefficient comparison. Both changes vanish near zero. These value estimates persist across the omission without requiring residual control inside the actuator.

Apply (4) of \S\ref{p50} with the density of \S\ref{p53} and the finite-band perturbation bounds, linearizing about the entire new reference. Fix a sufficiently large nonresonant $c>2p+10$ as there. By (4) above and (2)--(5) of \S\ref{p57} in the form of \S\ref{p58}, the actual band correction satisfies
\[
               |y|\le C_{C_1}\Lambda^{-2\gamma}
                            e^{(c-p)\tau}(1+X)^{2-p}.             \tag{5}
\]
Indeed (4) and fixed support give source norm $O_{C_1}(\Lambda^{-2\gamma})$ including the time moment, hence this contraction radius by (2) of \S\ref{p57}. Boundedness in the stronger norms suffices for exponential smallness in (5) there. At the plain small end, where the source in (4) vanishes, the power $0.8$ bound retains the size factor in (5) above. Fix the radii, then take $C_1$ sufficiently large to leave full residual below $K^{-P_0}$ in $\mathcal B$ after the fixed omission, for any required fixed power. The update keeps the input position on the actual graph.

Passing from the band in \S\ref{p57} to the full inverse needs a time weight since (5) cannot afford a factor $\sqrt\Lambda$. The perturbation is of order zero, bounded by
\[
       C_{C_1}\Lambda^{-2\gamma}e^{(c-p)\tau}
\]
\emph{including} potential factors since $j\lesssim X^2$ on the tail and $j(1+|u_e|)$ stays bounded near zero. Use the \emph{first} test estimate of \S\ref{p50} with $J_*=1-\tau$ on all angular modes. It persists in \S\ref{p53}. The square controls the transformed test's Hardy norm via its time derivative, and extra-coefficient absorptions there and in \S\ref{p49} preserve this square bound uniformly for fixed data. Thus for the adjoint $G$ before (5), with $c_0=1$,
\[
      \|h/(1-\tau)\|_b+\Lambda^{-1/2}\|h\|_b\le C\|G h\|_b .
\]
Since $(1-\tau)e^{(c-p)\tau}$ is bounded, the perturbation times $h$ costs $o(1)\|Gh\|_b$. This absorbs all modes without differentiating (5) and preserves the second test estimate.

Consequently (4) of \S\ref{p49} retains its dimensional polynomial exponents. In the outer region $X$ is exponentially small, (1) equals the incoming reference and the lift equals $P$. The normalized fields excluding the lift and their first derivatives in $X$ units are polynomially bounded by (7) of \S\ref{p61}, the plain angular estimates and the small-box bound of \S\ref{p57}. Indeed the scalar difference has the smooth defect and zero correction trace of (7) of \S\ref{p61}. For the angular correction only the scalar normal operator is principal in the normal variable, with bounded angular multipliers on the band. Scaling by $X^2/j$ leaves bounded source and lower terms. Gradient estimates for bounded forcing on scaled boxes, also at the smooth straightened zero wall, give the derivative bound at both projected stages. Use the analytic norm for angular derivatives. Gaussian conversion gives (1) of \S\ref{glue} and the initial trace. Polynomial integrals for the last correction persist since normalized values stay uniformly bounded on the tail and only the lift is unbounded near zero. Thus \S\ref{glue} yields a bounded physical trajectory off the actuator through $h_r=0$ with the prescribed exterior and initial data. A sufficiently large length ratio gives $O(K^{-10})$ errors on the retained interior and through exterior transitions. For fixed parameters boundedness on $r\ge r_a$ follows from initial Gaussian suppression including derivatives.

\paragraph*{Positive interval and residual mass.}

For $0\le h_r\le h_0/2$ use (1) and the high rule without band or remote corrections, passing smoothly to $P$ at the distant cutoff as in \S\ref{p60}. With $V=Y/B$, space scaled by $B$ and $R_*$ as there,
\[
 \begin{aligned}
 |V|&\le C(1+R_* e^{-\kappa R_*^2 h_r}),\\
 |\partial_{h_r} V-\Delta V-V^3|&\le C\Lambda^{-2\gamma}R_*^{-9},\\
 |V(0)-Y_{\rm true}(0)/B|&\le C\Lambda^{-2\gamma}R_*^{-6}
                                        \quad(r\ge r_a).
 \end{aligned}  \tag{6}
\]
By \S\ref{p60} with the bounded shift to $Z$, $R_*\asymp1+\sqrt j$ and $KG/B\le CR_*$, also at the small end by the Gaussian formula. For the first bound on $Z\le2A_B$ use (2)--(3) of \S\ref{p34}. On $R\le Z\le2A_B$ the normalized incoming error $O(b_*+\epsilon(1+Z))$ stays bounded after multiplication by $R_*$ by choice of $\xi$. On compact ranges and near zero the lift height and unlifted normalized fields are bounded. Elsewhere use \S\ref{p59} with the bounded shift of \S\ref{p62}. For the second bound multiply (2)--(3) above and the high residual estimate by $O(R_*)$ and bounded $\partial_{h_r}\tau$. Section~\ref{p61} gives arbitrary powers of $K^{-1}$ for $r_{\rm hi}$ also on this short positive interval. The small-end derivative argument without (5) makes the remote cutoff commutator exponentially small. The last bound follows from (5) at zero and the gluing error with $R_*\le CK$.

Estimate (6) gives the hypotheses of the comparison after (10) of \S\ref{p60} with power $2\gamma$. This continues the solution on $r\ge r_a$ within $C\Lambda^{-2\gamma}R_*^{-6}$ in height divided by $B$. Keep zero exterior data and prescribe zero discrepancy on the inner boundary. We use the solution only a fixed distance beyond it.

In the units of \S\ref{p64}, at $h_r=h_0/2$ for $|z_r|\le C_3\log\Lambda$,
\[
        Z=6e^{z_r+3h_r}\{1+O_{C_3}((1+\log\Lambda)^2/\Lambda)\}
\]
by (11) of \S\ref{p60} for $T$, with $T-Z=O(\epsilon)$ and zero shift on the plain region. The ratio $(KG/B)/Z$ is one to the same accuracy. For (1) compare $V$ with $W(h_0/2,z_r)$ using (8) of \S\ref{p61} and (6). Indeed $Z v(\tau,Z)=W(\tau,\log(Z/6)-3\tau)$ and the first derivatives of $W$ are bounded at these positive times. On compact intervals off zero $v_b-v_e=O(b_*+\epsilon)$ by the scalar inverse and \S\ref{p12}. Near zero use $v_b-v_0=O(b_* B_1)$, $|p_k(Z)-p(Z)|\le C Z^{1.8}/\Lambda$ from \S\ref{p12}, and the reference bounds of \S\ref{p61}, separating $P/B$. On $R\le Z\le2A_B$ multiplying the normalized difference by $Z$ still gives a negative power of $\Lambda$. For $Z\ge A_B$ the high formula is now $g_+/B$ and $W$ decays to arbitrary powers in $Z$ by \S\ref{p34}. Thus the error against $W(h_0/2,z_r)$ in height divided by $B$ is $O(\Lambda^{-\gamma_1})$ throughout for some $\gamma_1>0$. Even adding or omitting a uniformly bounded target, the radial integral of physical error is at most
\[
            C(1+\log\Lambda)(\Lambda^{-\gamma_1}+B^{-1})
                         =o((\log B)^{-1/2})
\]
since $B\asymp\Lambda$.

Use the outer estimates after (11) of \S\ref{p60}. For $z_r>C_3\log\Lambda$ in the retained region the field equals $g_+$ up to $O(B\Lambda^{-2\gamma}R_*^{-6})=o(1)$ by exponential growth of $R_*$. For the opposite tail subtract $P/B$ in the true equation on $z_r\le0$, where both scaled heights are bounded. The direct Gaussian, (5) and remote estimate bound the initial difference by $C(e^{c_2 z_r}+K^{-9})$. The supersolution $Ce^{C_4 h_r}(e^{c_2 z_r}+K^{-9})$ gives physical error $o(1)$ for $z_r<-C_3\log\Lambda$ with $C_3$ large. There $P$ converges uniformly to $g$ and $F_{\rm add}=0$. Both outer parts have negligible physical line term by \S\ref{p34} and its left-hand estimate. Preliminary free smoothing ensures smooth ordinary data and solutions.

In the actuator ball put $H=g+\beta(t)F_{\rm add}$ with $\beta$ rising smoothly from zero to one. Write $Y$ for the exact exterior field in physical units. Take $H+\theta(Y-H)$ with a fixed smooth spatial cutoff $\theta$ vanishing near $r\le r_a$ and equal to one before the ball's edge. Time traces agree at the initial and continuation joins, so no jump term occurs. The spatial commutator is $-2\nabla\theta\cdot\nabla(Y-H)-(Y-H)\Delta\theta$. For fixed parameters $\nabla Y$ stays bounded on this transition by interior heat estimates with bounded source $Y^3$ and smooth initial trace, since the joins preserve the equation there and both walls are a positive distance away. The remaining terms involve only bounded fields and derivatives of $H$. Thus the residual is bounded, spatially continuous for almost every time and supported compactly inside the ball. It admits the $L^1_t\mathcal C$ approximation of \S\ref{p65}.

Split terminal errors smoothly with margins around the logarithmic interval. Sending polynomial tolerance to zero diagonally gives (1)--(2) of \S\ref{p64} with $U_B(h,z)=W(h+h_0/2,z)$. Elapsed time before free relaxation is $O(\Lambda^{-1})$.

In dimension one work separately on the two rays with $r=|x-x_c|-R_c$, zero drift and $\psi=r$. There are no angular operators, shifts or angular cutoffs. Apply the scalar estimates, joining to the exterior solution and comparisons with each side's ordinary data and the same line orbit. The actuator interpolation joins their traces. In \S\ref{p64} sum the two one-dimensional Gaussian estimates.

\subsection{Local addition and exact null control}
\begin{proof}[Conclusion of the proof of Proposition~\ref{addition}]
For fixed data first choose the line trajectory, finite derivative orders and powers, then the angular ratio for the required accuracy and finally sufficiently large $k$. We verify (3) of Lemma~\ref{thin} for the above shifted line with $H=(1+\log B)^2$. Use \S\ref{p34} on $[h_0/2,h_0]$ for the sup and weighted bounds, then \S\ref{p25} including $L^1$ decay at least as fast as $(1+h)^{-1/2}$. The two free evolutions of \S\ref{p64} give the prescribed uniform accuracy in arbitrarily short time.
\end{proof}
\begin{proof}[Proof of the null assertion of Theorem~\ref{main}]
For zero datum take zero control. Otherwise smooth freely for less than $T/4$ to obtain $g\in\mathcal C$. With $\delta$ from the small-data theorem for duration $T/2$ and the actual actuator, approximate $-g$ within $\delta/2$ by a smooth compact increment. Section~\ref{p65} realizes it within another $\delta/2$ in less than $T/4$. At the resulting time $t_1<T/2$ the sup norm is below $\delta$. Apply small-data control on $(t_1,t_1+T/2)$, then extend the state and force by zero to $T$. The finitely many bounds have finite maximum. Matching $L^2$ traces cancel intermediate endpoint terms in the weak equation, giving the required distributional derivative, boundary condition and both endpoints.
\end{proof}

\section{Approximation at a prescribed time}\label{approx}
\begin{proof}[Completion of the proof of Theorem~\ref{main}]
\emph{Steering to and from zero.}
We use two results of the preceding construction. First, the null assertion just proved in \S\ref{sec17} gives a bounded control and a bounded solution in the stated class that takes the given $y_0$ to zero in time $T/2$.
The second result concerns short trajectories from zero. For every $F\in C_c^\infty(\Omega)$ and every $\eta,b>0$ there is some $0<s<b$ and a bounded controlled solution $z$ of \eqref{physical} on $[0,s]$ with
\[
 z(0)=0,\qquad \|z(s)-F\|_\infty<\eta .
\]
Here and below, changing the initial value in \eqref{physical} leaves the actuator unchanged.

This second assertion follows from the consequence of Proposition~\ref{addition} in \S\ref{p65}, applied with zero starting state. The proposition itself adds an increment supported in a doubled ball by acting in the smaller ball, provided a fixed enlargement lies inside the domain. The argument following it propagates this ability from $\omega$ along finite chains of balls. Each interior path has positive clearance, and finitely many neighborhoods suffice to cover the compact support of $F$. Thus the control still acts only in $\omega$, even for increments supported away from $\omega$. The short solution is continuous in $C_0(\Omega)$. Since the force and the solution are bounded, the right side belongs to $L^2((0,s)\times\Omega)$ and the linear energy formulation gives the regularity required here.

\emph{Choice of the increment.}
Fix $1\le p\le\infty$, $y_1\in X_p$ and $\varepsilon>0$. Take $F\in C_c^\infty(\Omega)$ with $\|F-y_1\|_p<\varepsilon/2$. For finite $p$ this is the usual density of test functions \cite[p.~12]{hunter}. To see it for $p=\infty$, approximate $y_1$ on $\overline\Omega$ by a real polynomial $P$ with uniform error less than $\varepsilon/6$ by Stone--Weierstrass. The set where $|y_1|>\varepsilon/6$ has compact closure in $\Omega$, so there is a cutoff $0\le\chi\le1$ in $C_c^\infty(\Omega)$ equal to one there. Taking $F=\chi P$ gives
\[
 |F-y_1|\le \chi|P-y_1|+(1-\chi)|y_1|\le\varepsilon/3 .
\]
For continuous functions on the closure, the uniform norm equals the essential supremum on $\Omega$, since every neighborhood of a maximum point meets the interior in a set of positive measure.

\emph{Placement at the terminal time.}
Set $c_p=|\Omega|^{1/p}$, with $c_\infty=1$. Use the short trajectory for this $F$ with $b=T/2$ and $\eta=\varepsilon/(2c_p)$. Its duration $s$ is known only after the trajectory has been chosen. Writing $(u_-,y_-)$ for the first pair and $(v,z)$ for the short one, take
\[
 (u,y)(t)=
 \begin{cases}
 (u_-,y_-)(t),&0<t<T/2,\\
 (0,0),&T/2<t<T-s,\\
 (v,z)(t-T+s),&T-s<t<T .
 \end{cases}
\]
The two traces at each join are zero in $L^2(\Omega)$. The equation is autonomous and zero is an equilibrium. Time integration by parts on the three intervals therefore gives the piecewise derivative with no jump terms. More explicitly, against any smooth compactly supported time test times a fixed $H^1_0$ function, the two endpoint pairings at each join cancel \cite[Theorem~6.42]{hunter}. The piecewise derivative lies in $L^2(0,T;H^{-1})$, the squared spatial energy norms add and the maximum of the three individual bounds is finite. The continuous $L^2$ trace obeys the same spatial essential bound even at exceptional times, by $L^2$ approximation from ordinary times.
Since $y(T)=z(s)$, we have
\[
 \|y(T)-y_1\|_p
 \le c_p\|z(s)-F\|_\infty+\|F-y_1\|_p<\varepsilon .
\]
This proves the asserted approximation, including when $y_1$ need not belong to $L^2$.

\emph{The restriction at the uniform endpoint.}
Consider any bounded trajectory in the stated class. Write $G=y^3+\mathbf1_\omega u$ and $M=\|G\|_{L^\infty((0,T)\times\Omega)}$. Let $S(t)$ be the Dirichlet heat semigroup on $L^2(\Omega)$. At every positive time it maps $L^2$ into $C_0(\Omega)$, since its kernel is continuous up to the boundary, vanishes there and is bounded by the free Gaussian \cite[Theorem~5.3.4]{heat}. Indeed $L^2$ data are integrable here, so dominated convergence applies for each fixed time. Also $0\le S(t)1\le1$, and positivity and self-adjointness give
\[
 \|S(t)\phi\|_1\le (S(t)|\phi|,1)=(|\phi|,S(t)1)\le\|\phi\|_1
 \qquad(\phi\in L^2(\Omega)).
\]

For $0<h<T$ put $D_h=y(T)-S(h)y(T-h)$. Test the equation on $[T-h,T]$ against $w(t)=S(T-t)\phi$. This is the time reversal of a homogeneous heat solution with $L^2$ initial value, so $w\in L^2(T-h,T;H^1_0)$ with $w_t\in L^2(T-h,T;H^{-1})$. Its equation is $w_t=-\Delta w$. Integration by parts in the energy class \cite[Theorem~6.42]{hunter} cancels the gradient terms and yields
\[
 (D_h,\phi)=\int_{T-h}^T (G(t),S(T-t)\phi)\,dt,\qquad
 |(D_h,\phi)|\le hM\|\phi\|_1 .
\]
Choosing $\phi=\operatorname{sgn}(D_h)\mathbf1_{\{|D_h|>hM\}}\in L^2(\Omega)$ gives $\|D_h\|_\infty\le hM$. Hence $y(T)$ is an $L^\infty$ limit of members of $C_0(\Omega)$. This space is closed in $L^\infty$ because its norm is the uniform norm and uniform limits preserve continuity and zero boundary values. Thus the upper inclusion holds as well. In particular the constant target one has distance exactly one from $\mathcal R_T(y_0)$ in $L^\infty$. Every reachable state vanishes continuously at the boundary, and zero itself is reachable.
\end{proof}

\section*{Use of artificial intelligence}
OpenAI Codex developed the mathematical argument, ran exploratory calculations, drafted the manuscript and checked the reasoning and exposition.

\end{document}